\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Geometric Approximation and Dimensional Transfer},pdfauthor={Fengyou Sun},pdfsubject={The Halo Programme, maximal operators and differentiation bases}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\newcommand{\Q}{\mathcal Q}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\logp}{\log^+}

\allowdisplaybreaks[2]
\title[Geometry and transfer in the Halo Programme]{Beyond the Halo Conjecture: Geometric Approximation and Dimensional Transfer}
\author{Fengyou Sun}
\date{December 31, 2026}
\theoremstyle{plain}
\newtheorem{productresult}{Theorem}

\newtheorem{weakresult}{Theorem}

\begin{document}
\begin{abstract}
A halo function measures how far the averages of an indicator
can spread. Why can differentiation fail at the integrability
cost specified by that very function? We separate two mechanisms
for homothety-invariant Busemann--Feller bases. Without doubling,
a change of threshold can make a single height arbitrarily
inexpensive. Under doubling, failure is equivalent to the existence
of finite families whose rows can all be activated at arbitrarily
small cost per unit volume of their union. The incidence geometry
determines this cost. The observation rule and homotheties turn
such families into one divergent function. We quantify what inner,
outer and fractional approximation preserve and compute the sharp
comparison error for a fixed number of heights. For convex rows
the sharp weak $(1,1)$ constant equals the volume of the union of
the normalized differences $(R-R)/|R|^{1/d}$. For uncentred
axis-parallel cubes it is $2^d$. We characterize equality at this
minimum and prove stability for nested box-union bases with
matching tests at every diameter. If the weak bound is
$L\ge2^d$ and tests have at most $K$ positive values, the
worst additive comparison error at unit budget has order
$(1-2^d/L)/K$ with absolute constants. The proof uses
rounding that preserves the integral on each grid cube.
A second argument controls the volume occupied by weak limits
of the comparison sets. On the line the leading term as
$K\to\infty$ is $(1-2/L)/(2K)$ uniformly for $L>2$.
On the line we evaluate the one-height error for power
profiles on an interval. A single increasing sequence of
finite problems gives the unrestricted error and proves
that arbitrary bounded open rows give the same supremum
as finite interval unions. At each fixed budget greater than one
the error vanishes for sufficiently small excess. A truncated moment describes the extra cost of
independent cube factors. For halos of lower power type $p>1$, admissible
cube lifting preserves the sharp almost-everywhere oscillation bound
even without doubling. For products of certain line bases we
compute the halo by discrete convolution, characterize survival
of a divergent tensor and determine which distributions give
differentiation for every placement on a cube.
We determine what ordinary linear projections preserve
for a pair of bases with opposite differentiation
behaviour and isolate a limitation of descent by full
assignment of mass.
\end{abstract}
\maketitle

\section{Why an indicator halo can miss a counterexample}\label{intro}

An averaging region may devote disjoint fractions $2^{-j}$ of its
volume to the heights $2^j$, $1\le j\le N$. Each height contributes
one to the average. For a single region the integral of the function
already pays for the entire sum. The harder question is how often
the same high values can be used again by other regions, each of
which reaches new observers. This question has an exact finite
formulation. It also explains why an example on the line can
survive in every finite dimension, yet a projection of a particular
higher-dimensional example can lose all trace of failure.

\subsection*{The observation rule and the cost}
Throughout the Euclidean part of this paper, $\B$ is a nonempty family of
bounded nonempty open sets in $\R^d$. The Busemann--Feller (BF) convention
allows every $x\in R$ to use $R\in\B$. Homothety invariance means that
$u+sR\in\B$ for $u\in\R^d$ and $s>0$. We impose both unless explicitly
stated otherwise. Put
\[
 \avg_R f=\frac1{|R|}\int_R f,\qquad
 M_{\B,\delta}f(x)=
 \sup_{\substack{x\in R\in\B\\\diam R<\delta}}\avg_R|f|,
 \qquad M_\B=M_{\B,\infty}.
\]
The diameter is Euclidean. We use Lebesgue measure, and take
the supremum of an empty family of nonnegative averages to be zero.
Being a differentiation basis requires rows of arbitrarily small
diameter through every point. The stated invariance guarantees
this property. The basis differentiates $f$ if $\avg_R f\to f(x)$ almost
everywhere as $x\in R$ and $\diam R\to0$. A density basis
differentiates every indicator. The halo function, with its
usual extension at small arguments, is
\[
 \Phi_\B(t)=
 \begin{cases}
 t,&0\le t\le1,\\
 \displaystyle\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>1/t\}|}{|E|},&t>1.
 \end{cases}
\]
Unless stated otherwise, we assume finiteness at every finite
argument. The bounded-input test \eqref{boundedtest} below then
implies density. The Halo Conjecture of
de Guzm\'an \cite{deguzman} asks whether the basis differentiates
every $f$ in its \emph{native class}, defined by $\int\Phi_\B(|f|)<\infty$.
A local formulation is equivalent by restricting to larger boxes
around bounded sets of observers and using the diameter cutoff.
We call this conclusion the native endpoint. We call a density
basis positive if this endpoint holds and negative if it fails.
This terminology always refers to the basis's own halo, with
no rescaling of the argument in the native integral.
Write $W_\B(G)$ for
\begin{equation}\label{weak}
 |\{M_\B f>\lambda\}|\le C\int G(|f|/\lambda)
                \quad(f\ \text{measurable},\ \lambda>0).
\end{equation}
An indicator estimate tests \eqref{weak} only on indicators, at every
threshold. Implicit constants in $\lesssim$ are uniform in the
tested functions, levels and finite lists.

\subsection*{Two different ways to fail}

For a finite nonempty list $\F$ of rows in $\B$, let $U$ denote its
union. Define the cost of reaching unit average on every row by
\[
 a_\Phi(\F)=\inf\left\{\frac1{|U|}\int_U\Phi(g):
 0\le g\ \text{bounded},\quad \avg_R g\ge1\ \ (R\in\F)\right\},
 \qquad \Phi=\Phi_\B .
\]
Theorem~\ref{cost} proves the following criterion, building on the
finite tests of \cite{structure,finitepaper}.
\[
 \B\text{ is negative}\quad\Longleftrightarrow\quad
 \sup_{t>0}\frac{\Phi(2t)}{\Phi(t)}=\infty
 \quad\text{or}\quad\inf_\F a_\Phi(\F)=0.
\]
If doubling fails, $t\ind_E$ can produce averages above $1/2$
on a set of measure close to $\Phi(2t)|E|$ at cost $\Phi(t)|E|$.
This explains why the precise convention for the native class
matters. There is no freedom to multiply the argument of $\Phi$
in its defining integral.

Under doubling the second test decides everything. Indeed a
bounded number of heights cannot drive the cost to zero. If
$g=\sum_{j=1}^K t_j\ind_{E_j}$ on disjoint subsets of $U$ activates the
list, some term on each row has average at least $1/K$. Thus
\[
 |U|\le\sum_{j:\,t_j\ge 1/K}\Phi(2Kt_j)|E_j|
       \lesssim_{\Phi,K}\int_U\Phi(g).
\]
Every bounded activator can be replaced by a finite one at bounded
multiplicative cost. Discard values below $1/4$, round the remaining
values up to dyadic heights and double them. Thus increasingly many
heights are essential in this case. Their number alone says little.
What matters is whether their simultaneous contributions reach a
union large compared with the total native cost.

\subsection*{Where geometry and invariance enter}

The finite cost depends only on the relative volumes of the
membership atoms of the list. The geometry of the permitted
sets determines which patterns and volumes can occur while
respecting \emph{all} the indicator tests. The BF convention
lets every observer in the union use an active row. A common
dilation shrinks the whole pattern without changing its cost
per unit volume. Independent translations of copies then reach
almost all of a fixed cube. Summable costs and shrinking diameters
give one native witness. In the doubling case its upper averages
can be made infinite almost everywhere on that cube.
Proposition~\ref{mixtures} gives a dual interpretation of
the finite cost at a power endpoint.

These roles are logically distinct. Theorem~\ref{treethm} gives
two bases on the same ultrametric space with the same prescribed
symmetries and comparable power halos but opposite endpoints.
In Euclidean space bounded normalized diameter gives a cube
enclosure and weak type $(1,1)$. Unbounded normalized diameter
alone cannot force failure, as the strong rectangle basis shows.
On the line connected open rows are intervals. Even for finite
unions of intervals the component counts must be unbounded in
a negative basis by Proposition~\ref{remote}. Planar connected
examples can have only intervals as their nondegenerate line
projections. Projection can therefore destroy the incidence
pattern that made activation cheap.

\subsection*{What finite tests and approximation preserve}

An approximation of a row changes its normalized measure, the set
of possible observers and the scale available at each observer.
Section~\ref{approx} treats these changes separately. A small
increase in volume can add remote observers who see the full
average. In Section~\ref{fraction} the approximant is a probability
mixture of rows through a fixed observer. Theorem~\ref{duality}
identifies the least mass left uncovered at a prescribed budget
with the largest additive error on $[0,1]$-valued inputs.

If two maximal operators agree pointwise on nonnegative tests
with at most $K$ distinct positive values, the largest possible
additive error on inputs in $[0,1]$ at unit comparison cost is
asymptotic to $1/(2K)$ as $K\to\infty$. Theorems~\ref{heights}
and~\ref{eusharp} give its exact value $1/W(K)$ for a general
budget $C$ via a delay equation. For the nested Euclidean class of
Section~\ref{fixedLsub}, with agreement at each diameter and a
common weak $(1,1)$ bound $L$, Theorem~\ref{fixedL} proves
\[
             1/W(K)-E_{d,K,C}(L)\asymp_{d,K,C}L^{-1}
                              \qquad(L\to\infty).
\]
The smallest admissible bound is $2^d$. In fact, for every
homothety-invariant convex BF family the sharp weak $(1,1)$
constant is
\[
              \left|\bigcup_{R\in\B}
                   \frac{R-R}{|R|^{1/d}}\right|.
\]
To see why, order successful rows by decreasing volume and keep
the part of each row first covered at that step. Viewed from a
common point of any sublist, these parts remain disjoint after
each is rescaled by the inverse $d$th root of its row's volume.
This gives the upper estimate at every height. Every nonzero
integrable function gives the matching limit as the height
decreases to zero. Theorems~\ref{diffweak} and~\ref{minweak}
give the proof and the rigidity statement, including the effect
of null holes on observation. The formula gives $2^d$ for
uncentred axis-parallel cubes of arbitrary side lengths. The
finite argument uses fractional weights and works even when no
disjoint subfamily retains the same fraction of the union.
An infinite weak constant alone gives no decision about a
superlinear native endpoint.

Theorems~\ref{nearminimum} and~\ref{allpositive} give the order
of the worst error at unit budget, uniformly in $L$ and $K$,
\[
 E_{d,K,1}(L)\asymp_d \frac{1-2^d/L}{K}
        \qquad(L\ge 2^d,\ K\ge1).
\]
The key case is $L=2^d(1+\epsilon)$ with $\epsilon$ small.
Round a bounded input to adjacent levels spaced $1/K$ apart,
preserving its integral on every cube of a fine grid inside
the tested row, with partial cubes treated by intersection.
The change in the integral on any eligible convex hull tends
uniformly to zero. The part missing from that hull costs at
most $O_d(\epsilon/K)$ in the response average. The same argument
works for arbitrary bounded open rows as explained after
Theorem~\ref{nearminimum}. The diameter tests are applied only
to the original families. This improves the earlier bound
$O_d(\epsilon^{1/d}/K)$ and closes the gap in the order for
$d>1$. A second proof using the correlations of the responses
makes the constants in \eqref{unitorder28} independent of
dimension. For $\gamma=1-2^d/L$, \eqref{restart30} and
\eqref{detgrid29} yield the explicit bounds
\[
 \frac{\gamma}{2(K+1+4\gamma/(2-\gamma)+\gamma^2/(K+1))}
 \le E_{d,K,1}(L)\le \frac{\gamma}{K+\gamma^2}.
\]
On the line \eqref{manyline29} determines the leading
coefficient as $K$ grows. At $K=1$, Theorem~\ref{powerprice30}
evaluates the error on an interval for every profile
$(1-z)^\alpha$ with $\alpha>0$. For decreasing witnesses
the first-order coefficient as $L\downarrow2$ is $1/e$ by
\eqref{monotoneline30}. Even optimizing the power cannot reach
this coefficient, by \eqref{powergap30}. The numerical value for unrestricted
witnesses at general finite $K$ and $L>2^d$ remains open.
The estimate for varying budgets after Theorem~\ref{allpositive} also gives exponential decay
in $K$ for the varying budget
$C=1+\epsilon^{1/d}$, with rate bounded away from zero as
$\epsilon\downarrow0$.
Theorems~\ref{finiteE} and~\ref{lineformula} give finite
optimization formulas with specified limiting operations.
Theorem~\ref{onegrid30} reduces the line problem to one increasing
limit with a certified finite error bound at fixed variation.
The pair of bases may depend on $K$. A single pair agreeing for
every finite $K$ agrees on all nonnegative inputs by increasing
simple approximation.

\subsection*{What changes when a coordinate is added}

The average of $f(x)\ind_{(-1,2)^k}(y)$ on a sufficiently small
product through $(x,y)$ with $y\in[0,1]^k$ is its horizontal
average. This equality transports a bad sequence as soon as the
rows have shrinking partners. The lifted halo $\Psi$ can nevertheless
charge more for the very same values of $f$. Theorem~\ref{anylift}
shows that every native input survives without rescaling precisely
when $\sup_{t>1}\Psi(t)/\Phi_\B(t)<\infty$. Conversely, projection
can forget the measure of each fibre. Section~\ref{descent}
compares the resulting probability laws with uniform averages
on the projected sets.

Theorem~\ref{trans} measures the price of independent cube
factors by a truncated moment of the original maximal function.
One indicator must supply all the levels in that moment.
Theorems~\ref{stacks} and~\ref{triad} address this simultaneous
requirement. Corollary~\ref{flip} and Theorem~\ref{onecoord}
show that synchronizing a side and allowing it to vary freely
can give opposite endpoints for lifts of a single basis. For
halos with no polynomial upper bound, Theorem~\ref{allfast}
finds one native witness for all finite independent cube products.
For lower power type strictly above one, Corollary~\ref{exptransfer}
preserves the sharp native oscillation under every admissible
cube lift even when doubling fails.

There are two distinct ways to obtain a planar counterexample
of order $t^p(1+\log t)^p$ with $p>1$. One may lift a line
example already of that order, or combine two special line
examples of order $t^p$. Projecting onto the first coordinate
distinguishes them. In the first construction every divergent
native line input survives extension by a bounded slab. For the
two specified equal-power factors, the test in
Theorem~\ref{sectiondual} reduces to convergence of
$\sum_{s\ge1}(1+s)^{-p/(p-1)}$. Thus a line input with finite
product cost differentiates on that line, and its slab extension
cannot supply the product counterexample. Section~\ref{twomechanisms}
also shows how to prescribe the first non-power dimension.
For the lines with band estimates specified there,
Theorems~\ref{inverseproduct} and~\ref{sectiondual} compute the
product order by convolution of reciprocal inverse gauges and
decide exactly when some divergent input of a subproduct survives.
Decreasing logarithmic corrections can produce iterated logarithms
or a pure power in just one dimension.
Theorem~\ref{prodsharp13} determines exactly which distributions
give differentiation for every placement on the unit cube.

At a prescribed doubling order $A$, normalized by $A(t)=t$
up to one with $A(t)/t$ nondecreasing, Theorem~\ref{dimexist}
gives a precise answer to the existence question. A negative
basis exists on the line, equivalently in some or every finite
dimension, exactly when $A(t)\gtrsim t(1+\log t)$ above one.
The result combines two theorems of \cite{dualitypaper}.
The new basis on the line need not be a projection of the one
in higher dimension. Proposition~\ref{actualdim} states the
separate tests for transfer of a specified example.
For the pair with rational cuts, Theorem~\ref{cutimages}
classifies proper linear images. The distinction between a
projected set and the mass pushed onto it is central to the
descent problem. For a nonlinear submersion the target
fraction can depend on whether one bounds the source diameter.
The companion paper \cite[Proposition~6.1 and Theorems~6.3--6.4]{profiles}
treats equality of the image families and the two different tests
for global halo size and local exterior density. We give the
full linear argument here.

\subsection*{The scope of the transfer results}

Section~\ref{limits10} determines when the full assignment of
horizontal mass to transverse tests is possible. The obstruction
there can occur on lists which satisfy the desired residual
estimate. This distinction is important for interpreting a failed
descent. All the results on existence, quantitative approximation
and transfer in this paper are independent of the general convex
native conjecture.

\subsection*{Sources of the geometric examples}

Goel \cite{goel} reports power counterexamples on the line and
in the plane, with real-analytic Jordan domains in the planar case.
For their transfer see \cite{structure}. The pair of invariant
Euclidean bases with agreement on all tests of a prescribed finite
number of heights and opposite endpoints is taken from
\cite[Theorems 1.1 and 8.1]{exact}. Our finite cost criterion,
ultrametric example and finite-height error estimates are independent
of these Euclidean examples. The line constructions in
\cite[Sections 3, 9 and 12]{dualitypaper} provide the geometric
inputs for the product and synchronized examples. We specify the
inputs separately from their transfer. The convex estimates in
Theorem~\ref{convexpower} use \cite{convexpaper}, and
Theorem~\ref{nearminimum} uses the individual convex hull
estimate of \cite{fht}, a directional comparison of quantiles
and a rounding that preserves cell integrals.
Proposition~\ref{convexprojection} gives the sharp pointwise
density factor $\binom{d+k}{d}$ for projection from dimension
$d+k$ to $d$. Section~\ref{register} records the scope of the
counterexamples, including the order of the quantifiers in
simultaneous divergence.

\section{A finite test and its realization at small scales}\label{finite}

Let $\Phi=\Phi_\B$. Throughout, increasing means nondecreasing
unless strict increase is specified. The function $\Phi$ is increasing and $\Phi(t)\ge t$.
For $t>1$ the latter follows by taking inside a single region a
subset of measure just above $|R|/t$. Say that $\Phi$ is doubling
if $\Phi(2t)\le D\Phi(t)$ for all $t>0$.
For a nonempty finite list $\F=(R_1,\ldots,R_N)$ put
\[
 U=\bigcup_i R_i,\qquad d\mu=\ind_U\,dx/|U|,\qquad
 g_i=\frac{|U|}{|R_i|}\ind_{R_i}.
\]
For any increasing finite gauge $G$ vanishing at zero set
\begin{equation}\label{activation}
 a_G(\F)=\inf\left\{\int_U G(h)\,d\mu:
 h\ge0\ \text{bounded},\quad \int_U h g_i\,d\mu\ge1\ \text{for all }i
 \right\}.
\end{equation}
This quantity uses only the relative volumes of the Boolean atoms of
the list, meaning the pieces with the same membership pattern.
Indeed on each positive-measure atom of a second nonatomic
realization, successive bisections give a uniform variable on
$[0,1]$. Applying the quantile function of the corresponding
conditional law of $h$ reproduces that law. For convex
$G$, taking the mean on each atom can only improve the cost.
The BF convention enters already here. Extend an admissible $h$
by zero outside $U$. Then $M_\B h\ge1$ on $U$, so every strict
superlevel set at a threshold below one contains $U$. To use
threshold one directly, we require strict success on each row.

\begin{theorem}[Finite activation criterion]\label{cost}
The native endpoint holds if and only if
\[
 \Phi\ \text{is doubling}\qquad\text{and}\qquad
             \inf_{\substack{\F\subset\B\\1\le|\F|<\infty}}a_\Phi(\F)>0 .
\]
Under doubling the second assertion is equivalent to $W_\B(\Phi)$.
If doubling holds and the infimum is zero, a compactly supported
nonnegative native function has infinite upper averages almost
everywhere on $(0,1)^d$.
\end{theorem}

\begin{proof}
Write $a$ for the infimum. A bound $a>0$ gives \eqref{weak} with
constant $1/a$ by applying \eqref{activation} to $|f|/\lambda$
on each finite active union. A bounded truncation suffices by strict
success and finiteness of the list. The level set is open and its
volume is the supremum of such finite union volumes by compact
exhaustion. Conversely \eqref{weak} at $1/2$ gives
$1\le C\int_U\Phi(2h)\,d\mu$ for each admissible $h$.
Use doubling.

For completeness, $\Phi(t)/t$ is nondecreasing. If $1<t_1<t_2$,
keep the fraction $t_1/t_2$ of a testing set on each atom of a
finite list active at $1/t_1$. The new set activates the whole list
at $1/t_2$. Exhaustion and the lower bound $\Phi(t)\ge t$ prove
the assertion. Thus
\[
       G(t)=\int_0^t\Phi(s)\frac{ds}{s}
       \quad\text{is convex},\qquad
       (\log 2)\Phi(t/2)\le G(t)\le\Phi(t).
\]
Under doubling, $G\asymp\Phi$. For a native $f$ and each fixed $c>0$
we can make $\int G(c|f-v|)$ arbitrarily small using $v$ continuous
of compact support. Indeed first truncate in space and height by
dominated convergence, then approximate the bounded part in $L^1$
with a uniform bound, using $G(t)\lesssim_M t$ on $[0,M]$.
Convexity handles the sum of the errors. The upper oscillation
$\limsup_{\diam R\to0,\,x\in R}\avg_R|f-f(x)|$
is at most $M_\B(f-v)(x)+|f(x)-v(x)|$.
At a fixed threshold $\eta>0$ its exceptional set has outer
measure bounded by a constant times $\int G(2|f-v|/\eta)$,
using the weak estimate and $G(t)\ge t$. Let this integral
tend to zero and take countably many thresholds. This argument
requires no measurability assertion for a supremum of oscillations.

We give the replication argument for necessity. The next construction also works with any increasing
finite gauge vanishing at zero in place of $\Phi$.
Suppose at some fixed $\lambda>0$ there are bounded nonnegative inputs on finite
active unions with $\int\Phi(h)/|U|$ arbitrarily small and all
averages strictly above $\lambda$. For any $\delta,\eta>0$ and
$0<\zeta<1$ there is then a function $v$ vanishing outside $(-1,2)^d$
with cost below $\eta$ and
\begin{equation}\label{flood}
   |\{x\in(0,1)^d:M_{\B,\delta}v(x)>\lambda\}|>1-\zeta .
\end{equation}
Place one entire list inside the unit cube by a common translation
and dilation and repeat periodically. Write $u$ for its active
volume and $b$ for its cost per period. The ratio $b/u$ is unchanged.
Take $N=\lceil u^{-1}\log(2/\zeta)\rceil$ independent uniform shifts
on the unit torus. The expected uncovered proportion is
$(1-u)^N\le\zeta/2$. Some choice covers more than $1-\zeta$.
The pointwise maximum of the shifted inputs costs at most
$Nb\le(1+\log(2/\zeta))b/u$ per unit volume. Shrink the period to
$1/L$ for an integer $L$ large enough that every witnessing
diameter is less than $\min(\delta,1)$, then
restrict to $(-1,2)^d$. All witnessing copies meeting the unit cube
are retained in full. The cost is at most $3^dNb$, proving
\eqref{flood}.

If $a=0$ and $\Phi$ is doubling, multiply the inputs in
\eqref{activation} by $2j$ to obtain the hypothesis at $\lambda=j$
for each integer $j\ge1$. The multiplication cost is finite for
each fixed $j$. Use \eqref{flood} with $\delta=2^{-j}$ and
$\eta=\zeta=2^{-j-3}$. Since $\sum_j\int v_j\le\sum_j\int\Phi(v_j)<\infty$,
the supremum of the $v_j$ is finite almost everywhere. Set it to
zero on the exceptional null set. This preserves all row integrals.
On the remaining set
$\Phi(\sup_j v_j)=\sup_j\Phi(v_j)\le\sum_j\Phi(v_j)$,
so the resulting function is native. Here we use left continuity
of $\Phi$ at positive arguments, by continuity from below of the
strict halo sets and the definition at one. More precisely, for $t_n\uparrow t>1$,
the strict level sets for each fixed $E$ increase to that for $t$.
Taking the supremum over both $n$ and $E$ commutes. The exceptional
volumes are summable, giving infinite upper averages almost everywhere.

Finally, if doubling fails, $\Phi(2t)/\Phi(t)$ is unbounded for
$t>1$ because it is bounded on $(0,1]$. The inputs $t\ind_E$ at $\lambda=1/2$ then give arbitrarily
small cost relative to active volume. Take finite active unions and
restrict the inputs to them. Apply the same construction at this
one threshold, with $\delta_j=2^{-j}$ and
$\eta_j=\zeta_j=2^{-j-4}$ for $j\ge1$, keeping total cost below
$1/8$. The supremum is
below $1/2$ on a subset of the unit cube of positive measure since
$\Phi(t)\ge t$, while its upper averages are at least $1/2$ almost
everywhere there. This contradicts native differentiation.
\end{proof}

Only the implication from inexpensive finite tests to a shrinking
witness used the full freedom to translate and dilate. For this implication it suffices that each finite list admit
all translations of copies at some sequence of common scales
tending to zero. To see this, start with the original list in
a cube of side $P$. Periodize at side $P$ and take the same
random translates, using fractions $u=|U|/P^d$ and
$b=P^{-d}\int_U\Phi(h)$ and targeting an uncovered fraction
below $\zeta/2$. Apply one permitted scale $s$ directly to this
entire pattern. The cubes of side $sP$ meeting the boundary of
$(0,1)^d$ have total volume $O_d(sP)$, and those meeting
$(-1,2)^d$ have total volume at most $(3+2sP)^d$. The latter
bounds the cost there by $(3+2sP)^dNb$. Taking $b/u$ small
first and then $s$ small proves \eqref{flood} with the desired
margins.

\subsection{What indicators miss at a power}

Let $p>1$, $q=p/(p-1)$ and $g_\pi=\sum_i\pi_i g_i$, where
$\pi_i\ge0$ and $\sum_i\pi_i=1$. The following formulation of
\cite[Section 3]{structure} shows the distinction on the same finite
incidence data.

\begin{proposition}[Two mixture tests]\label{mixtures}
The indicator bound $\Phi(t)\lesssim t^p$ for $t>1$ is equivalent to
\[
    \sup_\F\min_\pi\|g_\pi\|_{L^{q,\infty}(\mu)}<\infty .
\]
The full weak $(p,p)$ inequality is equivalent to the same bound
with $L^q(\mu)$. In fact
\begin{equation}\label{powercost}
       a_{t^p}(\F)=\left(\min_\pi\|g_\pi\|_{L^q(\mu)}\right)^{-p}.
\end{equation}
\end{proposition}
\begin{proof}
Use the unit ball of nonnegative $L^p$ functions on the finite
atom space. By finite-dimensional minimax and H\"older duality,
\[
 \max_{\|h\|_p\le1,\,h\ge0}\min_i\int h g_i\,d\mu
                   =\min_\pi\|g_\pi\|_q.
\]
Homogeneity gives \eqref{powercost}. The finite-union argument of
Theorem~\ref{cost} applies to the doubling gauge $t^p$.

For the indicator assertion, the restricted estimate implies
$\int_U M_\B\ind_E\,d\mu\lesssim\mu(E)^{1/p}$ for $E\subset U$
by integrating $\min(1,C\mu(E)s^{-p})$ over $0<s<1$.
Given nonnegative weights $b_E$ on the finitely many atom unions,
let $h=\sum_E b_E\ind_E$. Since the smallest row average is bounded
by $M_\B h$ everywhere on $U$,
\[
       \min_i\int h g_i\,d\mu
           \lesssim\sum_E b_E\mu(E)^{1/p}.
\]
Minimax, using the columns $\ind_E/\mu(E)^{1/p}$ of positive
measure, gives one mixture with
$\int_E g_\pi\,d\mu\lesssim\mu(E)^{1/p}$ for all such unions.
Apply this to $\{g_\pi>s\}$ for the weak bound. Conversely a weak
$L^q$ bound gives the integral inequality for every measurable $E$
by integrating $\min(\mu(E),C s^{-q})$ over $s>0$. An indicator activating all rows
at level $\alpha$ therefore has $\alpha\lesssim\mu(E\cap U)^{1/p}$.
Exhaust the halo.
\end{proof}

For $g\ge0$ put $O_g(s)=\int(g-s)_+\,d\mu$. Tonelli gives
\[
 \|g\|_q^q=q(q-1)\int_0^\infty s^{q-2}O_g(s)\,ds.
\]
A weak bound allows $O_g(s)\lesssim s^{1-q}$ for $s\ge1$. Substitution
leaves the divergent integral $\int_1^\infty ds/s$. To prove failure
one must show that \emph{every} mixture has large integrated cost
on some lists. A divergent upper bound alone proves nothing.
When $\Phi(t)\asymp t^p$ for $t\ge1$, the native class is
$L^1\cap L^p$, by splitting at height one. Weak native control and weak $(p,p)$ are then
equivalent, since one can discard $|f|\le\lambda/2$ in a level
test and use the power comparison on the remaining part.

We record a consequence used below. For an invariant BF family
of open sets, finiteness of all indicator halo constants suffices
for density. Indeed for $0\le h\le1$ integrable, on every finite
active union choose a set of relative measure $\avg_A h$ on
each Boolean atom $A$ of positive volume. This indicator has the
same averages on the list and total integral at most $\int h$.
Consequently, for $0<\alpha<1$,
\begin{equation}\label{boundedtest}
   |\{M_\B h>\alpha\}|\le\Phi_\B(1/\alpha)\int h .
\end{equation}
For a bounded measurable set approximate its indicator in $L^1$
by continuous functions in $[0,1]$ of compact support. Use
\eqref{boundedtest} on the absolute error in the oscillation
argument above. For an arbitrary set first restrict to a larger
box around each bounded box of observers. Sufficiently small rows
lie in the larger box. Finite linear combinations and uniform
approximation by simple functions now give
\[
   \lim_{\substack{x\in R\in\B\\\diam R\to0}}
    \avg_R |v-v(x)|=0 \quad\text{a.e.}
\]
for every bounded measurable $v$. Indeed, the oscillation
of the difference from a uniform approximant is at most twice
the approximation error. This argument uses fineness and the BF
rule for the finite-union test. It also applies to the
translation-only families below whenever they have small rows
at every point and finite halo constants.

\subsection{Which shape restrictions control the mixture cost?}

There are two questions here. The power test of
Proposition~\ref{mixtures} asks for a bound at a specified $p>1$.
The native problem tests the actual halo, which may grow more slowly
than every such power. The distinction is important for convex sets.

The next result needs finiteness at a single indicator level.

\begin{theorem}[Power costs under geometric restrictions]\label{convexpower}
Suppose $\Phi_\B(1/\alpha)<\infty$ for one $0<\alpha<1$.
Assume that the members are convex, or more generally that for
each $R$ there is an ellipsoid $E_R$ such that
\[
       |R\cap E_R|>\alpha|R|,\qquad |E_R|\le A|R|.
\]
There are constants $D,b>0$ depending on the geometric and testing
data such that every finite list has one probability mixture with
\begin{equation}\label{allmom}
                  \|g_\pi\|_{L^q(\mu)}\le Dq^b\qquad(2\le q<\infty).
\end{equation}
In fact any measurable partition $U=\bigsqcup_i W_i$ with
$W_i\subset R_i$ gives such a mixture by $\pi_i=|W_i|/|U|$.
In particular, for each $p>1$ one has
$\inf_{\F}a_{t^p}(\F)>0$ by Proposition~\ref{mixtures}.
\end{theorem}
\begin{proof}
We use the external convex maximal theorem
\cite[Theorem 1.1, Corollary 2.5 and Theorem 3.1]{convexpaper}.
For the convex case it gives
$\|M_\B\|_{p\to p}\le D(p-1)^{-b}$ for $1<p\le2$.
In the ellipsoid case the cited corollary and theorem give this
estimate for the family of all translates and positive dilates of
the $E_R$. The strict inequality for each $R$ suffices by
the cited Corollary 2.5, even without a uniform excess over
$\alpha$. For clarity, the containment needed to transfer it
is obtained by mapping $E_R$ onto the unit ball. All translates by
vectors of norm below one of the copies at scales between one and
two then have fraction strictly greater than $\alpha$ in the
ball of radius three. Denote the transformed row by $R'$.
For $z\in R'$ the tube $[z,2z]+B(0,1)$ therefore lies in the
strict $\alpha$-halo of $B(0,3)$ for the transformed family.
The affine change preserves the testing constant, and the tube
has volume at least $c_d|z|$. Thus $R'\subset B(0,K)$ with
$K$ depending only on $d$ and $\Phi_\B(1/\alpha)$. Applying
this observation before replacing the threshold by a smaller
one is essential when only a single level is given. In the
original coordinates the enlarged ellipsoid has volume at most
$K^d A|R|$ and contains every observer in $R$.

Given the partition, extend $h\ge0$ by zero from $U$ and put
$p=q/(q-1)$. Then
\[
 \int h g_\pi\,d\mu
   =\frac{1}{|U|}\sum_i |W_i|\avg_{R_i}h
   \le\frac1{|U|}\int_U M_\B h
   \le D(q-1)^b\|h\|_{L^p(\mu)} .
\]
Duality proves \eqref{allmom}. Smaller $q>1$ follow from $q=2$
on the probability space. The formula for the integrated cost
above now applies.
\end{proof}

For example, a uniform positive fraction of the volume in some
convex subset suffices when all indicator constants are finite.
Indeed enclose the subset in an ellipsoid of comparable volume.
To see the enclosure directly, take an inscribed simplex of at
least half the supremal volume. Each barycentric coordinate of
every point of the subset has modulus at most two, by replacing
one vertex of the simplex. In simplex coordinates the resulting
bounded set has an enclosing ball of dimensionally bounded volume.

We express the complementary-energy test of \cite{structure}
in terms of the growth of all moments of a single mixture.

\begin{proposition}[The precise logarithmic cost]\label{logcriterion}
Fix $\beta\ge0$ and $G_\beta(t)=t(1+\logp t)^\beta$ with value
zero at zero. Then $W_\B(G_\beta)$ is equivalent to the following
condition. On each finite list there is one mixture satisfying
\eqref{allmom} with $b=\beta$ and a uniform $D$.
\end{proposition}
\begin{proof}
On the finite atom space maximize $\min_i\int h g_i\,d\mu$
over $h\ge0$ with $\int G_\beta(h)\,d\mu\le1$.
The set is compact convex, since $G_\beta$ is convex by
differentiation on either side of one and the fact that the slope does not decrease at the join. The weak estimate bounds this maximum by a constant
$B$ independent of the list. Indeed if every average exceeds $s\ge1$,
then $1\le C\int G_\beta(h/s)\,d\mu\le C/s$.
Minimax gives a single mixture with
$\int h g_\pi\,d\mu\le B$ on that set. For an atom union $A$
of measure $u>0$ take
$h=\ind_A/[u(1+\log(1/u))^\beta]$. It is admissible, so
\[
           \int_A g_\pi\,d\mu\le Bu(1+\log(1/u))^\beta .
\]
For $\beta=0$ this bounds $g_\pi$ by $B$.
Otherwise apply it to $A=\{g_\pi>v\}$ to obtain
$\mu(A)\le \exp(1-(v/B)^{1/\beta})$.
Integration of this bound gives
$\|g_\pi\|_q\le B(e\Gamma(1+\beta q))^{1/q}\lesssim_\beta Bq^\beta$.

Conversely, for a set $A$ of measure $u>0$, H\"older's inequality
with $q=\max(2,\log(1/u))$ gives the same integral bound, up to
constants, from \eqref{allmom}. If $\int G_\beta(h)\,d\mu\le1$,
sum over $A_j=\{2^j<h\le2^{j+1}\}$ for $j\ge0$. Write
$u_j=\mu(A_j)$ and ignore null sets. For $u_j\ge 2^{-2j}$,
the contributions to $\int h g_\pi\,d\mu$ sum to at most
$C_\beta D\sum_j 2^j(1+j)^\beta u_j\lesssim_\beta D$.
For smaller $u_j$ use
$u_j(1+\log(1/u_j))^\beta\lesssim_\beta u_j^{3/4}$ and sum
$2^{-j/2}$. The part $h\le1$ costs at most one.
Thus $\min_i\int hg_i\,d\mu\le B'$ for a uniform $B'\ge1$.
If every average of $h$ is at least one, then
$\int G_\beta(2B'h)\,d\mu>1$. Doubling gives a positive lower
bound for $a_{G_\beta}$, proving the weak estimate by the
finite-union argument.
\end{proof}

Consequently an upper estimate of polynomial growth in $q$ solves
the power question, while an exact logarithmic order requires the
specific exponent in Proposition~\ref{logcriterion}. Even the
mixture may have to be chosen more carefully than an arbitrary
partition. The latter distinction will recur in
Corollary~\ref{overlapmom}. For results depending on planar
directional rank see \cite{solyanik}.

\section{Two bases on one space with the same symmetries}\label{tree}

We now construct the separation directly in a space where every
incidence calculation can be performed explicitly. All halo ratios now use the probability of the sets in question. A similarity here is
any map multiplying all distances by one positive constant. It need
not be onto.

\begin{theorem}\label{treethm}
For every $1<p<\infty$ there is a nonatomic ultrametric probability
space with two nested BF bases $\mathcal G\subset\mathcal D$ of
clopen sets, closed under every similarity of the space into itself.
Both are density bases and
\[
         \Phi_{\mathcal G}(t)\asymp\Phi_{\mathcal D}(t)
                       \asymp t^p\qquad(t>1).
\]
The smaller basis differentiates $L^p$. For the larger basis a
nonnegative $L^p$ function has infinite upper averages almost
everywhere. The latter conclusion survives if the additional sets
may be used only at designated target points. For a row $R_i$
after a given prefix, these are the points with that prefix and
with next letter in the target $P_i$ defined below.
\end{theorem}

\subsection{One block}
For an integer $m\ge1$ choose an integer $M>2^{(p-1)m}$.
Use a finite measure space of $M$ disjoint targets $P_i$ of mass
$1/M$ and disjoint sources $S_j$ of mass $2^{-pj}$,
$1\le j\le m$, outside the targets. Each $P_i$ is an atom. On each
$S_j$, with its conditional probability, take $M$ independent events
$B_{ij}$ of common probability $2^{(p-1)j}/M$. This is a finite
product of two-point spaces. In particular $|B_{ij}|=2^{-j}/M$,
where bars in this construction denote mass.
Use the two lists of sets
\[
        V_{ij}=P_i\cup B_{ij},\qquad
        R_i=P_i\cup\bigcup_{j=1}^m B_{ij}.
\]
Each mass is between $1/M$ and $2/M$. For a list $\mathcal L$
write $T_{\mathcal L}h$ for the maximum of the averages of $|h|$
over its members containing the point, zero on the uncovered part.

\begin{lemma}[Separate and simultaneous use of the sources]\label{block}
Uniformly in the block,
\begin{align}
 |\{T_V h>\alpha\}|&\lesssim_p\alpha^{-p}\int |h|^p,\label{blockgood}\\
 |\{T_R\ind_E>\alpha\}|&\lesssim_p\alpha^{-p}|E|.\label{blockbad}
\end{align}
For $1<r<p$ and $0\le h\le1$ one also has
\begin{equation}\label{smallblock}
 |\{T_R h>\alpha\}|\lesssim_{p,r}\alpha^{-p}\int h^r.
\end{equation}
Yet $f_m=\sum_{j=1}^m2^j\ind_{S_j}$ satisfies
$\int f_m^p=m$ and $\avg_{R_i} f_m\ge m/2$ for every $i$.
\end{lemma}
\begin{proof}
Fix $I\subset\{1,\ldots,M\}$ and put $a=|I|/M$, with $|I|$
counting indices. On $S_j$, $Y_j=\sum_{i\in I}\ind_{B_{ij}}$
has conditional mean $b_j=a2^{(p-1)j}$. Since
$\mathbb E e^{Y_j}\le\exp((e-1)b_j)$, for $u\ge1$ and $u>4b_j$,
\[
 \mathbb P(Y_j>u)
   \le \frac{\mathbb E(e^{Y_j}-1)}{e^u-1}
   \lesssim b_j e^{-u/2}.
\]
Use the bound $b_j/u$ from Markov's inequality below
one and the trivial bound one on $1\le u\le4b_j$ when this
interval is nonempty. Integrating $q u^{q-1}$ times these bounds
gives $\mathbb E Y_j^q\lesssim_q b_j+b_j^q$, $q=p/(p-1)$.
In particular
\[
       \int_{S_j}Y_j^q
       \lesssim_p a2^{-j}+a^q\le 2C_p a.
\]
For the list $V$, first charge the indices with
$\avg_{P_i}|h|>\alpha/2$ to the disjoint targets. All rows of
one such index together have mass at most $2/M$ in union.
Among the remaining successful rows at a fixed $j$, take $I$
to be their indices. Then
$\alpha a/2\le\int_{S_j}|h|Y_j\lesssim_p
\|h\ind_{S_j}\|_p a^{1/q}$. Their union costs at most $2a$.
Summing in $j$ proves \eqref{blockgood}.

For the combined rows put $H=\sum_{i\in I}\ind_{R_i}$.
We claim $|\{H>u\}|\lesssim_p a u^{-q}$. Below one use
$\int H\le2a$. Above or at one the sources with $4b_j\ge u$
have total mass $\lesssim_p(a/u)^q$ by a geometric sum.
On the other sources use the exponential estimate and
$\sum_j2^{-pj} b_j\le a$. This proves the claim.
For the indices of successful combined rows,
\[
 \alpha a\le\int |h| H
    \lesssim_p a^{1/q}\int_0^1 |\{|h|>s\}|^{1/p}\,ds
             \qquad (|h|\le1).
\]
Here we integrated the weak bound over each level set of $h$.
The successful union has mass at most $2a$. If $a=0$ it is empty,
and otherwise we may divide by $a^{1/q}$. For indicators this gives \eqref{blockbad}. For $0\le h\le1$
bound the last integral by
$(\int h^r)^{1/p}\int_0^1s^{-r/p}\,ds$. This proves
\eqref{smallblock}. The claims about $f_m$ follow from
$2^j|B_{ij}|=1/M$.
\end{proof}

\subsection{The space and its similarities}
Normalize each block to mass one, then give block $m$ mass $2^{-m}$
in a single countable alphabet $\mathcal A$. Its letters are the
atoms in the blocks. Multiply individual letter weights by factors
in $[1,2]$ and normalize the total again, choosing the factors in
succession so that all resulting weights $a_i$ are distinct.
Only finitely many equalities are forbidden at each step.
Distinctness is preserved by the common normalization.
On block $m$ the new measure is between two fixed positive
multiples of $2^{-m}$ times the original block measure, since
$1\le 1+\sum_{j\le m}2^{-pj}\le 1+1/(2^p-1)$.
Thus all estimates of Lemma~\ref{block} persist as inequalities
up to constants, scaling both integrals and masses by $2^{-m}$.
Indeed each nonnegative row average changes by at most a
fixed factor in either direction, so one applies the old bound
at the threshold divided by that factor. Independence of the
within-block bits is used only before changing the weights.
In particular the combined list on the
alphabet satisfies \eqref{smallblock} by summation over disjoint
blocks, and the separate list satisfies \eqref{blockgood}.

Give $\Omega=\mathcal A^{\mathbb N}$ product probability $\mu$.
For a finite word $v$ let $[v]$ be its cylinder. Set
$d(x,y)=\mu([v])$ for distinct points with longest common prefix $v$,
and set $d(x,x)=0$. The empty prefix has mass one. This is an
ultrametric. Cylinder diameters tend uniformly to zero since
$\sup_i a_i<1$, and the probability is nonatomic.
Both bases include all cylinders. At every prefix $v$ also allow
the next letter to range over a set $V_{ij}$ in any block, with
the tail unrestricted. For $\mathcal D$ allow the $R_i$ as well.
All these sets are clopen.

Prefix insertion $x\mapsto vx$ is a similarity of ratio $\mu([v])$.
In fact these are all the similarities. For a similarity $T$ take
the longest common prefix $v$ of $T\Omega$. Its diameter, hence
the ratio, is $\mu([v])$. After removing $v$ one has an isometric
embedding. Each first-letter cylinder $[i]$ maps into a first-letter
cylinder $[\sigma(i)]$, and $\sigma$ is injective because distinct
first letters give distance one. Diameters give $a_i\le a_{\sigma(i)}$.
Since $1=\sum_i a_i\le\sum_i a_{\sigma(i)}\le1$,
each inequality is equality and distinctness gives $\sigma(i)=i$.
Apply the same argument to the tails inside each cylinder.
Thus the embedding is the identity. This verifies invariance and
also specifies its limitation. These similarities act by insertion
of prefixes and have no nontrivial surjective isometries.

\subsection{Summation over the generations}
Let $e_n$ be the conditional expectation of a nonnegative $h$
given the first $n$ letters, starting with $e_0=\int h\,d\mu$.
For $s>1$ and $h\in L^s$ set
\[
       w_n=(e_n-e_{n-1})\ind_{\{e_n>2e_{n-1}\}} .
\]
The convexity estimate
\[
 u^s-v^s-sv^{s-1}(u-v)\ge c_s (u-v)^s
                         \quad(u>2v\ge0)
\]
follows by division by $(u-v)^s$ and minimization over
$v/(u-v)\in[0,1]$. Outside this range the left side is nonnegative.
Conditioning on the first $n-1$ letters cancels the linear term.
Thus $c_s\int w_n^s\le\int e_n^s-\int e_{n-1}^s$.
Telescope and apply Jensen's inequality to the final term to obtain
\begin{equation}\label{convexjump}
                \sum_{n\ge1}\int w_n^s\,d\mu\lesssim_s\int h^s\,d\mu.
\end{equation}
A row following a prefix of length $n-1$ averages the function
$e_n$ in the next letter. Outside $\{\sup_n e_n>\alpha/4\}$
the parent mean is at most $\alpha/4$. On the entire parent
$e_n\le2e_{n-1}+w_n$. Thus any successful row there must give
a next-letter average of $w_n$ above $\alpha/2$.
The cylinder exceptional set costs at most
$(4/\alpha)^s\int h^s$ by summing over disjoint first crossings
and Jensen's inequality.

For $\mathcal G$ use \eqref{blockgood} conditionally on each
prefix and sum by \eqref{convexjump} with $s=p$. This gives
weak $(p,p)$. For $\mathcal D$ take $h=\ind_E$, so $w_n\le1$.
Use \eqref{smallblock} with $1<r<p$ and \eqref{convexjump} with
$s=r$ for the added rows, keeping the cylinder bound and the
estimate for $\mathcal G$ at $p$. Here
$\int h^r=\int h^p=\mu(E)$. This gives the required
indicator estimate. Finite unions of cylinders approximate measurable
sets in measure. Indeed events depending on finitely many coordinates
form a generating algebra, and its closure for the distance
$\mu(A\triangle B)$ contains the generated $\sigma$-field by the
monotone class theorem. At a fixed depth the cylinder partition is
countable, so finite truncation suffices. This also gives $L^p$
approximation by finite-coordinate simple functions. Each such function is locally constant. For indicators the upper oscillation of $\ind_E$ is at most
$M_{\mathcal D}\ind_{E\triangle A}+\ind_{E\triangle A}$ when
$A$ is a finite union of cylinders. Its exceptional probability
at any fixed positive threshold tends to zero with $\mu(E\triangle A)$. For $L^p$ use the full weak estimate.
This proves the two positive differentiation assertions.

For the lower halo test take a first-letter source $S_j$ in any
block with $m\ge j$. Every target there sees it through $V_{ij}$
at density $\gtrsim 2^{-j}$, while the ratio of total target mass
to source mass is $\gtrsim_p 2^{pj}$. Choosing $j$ with
$2^j$ a suitably small fixed multiple of $t$ up to a factor two
proves the lower bound for large $t$. The whole space suffices on
the remaining bounded interval.

\subsection{One divergent function}
Choose integers $m_l=2^{bl}$ with an integer $b>p/(p-1)$.
Allocate disjoint groups $J_l$ of $2^{m_l}$ coordinate positions,
successively farther out in the word. Extend $f_m$ by zero to
letters outside its block and put
\[
         f(x)=\sup_l\ \max_{n\in J_l}
                  2^{-l} m_l^{-1/p} f_{m_l}(x_n).
\]
The integral of $f^p$ is bounded by a constant times
$\sum_l 2^{-lp}m_l^{-1}2^{m_l}2^{-m_l}m_l<\infty$.
In each group the probability of hitting some target letter
of block $m_l$ is bounded below by $1-\exp(-c_p)$.
These events are independent, so infinitely many occur almost
surely. At each hit the preceding prefix followed by the corresponding
$R_i$ witnesses an average $\gtrsim_p 2^{-l}m_l^{1-1/p}\to\infty$.
Its diameter is at most $(\sup_i a_i)^{n-1}$, which tends
to zero along the selected positions. Only the observing point needs a target letter.
The average still integrates over the source letters. Restricting just the additional rows $R_i$ for $m\ge2$ to
such observers therefore preserves failure and can only decrease
the upper halo. This variant drops the BF convention for those rows.
All $V_{ij}$ remain available at every point of the row, so the
lower halo bound is unchanged.
This completes the proof of Theorem~\ref{treethm}.

\begin{remark}[Changing the space and changing the group]\label{linecoding}
Subdivide $(0,1)$ into consecutive intervals of the letter
probabilities and repeat proportionally inside every interval.
Apart from countably many endpoints (and their exceptional codes of probability zero),
the coding preserves measure
and all the row averages. Every added row is a finite union of open
subintervals of its parent. Euclidean diameters of the witnessing
rows tend to zero. Add all ordinary subintervals so that endpoints
also have a basis. This addition preserves the two upper estimates
by the interval maximal theorem. The good basis differentiates
$L^p$ and the larger one is a density basis by continuous approximation.
Thus the separation also occurs on a Euclidean interval without full
homothety invariance. Closing these lists under arbitrary translations
and dilations would add new overlaps, for which the preceding block
estimates give no bound.
\end{remark}

\section{Inner exhaustion, outer approximation and the observing point}\label{approx}

For a region $R$ write $k_R=\ind_R/|R|$.
Approximating a region involves three pieces of data. They are its
normalized integration measure, the set of points entitled to take
the average, and the scale at which it is available.
For positive measures $|R|,|S|$ one has
\[
      \|k_R-k_S\|_1
      \le\frac{2|R\mathbin{\triangle} S|}{\max(|R|,|S|)}.
\]
Indeed subtract the two indicators divided by the larger volume
and then correct the normalization of the smaller. This estimate
only concerns the first of the three data.

\subsection{What Euclidean symmetry forces on a divergent sequence}

The following consequence of the remote-point argument in
\cite{structure} makes the role of the Euclidean hypotheses
quantitative. For $A>0$ put
\[
   \rho_A(R)=\sup_{z\in\R^d}
          \frac{|R\cap B(z,A|R|^{1/d})|}{|R|},
      \qquad \tau(R)=\frac{\diam R}{|R|^{1/d}} .
\]
Here $B(z,r)$ is an ordinary Euclidean ball.

\begin{proposition}[Dispersion of the witnessing regions]\label{remote}
Let $R\in\B$ and $r>0$. If $|R\cap B(z,r)|\ge\eta|R|$ with $\eta>0$, then
\begin{equation}\label{tube}
                \frac{\diam R}{r}\lesssim_d\Phi_\B(2/\eta).
\end{equation}
For $f\in L^1_{\rm loc}$, at almost every $x$, every sequence
$x\in R_j\in\B$ with $\diam R_j\to0$ and
$\avg_{R_j}|f|\to\infty$ satisfies
\[
             \tau(R_j)\longrightarrow\infty,\qquad
             \rho_A(R_j)\longrightarrow0\quad\text{for every fixed }A>0.
\]
If $\Phi_\B(t)\le B t^p$ for $t>1$ with $p>1$, then
\[
       \rho_A(R)\lesssim_{d,p}(BA/\tau(R))^{1/p}.
\]
Under the same power bound, each $R\in\B$ on the line
that is a union of $n$ disjoint open intervals satisfies
the stronger component estimate
\begin{equation}\label{nneeded}
             \frac{\diam R}{|R|}\lesssim_p Bn^{p-1}.
\end{equation}
\end{proposition}
\begin{proof}
Normalize the ball to $B(0,1)$. For any $y$ in the normalized
region, all dilations by $1\le s\le2$ followed by translations
$|u|<1$ put at least the fraction $\eta$ inside $B(0,3)$.
Every point of $B(0,1)+[y,2y]$ sees such an average by the BF
rule. This tube has volume at least $c_d |y|$. The halo of
$B(0,3)$ at threshold $\eta/2$ bounds that volume. Take the
supremum in $y$ and undo the normalization.

At a Lebesgue point of $|f|$ the averages on balls centred at
$x$ of sufficiently small radii are bounded. Enclosing $R_j$
in the ball of radius $2\diam R_j$ at $x$ shows that its average
is at most a point-dependent constant times $\tau(R_j)^d$.
This proves the first limit. Equation~\eqref{tube} gives the
second and the power bound. On the line a longest component
contains an open interval of length $|R|/n$. Apply \eqref{tube}
with $r=|R|/(2n)$ and $\eta=1/n$.
\end{proof}

For a finite halo, even without a power bound, the same argument
gives $\diam R/|R|\lesssim \Phi_\B(2n)/n$ on the line. Hence
uniformly bounded component counts force weak $(1,1)$ there.
In every dimension a uniform positive lower bound on $\rho_A$
for one fixed $A$ also forces weak $(1,1)$ by cube enclosure.
Consequently a single bounded region of comparable volume carrying
a fixed fraction of the mass suffices if it has bounded
diameter relative to $|R|^{1/d}$. Dispersion alone cannot certify
failure, as thin rectangles illustrate.

\subsection{Comparison at a prescribed scale}

\begin{proposition}[Two directions of approximation]\label{inout}
For every prototype $R$ of $\B$ suppose there are bounded open
$V_j\uparrow R$, with union exactly $R$. Given $0<\varepsilon<1$,
discard an initial segment separately for each prototype and take
the homothety orbits of the remaining sets as a basis $\mathcal V$.
The choices can be made so that for every $\delta>0$
\begin{equation}\label{inner}
 M_{\B,\delta}\le M_{\mathcal V,\delta}
       \le (1-\varepsilon)^{-1}M_{\B,\delta/(1-\varepsilon)}.
\end{equation}
For bounded open outer sets $O_j\supset R$ with $|O_j\setminus R|\to0$ and
$\diam O_j\to\diam R$, one still has
$M_{\B,\delta}\le M_{\mathcal O,\delta}$ for the family of their
copies, even after any finite initial removal per prototype.
A sufficient condition for the reverse bound is that every
retained $O$ be enclosed in some $S\in\B$ satisfying
$|S|\le C|O|$ and $\diam S\le D\diam O$. Then
$M_{\mathcal O,\delta}\le C M_{\B,D\delta}$.
\end{proposition}
\begin{proof}
For the inner sequence retain volumes and diameters at least
$1-\varepsilon$ times those of the parent. Both converge by increasing
exhaustion. For the diameter, any two prescribed points of $R$
eventually lie in a common $V_j$. Every observing point eventually belongs to the inner
copies, and their averages converge for bounded inputs. The reverse
bound follows by integrating on the parent. For the outer sequence
the original point belongs to every copy and the strict cutoff
eventually holds. The normalized measures converge. Enclosure gives
the other direction since the new observer also belongs to $S$.
All the inequalities extend by truncation.
\end{proof}

If both directions hold with fixed constants and one halo is
doubling, the two halos are comparable. Indeed, write $\Phi$ for
the doubling halo and $\Psi$ for the other one. Removing the
diameter cutoffs and enlarging the two comparison constants to
one common $A\ge1$ gives $\Psi(t)\le\Phi(At)$ and
$\Phi(t)\le\Psi(At)$ for $t>1$. Hence $\Psi(t)\lesssim\Phi(t)$,
and $\Phi(t)\lesssim\Phi(t/A)\le\Psi(t)$ for $t>A$.
On $1<t\le A$ use $\Phi(t)\le\Phi(A)$ and $\Psi(t)\ge t$.
Now \eqref{boundedtest} gives density, and the two native estimates
are equivalent by Theorem~\ref{cost}.
A lower comparison alone transfers large averages for a given
input. It does not ensure that the input belongs to the new native
class. This is the reason to check the opposite inequality.

\subsection{Small volume errors can create many observers}
The following example keeps the diameter and even the relative
Hausdorff error under control. Take as original basis the
axis-parallel rectangles in $\R^2$. For $N\ge4$ put
$w=N^{-2}$ and $R_N=(0,1)\times(0,w)$. For each $j\ge1$ adjoin
to $R_N$ the $N$ open squares
\[
 (1/2,1/2+\sigma)\times(3iw,3iw+\sigma),
 \quad 1\le i\le N,\qquad \sigma=2^{-j}w/10.
\]
Call the result $O_{N,j}$. For fixed $N$ the sets decrease to $R_N$.
Their relative excess volume is $4^{-j}/(100N)$, their diameters
equal $\diam R_N$, and the Hausdorff distances of the closures are
$O(1/N)$ uniformly in $j$. The Hausdorff error tends to zero as
$N\to\infty$. At fixed $N$ the excess volume tends to zero as
$j\to\infty$ while the satellite locations stay separated from
the original rectangle. Indeed a pair involving an added point has horizontal
separation at most $.51$ and vertical separation at most $.76$,
so its distance is less than one.

Let $E_N=(0,2)\times(0,2w)$. Translate the enlarged prototype
by $(s,t)\in(0,1)\times(0,w)$. Its core stays in $E_N$, so the
average of $\ind_{E_N}$ is greater than $1/2$. As the translates
vary, the added squares sweep out $N$ disjoint strips, each of area
at least $w$. Hence the halo ratio is at least $N/4$.
Any family retaining even one $j$ for each $N$ and all translates
has infinite Tauberian constant at $1/2$. Homothety closure preserves
this lower bound. The additional volume tends to zero, but the BF
convention gives every point in every satellite the full average.

The same sets, after a fixed rescaling and translation into a unit
square, may be inserted as the first terms of separate inner
exhaustions of squares. Complete each exhaustion by nested concentric
squares containing that first term and tending to the full square.
Keeping all first terms gives the same failure. The uniform retained
volume in \eqref{inner} is a substantive requirement.

\subsection{When outer approximation alone works}
Suppose each prototype $R$ is a bounded open convex set with centre
of dilation $z\in R$ chosen separately. The outer sets
$z+(1+1/j)(R-z)$ are already members of the basis. Their volumes
and diameters converge, so outer approximation alone is exact.
More generally, an imposed class of outer approximants works by
Proposition~\ref{inout} whenever the enclosures are available.
If $\overline R$ has larger measure than $R$, open neighbourhoods
of $\overline R$ cannot even give vanishing volume excess.
An inner procedure may still be possible. Conversely an increasing
union of connected open sets is connected, so a disconnected
prototype cannot be exhausted by nested connected inner sets.

\subsection{Analytic inner exhaustion}
Here is the regularization used in \cite[Section 7]{structure}.
For a bounded simply connected planar domain $G$ and an open
$k$-cube $Q$, a conformal map of the unit disc onto $G$ times an
affine cube map gives a real-analytic diffeomorphism from
$\mathbb D\times(-1,1)^k$ onto $G\times Q$.
For $s_j\uparrow1$, $0<s_j<1$, take the images of
\[
             |z|^{2j}+\sum_{\nu=1}^k y_\nu^{2j}<s_j^{2j}.
\]
These domains increase by monotonicity of the finite-dimensional
$\ell^r$ norms. Their closures are compactly contained in the
parameter product and they exhaust it. The defining gradient is
nonzero on the indicated positive level. The images therefore
have real-analytic boundaries and are topological balls, with
no extension of the conformal map to the original boundary required.
Apply \eqref{inner}. This preserves the relevant maximal estimates
without requiring one inner set to retain every microscopic part of
every witness. The argument supplies no convexity or uniform curvature
bound for the images. See also \cite[Theorem 7.1]{finitepaper}
for an analytic-domain construction.

\section{Fractional approximation and finite-height tests}\label{fraction}

\subsection{An exact criterion at one observer}
Fix $x\in R$ and a nonempty collection $\mathcal S$ of allowed
comparison regions through $x$. All scale restrictions are included
in $\mathcal S$. Write $M_{\mathcal S}h(x)=\sup_{S\in\mathcal S}\avg_S|h|$.
For $C\ge1$ define the deficit
\[
 d_C(R,\mathcal S)=
 \inf_{\pi}
 \int\left(k_R-C\sum_{S}\pi_S k_S\right)_+,
\]
where the probabilities have finite support in $\mathcal S$.
The deficit measures how much of the normalized volume of $R$
cannot be supplied with budget $C$. The comparison sets can overlap
and can extend outside $R$.

\begin{theorem}[Anchored fractional approximation]\label{duality}
One has the exact identity
\begin{equation}\label{deficit}
 d_C(R,\mathcal S)=
 \sup_{0\le h\le1}\left(\avg_R h-CM_{\mathcal S}h(x)\right).
\end{equation}
Fix $\delta,D>0$ and suppose that some $\B$-row through $x$
has diameter $<D\delta$. Then $M_{\mathcal A,\delta}f(x)\le
C M_{\B,D\delta}f(x)$ for every nonnegative input if and only if
each $\mathcal A$-row $R$ through $x$ of diameter $<\delta$
has zero deficit against the $\B$-rows through $x$ of diameter $<D\delta$.
At $C=1$ the deficit is half the $L^1$ distance to the closed
convex hull of the comparison densities.
\end{theorem}
\begin{proof}
Take the distance in $L^1$ from $k_R$ to the convex set
$C\,\mathrm{conv}\{k_S:S\in\mathcal S\}-L^1_+$.
For a fixed mixture density $v=C\sum_S\pi_S k_S$, subtract
$(v-k_R)_+$ to obtain $\min(v,k_R)$. No other nonnegative
subtraction can reduce the integral of $(k_R-v)_+$. By separation from open balls of any
smaller radius, this distance equals the supremum of
$\int hk_R-\sup_v\int hv$ over $\|h\|_\infty\le1$, with $v$
in that convex set. The inner supremum is infinite unless $h\ge0$,
and otherwise equals $CM_{\mathcal S}h(x)$. When the distance is zero, weak duality and the choice $h=0$
give equality directly. This proves \eqref{deficit}.
Homogeneity and monotone truncation give the
operator assertion. When $C=1$ both densities have mass one,
so their positive and negative differences have equal integrals.
\end{proof}

For finitely many $S$, this is a fractional covering problem
on the incidence atoms. At budget $C$, the unknown masses
$b_S=C\pi_S$ supply density $\sum_{S\supset A}b_S/|S|$ on an
atom $A$. Minimizing the total uncovered mass gives a linear
program. Formula \eqref{deficit} is its dual even for infinite
menus. Individual pointwise bounds for all inputs are stronger
than mere comparison of halo functions.

\begin{proposition}[No single approximating region]\label{quarters}
There is a homothety-invariant BF family $\mathcal V$ on the line
such that for the interval basis $\mathcal I$,
\[
 M_{\mathcal I,\delta}\le M_{\mathcal V,\delta}
                    \le2M_{\mathcal I,\delta}.
\]
Yet no sequence of members of $\mathcal V$ converges in symmetric
difference to $(0,1)$.
\end{proposition}
\begin{proof}
Use the two alternating pairs of open quarters $P,Q$ of $(0,1)$,
where $P=(0,1/4)\cup(1/2,3/4)$. Generate $\mathcal V$ by all
$P\cup J$ and $Q\cup J$ for open intervals $J\subset(0,1)$
of length at most $1/100$. Given an observer, take open intervals $J$ containing it with lengths tending
to zero. The half-mixture of these two densities converges in $L^1$
to $\ind_{(0,1)}$. Rescaling gives the first inequality. The
interval hull of each member has the same diameter and at most
twice its volume, giving the second.

If $S$ were approaching $(0,1)$ in measure, its scale $s$ would
satisfy $1-o(1)\le .51s$ and $.5s\le1+o(1)$. Any interval of
length one meets the two separated quarters in total length at
most $\max(s/4,1-s/4)$, according as it meets one or both.
Adding $.01s$ still bounds the intersection strictly below one
for all sufficiently late members. This is impossible.
\end{proof}

\subsection{How much do finitely many heights recover?}
An additive error for bounded functions cannot in general be
used as a multiplicative comparison on an unbounded input.
We quantify this distinction. Say that $R$ passes the $K$-height
test against $\mathcal S$ if
\[
    \avg_R h\le M_{\mathcal S}h(x)
\]
for every nonnegative simple $h$ taking at most $K$ distinct
positive values. Zero is free.

\begin{theorem}[Sharp error for a finite number of heights]\label{heights}
For $C\ge1$ let $W$ vanish on $(-\infty,0)$ and satisfy
\begin{equation}\label{heightdelay}
   W(t)=1+C\int_{t-1}^t W(r)\,dr\qquad(t\ge0).
\end{equation}
If $R$ passes the $K$-height test, $K\ge1$, then
\[
              d_C(R,\mathcal S)\le \frac1{W(K)}.
\]
Equality is attainable with bounded open sets on the line, in the
local comparison problem without homothety or density assumptions.
Here $W$ denotes the locally integrable solution, unique by
successive unit intervals. For $K=1$ the sharp error is $e^{-C}$. For $C=1$ it lies between
$(2K+1)^{-1}$ and $(2K)^{-1}$. For each $\ell>0$ and
$C=\ell/(1-e^{-\ell})$ one has
\begin{equation}\label{expdef}
    (1-\beta)e^{-K\ell}\le\frac1{W(K)}\le e^{-K\ell},
    \qquad \frac1{W(K)}\sim(1-\beta)e^{-K\ell}
                          \quad(K\to\infty),
\end{equation}
where $\beta=C e^{-\ell}$. For $C=1$ the sharp error is asymptotic to $1/(2K)$.
\end{theorem}
\begin{proof}
Equation \eqref{heightdelay} gives $W(t)=e^{Ct}$ on $[0,1]$.
The zero history has a jump at zero. On $[0,\infty)$ the
solution is locally absolutely continuous. On successive unit intervals solve
$W'(t)=C(W(t)-W(t-1))$ continuously from the previous endpoint.
Integration recovers \eqref{heightdelay}. The solution is strictly
increasing on $[0,\infty)$, since at the start of each new interval
its value strictly exceeds the delayed value, and while increasing
it stays above all delayed values on that interval. Put
$a=1/W(K)$ and $V(t)=aW(t)$.

\emph{Upper bound.}
For $0<s<1$ round $u\in[0,1]$ down to the largest of
$0,V(s),V(s+1),\ldots,V(s+K-1)$ not exceeding $u$.
Call the result $q_s(u)$. Summing the successive increments gives
\[
  \int_0^1 q_s(u)\,ds
   =\int_0^K [V(t)-V(t-1)]\ind_{\{V(t)\le u\}}\,dt
   =\frac{(u-a)_+}{C}.
\]
Apply the test to $q_s(h)$ for $0\le h\le1$, use
$\avg_R q_s(h)\le M_{\mathcal S}q_s(h)(x)\le M_{\mathcal S}h(x)$,
and integrate the two outer quantities in $s$. Only the rounded
row integral needs to be measurable in the shift.
Thus $\avg_R h\le a+CM_{\mathcal S}h(x)$, proving the bound
by \eqref{deficit}. The displayed integration uses the derivative
identity on the open unit intervals only, with $V(0)=a$.

\emph{An extremal distribution.}
On $R=(0,1)$ take the continuous nonincreasing function
\[
  h(u)=
  \begin{cases}
      1,&0<u\le a,\\
      V(K-V^{-1}(u)),& a<u<1 ,
  \end{cases}
\]
where the inverse is taken on $[0,K]$. Extend by zero outside $R$.
Its tail $F(y)=|\{u\in R:h(u)\ge y\}|$ is one for $0\le y\le a$
and satisfies $F(V(t))=V(K-t)$ for $0\le t\le K$, including the
atom at one. For $0=y_0\le y_1\le\cdots\le y_K\le1$ the integral
of $h$ rounded down to these levels is
\[
                \sum_{i=1}^K (y_i-y_{i-1})F(y_i).
\]
We show that all the choices $y_i=V(s+i-1)$, $0<s<1$, maximize
this sum.

Define $\psi(y)=\int_0^y b(z)\,dz$ on $[0,1]$, where
\[
       b(z)=V(K-1)\quad(0\le z<a),\qquad
       b(V(t))=V(K-t-1)\quad(0\le t\le K).
\]
The convention $V=0$ on negative arguments makes $\psi$ constant
on $[V(K-1),1]$. Its slope is nonincreasing.
For $y=V(t)$ a maximizer of
\[
          (y-z)F(y)+\psi(z)-\psi(y),\qquad 0\le z\le y,
\]
is $z=V(t-1)$, interpreted as zero for $t<1$.
Indeed the slope in $z$ is $b(z)-F(y)$, with the asserted sign
change or a maximum at zero. At $t=1$ the entire interval $[0,a]$
maximizes. Values assigned to a slope at an isolated discontinuity
do not change its primitive. The maximum is constant for $a\le y\le1$. To see this,
differentiate its value with respect to $t$ between successive
integers. The terms from moving $z$ cancel or $z$ is fixed at zero,
leaving
\[
 V'(t)[V(K-t)-V(K-t-1)]
       -[V(t)-V(t-1)] V'(K-t)=0 .
\]
Continuity of the maximum joins the intervals, including at $t=1$
by the equality on $[0,a]$. For $y<a$ the maximum is
$y(1-V(K-1))$, no greater than its value at $a$.
Writing $D$ for the constant maximum above $a$, summation yields
\[
       \sum_{i=1}^K (y_i-y_{i-1})F(y_i)
          \le KD+\psi(y_K)\le KD+\psi(1).
\]
The stated choices attain equality throughout. Denote this
optimal integral by $m$. We have $m\ge a>0$ by taking level $a$. Averaging in $s$ now gives
$Cm=\int_R h-a$ since $h\ge a$ on $R$.

\emph{Realization by open sets.}
Use all finite unions of open intervals in $(0,2)$ containing the
observer $x\in R$ and having mean of $h$ at most $m$.
For a nonnegative test $g$ consider its at most $K$ positive values
$c_i$ on $R$, with disjoint level sets $E_i\subset R$ of positive
measures $m_i$. Contributions outside $R$ can only help. Put
$v_i=\operatorname*{ess\,inf}_{E_i}h$. Rounding $h$ down to
the levels $0,v_1,\ldots,v_l$, where $l\le K$, shows
$\sum_i m_iv_i\le m$. Choose a density point of
$E_i\cap\{h<v_i+\eta\}$ for each $i$. Centre disjoint intervals
of lengths $\tau(1-\varepsilon)m_i$ at those points. Put the
remaining length $\tau[1-(1-\varepsilon)\sum_i m_i]$ in $(1,2)$
and add an interval of length $o(\tau)$ through $x$ if necessary.
As $\tau\downarrow0$ the upper limit of the mean of $h$ is at most
$(1-\varepsilon)(m+\eta)$ by continuity, while the lower limit
of the mean of $g$ is at least $(1-\varepsilon)\int_R g$.
Choose $\eta>0$ small for strict admissibility and let
$\varepsilon\downarrow0$. The zero test is immediate. This proves
the testing condition and \eqref{deficit} gives
$d_C\ge\int_R h-Cm=a$.

\emph{Rates.}
For $C=1$ the functions $2t$ and $2t+1$ bound $e^t$ from below
and above on $[0,1]$ and both solve \eqref{heightdelay} for $t\ge1$.
The comparison propagates. Indeed, on each next interval starting
at $t_0$ the positive part $w$ of a violation satisfies
$w(t)\le\int_{t_0}^t w(r)\,dr$, hence vanishes.

For $C>1$ the function $\ell/(1-e^{-\ell})$ increases from one
to infinity, so the parameter in \eqref{expdef} is unique.
Write $\beta=C e^{-\ell}=C-\ell=\ell/(e^\ell-1)<1$.
Then $Z(t)=e^{-\ell t}W(t)$ has zero history and satisfies
$Z'(t)=\beta[Z(t)-Z(t-1)]$ between the breakpoints. Integration
gives $Z(t)=1+\beta\int_{t-1}^t Z(r)\,dr$ for $t\ge0$.
Thus $1\le Z\le(1-\beta)^{-1}$ by taking a maximum on each
compact interval starting at zero. The difference
$H=(1-\beta)^{-1}-Z$ has constant history $(1-\beta)^{-1}$
on $(-\infty,0)$ and satisfies $H(t)=\beta\int_{t-1}^t H(r)\,dr$
for $t\ge0$. At $K$ we may iterate that equation $K$ times
using only nonnegative arguments. The difference there is at most
$\beta^K/(1-\beta)$. This proves \eqref{expdef} and the asymptotic.
\end{proof}

For example the first two sharp errors are $e^{-C}$ and
$1/[e^C(e^C-C)]$, by integrating the equation on the second
unit interval. The extremizing comparison families above depend
on the chosen $K,C$. The sharpness assertion is local.

\subsection{Sharpness with every translation and dilation allowed}

The proof uses the recovery of finite-height tests by choosing
subsets and adding volume, as in \cite{exact}. We must also keep
the competing averages of a specific bounded function small.
The extremal comparison just given permits arbitrarily small sets
with remote observers. We next realize the \emph{supremum} of the
same error in the original Euclidean category. The bases in this
argument depend on an approximation parameter. Their individual
weak $(1,1)$ constants are finite but need not be uniform.

\begin{theorem}[Euclidean sharpness in every finite dimension]\label{eusharp}
Fix $d,K\ge1$, $C\ge1$, and $a=1/W(K)$ as in
Theorem~\ref{heights}. For every $\varepsilon>0$ there are nested
homothety-invariant BF density bases $\mathcal G\subset\mathcal D$
of finite unions of open boxes in $\R^d$ such that both differentiate
$L^1$, and for every nonnegative simple $g$ with at most $K$
positive values,
\begin{equation}\label{allcuts}
     M_{\mathcal G,I}g(x)=M_{\mathcal D,I}g(x)
       \qquad(x\in\R^d,\ I\subset(0,\infty)).
\end{equation}
Here the subscript $I$ permits exactly the diameters in $I$, with
empty supremum zero. Yet there are $R\in\mathcal D$ and $x_0\in R$
such that
\[
 d_C(R,\{S\in\mathcal G:x_0\in S\})\ge a-\varepsilon .
\]
Thus the sharp error is unchanged even if the smaller family can
use all diameters to reconstruct this one row.
\end{theorem}

\begin{proof}
Keep $h$ and $m$ from the extremal distribution in the proof of
Theorem~\ref{heights}. For large $N$ let $w=N^{-1/d}$ and
$\delta=N^{-1/2}$. Put
\[
 b_i=20(2^{i-1}-1),\quad
 Q_i=b_i e_1+(0,w)^d\quad(1\le i\le2N),\qquad B=b_{2N}+2 .
\]
The symbol $e_1$ denotes the first coordinate vector. Here
and throughout the construction, $K,C,d$ are fixed while $N$
increases.
The nonzero ordered differences $b_j-b_i$ are all distinct and
separated from each other and zero by at least 20. Indeed the
power of two dividing $|b_j-b_i|/20$ determines the smaller
index, after which the other index is fixed. Let $D=100B^3$ and
$J=De_1+(0,w)^d$. The original row and the available space are
\[
 R=J\cup\bigcup_{i=1}^N Q_i,\qquad
 U=J\cup\bigcup_{i=1}^{2N}Q_i .
\]
They have the same diameter, attained on their closures by $0$
and $(D+w,w,\ldots,w)$. Define $H$ on $Q_i$, $i\le N$, as the
infimum of $h$ on $((i-1)/N,i/N)$, and set it to zero elsewhere.
Then $0\le H\le1$, $\int H\to\int_0^1 h$, and the integral of $H$
rounded down to any $K$ positive levels and zero is at most $m$.
The last assertion follows by comparison with $h$ separately on
the $N$ equal intervals.

Use as prototypes of $\mathcal G$ all finite unions of open
axis-parallel boxes $S\subset U$ satisfying
\begin{equation}\label{menu}
    \diam S=\diam R,\qquad |S|\ge\delta,\qquad
                        \avg_S H\le m/(1-\delta).
\end{equation}
Take all their homotheties and all axis-parallel open cubes. Add the orbit
of $R$ to form $\mathcal D$. For this fixed $N$ every prototype
is contained in a cube of volume at most a finite multiple of its
own. Thus both maximal operators are dominated by a finite multiple
of the cube maximal operator.

\emph{Recovery at all observers.}
Let $E_i$ denote the positive level sets of a test $g$ inside $R$,
omitting sets of zero volume. Write $r_i=|E_i|$. From each take a subset $F_i$ of volume
$\delta r_i$ consisting of the lowest values of $H$ there,
splitting ties by nonatomicity. There is a threshold $v_i$ such
that $H\le v_i$ on $F_i$ and $H\ge v_i$ on $E_i\setminus F_i$.
Rounding $H$ down to the levels $v_i$ and zero yields
\[
  (1-\delta)\sum_i r_i v_i\le m,\qquad
  \sum_i\int_{F_i}H\le\delta m/(1-\delta).
\]
Fill the union of the $F_i$ to volume $\delta|R|$ from
$Q_{N+1},\ldots,Q_{2N}$, which have total volume one and
zero $H$. This is possible for large $N$. The resulting measurable set, say $F$, has
$\int_F g\ge\delta\int_R g$ by the choice of the positive
level sets. Its mean of $g$ is therefore at least $\avg_R g$. Its volume strictly exceeds
$\delta$ and its mean of $H$ is strictly below $m/(1-\delta)$
since $|R|=1+1/N$.

Approximate it in measure inside $U$ by finite unions of open
boxes. Add arbitrarily small open boxes inside the two end cubes
whose closures contain the two extreme corners, and one through
the desired $x\in R$. The diameter is now exactly $\diam R$.
Both strict margins persist, and the means of the bounded $g$
converge to the preceding mean. This works also when there are
no positive level sets on $R$. This construction is made separately for each observer
and test. For $R'=u+sR$, pull the test back by $z\mapsto u+sz$,
perform the construction, and push forward again. The recovered
diameter is exactly $s\diam R$, so every allowed diameter set is
respected, including a singleton. Taking suprema proves
\eqref{allcuts}.

\emph{Control of every other copy.}
Let $x_0$ be the centre of $J$. Ordinary cubes through $x_0$
meeting the support of $H$ have side at least $D-B$.
Consider $t+sS$ through $x_0$ meeting a core cube $Q_j$, $j\le N$,
where $S$ satisfies \eqref{menu}. Call the first $2N$ cubes the
near group and $J$ the far group. If the preimages of $x_0$
and a point of intersection are in the same group then
$s\ge(D-B)/B$, by their first coordinates. The average is then
at most $\delta^{-1}(B/(D-B))^d$ since $\int H\le1$.
Otherwise the preimage of $x_0$ lies in $J$ and the other
preimage in the near group, since $s>0$. Both the first-coordinate difference between $x_0$ and the
hit point and that between their preimages lie in $[D-B,D+1]$.
Their quotient is $s$, so $1/2\le s\le2$ and
\[
                  |s-1|\le(2B+2)/(D-B),\qquad
                  B|s-1|<1 .
\]
In this case $t+sJ$ lies within sup distance $2w$ of $x_0$
and misses all core cubes. If
$(t+sQ_i)\cap Q_j\ne\varnothing$, $j\le N$, then
$|t_1-(b_j-b_i)|\le B|s-1|+(1+s)w<4$. All hits therefore have the same difference.
For difference zero, at each preimage point $z\in S$ one has
$H(t+sz)\le H(z)$, since the only hits preserve the cube index.
For nonzero difference only one ordered pair can hit, so the
average is at most $1/(Ns^d\delta)$. This verifies
\[
              M_{\mathcal G}H(x_0)\le m/(1-\delta)+o(1)
                  \quad(N\to\infty).
\]
Finally $\avg_R H\to\int_0^1h$. Apply \eqref{deficit} and use
$\int_0^1 h-Cm=a$.
\end{proof}

Theorem~\ref{eusharp} is an unconditional example of a limitation
of reconstruction. Both bases have a linear halo up to constants.
Opposite differentiation at a common halo is a further requirement,
as in the next application.

\begin{corollary}[A consequence of exact coincidence]\label{consequence}
Let $A$ be an increasing finite doubling gauge with $A(0)=A(0+)=0$.
Assume a nested pair satisfying \eqref{allcuts} as in
\cite[Theorem 1.1]{exact}, with the
smaller basis satisfying $W_{\mathcal G}(A)$ and a nonnegative compactly
supported witness $f$ with $\int A(f)<\infty$ and infinite upper
averages on the unit cube for the larger basis $\mathcal D$. For each fixed $\ell>0$ all rows of the larger
basis have deficit at most $e^{-K\ell}$ at budget
$C=\ell/(1-e^{-\ell})$ against the smaller basis through the same
observer under the same diameter restriction. Yet no finite $C$
makes every deficit zero, even if all diameters of the smaller
basis are allowed.
\end{corollary}
\begin{proof}
Pointwise equality on the stated tests gives the hypothesis of
Theorem~\ref{heights} for each row. Uniform zero deficit would
give $M_{\mathcal D}f\le C M_{\mathcal G}f$. Since $A(0+)=0$, we have $\int A(f/\lambda)\to0$ as
$\lambda\to\infty$ by dominated convergence. Thus the weak bound
makes the right side finite almost everywhere. This contradicts
divergence.
\end{proof}

The error term for $0\le f\le T$ is $T d_C$. This factor explains
why taking finer approximations at a fixed amplitude and passing to
arbitrarily many heights are different operations.

\subsection{A prescribed weak \texorpdfstring{$(1,1)$}{(1,1)} constant}\label{fixedLsub}

For fixed $d,K,C$ as in Theorem~\ref{eusharp}, all boxes in
the optimization are axis-parallel. Write $E(L)=E_{d,K,C}(L)$ for the
supremum of $d_C(R,\{S\in\mathcal G:x\in S\})$ over $x\in R\in\mathcal D$
and nested homothety-invariant BF density bases
$\mathcal G\subseteq\mathcal D$ of finite unions of open boxes
in $\R^d$ satisfying \eqref{allcuts},
with the additional requirement
\[
          |\{M_{\mathcal D}f>u\}|\le L\|f\|_1/u\qquad(u>0).
\]
By nesting this also bounds the smaller maximal operator.
The class is nonempty exactly for $L\ge2^d$
by Theorem~\ref{minweak} below.

\begin{theorem}[Sharp order of the gap at fixed weak norm]\label{fixedL}
Let $a=1/W(K)$. Whenever the class is nonempty,
$E(L)\le a-c_{K,C}/L$ for some $c_{K,C}>0$. Moreover
\[
               a-E(L)\asymp_{d,K,C} L^{-1}
                         \qquad(L\to\infty).
\]
For the first inequality the weak bound on indicators for
the smaller basis suffices, together with the stated test agreement. The second assertion holds with the diameter
tests of \eqref{allcuts} unchanged.
\end{theorem}

\begin{proof}
\emph{A bound on all small rows at one observer.}
Normalize $|R|=1$ by dilation, put $\mathcal S=\{S\in\mathcal G:x\in S\}$,
and set $\sigma(z)=\inf\{|S|:z\in S\in\mathcal S\}$ with empty infimum
infinite. For every $v>0$,
\begin{equation}\label{smallrows}
                    |\{\sigma<v\}|\le Lv .
\end{equation}
Indeed apply the weak bound at $1/v$ to normalized indicators of
balls shrinking to $x$. The indicator estimate applies to these
scalar multiples by homogeneity. Each fixed open $S$ of volume below $v$
through $x$ eventually contains the ball, so each point in the
open union belongs to the lower limit of the level sets. Apply
Fatou's lemma. This argument also gives $L\ge1$.

In \eqref{deficit} we may set $h=0$ off $R$. This preserves
the first average and can only lower the comparison maximum. Write
$H_0=\int_R h$, $m_0=M_{\mathcal S}h(x)$. If $H_0<a/2$, the gap
from $a$ is at least $a/2$. Otherwise the indicator tests imply
$t|\{h\ge t\}|\le m_0$ for $t>0$, so
\[
    2m_0\ge\int_R h^2\ge H_0^2,\qquad m_0\ge b:=a^2/8.
\]
Use $V,q_s$ from Theorem~\ref{heights}. The derivative $V'$ is
bounded above and bounded away from zero almost everywhere on
$(0,K)$. Indeed for $K>1$ we can take
\[
 \gamma=\min\{1,Ca,C\min_{1\le t\le K}(V(t)-V(t-1))\}>0.
\]
The inner difference is continuous and strictly positive on the
compact interval. On $(0,1)$ we have $V'=CV\ge Ca$, and elsewhere
the delay equation gives $V'\ge\gamma$ almost everywhere.
For $K=1$ take $\gamma=\min(1,Ca)$. For $0<\eta<1$ put
\[
 D_s=\{z\in R:q_s(h(z))>0,\ h(z)-q_s(h(z))<\eta\},
 \qquad U_v=\{\sigma<v\}.
\]
For each $z$ the set of $s\in(0,1)$ with $z\in D_s$ has length at
most $\eta/\gamma$. Indeed one of the points $s+i$, $0\le i<K$,
must map under $V$ into $(h(z)-\eta,h(z)]$. The full preimage
in $[0,K]$ has length at most $\eta/\gamma$ by absolute continuity
and the lower derivative bound. Reducing modulo one cannot
increase its measure.

Apply the $K$-height test to $q_s(h)\ind_{R\setminus(D_s\cap U_v)}$.
Multiplying this test function by $1+\eta$ gives a function bounded
by $h+\eta\ind_{D_s\setminus U_v}$. Rows of volume below $v$ miss
the last set. All others give it average at most $|D_s|/v$. Hence
\[
 (1+\eta)\left(\int_R q_s(h)-|D_s\cap U_v|\right)
                  \le m_0+\eta |D_s|/v .
\]
Average in $s$, use \eqref{smallrows}, and recall that
$\int_0^1\int_R q_s(h)\,ds\ge(H_0-a)/C$. We obtain
\[
 a-H_0+Cm_0
 \ge\frac{C\eta}{1+\eta}
       \left(b-\frac{(1+\eta)Lv}{\gamma}
                -\frac{\eta}{v\gamma}\right).
\]
Take $v=b\gamma/(8L)$ and $\eta=b\gamma v/4$. The bracket is at least
$b/2$, proving the first assertion with
$c_{K,C}=\min(a/2,Cb^3\gamma^2/128)$.

\emph{Construction for the reverse bound.}
We keep the diameter bounded while increasing the number of small
boxes. A small fixed proportion of a grid is occupied. Each box
carries one value of the extremal function. We arrange that any
competing homothety either decreases these values pointwise or
has small average on every band of values, up to a vanishing
additive error. This will let us choose comparison sets of volume
at least a fixed multiple of $1/L$.

Let $\nu$ be the pushforward of Lebesgue probability on $(0,1)$ by the
extremal function from Theorem~\ref{heights}. Thus $\nu$ is supported
on $[a,1]$, has mass $a$ at $1$, and has density bounded by some
$M<\infty$ on $[a,1)$. The density bound follows from the formula
$\nu([V(t),1])=V(K-t)$ and the two derivative bounds on $V$.
For a probability measure $\mu$ and $0\le A\le1$ define
\[
 Q_K(A,\mu)=
  \sup_{0=y_0\le y_1\le\cdots\le y_K\le1}
       \sum_{i=1}^K (y_i-y_{i-1})\mu\{A\ge y_i\}.
\]
The value $Q_K(\mathrm{id},\nu)$ is $m$ in the proof of
Theorem~\ref{heights}, and $\int u\,d\nu(u)-Cm=a$.

Choose a small constant $0<\lambda<1$, to be fixed independently
of the accuracy. For $n\to\infty$ set $w=1/(10n)$ and take
\[
 \begin{gathered}
 Q=(0,1)^d,\qquad P=2e_1+Q,\qquad J=(100,\ldots,100)+(0,w)^d,\\
 C_i=i/n+(0,w)^d,\qquad i\in\{0,\ldots,n-1\}^d .
 \end{gathered}
\]
Here $P$ is reserved for adding volume and $x_0$ is the centre of $J$.
Let $X_i\in\{0,1\}$ indicate occupied cells, with $X_0=1$, and let
$Y_i\in[a,1]$ be their labels. Put
\[
 R=J\cup\bigcup_{X_i=1}C_i,\quad U=R\cup P,\quad
 H=\sum_i X_iY_i\ind_{C_i},\quad r_n=|R|,\quad d\mu=\ind_R\,dz/r_n .
\]
The opposite corners $0$ and $(100+w,\ldots,100+w)$ of the enclosing
cube lie in $\overline R$, so $\diam U=\diam R$.

\emph{Uniform estimates on the grid.}
We claim that the choices can be made with $r_n\to\lambda10^{-d}$,
$\mu\{H\in I\}=\nu(I)+o(1)$ uniformly over intervals $I$, and the
following alternative for every $Tz=t+sz$, $s>0$, with $x_0\in T(U)$.
Either $H\circ T\le H$ throughout $U$, or
\begin{equation}\label{bandmix}
 \int_{\{H\in I\}} H\circ T\,d\mu\le\lambda\nu(I)+o(1)
       \quad\text{for all intervals }I,\qquad
 \int_P H\circ T\le2^{d+1}\lambda .
\end{equation}
All errors tend to zero uniformly in the indicated choices for
fixed $\lambda$.

Initially choose the $X_i$ independently with success probability
$\lambda$, and independently draw all $Y_i$ with law $\nu$.
We first show that for $s\ge1/2$ the sum
\[
 Z(T,I)=\sum_{i\ne j}|C_i\cap T^{-1}C_j|X_i X_j\ind_{\{Y_i\in I\}}
\]
is at most $10^{-d}\lambda^2\nu(I)+o(1)$ uniformly. Its expectation
is bounded by the leading term since the intersections are disjoint
and the cells have total volume $10^{-d}$. Changing a single pair
$(X_i,Y_i)$ changes the sum by at most $(1+2^d)w^d$, by summing
its row and column. For a fixed $T,I$, the probability of a
deviation above a fixed $\xi>0$ from the expectation is at most
$2\exp(-c_d\xi^2 n^d)$. Indeed reveal the independent pairs one
by one. The successive conditional expectations have centred
increments bounded in absolute value by $B=(1+2^d)w^d$. Convexity
on $[-B,B]$ bounds each conditional exponential moment at parameter
$u$ by $\cosh(uB)\le e^{u^2 B^2/2}$. Multiply the bounds and
optimize the exponential Markov inequality.

For $0<\xi<1$ discard $s>\xi^{-1/d}$ at cost at most $\xi$ in
$Z$ by $|T^{-1}Q|=s^{-d}$. Only $\|t\|_\infty\le1+s$ matters.
On the remaining parameter box use a net within the box of mesh
at most $\xi w$ in the maximum norm, of
size $O_{\xi,d}(n^{d+1})$. Moving to a neighbouring parameter
changes $Z$ by at most $O_d(\xi)$. Indeed for $z\in Q$ a change of
membership in $T^{-1}C_j$ requires $Tz$ within $2\xi w$ in sup
norm of $\partial C_j$. These neighbourhoods have total volume
$O_d(\xi)$ and $s^{-d}\le2^d$. To handle intervals, partition
$[a,1)$ into finitely many intervals of $\nu$-mass at most $\xi$,
keeping $\{1\}$ separate. Inner and outer unions approximate all
intervals to within $2\xi$ in mass. For each of the finitely many
unions the same bounded-difference estimate holds, since it uses
only the fact that the membership function takes values in $[0,1]$.
For fixed $\xi$ the number of parameter checks is polynomial in
$n$, whereas the failure probability per check decays exponentially
in $n^d$. The union bound and monotonicity in the tested set now
prove the estimate to accuracy $O_d(\xi)$
with probability tending to one. The empirical masses and $r_n$
obey the claimed bounds by the same finite partition and the law of
large numbers. Since $\mathbb P(X_0=1)=\lambda$, we may impose
$X_0=1$ simultaneously. Taking $\xi\downarrow0$ along a sequence
and $n$ sufficiently large at each stage gives deterministic
choices with all the stated errors tending to zero.

If $H\circ T$ is positive anywhere in $U$, comparison of first
coordinates with $x_0$ gives $s\ge1/2$, and consequently
$\int_P H\circ T\le 2^d r_n$. Suppose $s\le2$ and $T(C_i)$ meets
$C_i$ for some $i$. The preimage of $x_0$ must be in $J$, since
the first coordinates of $Q\cup P$ span only three units.
At that preimage and at a point mapping into its own cell the
sup norm of the displacement is at most $w$. Their first
coordinates differ by at least $99$, so $|s-1|\le2w/99$.
Every point of $Q\cup P$ is within sup distance three of the
self-intersection preimage in $C_i$. Its displacement is therefore
at most $w+3(2w/99)<2w$.
Different cells cannot meet under this map, $P$ cannot hit a cell,
and $T(J)$ stays far from $Q$. This gives $H\circ T\le H$ on $U$.
For $s>2$ all points mapping into their own cells satisfy
$\|(s-1)z+t\|_\infty\le w$ and have total volume at most $(2w)^d$.
The contribution from $J$ is at most $w^d$. Dividing the
off-diagonal estimate for $Z(T,I)$ and these errors by $r_n$
proves \eqref{bandmix} in every remaining case.

\emph{Simultaneous control of rounded integrals.}
Let $A$ be any finite convex combination of these $H\circ T$ on $U$.
Assign each map satisfying the pointwise bound to the first class,
and let $\rho$ be the total weight of the remaining maps. Put
$\alpha=1-\rho$. For $\rho>0$ let $Z$ be their normalized mixture,
so that $A\le\alpha H+\rho Z$ and $Z$ satisfies \eqref{bandmix}
in place of $H\circ T$. We claim, uniformly in the mixture,
\begin{equation}\label{scaledround}
 Q_K(A,\mu)\le \alpha m+B_0\sqrt\lambda\,\rho+o(1),\qquad
 \int_P A\le 2^{d+1}\lambda\rho ,
\end{equation}
where $B_0$ depends only on $K,C$. The second assertion uses
$H=0$ on $P$. The first is immediate for $\rho=0$ by empirical
convergence, and for $\rho=1$ by integration of $Z$.

For $0<\rho<1$ choose $\sqrt\lambda\le a$, put
$\epsilon=\sqrt\lambda\,\rho$ and
$\phi(y)=\min(1,(y-\epsilon)_+/\alpha)$. We have
\[
 \mu\{A\ge y\}\le\nu([\phi(y),1])
        +2\max(1,M)\sqrt\lambda\,\rho+o(1)
                       \qquad(0\le y\le1).
\]
For $y\le\alpha+\epsilon$ and $\alpha\ge1/2$, a point with
$A\ge y$ and $H<\phi(y)$ must have $Z\ge\sqrt\lambda$ and
$(y-\rho)/\alpha\le H<\phi(y)$. If $\phi(y)=0$ there are no
such points. Otherwise the interval has length at most $2\rho$
and excludes the atom at one. Apply \eqref{bandmix} and Markov's
inequality on this interval. For $\alpha<1/2$ the global bound
$\mu\{Z\ge\sqrt\lambda\}\le\sqrt\lambda+o(1)$ suffices since
$\rho>1/2$. Finally if $y>\alpha+\epsilon$, the entire tail
has mass at most $\sqrt\lambda+o(1)$, covered by the atom at one.

To sum the tail bounds, decompose the level increments using
\[
      y=\alpha\phi(y)+\min(y,\epsilon)+(y-\alpha-\epsilon)_+ .
\]
The first term contributes at most
$\alpha m+2\max(1,M)\sqrt\lambda\,\rho+o(1)$.
The second contributes at most $\epsilon$, and the third at most
$\rho(\sqrt\lambda+o(1))$ by the high-tail bound. This proves
\eqref{scaledround}. Fix $\lambda$ small enough that
$B_0\sqrt\lambda+2^{d+1}\lambda<m$.

\emph{Simultaneous comparison against every competing map.}
Take $0<\delta<1/4$ and $n$ sufficiently large that the error in
\eqref{scaledround} and the error in $\int H\,d\mu$ are at most
$\delta$. Use all finite unions of open boxes $S\subset U$ satisfying
\begin{equation}\label{uniformmenu}
 \diam S=\diam R,\quad |S|\ge\delta r_n/2,\quad
 \avg_S (H\circ T)\le m+5\delta
                  \quad\text{whenever }x_0\in T(U)
\end{equation}
as prototypes for $\mathcal G$, together with the cubes. Take all
homotheties and add the orbit of $R$ to obtain $\mathcal D$.

For a nonnegative $K$-height test $g$ let $E_i$ be its positive level sets in $R$ of
positive volume. Consider measurable $0\le f\le1$ supported on
$P\cup\bigcup_i E_i$, with
\[
 \int_{E_i}f=\delta|E_i|,\qquad
 \int_P f=\delta\left(r_n-\sum_i|E_i|\right).
\]
Thus $\int f=\delta r_n$ and $\int fg\ge\delta\int_R g$.
For each mixture $A$ separately choose the lowest $\delta$ fraction
of $A$ on each $E_i$, with $f$ constant on $P$. Here the maps
in a mixture range over all $T$ with $x_0\in T(U)$, even before
any comparison prototype has been chosen. At a quantile
$v_i$ take the whole part below $v_i$ and the required fraction
of the ties. The remaining part has $A\ge v_i$, so
$(1-\delta)\sum_i v_i|E_i|/r_n\le Q_K(A,\mu)$, and the chosen
part contributes at most $\delta\sum_i v_i|E_i|$ to $\int fA$.
Since $|P|=1$ the constant value on $P$ is at most $\delta r_n$.
Thus
\[
 \frac{\int fA}{\delta r_n}
  \le\frac{Q_K(A,\mu)}{1-\delta}+\int_P A
  \le\frac{m+\delta}{1-\delta}\le m+3\delta .
\]
Here $|P|=1$ and the margin in \eqref{scaledround} pays for the added
volume. The feasible functions $f$ form a weak-star compact convex subset
of $L^\infty(U)$. For any finite list of maps the vector of
normalized integrals against $H\circ T$ therefore ranges over a
compact convex set. If it missed the closed orthant with all
coordinates at most $m+3\delta$, strict separation would give
a nonzero separating vector. It must have nonnegative coordinates
because the orthant is unbounded in every negative coordinate
direction. Normalizing it to a probability vector contradicts
the preceding bound for its mixture. The finite
intersection property gives a single $f$ satisfying every constraint.

For fixed $n$ the restrictions of all $H\circ T$ in question are
totally bounded in $L^1(U)$. Nonzero restrictions require $s\ge1/2$,
their norms tend uniformly to zero as $s\to\infty$, and bounded
$s$ allows only bounded translations for a hit. On compact parameter
sets use continuity in $L^1(U)$ by the null boundaries of the
finitely many boxes. Approximate $f$ by indicators of finite unions
of open boxes in $U$ against $1,g$ and uniformly against this
collection. Indeed take a finite net, approximate its members and
$1,g$ by simple functions in $L^1(U)$ and split their common atoms
to match the integrals of $f$ there. Approximate the resulting set
in measure by finite open box unions in $U$, then let the net error
tend to zero. Add boxes of vanishing volume through a prescribed
$x\in R$ and at both extreme corners inside $C_0,J$ as in
Theorem~\ref{eusharp}. The strict slack in \eqref{uniformmenu}
makes the resulting sets admissible eventually. Their means of $g$
tend to at least $\avg_R g$. This proves \eqref{allcuts} by rescaling.

At $x_0$ every competing copy of a prototype obeys the last constraint
of \eqref{uniformmenu}. Cubes through $x_0$ hitting the support of $H$
have side at least $99$ and average at most $r_n/99^d<m$ for large
$n$. By \eqref{deficit} the deficit is at least
$a-(1+5C)\delta$. All prototypes of both families lie in a cube of
side $101$ and have volume at least $\delta\lambda10^{-d}/4$,
apart from the ordinary cubes which need no comparison. The
uncentred cube weak $(1,1)$ estimate thus bounds both weak constants
by $A_{d,K,C}/\delta$, independently of $n$. Both bases differentiate
$L^1$. Taking $\delta=A_{d,K,C}/L$ for sufficiently large $L$
proves the reverse bound.
\end{proof}

\subsection{A finite comparison budget giving zero error}

The small-row estimate \eqref{smallrows} has a geometric consequence
in affine coordinates. In this subsection the weak constant need
only hold on indicators. For $L\ge1$ put
\[
 c_d(L)=
 \left(\frac{2^{-d-1}}{d+1}\right)^{d-1}
                 \big[d(d+1)^d L\big]^{-d}.
\]
\begin{lemma}[Cones and the volume of the convex hull]\label{coneweak}
If $\B$ satisfies the indicator weak $(1,1)$ bound with constant
$L$, every $R\in\B$ admits affine coordinates in which
$R\subset[-2,2]^d$ and $|R|\ge c_d(L)$. In particular
\[
                  |\operatorname{conv} R|\le 4^d|R|/c_d(L).
\]
\end{lemma}
\begin{proof}
An invertible affine change applied to the whole family preserves
the weak constant and conjugates positive homotheties to positive
homotheties. Choose a simplex with vertices in $R$ and volume at
least half the supremum over such simplices. Replacing one vertex
shows that the barycentric coordinates of points in $R$ have
moduli at most two. For some one of these coordinates its value
is at least $\kappa=1/(d+1)$ on a portion of relative volume at
least $\kappa$. Take the vertices to $0,e_1,\ldots,e_d$, with
that coordinate becoming $y_d$. Write $A=R\cap\{y_d\ge\kappa\}$.
For $d=1$ the segments from zero to $R$ fill length at least one,
so \eqref{smallrows} gives $L|R|\ge1$.

For $d\ge2$ write $p_i=(p_i',0)$ for the $d$ horizontal vertices.
For $0<t<1$ the sets $p_i+t(R-p_i)$ have volume less than $|R|$
and contain $p_i$. The union of these sets for fixed $i$ therefore
has volume at most $L|R|$ by \eqref{smallrows}. Its section at
height $0<u<\kappa$ contains $p_i'+u D_i$, where
\[
             D_i=\{(y'-p_i')/y_d:y\in A\}.
\]
Integrating gives $|D_i|\le d\kappa^{-d}L|R|$.
The projective change $\psi(y)=(y'/y_d,1/y_d)$ has absolute
Jacobian $y_d^{-d-1}\ge2^{-d-1}$ on $A$ and
$D_i=\pi_i\psi(A)$ for $\pi_i(z,s)=z-s p_i'$.
In the basis $(p_i',1)$ the maps $\pi_i$ are coordinate deletions
followed by determinant-one changes in absolute value. Indeed the
remaining columns are the edge vectors $p_j'-p_i'$ of a standard
simplex, and the full basis also has determinant of modulus one.
The Loomis--Whitney inequality gives
\[
 (2^{-d-1}\kappa |R|)^{d-1}
 \le|\psi(A)|^{d-1}
 \le\prod_i|D_i|
 \le(d\kappa^{-d} L |R|)^d .
\]
This is the desired estimate. For completeness, the projection
inequality follows by bounding the indicator of a set by the product
of the indicators of its coordinate deletions, then applying
H\"older's inequality successively in every coordinate with
exponent $d-1$ on the $d-1$ factors depending on that coordinate.
After all integrations each factor is the $(d-1)$st root of its
projection measure.
\end{proof}

\begin{theorem}[Exact vanishing for large budgets]\label{zerobudget}
Let $D=4\sqrt d$, $c=c_d(L)$ and $N_d(A)=\int_1^A s^{d-2}\,ds$.
For every admissible $L$,
\[
       E(L)=0 \quad\text{if}\quad
       C\ge \frac{72D^d}{c}\, N_d(48LD^d/c).
\]
It suffices that the two operators agree on indicators with
unrestricted diameters and that the larger one satisfy the
indicator weak $(1,1)$ bound.
\end{theorem}
\begin{proof}
Fix $x\in R\in\mathcal D$ and normalize the whole pair by
Lemma~\ref{coneweak} for this $R$. This step can change the
allowed diameters, so only the unrestricted indicator tests will
be used. Put $r=|R|\ge c$. The union $U$ of the $\mathcal G$-rows
through $x$ of volume below $r/(2L)$ has volume at most $r/2$.
Test $\ind_{R\setminus U}$ at $x$. Some $S\in\mathcal G$ through
$x$ has mean greater than $1/3$ on this test. In particular
$|S|\ge r/(2L)$, and $B=S\cap R$ has measure $b>|S|/3$.

For any unit vector $\theta$ write
$F(t)=|B\cap(B+t\theta)|$. For $0<u\le D$ one has
\[
                         \int_0^u F(t)\,dt\ge\frac{u b^2}{4D^d}.
\]
Indeed enclose $B$ in a cube of side $D$ with one axis $\theta$.
Partition that axis into $\lceil D/u\rceil$ equal intervals.
On each line parallel to $\theta$, pairs in the same interval
contribute half the sum of the squares of the lengths occupied in
these intervals, counting pairs in increasing order. Integrate
over the transverse variables and apply Cauchy--Schwarz, using
$\lceil D/u\rceil D^{d-1}\le 2D^d/u$.
Set $A=8D^d/b$. Since $F\le b$, the integral from $u/A$ to $u$
is still at least $u b^2/(8D^d)$.

Average the rows $x+s(S-z)$ with $z$ uniformly distributed in
$S$ and $s$ independently distributed on $[1,A]$ with density
$s^{d-2}/N_d(A)$. All these rows belong to $\mathcal G$ and
contain $x$. Tonelli and the change $t=u/s$ show that the mixture
of their normalized integration measures has density at
$y=x+u\theta$, for $0<u\le D$, at least
\[
 \frac{1}{N_d(A)|S|^2}\int_1^A F(u/s)\frac{ds}{s^2}
     =\frac{1}{N_d(A)u |S|^2}\int_{u/A}^u F(t)\,dt
     \ge\frac{1}{72 N_d(A)D^d}.
\]
As $A\le48LD^d/c$, this gives $\avg_R h\le C M_\mathcal G h(x)$
for every $h\ge0$ under the asserted condition.
Apply \eqref{deficit} and undo the affine change.
\end{proof}

\begin{corollary}[Smaller budgets on the line]\label{linebudget}
For $d=1$ the admissible constants are precisely $L\ge2$.
Put $\delta=2/L$. Then $E(L)\le1-\delta$ and $E(L)=0$ for
$C\ge4L\log(4L)$. For $2\le L<4$ one also has
\[
       E(L)=0\qquad\text{if}\qquad
                   C\ge(1-2\sqrt{\delta(1-\delta)})^{-1}.
\]
In particular $E(2)=0$ for every $K,C$.
\end{corollary}
\begin{proof}
The optimal weak $(1,1)$ constant of any homothety-invariant
BF family on the line equals $2\sup_S\diam S/|S|$.
For the lower bound, the union of rows of volume less than $v$
through zero includes $(-v\diam S/|S|,v\diam S/|S|)$ by using
homotheties based on pairs of points in $S$. Apply \eqref{smallrows}.
For the upper bound use the interval hulls and the uncentred
interval maximal bound with constant two. Indeed from every finite
list of successful intervals take a minimal sublist covering the
same union. No point belongs to three intervals of that sublist
since two with extreme endpoints would cover the third.
Summation and exhaustion give the bound. The interval family
therefore realizes $L=2$.

Normalize $\diam R=1$ and write $r=|R|\ge\delta$. Test
$\ind_R$ with diameter one to find rows $S_j$ through $x$ of
measure at least $\delta$ and with
$|S_j\setminus R|/|S_j|\to0$. For $0\le h\le1$, writing
$H=\avg_R h$ and $m=M_\mathcal G h(x)$, this gives
$1-m\le r(1-H)/\delta$. Thus
$H-Cm\le1-\delta/r+(\delta/r-C)m\le1-\delta$.
For the first vanishing assertion normalize any shape $S$ of
$\mathcal G$ into $(0,1)$ with diameter one and measure $b\ge\delta$.
Use the preceding mixture argument with $B=S$, $D=1$ and
$A=8/b$. The density is at least $1/(8\log(8/b))$ on $R$.
Since $r,b\ge\delta$, this dominates the density $k_R$
divided by $(8/\delta)\log(8/\delta)=4L\log(4L)$.

For $\delta>1/2$ let the hull of $R$ have endpoints $x-u,x+v$.
For $0<\tau<2b-1$ take $s=1/\tau$ and now choose $z$ uniformly
in $S\cap[\tau u,1-\tau v]$, of measure at least $b-\tau$.
For every $y\in R$ the number $z+\tau(y-x)$ is in $[0,1]$,
and fails to be in $S$ on a set of $z$ of measure at most $1-b$.
Thus
\[
 m\ge\frac{r\tau}{b}\left(1-\frac{1-b}{b-\tau}\right)H.
\]
Take $\tau=b-\sqrt{b(1-b)}$ if $b<1$ and let $\tau\uparrow1$
if $b=1$. The coefficient becomes
$r(1-\sqrt{(1-b)/b})^2\ge1-2\sqrt{\delta(1-\delta)}$.
This proves the last assertion.
\end{proof}

\begin{theorem}[The other extremal regime on the line]\label{linepositive}
When $d=C=1$ and $L\ge2$, put $\delta=2/L$. Then
\[
       \frac{1-\delta}{27(K+1)}\le E(L)
                              \le\frac{1-\delta}{K}.
\]
Thus $E(2)=0$, $E(L)>0$ exactly when $L>2$, and
$E(L)\asymp_K L-2$ as $L\downarrow2$.
\end{theorem}
\begin{proof}
Normalize $\diam R=1$ and take $0\le h\le1$ supported on $R$.
Round $h$ up to $g=\lceil Kh\rceil/K$. For every $\eta>0$ there
is a comparison row $S$ of diameter one through the given observer
with $\avg_S g\ge\avg_R g-\eta$. Then
\[
 \avg_R h-\avg_S h
 \le\eta+\int_R(g-h)(k_S-k_R)
 \le\eta+\frac1K(1-|S|/|R|)_+
 \le\eta+\frac{1-\delta}K .
\]
Take suprema and use \eqref{deficit}.

For the lower bound let $\delta<1$ and fix
$0<\zeta<\min(1-\delta,1/4)$. Write $b=1-\zeta$ and $\alpha=2\zeta$.
Set $R=(0,1)$, $H(z)=(1-z)\ind_R(z)$ and $x_0=1-\eta$ for
sufficiently small $\eta>0$. Put
\[
                  \Delta=\frac{\zeta(1-2\zeta)^2}{2(K+1)}.
\]
Use as prototypes for $\mathcal G$ all finite open interval
unions $S\subset R$ of diameter one satisfying
\[
  \big||S|-b\big|\le\eta,\qquad
  \avg_S H\le\tfrac12-\Delta+\eta,\qquad
  |S\cap(0,u)|\ge bu-\eta\quad(0\le u\le\alpha).
\]
Take all homotheties and add the orbit of $R$ for $\mathcal D$.
Both weak constants are at most $2/(b-\eta)<L$.

To recover a test $g$, take a fractional selector $f=b$ on
$(0,\alpha)$. Partition $(\alpha,1)$ by the values of $g$,
including zero. In each class of measure $p>0$ put $f=0$ on its
leftmost fraction $\zeta$ and $f=1$ on the rest. Thus
$\int f=b$, $\int fg=b\int_R g$ and $\int f H/b\le1/2-\Delta$.
Indeed the mean location of the right piece exceeds that of the
left piece by at least $p/2$, since their respective distances
in mean from a separating point are at least $bp/2$ and
$\zeta p/2$. The drop in normalized integral of $H$ on this
class is at least $\zeta p^2/2$. Sum and use
$\sum p^2\ge(1-\alpha)^2/(K+1)$.

Approximate $f$ by indicators against $1,g,H$ and all
$\ind_{(0,u)}$ simultaneously. For example split each test class
in cells of a fine mesh to match the integral of $f$ there.
This gives exact integrals against $1,g$, convergence against
$H$, and errors at most the mesh size on every initial interval.
Approximate in measure by finite open interval unions inside $R$,
adding vanishing intervals at both ends and through the prescribed
observer. The resulting sets are eventually admissible for each
fixed $\eta$ and give \eqref{allcuts} by rescaling.

If $x_0\in T(S)$ for $Tz=t+sz$ with $s\le1$, then
$Tz\ge x_0-s(1-z)\ge z-\eta$ on $S$. Thus
$H(Tz)\le H(z)+\eta$ there. For $s>1,t\ge0$ we have
$H(Tz)\le H(z)$. For $s>1,t<0$ put $u=-t/s$. If $u\le\alpha$, then
$H(Tz)\le H(z)+u-\ind_{(0,u)}(z)$ on $S$. Indeed $Tz\le0$
for $z\le u$, and $Tz\ge z-u$ for $z>u$. Thus
\[
 \int_S H(Tz)\,dz
 \le\int_S H+u|S|-|S\cap(0,u)|
 \le\int_S H+2\eta.
\]
If $u>\alpha$, then $s>(1-\eta)/(1-\alpha)$, so
\[
       \avg_{T(S)} H\le\frac{1}{2s|S|}
         \le\frac{1-2\zeta}{2b}+O(\eta)
         =\frac12-\frac{\zeta}{2b}+O(\eta).
\]
Consequently the deficit at $x_0$ is at least $\Delta-O(\eta)$.
Let $\eta\downarrow0$ and choose $\zeta=(1-\delta)/6$.
This gives the claimed bound. More precisely, taking $\zeta$
up to $1-\delta$ when $\delta$ is close to one gives
$\liminf_{L\downarrow2}E(L)/(1-2/L)\ge1/[2(K+1)]$.
For other fixed budgets the very same example gives
$E(L)\ge (C\Delta-(C-1)/2)_+$ for every allowed $\zeta$.
\end{proof}

\begin{proposition}[Dependence on the number of heights near two]\label{lineslope}
In dimension one at $C=1$, use the same $W$ as in
Theorem~\ref{heights}. Then
\[
 \frac1{W(K)}
 \le\liminf_{L\downarrow2}\frac{E(L)}{1-2/L}
 \le\limsup_{L\downarrow2}\frac{E(L)}{1-2/L}
 \le\frac1{W(K-1)}.
\]
In particular the two bounds are asymptotic to $1/(2K)$ as
$K\to\infty$. The order of these limits is fixed.
\end{proposition}
\begin{proof}
For $K\ge2$ round $1-h$ down on $R$ by the shifted levels of
Theorem~\ref{heights} with $K-1$ in place of $K$. As before,
restrict $0\le h\le1$ to $R$ and normalize $\diam R=1$, so that
$\delta=2/L$ is a lower bound for the volume of every response
of this diameter. Subtract the
result from one on $R$ to obtain a test $g$ with at most $K$
positive values, putting zero elsewhere. At each point of $R$
the expected excess $g-h$ is exactly $\min(1-h,1/W(K-1))$
by the shift integral in that proof. Since
$k_S-k_R\le(\delta^{-1}-1)k_R$ there for every unit response,
the first argument of Theorem~\ref{linepositive} gives
$E(L)\le(\delta^{-1}-1)/W(K-1)$ after averaging the shift.
No measurable choice of responses is needed since the right
side before averaging depends only on the test and $R$.
For $K=1$ use the upper bound there and $W(0)=1$.

For the reverse inequality write $h_*$ for the decreasing extremal
test of Theorem~\ref{heights}, $a=1/W(K)$ and
$H_0(z)=1-h_*(1-z)$ on $(0,1)$. Rounding $H_0$ upwards to
at most $K+1$ levels in $[0,1]$ including one costs at least $a$ in
integrated excess. Indeed reflection and complementation give a
rounding of $h_*$ downwards to zero and at most $K$ positive
values. The best such downward rounding has integral
$m=\int_0^1 h_*-a$ at unit budget. This explains the need
to fix the top level.

Put $\gamma=1-\delta$, $\zeta=\gamma(1-\gamma)$, $b=1-\zeta$,
$\alpha=\sqrt\zeta$ and $\tau=2\alpha$, taking $\gamma$ small.
Use $H=1$ on $(0,\tau)$ and $H=H_0$ on $[\tau,1)$, with zero
extension. Write $\bar H=\int_0^1 H$. Repeat the selector
construction of Theorem~\ref{linepositive}, using these parameters.
We claim that the decrease in mean is at least
\[
                   \Delta=\frac{\zeta}{b}(a-\tau-\alpha-2\zeta).
\]
On each positive-measure class in $(\alpha,1)$ let $v_i$ be the
essential supremum of $H$ on its retained part. These at most
$K+1$ levels include one, since the removed part has measure
at most $\zeta<\tau-\alpha$. Round $H$ upwards with these levels
and call the result $P$. Its integral is at least
$\bar H+a-\tau$ by comparison with the rounding of $H_0$.
On each retained part $P\le v_i$ almost everywhere. On the
removed part $H\ge v_i$ by monotonicity. If $p_i$ are the class
measures, it follows that
\[
    \sum_i p_i v_i\ge\int_0^1P-\alpha-\zeta,\qquad
    \int_{\rm removed} H\ge\zeta\sum_i p_i v_i.
\]
Subtract the selector mean from $\bar H$, remembering the constant
selector $b$ on $(0,\alpha)$. The two inequalities give the
claim, even with one $\zeta$ to spare.

Use the same prototype conditions with the mean ceiling replaced
by $\bar H-\Delta+\eta$. The approximation still works since $H$
is bounded monotone on $(0,1)$ and can be included among the
tests. For fixed $\gamma$ let $\eta\downarrow0$. If $s\le1$,
the inequality $Tz\ge z-\eta$ gives an integrated excess at most
$2\eta$ by monotonicity and translation of the interval of
integration. The case $s>1,t\ge0$ is unchanged. For $s>1,t<0$
and $u=-t/s\le\alpha$, the potential gain on $z>u$ is at most
\[
        \int_u^1(H(z-u)-H(z))\,dz\le u .
\]
On $0<z<u$ the loss on $S$ is at least $bu-\eta$, since $H=1$
there. The net increase in the mean is $O(\zeta\alpha+\eta)$.
For $u>\alpha$ the average is at most
$\bar H(1-\alpha)/[(1-\eta)(b-\eta)]$, which is below
$\bar H-\Delta$ for small $\gamma$ and sufficiently small
$\eta$, since $\int H_0>0$ and $\zeta=o(\alpha)$.
Consequently $E(L)\ge\Delta-O(\zeta\alpha)$ after taking the
limit in $\eta$. Divide by $\gamma$ and let $\gamma\downarrow0$.
\end{proof}

\subsection{Weak constants near the dimensional lower bound}

A second vanishing result is useful for $C$ close to one.
We first prove the stability inequalities for admissible $L$,
then show that the lower bound itself is admissible.

\begin{theorem}[Stability at the volume lower bound]\label{nearminimum}
Necessarily $L\ge2^d$. For $0<\epsilon\le\epsilon_d$ and
$L\le 2^d(1+\epsilon)$ there are positive dimensional constants
$A_d,A'_d$ such that, with $C_*=(1-A_d\epsilon^{1/(d+1)})^{-1}$
and $\epsilon_d$ small enough that $1<C_*<\infty$,
\begin{align*}
 E_{d,K,C}(L)&\le (1-C/C_*)_+,\\
 E_{d,K,C}(L)&\le \frac{A'_d\epsilon}{K}
                       \left(\frac{C_*-C}{C_*-1}\right)_+ .
\end{align*}
Thus $E_{d,K,C}(2^d)=0$, and for each fixed $C>1$ the error
vanishes in a right neighbourhood of $2^d$. Admissibility at
and above $2^d$ follows independently from the cube calculation
after Theorem~\ref{diffweak}.
\end{theorem}
\begin{proof}
Let $R,S$ range over all members of $\mathcal D$ normalized to
volume one. The open union of the differences $R-R$ has measure
at most $L$. Indeed a point $z=u-v$ of one difference belongs
to $s(R-v)$ for some $s<1$ close enough to one, since $u$ is interior.
Use \eqref{smallrows} for $\mathcal D$ at zero with volume cutoff one.
Brunn--Minkowski gives $|(R-R)/2|\ge1$.

First we prove the bound in the first line. For $d=1$ use
Corollary~\ref{linebudget}.
Indeed $\delta\ge1/(1+\epsilon)$, so $E(L)\le1-\delta$,
and $E(L)=0$ for $C\ge(1-2\sqrt{\epsilon})^{-1}$. In the
remaining range $1-C(1-3\sqrt{\epsilon})\ge\sqrt{\epsilon}$
for small $\epsilon$. The unit-budget estimate in the second
line follows from Theorem~\ref{linepositive}. We interpolate
in $C$ at the end of the proof.

Let $d\ge2$. Write $P_R=\overline{\operatorname{conv} R}$
and $D_R=(R-R)/2$. Since $1\le |D_R|\le1+\epsilon$,
the individual convex hull estimate of Figalli, van Hintum
and Tiba \cite[Theorem 1.4]{fht}, applied to $R,-R$ with
weight $1/2$, gives
\begin{equation}\label{individualhull11}
             |P_R\setminus R|\lesssim_d\epsilon .
\end{equation}
Take $\epsilon_d$ below its smallness threshold. The closure
does not change the volume. We shall compare each $P_R$ with
its reflection by controlling the two ends of every projection.

\emph{Directional centring.}
Fix a unit direction and normalize its projection interval
to $[0,1]$. Use an invertible affine coordinate change with
absolute determinant one, taking the normalized projection
as first coordinate and adjusting the transverse coordinates.
In these coordinates let $a(t)$ denote the section area of
$R$ and $b(t)=a(1-t)$ that of its reflection about the centre
of the projection interval and the origin in the transverse
coordinates. These are probability densities. Let $X,Y$ be
their increasing quantiles on $(0,1)$, with one-sided endpoints
$0,1$. They are piecewise absolutely continuous, with finitely
many possible jumps. Indeed, partition the original box union
into disjoint boxes modulo null sets. Each projected law is a
finite mixture of the laws obtained by projecting uniform
measure on the individual boxes. Each such component is a
translated convolution of interval densities, omitting zero
coefficients. Thus the densities are piecewise
polynomial on a finite partition. On each open interval of
positivity the inverse distribution function has derivative
$1/a(X)$ or $1/b(Y)$ almost everywhere, and its integral recovers
the interval length by change of variables. Gaps give the jumps.

Put $A=X'(v)$ and $B=Y'(v)$ for almost every $0<v<1$.
The section at $(X(v)+Y(v))/2$ of the half sum of these two
sets has area at least
\[
 \left(\frac{a(X(v))^{1/(d-1)}+b(Y(v))^{1/(d-1)}}{2}\right)^{d-1}
                  \ge (AB)^{-1/2}
\]
by Brunn--Minkowski in dimension $d-1$. Integrating along the
strictly increasing midpoint parameter and omitting its jumps
gives $1+\epsilon\ge\int_0^1(A+B)/(2\sqrt{AB})\,dv$, since
the half sum is a translate of the transformed difference body.
Indeed, on each interval of the common partition of the two
quantiles the midpoint has derivative $(A+B)/2$ almost
everywhere. Its image intervals are disjoint up to endpoints.
The substitution on them discards only nonnegative contributions
from the missed heights.
Consequently
\[
       \int_0^1\left(\frac{A-B}{A+B}\right)^2dv
          \le 2\int_0^1\left(\frac{A+B}{2\sqrt{AB}}-1\right)dv
          \le 2\epsilon .
\]

Put $\rho=\epsilon^{1/(d+1)}$ and $\kappa=\rho^{d-1}/2$.
The section area of $P_R$ is at least
$\min(t,1-t)^{d-1}$ for $0<t<1$. Indeed a maximal section
has area at least one, and the cones from it to points at
the two extreme heights give this bound. By
\eqref{individualhull11} the set $\{t\in[0,1]:a(t)<\kappa\}$
has length at most $2\rho+O_d(\epsilon/\kappa)=O_d(\rho)$.
The same holds for $b$. All jumps of $X$ together have size
$O_d(\rho)$, and likewise for $Y$. The ranks $v$ with
$a(X(v))<\kappa$ have measure $O_d(\kappa\rho)$ and
$\int A\,dv$ over these ranks is $O_d(\rho)$ by substitution.
For example, writing $E_a=\{t:a(t)<\kappa\}$ in $[0,1]$,
the exceptional rank measure is $\int_{E_a}a(t)\,dt$, while
\[
 \int_{\{X\in E_a\}} X'(v)\,dv
     =|E_a\cap\{a>0\}|.
\]
The omitted gaps have total length at most $|E_a|$ and account
for the jumps separately. The same estimates hold for $b(Y(v))$
and $B$. On the union
of the two exceptional sets the integral of $A+B$ is therefore
$O_d(\rho)$, since each derivative is at most $1/\kappa$ on
its own good ranks. On the remaining ranks we have
\[
 \int_{\rm good}|A-B|\,dv
    \le\sqrt{2\epsilon}\left(\int_{\rm good}(A+B)^2\,dv\right)^{1/2}
    \lesssim\sqrt{\epsilon/\kappa}\lesssim_d\rho ,
\]
using $\int(A+B)\,dv\le2$. Including the jumps proves
$\|X-Y\|_\infty\lesssim_d\rho$. Integrate this last inequality.
The mean projection of $R$ differs from the midpoint by
$O_d(\rho)$ in the normalized coordinate.

\emph{Comparing two shapes.}
Return to the original coordinates and centre each normalized
row at its centroid. Denote its width in the chosen direction
by $w_R$. The preceding argument bounds the support value of
$P_R$ between $(1/2-O_d(\rho))w_R$ and
$(1/2+O_d(\rho))w_R$, uniformly in direction. Moreover,
$|D_R\setminus D_S|\le\epsilon$ since $|D_R\cup D_S|\le1+\epsilon$
and $|D_S|\ge1$. If $w_R>w_S$, put $\theta=1-w_S/w_R$.
The upper cap of $P_R$ of depth $\theta w_R/2$ has volume
at least $(\theta/2)^d$ by contraction about a top point.
Its part in $R$ has volume at least
$(\theta/2)^d-O_d(\epsilon)$ by \eqref{individualhull11}.
Choose a point of $R$ within $\theta w_R/4$ of the bottom
supporting hyperplane. Subtract this point from the cap in
$R$ and divide by two. The result lies in $D_R$ at heights
strictly above $w_S/2$, hence outside $D_S$. More explicitly,
\[
 2^{-d}\big((\theta/2)^d-O_d(\epsilon)\big)
       \le |D_R\setminus D_S|\le\epsilon .
\]
This gives $\theta\lesssim_d\epsilon^{1/d}$.
In particular, the width estimate uses only the cap argument
and \eqref{individualhull11}. For the centred support functions,
divide the upper estimate for $P_R$ by the lower one for $P_S$
in the same direction. The quotient is at most
$(1+O_d(\rho))(1+O_d(\epsilon^{1/d}))=1+O_d(\rho)$.
The opposite directions for $P_S$ obey the same comparison.
The supporting half-space description now shows that for a
constant $B_d$ depending only on $d$,
\[
             P_R\subset(1+B_d\rho)P_S,\qquad
             -P_S\subset (1+B_d\rho)P_S .
\]

Fix $S\in\mathcal G$ normalized as above, and let $Z$ be
uniform on $\rho P_S$. Put $s=(1+\rho)(1+B_d\rho)$.
For every $y\in R$ one has $y-Z\in sP_S$. Therefore
\[
 \Pr\{y\notin Z+sS\}\le
     \frac{s^d|P_S\setminus S|}{\rho^d|P_S|}
                    \lesssim_d\epsilon/\rho^d=\rho .
\]
For a prescribed $x\in R$ the chance of containing both $x$
and $y$ is at least $1-O_d(\rho)$ by the union bound.
For bounded $f\ge0$ put $T_Z=Z+sS$. Tonelli gives
\[
 \begin{aligned}
 M_{\mathcal G}f(x)
 &\ge \mathbb E\!\left[\ind_{T_Z}(x)\avg_{T_Z}f\right]\\
 &\ge s^{-d}\int_R f(y)\Pr\{x,y\in T_Z\}\,dy
 \ge (1-O_d(\rho))\avg_R f .
 \end{aligned}
\]
Here $|R|=|S|=1$ and $s^{-d}=1-O_d(\rho)$. Use monotone
truncation for arbitrary nonnegative inputs. Translate and scale back and
apply \eqref{deficit}. This proves the first line.

\emph{Using the diameter tests at unit budget.}
For any two actual rows $U\in\mathcal D$, $V\in\mathcal G$ of
the same diameter put $R=|U|^{-1/d}U$, $S=|V|^{-1/d}V$.
The cap estimate above gives $w_R\ge(1-O_d(\epsilon^{1/d}))w_S$
in every direction, by interchanging the roles of $R,S$ if needed.
This uses only the widths, so the larger error from directional
centring does not enter. The diameter is the supremum of the
widths. Using $\diam U=\diam V$ gives
\[
 \frac{|V|}{|U|}=\left(\frac{\diam R}{\diam S}\right)^d
                   \ge 1-O_d(\epsilon^{1/d}).
\]
\emph{Where the earlier loss entered.}
For $0\le h\le1$ supported on $U$, round up to
$g=\lceil Kh\rceil/K$. Choose a same-diameter response $V$
through the prescribed observer with
$\avg_V g\ge\avg_U g-\eta$, using \eqref{allcuts}. Then
\[
 \avg_U h-\avg_V h\le\eta+\int_U(g-h)(k_V-k_U)
 \le\eta+\frac1K\left(1-\frac{|V|}{|U|}\right)_+ .
\]
For the last inequality use $0\le g-h\le1/K$ and integrate
the positive part of $k_V-k_U$ on
$U\cap V$, whose volume is at most $|V|$. Thus the width
comparison alone gives the earlier upper estimate
\[
 E_{d,K,1}(2^d(1+\epsilon))\lesssim_d\epsilon^{1/d}/K .
\]
To obtain linear dependence on $\epsilon$, combine
\eqref{individualhull11} with rounding that preserves the
integral on each cell.
Fix $x\in U$ and $D=\diam U$. For the responses $V$ of diameter
$D$ through $x$ the preceding bound gives $|V|\ge |U|/2$ for
small $\epsilon$. This qualitative lower bound suffices.

In \eqref{deficit} restrict $0\le h\le1$ to $U$, which preserves
its mean there and can only decrease the comparison maximum.
For $0<r<D$ partition space into half-open cubes of side $r$.
On the intersection $A$ of each cube with
$U\cap\{j/K\le h<(j+1)/K\}$, $0\le j<K$, take $g_r=(j+1)/K$
on a subset of measure $\int_A(Kh-j)$ and $g_r=j/K$ on the
rest. Such a subset exists by nonatomicity. Keep the value one
where $h=1$ and put $g_r=0$ off $U$. Then $g_r$ has at most
$K$ positive values, $|g_r-h|\le1/K$ and $g_r-h$ integrates
to zero on $U$ and on every grid cube.

The function $g_r$ is fixed before any response is chosen.
For a response $V$ set $P=\overline{\operatorname{conv}V}$.
The union $P_r$ of grid cubes meeting $P$ lies in
$P+[-r,r]^d$. Uniformly in these responses,
\[
 |P_r\setminus P|\le 2dr(2D+2r)^{d-1}.
\]
Indeed $P\subset x+[-D,D]^d$. Add the $d$ coordinate segments
$[-r,r]e_i$ in succession. By convexity each nonempty section
parallel to $e_i$ is an interval, possibly a point. Its length
increases by $2r$, and the transverse projection has measure
at most $(2D+2r)^{d-1}$. Now $\int_{P_r}(g_r-h)=0$ and
\eqref{individualhull11} after rescaling gives
$|P\setminus V|\lesssim_d\epsilon |V|$. Hence
\[
 \left|\avg_V(g_r-h)\right|
 \le \frac{|P_r\setminus P|+|P\setminus V|}{K|V|}
 \lesssim_d \frac1K\left(\epsilon+\frac{rD^{d-1}}{|U|}\right).
\]
By \eqref{allcuts} with $I=\{D\}$, $\avg_U h=\avg_U g_r$
is bounded by the supremum of $\avg_V g_r$ over these responses.
Let $r\downarrow0$ for this fixed $U$, before taking the supremum
over rows. This yields $\avg_U h-M_{\mathcal G}h(x)
\lesssim_d\epsilon/K$ and proves the second line for $C=1$.
The factor $D^d/|U|$ need not be uniformly bounded over the
class of bases. It occurs only in the term that tends to zero
for each fixed $U$.

Finally, in every dimension the admissible pairs are independent
of $C$. By \eqref{deficit}, $E_{d,K,C}(L)$ is convex in $C$ as a
supremum of affine functions. Interpolation between $1$ and $C_*$
gives the second line up to $C_*$, and the first line gives zero
thereafter. At $L=2^d$ let $\epsilon$ decrease to zero.
\end{proof}

\paragraph{Extension of the upper bounds to arbitrary open rows.}
Let $E^{\rm open}_{d,K,C}(L)$ be the same supremum as in
Section~\ref{fixedLsub} over bounded nonempty open rows,
with the restriction to finite unions of boxes removed.
Retain nesting, homothety invariance, the BF and density
properties, \eqref{allcuts} and the weak bound $L$.
Both upper estimates of Theorem~\ref{nearminimum} hold for
$E^{\rm open}_{d,K,C}(L)$. On the line the upper estimates of
Corollary~\ref{linebudget} and Theorem~\ref{linepositive} use
only diameter and length. In dimension $d\ge2$ the box
assumption enters the directional proof through the quantiles.
We transfer the resulting shape estimates by inner exhaustion.

Indeed, for any two normalized open rows $R,S$, exhaust each
from within by increasing finite unions $R_n,S_n$ of open
boxes. Write $\widehat R_n=|R_n|^{-1/d}R_n$ and define
$\widehat S_n$ similarly. Then
\[
 D_{\widehat R_n}\subset |R_n|^{-1/d}D_R,\qquad
 D_{\widehat S_n}\subset |S_n|^{-1/d}D_S.
\] The two outer sets converge
in symmetric difference measure to $D_R,D_S$ by continuity
of dilations in $L^1$. Thus the union of the normalized
half differences has volume at most $1+\epsilon+o(1)$.
The preceding shape argument used only this two-set bound
and the volume normalization. Apply it with deficit
$\epsilon+o(1)$, decreasing the original smallness threshold
if needed.

The centroids converge by bounded convergence, and the
support functions of the unnormalized hulls increase to
those of the limiting hulls by exhaustion. Hence the width
ratios and the two centred inclusions pass to the limit in
each direction, with the same dimensional constants.
Estimate \eqref{individualhull11} holds for the open rows
themselves. Now use the random translations, the rounding
on grid cubes and the diameter tests directly on the original
rows. The approximants need
satisfy no test agreement. This passage proves upper bounds
without identifying the two suprema for a fixed $L$.

\paragraph{A bound in terms of the missing volume.}
For any fixed admissible pair with finite weak constant, the
grid proof also gives a direct estimate independent of how
close $L$ is to the minimum. Write
$\mathcal V=\{V\in\mathcal G:x\in V,\ \diam V=\diam U\}$.
Then
\[
 d_1(U,\mathcal V)
 \le \frac1K\sup_{V\in\mathcal V}
            \frac{|\overline{\operatorname{conv}V}\setminus V|}{|V|}.
 \tag{MV}\label{hullerror28}
\]
Indeed Lemma~\ref{perbasis} below, which uses just the weak
bound and invariance, gives $\inf_{V\in\mathcal V}|V|>0$.
For this fixed basis and diameter let the mesh tend to zero
in the first estimate for $|\avg_V(g_r-h)|$, without using
\eqref{individualhull11}. Taking the supremum in
\eqref{deficit} proves the assertion. In particular if all
the responses fill their convex hulls up to null sets, even
the one-height test recovers all the averages from above
at the prescribed diameter. The agreement at the observer
is still required.

\paragraph{The volume occupied by a limit of responses.}
Here is a second proof of the unit-budget bound, with an
explicit constant for every finite $L\ge2^d$. It also improves
\eqref{hullerror28}. Write $\delta=2^d/L$, $\gamma=1-\delta$
and $P(V)=\overline{\operatorname{conv}V}$. For the same
$\mathcal V$ and either class of rows we have
\[
 Kd_1(U,\mathcal V)\le
 \min\left\{\gamma,\ \sup_{V\in\mathcal V}
                 \left(1-\frac{|V|}{|P(V)|}\right)\right\}.
 \tag{MV$'$}\label{densityerror29}
\]
The two entries arise from different estimates. We do not
bound the missing fraction of each hull by the first entry.

\emph{Weak limits.}
All responses lie in a fixed bounded cube about $x$.
Their volumes have a positive lower bound for this fixed basis
and diameter, by Lemma~\ref{perbasis}. To see this directly,
the union of the differences of the volume-one rows has
measure at most $L$ by \eqref{smallrows}, as at the start of
Theorem~\ref{nearminimum}. Choose a ball about zero leaving
less than half a unit of that union outside. The translate of
the ball to any point of any volume-one row contains more than
half that row. Two such translates for the same row intersect,
which bounds its diameter.

Given any sequence $V_j\in\mathcal V$, pass to a subsequence
on which $\ind_{V_j}$ converges weak-star in $L^\infty$ to
$f$, using separability of $L^1$. Thus $0\le f\le1$,
$|V_j|\to v=\int f>0$. We claim
\[
          |\{f>0\}|\le v/\delta,\qquad
                    \int f^2\ge\delta v .
 \tag{WF}\label{weakfill29}
\]
Put $A_j=|V_j|^{-1/d}V_j$. Their indicators converge weak-star
to $a(y)=f(v^{1/d}y)$ by change of variables and continuity
of dilation on $L^1$. Their supports stay in a bounded cube.
The correlations
\[
 c_j(z)=\int\ind_{A_j}(y)\ind_{A_j}(y-z)\,dy
 \quad\hbox{converge weak-star to}\quad
 c(z)=\int a(y)a(y-z)\,dy .
\]
Indeed, for a compactly supported continuous test $\psi$,
approximate $\psi(y-y')$ uniformly on the product of the
two closed cubes by finite sums of products of continuous
functions of $y$ and $y'$ separately. Weak convergence of
each factor gives the limit. The uniform bound $0\le c_j\le1$
extends it to all $L^1$ tests. Test with the indicator of
the complement of $\bigcup_j(A_j-A_j)$ inside a bounded cube
containing all the differences and the support of $c$.
As $c\ge0$, it vanishes almost everywhere off the union,
which has measure at most $L$. This argument uses the union itself, even when
its closure has greater measure.

Let $B$ be the set of density points of $\{a>0\}$.
For $z=y-y'$ with $y,y'\in B$, the positive set of $a$
and its translate by $z$ both have density one at $y$.
Thus $c(z)>0$. Apply Brunn--Minkowski to compact subsets
of $B$ and use inner regularity to obtain
\[
 2^d |\{a>0\}|=2^d|B|\le|\{c>0\}|\le L .
\]
Rescaling gives the first part of \eqref{weakfill29}, and
Cauchy--Schwarz gives the second.

\emph{Sharpness of the two limit inequalities.}
Both constants in \eqref{weakfill29} can be attained
simultaneously, even by responses at one diameter and
observer. Partition $(0,1)^d$ into $j^d$ equal cubes.
In each take an open box union of fraction $\delta$ of
its volume. In the two opposite corner cells include pieces
abutting the extreme corners. In the cell containing a fixed
point with irrational coordinates include a small neighbourhood
of that point. These requirements are possible by first
reserving sufficiently small boxes. For $\delta=1$ take
the full row. The resulting rows $V_j$ have diameter $\sqrt d$
and their indicators converge weak-star to
$\delta\ind_{(0,1)^d}$ by continuous approximation.
Take both bases equal to the homotheties of these rows and the
unit cube. Cube enclosure gives weak constant at most
$2^d/\delta$, using the independent cube calculation below.
Conversely \eqref{weakfill29} forces that much. This example
has zero comparison error since the two bases coincide.
Sharpness at the weak limit step alone cannot prove sharpness
for the deficit.

For any response limit the exact variance identity on
$A=\{f>0\}$ is
\[
 \frac{\int f^2}{v}-\delta
   =\frac1v\int_A(f-v/|A|)^2+\frac{v}{|A|}-\delta .
\]
Both terms are nonnegative. Thus equality in the second
inequality of \eqref{weakfill29} forces $f=\delta\ind_A$
almost everywhere and equality in the first.

\emph{Rounding in order of fractional part.}
Take $0\le h\le1$ supported on $U$. Use the grid construction
of Theorem~\ref{nearminimum} on successively finer dyadic
cubes. In every piece $A$ of a cube and a height band, round
up on the required mass of \emph{largest} fractional parts
of $Kh$, splitting ties by nonatomicity. Write $g_j$ for the
result and $e_j=K(g_j-h)$. On $A$ this error has integral
zero and oscillation at most one. In fact if the cut is at
fractional part $\theta$, then $-\theta\le e_j\le1-\theta$.
Include the pieces with $h=1$ or outside $U$ with zero error.
For $p=|V\cap A|/|A|$, the two means of $e_j$ on $V\cap A$
and $A\setminus V$ differ by at most one. It follows that
$\int_{V\cap A}e_j\le |A|p(1-p)$, also at $p=0,1$.
By concavity of $p(1-p)$ we may combine all pieces in a
cube. With $P_j$ denoting averaging on the grid we obtain
\[
                 \int_V e_j\le |V|-\|P_j\ind_V\|_2^2 .
\]
By \eqref{allcuts} choose $V_j\in\mathcal V$ with
$\avg_{V_j}g_j\ge\avg_U h-1/j$. Pass to the subsequence in
\eqref{weakfill29}. Since $P_j$ is self-adjoint and
$P_j\psi\to\psi$ in $L^2$ for fixed $\psi\in L^2$, we have
$P_j\ind_{V_j}\rightharpoonup f$ in $L^2$. Here weak-star
convergence suffices on the fixed bounded cube. Hence
\[
 K\left(\avg_U h-M_{\mathcal V}h(x)\right)
 \le 1-\liminf_j\frac{\|P_j\ind_{V_j}\|_2^2}{|V_j|}
 \le 1-\frac{\int f^2}{v}\le\gamma .
\]
Alternatively, $P_j\ind_V$ is supported on the grid cover of
$P(V)$ used in Theorem~\ref{nearminimum}, of volume at most
$|P(V)|+o(1)$ uniformly over $\mathcal V$. Cauchy--Schwarz
bounds its squared norm below by $|V|^2/(|P(V)|+o(1))$.
Use the positive volume lower bound and \eqref{deficit} to
obtain the other entry of \eqref{densityerror29}.

\subsubsection*{The exact constant for convex rows}

The lower bound in Theorem~\ref{nearminimum} is attained in every
dimension. We first compute the weak constant for a convex family.
The finite argument also gives two bounds for general rows.

Let $W_1(\B)$ be the least $L$ for which
$\lambda|\{M_\B f>\lambda\}|\le L\|f\|_1$ for all $f\in L^1$
and $\lambda>0$. Write $W_1^{\rm ind}(\B)=
\sup_{t>1}\Phi_\B(t)/t$ for its restriction to indicators.
In this discussion we allow infinite halo values and weak
constants and do not assume density.

\paragraph{What indicator tests determine.}
For any BF family of bounded nonempty open sets with Lebesgue
measure, even without homothety invariance,
\[
 W_1(\B)=W_1^{\rm ind}(\B)=\lim_{t\to\infty}\Phi_\B(t)/t .
\]
Indeed, take a nonempty finite list successful on $|f|$ at height
$\lambda>0$, where $f\in L^1$, and write $U$ for its union.
For some finite $N$, the function
$g=\min(|f|,N)\ind_U$ still makes every average strictly greater
than $\lambda$. Partition $U$ according to membership in the
listed rows. On each atom $J$ of this partition choose a measurable
subset of measure $(\lambda t)^{-1}\int_J g$ for
$t>\max(1,N/\lambda)$. This is possible by nonatomicity. The
union $E_t$ of the chosen subsets makes every average of $\ind_{E_t}$
strictly greater than $1/t$. Consequently
\[
 \frac{\Phi_\B(t)}t\ge\frac{|U|}{t|E_t|}
   =\frac{\lambda|U|}{\int_U g}
   \ge\frac{\lambda|U|}{\|f\|_1}.
\]
Take the lower limit first, exhaust the open level set by finite
unions, then take the supremum over $f,\lambda$. The reverse
bound follows from $\Phi_\B(t)/t\le W_1^{\rm ind}(\B)\le W_1(\B)$.
The case of an empty level set contributes zero.
Here the test $E_t$ may vary with $t$. The geometric assertion
below also identifies a limit for \emph{each fixed} nonzero $f$
when the rows are convex.

For $s_R=|R|^{1/d}$ set
\[
 D_\B=\bigcup_{R\in\B}\frac{R-R}{s_R},\qquad
 V_-=\bigcup_{0<a<1} aD_\B,\qquad
 V_+=\bigcup_{R\in\B}\frac{\operatorname{conv} R-R}{s_R}.
\]
These sets are open. Since $D_\B$ is open, $D_\B\subseteq V_-$.
Convexity of the hull gives $V_-\subseteq V_+$.

\begin{weakresult}[The sharp weak constant]\label{diffweak}
Let $\B$ be a homothety-invariant BF family of bounded nonempty
open sets in $\R^d$. For $0<\|f\|_1<\infty$ put
$U_\lambda=\{M_\B f>\lambda\}$. Then
\[
 |V_-|\le\liminf_{\lambda\downarrow0}
 \frac{\lambda|U_\lambda|}{\|f\|_1}
 \le W_1(\B)\le |V_+|.
\]
In fact, when $|V_+|<\infty$ one has
$\lambda|U_\lambda|\le |V_+|\int_{U_\lambda}|f|$.
For convex rows all three geometric sets coincide and
\[
 W_1(\B)=W_1^{\rm ind}(\B)
 =\lim_{t\to\infty}\frac{\Phi_\B(t)}t
 =\lim_{\lambda\downarrow0}\frac{\lambda|U_\lambda|}{\|f\|_1}
 =|D_\B|.
\]
For convex rows with $|D_\B|<\infty$, the sets
$(\lambda/\|f\|_1)^{1/d}U_\lambda$ converge to $D_\B$
in symmetric difference measure as $\lambda\downarrow0$.
\end{weakresult}

\begin{proof}
\emph{Upper bound at every height.}
We may assume $|V_+|<\infty$. Take a finite list $R_1,\ldots,R_N$ with $\int_{R_i}|f|>
\lambda |R_i|$. Order it so that $s_i=|R_i|^{1/d}$ is
nonincreasing, breaking ties arbitrarily. Put
\[
 H_i=\operatorname{conv}R_i,\qquad
 E_i=H_i\setminus\bigcup_{j<i}H_j,\qquad
 w_i=\frac{|E_i|}{|R_i|}.
\]
For a convex list, $E_i$ is precisely the part first covered
by $R_i$. For fixed $y$, consider the sets
\[
                   (E_i-y)/s_i,\qquad i\text{ with }y\in R_i .
\]
They lie in $V_+$ and are pairwise disjoint. Indeed, if a vector
$v$ occurred for both $i<j$, then $y$ and $y+s_i v$ would lie in
$H_i$. Since $s_j\le s_i$,
\[
 y+s_jv=(1-s_j/s_i)y+(s_j/s_i)(y+s_i v)\in H_i,
\]
contrary to $y+s_jv\in E_j$. Taking volumes proves
$\sum_i w_i\ind_{R_i}(y)\le |V_+|$ at every $y$. Thus
\begin{align*}
 \lambda\Big|\bigcup_i R_i\Big|
 &\le \lambda\sum_i|E_i|
 \le \int_{\bigcup_i R_i}|f(y)|\sum_i w_i\ind_{R_i}(y)\,dy\\
 &\le |V_+|\int_{U_\lambda}|f|.
\end{align*}
The weights on nonconvex rows may exceed one. Only averages on
the original rows enter the estimate, and $\sum_i |E_i|$ is the
volume of the union of the hulls. The successful rows cover
$U_\lambda$ by the BF convention. Take successive finite unions
from a countable subcover and use continuity from below.

\emph{Lower bound for arbitrary rows.}
Write $m=\|f\|_1$ and $b=(\lambda/m)^{1/d}$. Every $z\in V_-$
belongs with zero to an open row $S$ of volume strictly below one.
Indeed if $z=a(u-v)/s_R$, with $u,v\in R$ and $0<a<1$, take
$S=a(R-v)/s_R$. As $\lambda\downarrow0$,
\[
              \int_{b^{-1}S}|f|\longrightarrow m
                 >m|S|=\lambda|b^{-1}S|.
\]
The convergence follows by dominated convergence since $S$
contains a neighbourhood of zero. By homothety invariance
$z\in bU_\lambda$ eventually. Fatou's lemma along every
sequence tending to zero gives the lower bound.

\emph{Equality for convex rows.}
For convex $R$, the difference $R-R$ is convex and contains zero.
Thus $V_-=D_\B=V_+$ and the two estimates agree. Taking any
fixed indicator of finite positive measure and $\lambda=1/t$
gives the halo limit since $W_1^{\rm ind}(\B)\le W_1(\B)$.
When $|D_\B|<\infty$, eventual inclusion at each point of $D_\B$
gives $|D_\B\setminus bU_\lambda|\to0$ by dominated convergence.
Since $|bU_\lambda|\le |D_\B|$, we also have
$|bU_\lambda\setminus D_\B|\le |D_\B\setminus bU_\lambda|$.
\end{proof}

\paragraph{Cubes and a single convex shape.}
For translates and positive dilates of one bounded open convex
set $P$, the answer is $|P-P|/|P|$. In particular, for the
uncentred maximal operator over the family $\Q_d$ of axis-parallel open cubes,
\[
 D_{\Q_d}=(-1,1)^d,\qquad
 \sup_{\substack{0\ne f\in L^1\\\lambda>0}}
 \frac{\lambda|\{M_{\Q_d}f>\lambda\}|}{\|f\|_1}=2^d .
\]
For a direct check of sharpness take $f=\ind_{(0,1)^d}$. If
$t>1$, then
\[
  (1-t^{1/d},t^{1/d})^d\subseteq\{M_{\Q_d}f>1/t\},
  \qquad
  \frac{|\{M_{\Q_d}f>1/t\}|}{t}\ge (2-t^{-1/d})^d .
\]
Indeed each such point and the closed unit cube fit in an
open cube of side strictly less than $t^{1/d}$. The displayed
lower bound tends to $2^d$.

Every centrally symmetric convex prototype has the same constant,
including Euclidean balls. For balls the low-height limit is
due to Janakiraman \cite{janak}, as recorded in \cite[p.~314]{houwu}.
The disjointness argument supplies the matching upper bound
at every height. It uses all observers in a successful row and
does not give this sharpness statement for centred operators.

Even if only one positive diameter is allowed, the weak constant
and limiting halo ratio for a single convex prototype are unchanged.
Let $P_0$ be the copy of the chosen diameter, $v=|P_0|$, and fix
$0<a<1$. Test a ball $B_t$ about zero of volume $v/(at)$.
Each $z\in P_0-P_0$ lies with zero in a translate of $P_0$.
For large $t$ that translate contains $B_t$, so the mean is
$1/(at)>1/t$. Fatou's lemma gives a limiting lower ratio at
least $a|P_0-P_0|/v$. Let $a\uparrow1$ and use the unrestricted
upper bound. This argument works for any nonempty set of
allowed positive diameters.

\paragraph{A sharp fractional packing.}
Let the rows be convex and put $D=D_\B$. On a finite list
take $\alpha_i=w_i/|D|$ from the proof of
Theorem~\ref{diffweak} when $|D|<\infty$. Then
\[
  \alpha_i\ge0,\qquad \sum_i\alpha_i\ind_{R_i}\le1,\qquad
  \sum_i\alpha_i|R_i|=\frac1{|D|}\Big|\bigcup_i R_i\Big|.
\]
The fraction $1/|D|$ is optimal as a uniform guarantee over all
finite lists from $\B$, with $1/\infty=0$. A particular list
can admit a larger fraction. For optimality we use the
homothety invariance assumed in Theorem~\ref{diffweak}.
Indeed the unit-volume rows containing zero have union exactly
$D$, by translating and normalizing each row at any one of its
points. On any finite sublist the coefficients must sum to at
most one by the constraint at zero. Exhaust $D$ by these finite
unions. If $|D|=\infty$, there is no uniform positive fraction.

For any BF family of bounded nonempty open sets, with no
convexity or invariance requirement, and $0<L<\infty$,
$W_1(\B)\le L$ is equivalent to the existence on every finite
list of a fractional packing of value at least $|U|/L$, where
$U=\bigcup_i R_i$. One direction follows by integrating against
$|f|$ on successful lists. Conversely, finite linear programming
duality gives
\[
 \max_{\substack{\alpha_i\ge0\\ \sum_i\alpha_i\ind_{R_i}\le1}}
       \sum_i\alpha_i|R_i|
 =\min_{\substack{g\ge0\\ \int_{R_i} g\ge |R_i|\ \forall i}}
       \int_U g .
\]
Indeed the dual variables are the masses of $g$ on the
positive-measure membership atoms, realized by constant densities
on them. If the packing constraint fails at $y$, the intersection
of the listed rows containing $y$ is an open neighbourhood on
which the same summands remain present. All other summands are
nonnegative, so the violation has positive volume. Thus the
positive-volume atom constraints suffice pointwise. Every feasible $g$, extended by zero, activates
all the rows at height $1-\epsilon$ for $0<\epsilon<1$. The weak
bound and $\epsilon\downarrow0$ give the required minimum.

\paragraph{Earlier results and the role of scale.}
The sharp uncentred constant $2$ on the line is classical
\cite[Theorem~2.1]{grafkin}. In every dimension the upper
bound $2^d$ for \emph{one fixed side length} already follows
from the covering theorem of Sokolin and Besicovitch--Rado
\cite[Theorem~4.2]{radocover}. Apply it to the closures of
finitely many successful congruent cubes. A disjoint sublist
retains at least $2^{-d}$ of the union in volume, so summing
the successful inequalities gives the bound. Cube boundaries
have measure zero. The small-ball test above proves sharpness.

For variable side lengths the level set is a union over scales.
Separate bounds at the individual scales do not by themselves
give a bound on the union. There is also an obstruction to using
one disjoint sublist across the scales. Ajtai's example
\cite[Theorem~5.1]{radocover} rules out a universal disjoint
fraction $1/4$ for squares. The example with closed squares also
gives open ones by slightly enlarging each square about its centre
and taking interiors. Intersections persist and the strict area
gap survives by finiteness. The fractional packing above gives
$2^{-d}$ simultaneously for cubes of all side lengths.

Stein and Str\"omberg \cite[Section~2, pp.~260--261]{steinStrom}
already used the volumes of successively uncovered pieces in
a weighted overlap estimate for a centred maximal operator.
Their argument uses enlarged sets. In Theorem~\ref{diffweak}
the decisive step is disjointness after the separate rescalings
about each common point $y$, which gives the exact overlap bound
for the original rows. We have not located an earlier proof of
the sharp uncentred cube bound for arbitrary side lengths in
$d\ge2$.

\subsubsection*{Attainment and rigidity at the minimum}

\begin{weakresult}[The minimum and its equality case]\label{minweak}
For a homothety-invariant BF family of bounded nonempty open
sets, $W_1^{\rm ind}(\B)\ge2^d$. Equality holds if and only if
there is a common bounded centrally symmetric open convex set
$P$ such that every row agrees up to null sets with a translate
of a positive dilate of $P$. The choice with volume one and
centre zero is unique. In that case $W_1(\B)=2^d$ and the
maximal operators for $\B$ and the full orbit of $P$ agree
pointwise for every restriction on the allowed diameters.

For the finite unions of axis-parallel boxes of
Section~\ref{fixedLsub}, $P$ must be a box. The admissible
bounds are exactly $L\ge2^d$, and $E_{d,K,C}(2^d)=0$.
\end{weakresult}

\begin{proof}
Normalize each row $R$ to volume one. The lower bound in
Theorem~\ref{diffweak} applied to one indicator, followed by
Brunn--Minkowski, gives
\[
 W_1^{\rm ind}(\B)\ge |D_\B|\ge |R-R|\ge 2^d.
\]
Suppose equality holds. Each $R$ agrees up to a null set with
the interior $P_R$ of a centrally symmetric convex body. Indeed
this is the equality case of Brunn--Minkowski for $R,-R$.
Explicitly, \cite[Theorem 1.3]{fht} with weight $1/2$ and deficit
zero puts translates of $R$ and $-R$ inside one convex set
of volume one. Their closures coincide with its closure, since
each occupies full measure there. The two closures are reflections
of each other up to translation, giving central symmetry.
On the line the same conclusion follows from the interval hull
argument in Corollary~\ref{linebudget}.
Thus $P_R=\operatorname{int}\overline R$ and openness gives
$R\subseteq P_R$.

In fact $R-R=P_R-P_R$. For each $z\in P_R-P_R$ the intersection
$P_R\cap(z+P_R)$ is open and nonempty, and still has positive
volume after removing the two null exceptions. The reverse
inclusion is immediate. The sets $(R-R)/2$ are therefore the
centred copies of the $P_R$, all of volume one. Their union is
$D_\B/2$, also of volume one. Fix one copy $P$. Its union with
any other has volume one, so the two agree almost everywhere.
They have identical closures by openness and are the interiors
of those closures by convexity. This proves equality with $P$
for every copy, without taking an uncountable union of null
exceptions. It also proves uniqueness in the stated normalization.

Conversely, suppose the stated agreement up to null sets holds.
For each row $R$ and corresponding open homothet $H$,
openness and agreement in measure give
$\overline R=\overline H$, since each open ball meeting either
set meets both. Hence $R\subseteq\operatorname{int}\overline H=H$,
where the last equality uses convexity. The diameters agree.
This proves one operator inequality. For the other, every
homothet $H$ is represented by some such $R$ by applying the
same homothety to one fixed pair. For $x\in H$ choose $x_j\in R$
with $x_j\to x$. Then $x\in R+x-x_j$, and these translates
preserve the diameter. Their averages of bounded inputs converge
to the average on $H$ by continuity of translations in $L^1$
of the averaging kernel. Truncation gives the result for arbitrary
nonnegative inputs. The single-shape formula now gives $2^d$.

For rows that are finite unions of axis-parallel open boxes,
$\overline R$ is both a convex polytope and a finite union of
closed boxes. Its boundary lies in finitely many coordinate
hyperplanes. Each facet lies in one of these planes, since
otherwise their intersections with that facet have zero
relative area. The intersection of the supporting half-spaces
is therefore a box. For $d=1$ it is an interval.
Taking both bases to be the ordinary cubes gives admissibility
for every $L\ge2^d$ by Theorem~\ref{diffweak} and cube
differentiation. At the minimum the smaller basis has the same
box proportions by nesting. Both operators coincide, so
\eqref{deficit} gives zero error for every $C\ge1$.
\end{proof}

\begin{weakresult}[The exact zero set at unit budget]\label{allpositive}
For $d,K\ge1$ and $L\ge2^d$, put $\gamma=1-2^d/L$ and
$\zeta_*=\min(\gamma,1/6)$. Then
\[
 E_{d,K,1}(L)\ge \frac{\zeta_*(1-2\zeta_*)^2}{2(K+1)}
                    \ge\frac{\gamma}{27(K+1)} .
\]
In particular $E_{d,K,1}(L)=0$ exactly at $L=2^d$. With $W$
from Theorem~\ref{heights} at $C=1$, one also has
\[
 E_{d,K,1}(L)\ge\frac{\gamma}{W(K)}-C_K\gamma^2
                       \qquad(\gamma\downarrow0).
\]
In particular
\[
 \liminf_{L\downarrow2^d}
     \frac{E_{d,K,1}(L)}{1-2^d/L}\ge\frac1{W(K)} .
\]
\end{weakresult}

\begin{proof}
Theorem~\ref{minweak} handles equality. For $L>2^d$ put
$\delta=2^d/L$. We extend the lower-bound constructions of
Theorem~\ref{linepositive} and Proposition~\ref{lineslope}.
The comparison sets must recover tests depending on all $d$
coordinates. Merely extending the one-dimensional sets by a
cube would leave this requirement unproved.

Write $R=(0,1)^d$, $R_u=\{z\in R:z_1<u\}$ and
$x_0=(1-\eta,1/2,\ldots,1/2)$. For either line construction
write $H$ for its nonincreasing test on $(0,1)$, extended by
zero, and put $H_d(z)=H(z_1)\ind_R(z)$ and
$\bar H=\int_0^1H$. Choose $0<\zeta<\gamma$ and $b=1-\zeta$.
We specify $\alpha$ and the required mean decrease $\Delta$
separately below. For $\eta>0$ sufficiently small take as
comparison prototypes all
finite open box unions $S\subset R$ with both opposite corners
$\mathbf0,\mathbf1$ in their closure and
\[
 \big||S|-b\big|\le\eta,\qquad
 \avg_S H_d\le\bar H-\Delta+\eta,\qquad
 |S\cap R_u|\ge bu-\eta\quad(0\le u\le\alpha).
\]
Generate $\mathcal G$ by their homotheties and add the orbit of
$R$ to obtain $\mathcal D$. For every prototype, including $R$,
the hull lies in $R$ and the volume is at least $b-\eta$.
Hence $V_+\subseteq (b-\eta)^{-1/d}(-1,1)^d$ for the entire
larger family. Theorem~\ref{diffweak} gives the required weak
bound $2^d/(b-\eta)<L$. Both families differentiate $L^1$
by cube enclosure.

\emph{Recovering the tests.}
Given a $K$-height test $g$ on $R$, set the selector equal to
$b$ on $R_\alpha$. In each level set of $g$ on the remainder,
including the zero level, delete the fraction $\zeta$ with
smallest first coordinate and retain the rest. The projected
Lebesgue measure of a class of volume $p$ has density at most
one, so the cut is exact. The selector $f$ has mass $b$ and
$\int_R fg=b\int_R g$.

For $H(v)=1-v$ on $(0,1)$, the deleted and retained portions
have mean distances from their separating hyperplane at least
$\zeta p/2$ and $bp/2$, respectively. Indeed a mass $r$ on a
half-line with density at most one has first moment at least
$\int_0^r(r-t)\,dt$. The normalized drop is therefore at least
$\zeta p^2/2$ on this class, giving
$\Delta=\zeta(1-2\zeta)^2/[2(K+1)]$ when $\alpha=2\zeta$,
since the at most $K+1$ class volumes sum to $1-\alpha$.
Here we take $\zeta<\zeta_*$.

For the second test use $a=1/W(K)$, $H_0$ and the upward
rounding bound of Proposition~\ref{lineslope}. Set
$h_0=\int_0^1 H_0>0$, positive because the extremal test
$h_*$ there is strictly below one on a set of positive measure.
Choose $\zeta<\alpha<\tau<1$ with
$\tau-\alpha>\zeta$ and $\tau+\zeta<a$. Put $H=1$ on
$(0,\tau)$ and $H=H_0$ on $[\tau,1)$. Write $D$ for the
deleted set outside $R_\alpha$, $p_i$ for the class volumes
there before deletion and $v_i$ for the essential suprema of
$H_d$ on the retained parts of the nonnull classes. These
at most $K+1$ values include one, since $|D|\le\zeta$.
Round $H_d$ up on $R$ to the least available level and call
the result $P$. By Fubini and $0\le\bar H-h_0\le\tau$,
$\int_R P\ge h_0+a\ge\bar H+a-\tau$. On the retained part
of class $i$ one has $P\le v_i$ almost everywhere. On its
deleted part one has $H_d\ge v_i$. Hence
\[
 \sum_i p_i v_i\ge\int_R P-\alpha-\zeta,\qquad
                   \int_D H_d\ge\zeta\sum_i p_i v_i.
\]
The constant selector on the first strip contributes exactly
$\zeta\alpha$ to $\int_R(1-f)H_d$. Consequently
\[
 \bar H-b^{-1}\int_R fH_d
 =\frac{\int_D H_d-\zeta(\bar H-\alpha)}b
 \ge\frac{\zeta}{b}(a-\tau-\zeta)=:\Delta .
\]

On a fine cubical grid match the selector mass separately in
each cell and test class by nonatomicity. The error on any
$R_u$ is at most the mesh, and the integrals against $H_d$
converge by one-dimensional monotonicity. Approximate the
resulting sets in measure by finite open box unions inside
$R$. Add boxes of vanishing volume at the two corners and
through the prescribed observer in $R$. For fixed $\eta$ these
responses are eventually admissible, have exactly diameter
$\sqrt d$ and their averages of $g$ tend to $\avg_R g$.
Rescaling proves \eqref{allcuts}.

\emph{All copies through the observer.}
Let $Tz=t+sz$ with $x_0\in T(S)$. We have
$H_d(Tz)\le H(t_1+sz_1)$ on $S$. If $s\le1$, then
$t_1+sz_1\ge z_1-\eta$, so the integrated gain is at most
$2\eta$ by monotonicity, treating $z_1\le\eta$ separately.
For $s>1$ and $t_1\ge0$ there is no gain. For $s>1$ and
$t_1<0$ put $u=-t_1/s$. If $u\le\alpha$, the linear test gives
an integrated gain at most $u|S|-|S\cap R_u|\le2\eta$.
For the second test the gain above $u$ is at most
$\int_u^1(H(v-u)-H(v))\,dv\le u$, since transverse sections
have measure at most one. The loss below $u$ is at least
$bu-\eta$. Finally if $u>\alpha$, then
$s>(1-\eta)/(1-\alpha)$ and
\[
 \avg_{T(S)}H_d\le\frac{\bar H}{s|S|}
 \le\frac{\bar H(1-\alpha)}{(1-\eta)(b-\eta)} .
\]

For each fixed choice of selector parameters, \eqref{deficit}
bounds $E_{d,K,1}(L)$ from below by
$\bar H-M_{\mathcal G}H_d(x_0)$ since $R\in\mathcal D$, even
though both the families and the observer depend on $\eta$.
We may therefore let $\eta\downarrow0$ in our lower bounds
for this supremum. For the linear test the large-$u$ estimate
tends to $1/2-\zeta/(2b)\le1/2-\Delta$. Taking $\zeta\uparrow\zeta_*$
gives the first bound. The second inequality follows from
$1-2\zeta_*\ge2/3$ and $\zeta_*\ge\gamma/6$.

For the second test the integrated gain at $u\le\alpha$
is at most $\zeta\alpha+\eta$. Accounting also for $u>\alpha$
gives
\[
 E_{d,K,1}(L)\ge
 \min\left\{\frac{\zeta}{b}(a-\tau-\zeta-\alpha),
                 \frac{\bar H}{b}(\alpha-\zeta)\right\}.
\]
Take $\alpha=(1+a/h_0)\zeta$ and $\tau=\alpha+2\zeta$ for
small $\gamma$. The second entry is at least $a\zeta/b$.
Letting $\zeta\uparrow\gamma$ gives the stated estimate with
a constant depending only on $K$.
\end{proof}

\paragraph{The order at unit budget in every dimension.}
For every $d,K\ge1$ and every finite $L\ge 2^d$ we conclude that
\[
 \frac{1-2^d/L}{54K}\le E_{d,K,1}(L)
 \le E^{\rm open}_{d,K,1}(L)\le\frac{1-2^d/L}{K}.
 \tag{UB}\label{unitorder28}
\]
Indeed, the lower bound follows from Theorem~\ref{allpositive}
and $K+1\le2K$. The upper bound with coefficient one is
\eqref{densityerror29}, since allowing every diameter only
decreases the deficit. Already Theorem~\ref{nearminimum}
gives the sharp order with dimensional constants.
For $L=2^d(1+\epsilon)$ with
$0<\epsilon\le\epsilon_d$, Theorem~\ref{nearminimum} and
its extension give that order from above since
$1-2^d/L=\epsilon/(1+\epsilon)$. At equality pass to the limit.
For $\epsilon>\epsilon_d$, Theorem~\ref{heights} gives
$1/(2K)$ as an upper bound and $1-2^d/L$ is bounded below
by a positive dimensional constant.

\paragraph{The leading term for many test heights.}
Put $\gamma=1-2^d/L$. A complementary lower estimate to \eqref{unitorder28}
is valid uniformly in $L$ and $K$. We have
\[
 E_{d,K,1}(L)\ \ge
 \frac{\gamma}{2(K+1+27\gamma)} .
 \tag{LH}\label{manylower29}
\]
On the line we have the upper bound
\[
 E_{1,K,1}(L)\le E^{\rm open}_{1,K,1}(L)
               \le \frac{\gamma}{2(K-2/L)}
                          \qquad (L>2).
 \tag{UH}\label{manyupper29}
\]
In particular, the following expansion holds for both classes
of rows, with the same estimate for $E^{\rm open}$,
\[
 E_{1,K,1}(L)=\frac{1-2/L}{2K}
                   \big(1+O(K^{-1})\big)
       \quad(K\to\infty),\qquad\text{uniformly for }2<L<\infty.
 \tag{AH}\label{manyline29}
\]
We give the volume condition under which the upper estimate
also applies in higher dimensions.

\emph{An asymmetric rounding.}
Fix $x\in U\in\mathcal D$ and let $\mathcal V$ consist of
the $\mathcal G$-rows through $x$ of diameter $\diam U$.
Suppose $|V|\ge\delta|U|$ for all $V\in\mathcal V$, where
$0<\delta<1$. For $0\le h\le1$ supported on $U$ and any
nonnegative $K$-height test $g$ supported there,
\eqref{allcuts} gives
\[
 \avg_U g
 \le\sup_{V\in\mathcal V}\avg_V g
 \le M_{\mathcal V}h(x)+\delta^{-1}\avg_U(g-h)_+ .
\]
Hence the deficit on $h$ is at most the mean on $U$ of
\[
       (h-g)_++\frac{1-\delta}{\delta}(g-h)_+ .
\]
Use a grid of spacing $w=1/(K-\delta)$ with a shift
uniform on $(0,w)$. At a value $h$ between adjacent grid
points, with fractional position $t\in[0,1]$ from the left,
choose the endpoint of smaller cost. The expected cost is
\[
 w\int_0^1\min\{t,(1-\delta)(1-t)/\delta\}\,dt
                  =\frac{1-\delta}{2(K-\delta)} .
\]
The infinite grid requires at most $K$ positive levels after
clipping to $[0,1]$. In fact with shift $s$ the last needed
grid point is at most $s+(K-1)w$. If $h$ exceeds that
point its distance above it is at most $(1-\delta)w$, so
rounding down is optimal. Clipping can only reduce the cost.
Take zero off $U$. Averaging the cost over shifts proves
\[
            d_1(U,\mathcal V)\le\frac{1-\delta}{2(K-\delta)} .
\]
The unrestricted deficit is no larger. On the line one
may take $\delta=2/L$ by Corollary~\ref{linebudget} since
$|U|\le\diam U$. This proves \eqref{manyupper29}. In other
dimensions the same bound with $\delta=2^d/L$ holds whenever
the stated volume condition holds with this value for every
tested row and observer. We do not assume that condition in
\eqref{manylower29}.

\emph{A selector controlling all larger copies.}
We use the notation $R,R_u,H_d,x_0$ of the linear construction
in Theorem~\ref{allpositive}. Thus $R=(0,1)^d$,
$R_u=\{z\in R:z_1<u\}$, $H_d(z)=(1-z_1)\ind_R(z)$ and
$x_0=(1-\eta,1/2,\ldots,1/2)$. Fix $0<\zeta<\gamma$,
$b=1-\zeta$ and $\Delta=\zeta/[2(K+1+27\zeta)]$.
For each $K$-height test
$g$ we construct $0\le f\le1$ on $R$ with
\[
 \int_R f=b,\qquad \int_R fg=b\int_R g,\qquad
 \int_R fH_d\le b(1/2-\Delta),
 \qquad 0\le D(u):=bu-\int_{R_u}f\le bu/3 .
\]
First delete the leftmost $\zeta$ fraction in every class
of $g$ on $R$, including the zero class. Let $f_0$ be the
retained indicator, $D_0$ its discrepancy. If the classes
have volumes $p_i$ and their parts in $R_u$ have volumes
$t_i(u)$, then
\[
 D_0(u)=\sum_i\min\{bt_i(u),\zeta(p_i-t_i(u))\}\ge0 .
\]
The function vanishes at the endpoints and has derivative
between $-\zeta$ and $b$ almost everywhere, by Fubini.
It is absolutely continuous. Set
\[
 r=\max\{u\in[0,1]:D_0(u)\ge bu/3\}.
\]
This set contains zero, $r<1$, $D_0(r)=br/3$ and
$D_0(u)\le bu/3$ for $u\ge r$. Take $f_r=b$ on $R_r$,
and on the remainder retain the rightmost fraction $b$
of each class restricted to that remainder. Its discrepancy
$D_r$ vanishes up to $r$ and obeys $0\le D_r\le D_0$
thereafter. Indeed the formula for $D_0$ applies with the
left masses reduced by $t_i(r)$ and right masses unchanged.
If $r=0$ the two selectors agree.

Set $f=(f_0+2f_r)/3$. Both terms preserve the prescribed mass
on each class. For $u\le r$ use $D_0(u)\le bu$, and for
$u\ge r$ use $D_r(u)\le D_0(u)\le bu/3$. Thus
$0\le D=(D_0+2D_r)/3\le bu/3$ throughout.
The first-moment estimate in Theorem~\ref{allpositive} on
the suffix gives
\[
 \frac1b\int_r^1D_r(u)\,du
 \ge \frac{\zeta}{2}\sum_i(p_i-t_i(r))^2
 \ge \frac{\zeta(1-r)^2}{2(K+1)}.
\]
Also $D_0(u)\ge br/3-b(r-u)$ on $[0,r]$, so
$\int_0^r D_0\ge br^2/18$ by integrating the positive part.
Fubini and minimization of a quadratic now give
\[
 \frac12-\frac1b\int_R fH_d
 =\frac1b\int_0^1D(u)\,du
 \ge\frac{\zeta(1-r)^2}{2(K+1)}+\frac{r^2}{54}
 \ge\Delta .
\]

For $A_f(u)=\int_{R_u}fH_d$, integration by parts gives
\[
 \begin{aligned}
 A_f(u)-uA_f(1)
 &= (1-u)\left(\frac{bu}{2}-D(u)-\int_0^uD(v)\,dv\right)
                      +u\int_u^1 D(v)\,dv\\
 &\ge0 .
 \end{aligned}
\]
Indeed the two subtracted quantities in parentheses sum
to at most $bu/3+bu^2/6$. This weighted condition is what
controls the larger copies of a prototype.

Use all finite unions of open boxes $S\subset R$ whose
closures contain the two opposite corners and which satisfy
\[
 \big||S|-b\big|\le\eta,\qquad
 \avg_S H_d\le 1/2-\Delta+\eta,\qquad
 \int_{S\cap R_u}H_d\ge u\int_S H_d-\eta
                             \quad(0\le u\le1).
\]
Approximate the selector as in Theorem~\ref{allpositive}.
The prefix integrals converge uniformly by the cell
approximation and integration by parts, so the weighted
condition holds with the prescribed tolerance. The two
bases generated as there obey \eqref{allcuts} and have
weak constants at most $2^d/(b-\eta)<L$ for small $\eta$.

For $x_0\in t+sS$, only $s>1$ with $t_1<0$ needs a new
estimate. Write $u=-t_1/s<1$, so $s>(1-\eta)/(1-u)$.
When $u\le1-b/2$, the integrand $H_d(t+sz)$ vanishes for
$z_1\le u$ and is at most $(H_d(z)+\eta)/(1-u)$ for
$z\in S$ with $z_1>u$. Hence
\[
 \int_S H_d(t+sz)\,dz
 \le \frac{(1-u)\int_S H_d+2\eta}{1-u}
 \le \int_S H_d+4\eta/b .
\]
For $u>1-b/2$ the mean is at most
$(1-u)/(2(1-\eta)(b-\eta))\le1/4+O_b(\eta)$, and
$1/4\le1/2-\Delta$. The other cases follow by monotonicity
as in Theorem~\ref{allpositive}. Letting $\eta\downarrow0$
first and then $\zeta\uparrow\gamma$ proves
\eqref{manylower29} when the right side is positive.
Otherwise nonnegativity suffices. The two estimates give
\eqref{manyline29} by division by $\gamma/(2K)$, with the
constants independent of $L$. Explicitly, for $K\ge2$ and
either supremum $E$ on the line, with $\delta=2/L<1$,
\[
 \frac K{K+1+27\gamma}\le\frac{2K E}{\gamma}
          \le\frac K{K-\delta},\qquad
 \left|\frac{2K E}{\gamma}-1\right|\le\frac{28}{K}.
\]
No lower bound for $\gamma$ is required.

In all dimensions \eqref{manylower29} and the universal upper
bound $1/(2K)$ from Theorem~\ref{heights} show that
\[
 \frac{(1-\delta)K}{K+1+27(1-\delta)}
 \le 2K E_{d,K,1}(L)\le 2K E^{\rm open}_{d,K,1}(L)\le1,
 \qquad \delta=2^d/L .
\]
Thus $2K E_{d,K,1}(L)\to1$ whenever $K\to\infty$ and
$L/2^d\to\infty$, even if $d$ varies. This joint limit uses
no volume comparison between distinct rows.

The constructions for \eqref{manylower29} also satisfy the
volume condition with $\delta=2^d/L$. All prototypes have
the same diameter and volumes between $b-\eta>\delta$ and
one. Thus \eqref{manyline29} extends, with $2^d$ in place
of $2$, to the supremum subject to this additional condition.
In dimension at least two the condition need not hold.
For instance, take both bases equal to the union of the cube
basis and the homotheties of one thin rectangular box.
The weak bound $2^{d+1}$ follows by summing the two estimates
for affine copies of the cube basis. The box can have the
diameter of the unit cube and arbitrarily small volume.

\paragraph{A sharper lower bound from the first admissible restart.}
The linear construction in \eqref{manylower29} can be improved
by choosing where to resume deletion separately for each test.
For $0\le z\le1$ put
\[
 a(z)=\frac{z}{K+1},\qquad
 T(z)=1+\frac{4a(z)}{2-z}+a(z)^2 .
\]
For $\gamma=1-2^d/L$ we have
\[
 E_{d,K,1}(L)
 \ge\frac{a(\gamma)}{T(\gamma)+
           \sqrt{T(\gamma)^2-4a(\gamma)^2}}
 \ge\frac{\gamma}{2\big(K+1+4\gamma/(2-\gamma)+\gamma^2/(K+1)\big)} .
 \tag{RS}\label{restart30}
\]
We retain the diameter tests and allow all homothetic copies
in the comparison maximum.

Suppose $0<\zeta<\gamma$ and abbreviate $b=1-\zeta$,
$a=a(\zeta)$ and $T=T(\zeta)$. Use $R,R_u,H_d,x_0$
as in \eqref{manylower29}. For each test $g$ let $p_i$ and
$t_i(v)$ be its class volumes in $R$ and $R_v$, respectively,
including the zero class. Given $s\in[0,1]$, put $f_s=b$
on $R_s$ and retain the rightmost fraction $b$ of each class
in $R\setminus R_s$, using first coordinates. Thus
$\int_R f_s=b$ and $\int_R f_s g=b\int_R g$. The discrepancy is
\[
 D_s(v)=bv-\int_{R_v} f_s
       =\sum_i\min\{b(t_i(v)-t_i(s))_+,\zeta(p_i-t_i(v))\}.
\]
It is jointly continuous, decreases weakly in $s$, vanishes
for $v\le s$ and at $v=1$, and has derivative in $v$ between
$-\zeta$ and $b$ almost everywhere. The first-moment estimate
of Theorem~\ref{allpositive} on the remaining classes gives
\[
 \frac2b\int_s^1 D_s(v)\,dv
 \ge\zeta\sum_i(p_i-t_i(s))^2\ge a(1-s)^2 .
\]

The losses for enlarged copies are governed by the function
\[
 \begin{aligned}
 P_s(u)&=\frac12-\frac{1}{b(1-u)}
                  \int_{R\setminus R_u} f_s H_d\\
       &=\frac{u}{2}-\frac{D_s(u)}{b}
                          +\frac{\int_u^1D_s(v)\,dv}{b(1-u)}
                       \qquad(0\le u<1).
 \end{aligned}
\]
The second identity follows by integration by parts.
Set $P_s(1)=1/2$. This extension is jointly continuous
since the first integral is at most $(1-u)^2/2$.
For $u\le s$ we have $P_s(u)\ge P_s(0)$.
Choose the smallest $r\in[0,1]$ with $P_r(u)\ge P_r(0)$ for
every $u$. The admissible set is closed and contains $1$.
There is a $t\in[r,1)$ with $P_r(t)=P_r(0)$. Indeed, for
$r=0$ take $t=0$. Otherwise choose $s_j\uparrow r$ from
below and $u_j>s_j$ with $P_{s_j}(u_j)<P_{s_j}(0)$.
A subsequential limit $t$ gives equality by continuity and
minimality. It is less than one since $P_r(0)<1/2$ by
$\int_R f_r=b>0$ and $H_d>0$ on $R$.

Write $A=2P_r(0)$, $q=D_r(t)/b$ and $y=1-t$.
On $[0,t]$ we have $D_r(v)\ge b(q-t+v)_+$ and $q\le t$.
On $[t,1]$, $D_r\ge D_t$ and the derivative of $D_r-D_t$
is at least $-1$. Thus
\[
 D_r(v)-D_t(v)\ge (bq-v+t)_+\quad(t\le v\le1),\qquad
 bq\le y .
\]
The two triangles and the first-moment estimate at $s=t$
therefore give
\[
 Y:=\frac2b\int_t^1D_r(v)\,dv\ge ay^2+bq^2,\qquad
 A=\frac2b\int_0^1D_r(v)\,dv\ge (1+b)q^2+ay^2.
\]
The contact identity $P_r(t)=P_r(0)$ gives
$A=1-y-2q+Y/y$. Consequently Cauchy--Schwarz gives
\[
 0<1-A\le (1-a)y+2q
 \le\sqrt{A\left(\frac{(1-a)^2}{a}+\frac4{1+b}\right)} .
\]
This is $aA^2-TA+a\le0$. Its smaller root gives
$P_r(0)\ge\Delta:=a/(T+\sqrt{T^2-4a^2})$.

To pass from $f_r$ to sets, use the prototypes of
\eqref{manylower29} with the same corner and volume conditions,
replacing the two conditions on $H_d$ by
\[
 \int_{S\setminus R_u}H_d
      \le b(1-u)(1/2-\Delta)+\eta\qquad(0\le u\le1).
\]
They recover every test by the same cell approximation,
since the bounds on $P_r$ hold simultaneously for all $u$
and the errors in the integrals over the strips are uniform.
The estimate at $u=0$ bounds the original mean by
$1/2-\Delta+O_b(\eta)$. For a copy $w+\sigma S$ through
$x_0$ with $\sigma>1$, $w_1<0$ and $u=-w_1/\sigma\le1-b/2$,
the first-coordinate estimate in \eqref{manylower29} gives
\[
 \int_S H_d(w+\sigma z)\,dz
 \le \frac{\int_{S\setminus R_u}H_d+\eta}{1-u}
 \le b(1/2-\Delta)+4\eta/b .
\]
When $u>1-b/2$ the previous bound on the mean is
$1/4+O_b(\eta)$, sufficient since $\Delta\le a/2\le1/4$
by the quadratic inequality evaluated at $A=a$.
All other copies are handled by the same monotonicity
argument as before. The weak bound is still $2^d/(b-\eta)<L$
for sufficiently small $\eta$. Let $\eta\downarrow0$ and
then $\zeta\uparrow\gamma$. This proves \eqref{restart30},
with the case $\gamma=0$ immediate.

\paragraph{A shifted grid without a response volume ratio.}
Put $\delta=2^d/L$. For $0<\delta<1$ let $c\in(0,1)$
be the unique solution of $\log c=c-1/\delta$, using
strict monotonicity of $c-\log c$ there. Then for $K\ge2$,
\[
  E^{\rm open}_{d,K,1}(L)
       \le \frac{(1-c)^2}{2(K-1)} .
  \tag{SG}\label{shiftgrid29}
\]
The leading coefficient improves on $1-\delta$ at fixed $L>2^d$.
Indeed $-\log c\ge2(1-c)/(1+c)$ by differentiation, so
$1/\delta-1\ge(1-c)^2/(1+c)$ and hence
$1-\delta\ge (1-c)^2/(1+c+(1-c)^2)>(1-c)^2/2$.

Fix $x\in U$ and $0\le h\le1$ supported on $U$. Take a bounded
cube $B$ containing $U$ and all responses of diameter $\diam U$
through $x$. Fix $s\in(0,w)$, $w=1/(K-1)$, and write
$h=a+wr$ on $B$, with $a\in s+w\mathbb Z$ and $0\le r<1$.
Set
\[
 u(r)=
 \begin{cases}
 r,&0\le r\le c,\\
 c/(1-r+c),&c<r\le1 .
 \end{cases}
 \qquad
 \min(u(r),t)-rt\le c(1-t)\quad(0\le t\le1).
\]
For $r\le c$ use $\min(u,t)\le r$. For $r>c$ the maximum
of $\min(u,t)+(c-r)t$ occurs at $t=u$.

On each cell of a refining dyadic partition of $B$, choose
a subset whose volume equals the integral of $u(r)$ there. The
indicator $b_j$ of the union tends weak-star to $u(r)$
by approximation of integrable functions by dyadic steps.
Put $g_j=a+wb_j$. Its values lie among
$s-w,s,\ldots,s+(K-1)w$. Subtracting $s-w$ on $B$
and extending by zero gives an admissible $K$-height test,
since every average in the comparison changes by the same
constant. By \eqref{allcuts} choose diameter responses $V_j$
with $\avg_{V_j}g_j\ge\avg_U g_j-o(1)$.

As in \eqref{weakfill29}, pass to a subsequence such that
$\ind_{V_j}$ tends weak-star to $f$, $|V_j|\to v>0$ and
$|\{f>0\}|\le v/\delta$. Pass again so $b_j\ind_{V_j}$ tends
weak-star to $b$. Since the product is dominated by each
factor, $0\le b\le\min(u(r),f)$. Thus
\[
 \lim_j\avg_{V_j}(g_j-h)
 =\frac{w}{v}\int_{\{f>0\}}(b-rf)
 \le wc(1/\delta-1).
\]
It follows that
$\avg_U h-M_{\mathcal G}h(x)
 \le w\big(\avg_U (r-u(r))+c(1/\delta-1)\big)$.
Only this last bound needs averaging over the shift.
For uniform $s$ each fractional position $r$ is uniform.
The parenthesis therefore averages to
\[
 \frac{1-c^2}{2}+c\log c+c(1/\delta-1)
       =\frac{(1-c)^2}{2}.
\]
Apply \eqref{deficit} to obtain \eqref{shiftgrid29}.

\paragraph{A deterministic choice for every finite number of heights.}
The same argument also gives a strict improvement on
$(1-\delta)/K$ for every $K\ge1$ and $0<\delta<1$. Here
$c$ is a free parameter in the definition of $u$. For
$0<z<1$ take $c=(1-z)^2$ and $w=1/(K+z^2)$. Use the $K+1$
levels $0,w,\ldots,Kw$. On $h<Kw$ split as before with
$a=w\lfloor h/w\rfloor$ and $r=(h-a)/w$. On $h\ge Kw$
take $g_j=Kw$ deterministically, so this part contributes
no positive response excess. In the construction of $b_j$
match the integrals on each cell intersected with $\{h<Kw\}$
and take $b_j=0$ elsewhere. The response bound is still
$wc(1/\delta-1)$. Indeed, writing $E=\{h<Kw\}$ in the
common cube, the contribution from $E$ is bounded above by
$wc\int_{E\cap\{f>0\}}(1-f)/v$, which is at most
$wc(|\{f>0\}|/v-1)$ by $f\le1$. On the first part the limiting loss on
the tested row is controlled by
$\max_{0\le r\le1}(r-u(r))=(1-\sqrt c)^2=z^2$, obtained
at $r=1+c-\sqrt c$ by differentiation. On the second part
$h-Kw\le wz^2$. Thus, choosing $z=1-\delta$ for the
second inequality,
\[
 E^{\rm open}_{d,K,1}(L)
 \le \inf_{0<z<1}\frac{z^2+(\delta^{-1}-1)(1-z)^2}{K+z^2}
 \le \frac{1-\delta}{K+(1-\delta)^2}.
 \tag{DG}\label{detgrid29}
\]
The infimum itself has a simple expression. With
$q=\delta^{-1}-1$ and $T=K+(K+1)q$ it equals
$\lambda=2q/(T+\sqrt{T^2-4Kq})$. Indeed $\lambda$ is the
smaller root of $K\lambda^2-T\lambda+q=0$ and lies in
$(0,1)$ by evaluation at zero and one. Subtracting
$\lambda(K+z^2)$ from the numerator leaves the square
$(1+q-\lambda)(z-q/(1+q-\lambda))^2$. Its zero is in $(0,1)$.
This optimizes the stated bound within this choice of grids.
In particular \eqref{detgrid29} is strictly better than the
last bound in \eqref{unitorder28} for $L>2^d$. The same
interpolation in the budget as in Theorem~\ref{nearminimum}
now yields, in its small-excess range and with its $C_*$,
\[
 E^{\rm open}_{d,K,C}(L)
 \le \frac{\gamma}{K+\gamma^2}
                \left(\frac{C_*-C}{C_*-1}\right)_+
 \qquad (C\ge1).
\]
Thus one may take $A'_d=1$ in the second inequality of that
theorem, since $\gamma\le\epsilon$.

\paragraph{A sharper one-height ceiling and its limitation.}
For $K=1$ use the same response volume floor $0<\delta<1$
as in the proof of \eqref{manyupper29}. Put
$\rho=1-\delta$, $j=\lfloor1/\delta\rfloor$ and
$\theta=1/\delta-j$. Then
\[
 d_1(U,\mathcal V)
       \le (1-\theta)\rho^j+\theta\rho^{j+1}
       =j\delta\rho^j .
 \tag{OH}\label{oneheight29}
\]
In particular $E^{\rm open}_{1,1,1}(L)$ is bounded by this
quantity for $\delta=2/L$, $L>2$. To see the estimate write
$H$ for the nonincreasing rearrangement of $h$ on $U$ with
respect to normalized volume, $F(a)=\int_0^a H$, and
$m=M_{\mathcal V}h(x)$. Test an indicator of the top fraction
$a$ of $h$, splitting ties by nonatomicity. A response of
volume $s|U|$ captures at least $(a-\eta)s|U|$ there, with
$s\ge\delta$, for each $0<\eta<a$. Its average of $h$ is
at least
\[
 \frac1s\int_{a-(a-\eta)s}^a H(v)\,dv
 \ge\frac1\delta\int_{a-(a-\eta)\delta}^a H(v)\,dv ,
\]
since the left endpoint is nonnegative and $H$ decreases.
Letting $\eta\downarrow0$ gives
$F(a)-F(\rho a)\le\delta m$. Telescoping from $a=1$
yields $F(1)-m\le (n\delta-1)m+\rho^n$ for every integer
$n\ge1$, using $H\le1$. Interpolate $n=j,j+1$ with weights
$1-\theta,\theta$ to cancel $m$.

This last optimization is exact for the necessary conditions
$0\le H\le1$, $H$ nonincreasing and
$F(a)-F(\rho a)\le\delta m$ for $0\le a\le1$.
Indeed take $m=\rho^j$, $H=1$ on $(0,\rho^j]$ and
$H=\rho^{j-i}$ on $(\rho^{i+1},\rho^i]$, $0\le i<j$.
On each of these intervals the difference of primitives
is constant, since $H(a)=\rho H(\rho a)$ almost everywhere
there. Its common value is $\delta m$, and for $a<\rho^j$
the difference is $\delta a$. Thus $F(1)-m=j\delta\rho^j$.
This distributional computation supplies no family of
geometric responses controlling all its homothetic copies.

Nevertheless \eqref{oneheight29} quantifies the large-$L$
gap on the line. Since $j=\delta^{-1}-\theta$ with
$0\le\theta<1$, Taylor expansion gives, uniformly in $\theta$,
\[
 \log(j\delta)+j\log(1-\delta)
   =-1-\delta/2+O(\delta^2).
\]
Taking $\delta=2/L$ and using $W(1)=e$ at unit budget gives
\[
 \liminf_{L\to\infty}
       L\big(e^{-1}-E^{\rm open}_{1,1,1}(L)\big)\ge e^{-1}.
\]

\paragraph{The line near its minimum for fixed $K$.}
There is a further bound using the two ends of an interval.
For $\delta=2/L$ and $\gamma=1-\delta$ it gives
\[
 \delta E^{\rm open}_{1,K,1}(L)\le\frac{\gamma}{2K}+2\gamma^2 .
 \tag{EP}\label{endpad29}
\]
Consequently the upper limit in Proposition~\ref{lineslope}
is at most $1/(2K)$, including for $K=1$.

Normalize the interval hull of $U$ to $[0,1]$ and put
$r=|U|\ge\delta$. Write $H=\avg_U h$ with $0\le h\le1$
supported on $U$. For $0<t<1/K$ form the test
$g=K^{-1}\max\{0,\lceil K(h-t)\rceil\}$ on $U$, zero elsewhere.
On the part of $U$ within distance $\gamma+\epsilon$ of
either endpoint set $g=1$, where $0<\epsilon<\delta/2$.
Put $G=\avg_U g$. Choose a unit-diameter response $S$ with
$\avg_S g\ge G-\eta$, $0<\eta<\epsilon$, and write $b=|S|$.
Corollary~\ref{linebudget} gives $b\ge\delta$. Then
\[
 \int_{U\setminus S}g\le (r-b)G+b\eta\le r-\delta+\eta .
\]
The hull of $S$ is a translate of $[0,1]$ by less than
$\gamma+\epsilon$ in absolute value. Otherwise it misses
one entire end strip, costing at least
$\gamma+\epsilon-(1-r)=r-\delta+\epsilon$.
Hence $h\le g$ on $U$ outside that hull. Inside it,
$h\le g+t$ and the holes have length $1-b$. Thus
\[
 \begin{aligned}
 b(H-\avg_S h)
 &\le (r-b)(G-H)+t(1-b)+b\eta\\
 &= (r-b)(G-H+t)+(1-r)t+b\eta .
 \end{aligned}
\]
Since $G-H+t\ge0$, the right side is at most
$(r-\delta)(G-H)+\gamma t+\eta$. For $\mathcal V$ the unit-diameter responses at our observer,
this bounds $\delta(H-M_{\mathcal V}h(x))$ when the deficit
is positive.
For uniform $t$ the unmodified rounding has expectation $h$,
so $\mathbb E G\le H+2(\gamma+\epsilon)/r$.
Average only the bound and use $(r-\delta)/r\le\gamma$.
Let $\eta$ and then $\epsilon$ decrease to zero and apply
\eqref{deficit}. This proves \eqref{endpad29}.

\paragraph{An upper bound using the ends and the interior together.}
For $d=K=1$, write $\delta=2/L$, $\gamma=1-\delta$.
When $0<\gamma<1/3$ take $n=\lceil 1/\gamma-2\rceil$.
Then
\[
 E^{\rm open}_{1,1,1}(L)\le \frac{\gamma}{1-\gamma}
 \left(1-n\gamma+\frac{n(n-1)\gamma^2}{2(1-2\gamma)}\right)
 =\frac{\gamma}{2}+\gamma^2+O(\gamma^3).
 \tag{ER}\label{endrank30}
\]
The expansion follows by writing $n=1/\gamma-2+\theta$,
$0\le\theta<1$. The bound improves \eqref{endpad29}
for small $\gamma$.

Use the normalization of \eqref{endpad29} and put
$z=1-\delta/r$, $w=\gamma/r$, $k=z/(1-2z)$.
Write $H$ for the nonincreasing rearrangement of $h$ on $U$
with normalized volume, $F(a)=\int_0^aH$, $m=M_{\mathcal G}h(x)$
and $c=F(1)-(1-z)m$. Testing $U$ at diameter one gives
$c\le z$, as in Corollary~\ref{linebudget}.

For any $0\le a\le1-w$, choose a top fraction $a$ of $h$
in $U$, splitting ties. Write $q=ka$. Take the indicator
$g$ of this top fraction together with the first and last
fractions $q+\epsilon$ of $U$ in spatial order. These fractions
refer to normalized volume, with $\epsilon>0$ small.
Then $G=\avg_U g\le a+2(q+\epsilon)$.
Choose a unit-diameter response $S$ of length $b\ge\delta$
with $\avg_S g\ge G-\eta$. Use the density
$B=(\delta/b)\ind_S$ only to estimate the integrals. It gives
\[
 \frac1r\int_U (1-B)g
 \le zG+(1-z)\eta\le q+2z\epsilon+\eta<q+\epsilon
\]
for $0<\eta<(1-2z)\epsilon$. Hence all of $U$ outside the
interval hull of $S$ is covered by the two added fractions,
up to a null set. Indeed an uncovered point there would
force one entire added fraction to be missed.
Inside the hull the total missing mass of $B$ is $\gamma$.
Since the complement of the test excludes the top fraction,
\[
 c\le\frac1r\int_U (1-B)h
 \le q+\epsilon+F(a+w)-F(a).
\]
The last term bounds any selection of normalized mass at
most $w$ from the remaining ranks, also for fractional
selections by the layer-cake formula. Let $\epsilon\downarrow0$.

Since $n\le1/\gamma-1$, we have $nw\le1$ and $nz\le1$.
Sum over $a=iw$, $0\le i<n$, to obtain
$F(1)\ge nc-kw n(n-1)/2$. Now $c\le z$ gives
\[
 F(1)-m=\frac{c-zF(1)}{1-z}
 \le\frac{z(1-nz)}{1-z}
    +\frac{\gamma}{1-\gamma}\frac{n(n-1)z^2}{2(1-2z)}.
\]
This last expression increases with $z$ on $[0,\gamma]$.
Indeed its derivative is bounded below by
\[
 \frac{1-nz(2-z)}{(1-z)^2}
       +\frac{n(n-1)z^2}{(1-2z)^2},
\]
using $\gamma/(1-\gamma)\ge z/(1-z)$.
After multiplication by $(1-z)^2(1-2z)^2$, this is a
quadratic in $n$ with positive leading coefficient for
$0<z<1/3$ and discriminant
$z^3(3z-2)(z^2-4z+2)(3z^2-6z+2)<0$.
At zero the derivative is one. Substituting $z=\gamma$
and using \eqref{deficit} proves \eqref{endrank30}.

\paragraph{Consequences of near equality.}
The upper estimate can be refined further at second order.
\[
 \limsup_{L\downarrow2}
 \frac{E^{\rm open}_{1,1,1}(L)-\gamma/2}{\gamma^2}
 \le\frac12 .
 \tag{ER$'$}\label{endrankplus30}
\]
This is an upper bound only. We first describe a necessary
condition for any sequence attaining the coefficient $1/2$
at first order.

Retain the notation of \eqref{endrank30} and suppose that
$\gamma\to0$ and $(F(1)-m)/\gamma\to1/2$. Then $z/\gamma\to1$
and $c/\gamma\to1$. Indeed on a subsequence with
$z/\gamma\to v$ and $c/\gamma\to u\le v\le1$,
the rank estimate
$c\le ka+F(a+w)-F(a)$ implies
\[
 \liminf H(a)\ge (u-va)_+\qquad (0<a<1)
\]
by monotonicity, since $w/\gamma\to1$.
Here $u\ge1/2$ because $c=F(1)-m+zm$.
Thus $\liminf F(1)\ge u^2/(2v)$ and
$1/2\le u-u^2/2$, forcing $u=v=1$.
It follows that $F(1)\to1/2$ and $H(a)\to1-a$ in $L^1(0,1)$.
Indeed the negative part of $H(a)-(1-a)$ tends to zero by
dominated convergence. Monotonicity yields uniform convergence
on compact subintervals, by comparison on a finite mesh.

Fix $0<\lambda<1/2$. We improve the rank estimate for
$\lambda\le a\le1-\lambda$ along such a sequence. For a top
fraction $a$ let $e_1(p),e_2(p)$ be the fractions outside the
top set among the first and last fractions $p$ of $U$.
Choose $p=z(a+e_1(p)+e_2(p))$. This equation has a unique
solution on $[0,ka]$ by contraction, as each $e_i$ is
$1$-Lipschitz. For small $\gamma$ the two end portions are
disjoint. Repeat the test in \eqref{endrank30} with end
fractions $p+\epsilon$. Its missing fraction is at most
$p+\epsilon$ as before.

Write $u_0$ for the fraction of $U$ outside the response
hull, which can occur at only one end, say $i$. If the missing
fraction on the test is $v_0$, then $u_0\le v_0\le p+\epsilon$.
At least $(e_i(p)+u_0-p)_+$ of the outside fraction lies off
the top set. Moreover the missing fraction off the test is
at most $w-(v_0-u_0)$ because the hull already spends
$v_0-u_0$ of its missing mass on the test. Hence, for
$\tau=\min\{1-H(a),H(a+w)\}$,
\[
 c\le v_0+F(a+w)-F(a)
      -\tau\big((e_i(p)+u_0-p)_++v_0-u_0\big)
 \le p+\epsilon+F(a+w)-F(a)-\tau e_i(p).
\]
In the first inequality use the right-hand value of $H$ at
each cut. The part lost outside the top set has height at most
$H(a)$, and shortening the interval of remaining ranks by
$v_0-u_0$ costs at least $(v_0-u_0)H(a+w)$. In the second use $0\le\tau\le1$. Since
$e_{3-i}(p)\le p$, we have $p\le z(a+e_i(p))/(1-z)$.
Uniform convergence gives $\tau\ge z/(1-z)$ for small
$\gamma$, uniformly in this range of $a$. Letting
$\epsilon\downarrow0$ gives
\[
 c\le \frac{z}{1-z}a+F(a+w)-F(a).
\]

Consequently in the sum used in \eqref{endrank30}
the upper bound for $F(1)-m$ improves by at least
\[
 \frac{z}{1-z}
 \left(\frac{z}{1-2z}-\frac{z}{1-z}\right)
 \sum_{\substack{0\le i<n\\\lambda\le iw\le1-\lambda}}iw
 =\gamma^2\left(\frac12-\lambda+o(1)\right).
\]
Let $\lambda\downarrow0$. Any sequence contradicting
\eqref{endrankplus30} would, by \eqref{endrank30} and
approximation of the suprema to $o(\gamma^2)$, satisfy the
first-order hypothesis just considered. This proves the claim.

\paragraph{A budget tending to one with the weak constant.}
There is an additional estimate when $K$ varies. Suppose
$\mu>0$ bounds the relative excess of the volume ratio in the
sense that
\[
 |U|/|V|\le 1+\mu
 \quad (U\in\mathcal D,\ V\in\mathcal G,\ \diam U=\diam V).
\]
Here $\mu$ is a scalar. For $C>1$ put
$\rho=(C-1)/(C\mu)$ and let $\ell>0$ be the unique solution of
$(e^\ell-1)/\ell=1+\rho$. Then for $K\ge2$ every admissible pair
with this ratio bound satisfies
\[
 d_C(U,\{V\in\mathcal G:x\in V\})
 \le
 \frac{C-1}{\max\{(1+\rho)^K,e^{(K-1)\ell}\}-1}
 \qquad(x\in U\in\mathcal D).
\]
For $K=1$ the same bound holds with just $(1+\rho)^K$ in the
denominator before subtracting one. For $L\le2^d(1+\epsilon)$
as in Theorem~\ref{nearminimum} one may take
$\mu=B'_d\epsilon^{1/d}$ by the width comparison above, or
$|U|/|V|\le L/2$ on the line. Thus there are constants $c_d,C_d>0$
such that
\[
 E_{d,K,1+\epsilon^{1/d}}(L)
          \le C_d\epsilon^{1/d}e^{-c_d K}
\]
uniformly for sufficiently small $\epsilon>0$. Indeed $\rho$
is then bounded below by a positive dimensional constant $\rho_0$.
The first grid below suffices, since for $K\ge1$,
\[
 ((1+\rho)^K-1)^{-1}\le
 (1+\rho_0)^{-K}(1+\rho_0)/\rho_0 .
\]

To prove the estimate let $0\le h\le1$ be supported on $U$ and
write $H=\avg_U h$. For any upward rounding $g$ on $U$ to at
most $K$ positive levels, extended by zero off $U$, the
diameter test and direct integration against the two normalized indicators give
\[
 H-M_{\mathcal G}h(x)\le\mu\avg_U(g-h).
\]
In fact $\int_U(g-h)(k_V-k_U)\le\mu\avg_U(g-h)$ for each
response. The error in attaining the test supremum may tend to
zero separately for each $g$. Hence if the expected rounding
error at $u\in[0,1]$ is at most $\rho(u+b)$, then
\[
 H-CM_{\mathcal G}h(x)
 \le C\mu\rho(H+b)-(C-1)H=(C-1)b .
\]
Only the mean of $g$ on $U$ needs to be averaged. No measurable
choice of responses is involved.

First take $b=((1+\rho)^K-1)^{-1}$ and round up to the levels
$b((1+\rho)^j-1)$ for $j=1,\ldots,K$. Successive levels,
starting from zero, satisfy $y_j=(1+\rho)y_{j-1}+\rho b$,
giving the required bound. For $K\ge2$ one can instead take
$b=(e^{(K-1)\ell}-1)^{-1}$ and choose a uniform $s\in(0,1)$.
Use the $K-1$ levels
\[
           b(e^{(s+j)\ell}-1),\qquad 0\le j\le K-2 ,
\]
and the top level one. Before truncation at one, rounding
$u+b$ upwards to the grid $b e^{(s+j)\ell}$, $j\in\mathbb Z$,
multiplies it by a variable with law $e^{\ell V}$ for uniform
$V\in(0,1)$. This follows by taking the fractional part of
$s-\ell^{-1}\log((u+b)/b)$. Negative indices are below $b$,
and indices at least $K-1$ are above $1+b$. Thus subtracting
$b$ and truncating at one gives the announced finite rounding,
with expected excess at most
$((e^\ell-1)/\ell-1)(u+b)=\rho(u+b)$. Taking the better
bound and applying \eqref{deficit} proves the claim.

\subsection{A variational formula at a prescribed weak constant}

We now express the value at a specified $L$ using finite
optimization. We keep $L$ unchanged in every inequality tested.
The order of the operations matters because the complexity of
a response to a test may depend on the test.

\begin{lemma}[A lower volume bound for each fixed basis]\label{perbasis}
If the weak indicator constant is finite for a homothety-invariant
BF basis of bounded open sets, then
$\inf_{S\in\B}|S|/(\diam S)^d>0$. Conversely this last condition
implies weak $(1,1)$.
\end{lemma}
\begin{proof}
Normalize each shape to have volume one. The union $V$ of all
their differences $S-S$ is $D_\B$ and has measure at most
$W_1^{\rm ind}(\B)$ by Theorem~\ref{diffweak}. Choose $D$ with
$|V\setminus B(0,D)|<1/2$. For every $x\in S$ the set $S-x$ lies
in $V$, so $|S\cap B(x,D)|>1/2$. Two such balls must meet,
giving $\diam S\le2D$. The converse follows by cube enclosure.
The infimum can depend on the basis even at a fixed $L$, as is
seen by applying invertible linear maps to the cube basis in
dimension at least two. Homothety invariance enters the geometric
conclusion. The equality of the indicator and full weak constants
proved before Theorem~\ref{diffweak} holds without it.
\end{proof}

Normalize the distinguished observer to $0$ and the diameter of
$R$ to one. By a rational step function we mean a nonnegative
simple function of bounded support constant on cells of a finite
rational rectangular grid with rational values. Boundary values
are immaterial. Fix such an $h$ with $0\le h\le1$ vanishing on a
neighbourhood of zero. Enumerate all pairs $(g_j,q_j)$ consisting
of a rational step function with at most $K$ positive values and
an integer $q_j\ge2$. Fix integers $N\ge1$ and
$\mathbf n=(n_0,n_1,\ldots)$ with $n_i\ge2$. The following are
the variables and constraints of stage $j$.

\begin{enumerate}
\item At stage zero choose $0\le m\le1$ and an open set
$R\subset[-1,1]^d$ represented by at most $n_0$ open boxes of
side lengths at least $1/n_0$. One box must contain zero with
margin at least $1/n_0$ to every face. Require $\diam R=1$ and
$|R|\ge1/N$.
\item At each $i=1,\ldots,j$ choose between one and $n_i$
response sets $S_{il}\subset[-2,2]^d$, each of diameter one,
volume at least $1/N$, and represented by at most $n_i$ open
boxes of side lengths at least $1/n_i$. Require
\[
           \avg_{S_{il}}g_i\ge \avg_R g_i-1/q_i.
\]
The union of the closed boxes obtained from the boxes of $R$
by concentric contraction by the factor $1-1/q_i$ must be
covered by the closed boxes of these responses after moving
every response face inwards by $1/n_i$. An inverted interval
is interpreted as empty.
\item Impose the first $j$ checks in a fixed enumeration of the
following countable list, skipping a check if one of its sets
has not been introduced or its index is absent. Use all rational
translations and positive rational dilations of the named sets.
\begin{enumerate}
\item If a copy $T$ of any response contains zero, then
$\avg_T h\le m$.
\item For each finite list of copies $T_\ell$ of responses or
of $R$, each rational step function $f$ and each positive
rational $\lambda$, impose
\[
    \min_\ell\avg_{T_\ell} f>\lambda
        \quad\Longrightarrow\quad
    \lambda\left|\bigcup_\ell T_\ell\right|\le L\int f .
\]
\end{enumerate}
\end{enumerate}

Let $e_j(h,N,\mathbf n)$ be the maximum of $\avg_R h-Cm$ under
these constraints and $-\infty$ if they are infeasible. Each
stage is a compact semialgebraic optimization with parameters
$L,C$. Each stage checks only a finite part of the weak constraint. The finite choices of counts can be handled separately.
For nested stages, enumerate the checks by the names of the
variables, including all possible response indices, independently
of the choices of counts. A check on named sets is imposed as
soon as it is among the first $j$ and all its named sets are
present. Thus restricting a feasible stage to an earlier stage
preserves every constraint of that earlier stage.
Volumes and integrals use finite intersections of boxes, and
diameters use the extreme corners of their closures. The
covering condition is closed, since every point of a limiting
core is a limit of points in the approximating cores and the
response boxes are closed after contraction. More precisely, for
each approximating point select a covering response box. One
index recurs on a subsequence. Its weak face inequalities pass
to the limit even if some contracted sides have length zero.
The condition is semialgebraic
by partition at the finitely many face coordinates, including
the faces themselves. Both implications have open antecedents
and closed conclusions. Thus maxima exist, and the values
decrease with $j$.

\begin{theorem}[Exact finite-stage representation]\label{finiteE}
For every admissible $L$ one has
\[
       E(L)=\sup_{h,N,\mathbf n}\ \inf_{j\ge0}e_j(h,N,\mathbf n).
\]
\end{theorem}
\begin{proof}
For any admissible pair and row choose a common $N$ using
Lemma~\ref{perbasis}. In the dual formula \eqref{deficit} one
may first restrict the test to $R$ and remove a ball about zero.
This loses arbitrarily little in the row mean and can only lower
the comparison supremum. Approximate the resulting function
in $L^1$ by rational steps in $[0,1]$ vanishing on a fixed smaller
ball of radius $\rho$. Any comparing row through zero hitting
either support has volume at least $\rho^d/N$, so its mean changes
by at most $N\rho^{-d}$ times the approximation error. This proves
sufficiency of the specified $h$. Put $m=M_\mathcal G h(0)$.
At each $i$, the singleton diameter test on $g_i$ supplies open
responses of diameter one for all observers in the compact core.
A finite subcover exists. On the compact core, the maximum over
all boxes of this subcover of the minimum signed distance to
their faces (positive on the inside) is continuous and strictly
positive. Its minimum therefore permits a common inward movement
of the faces. Each chosen response meets
$R$, hence lies in $[-2,2]^d$. Choose $n_i$ sufficiently large.
The resulting variables pass every check, proving the lower
bound for the right side.

Conversely suppose all stages are feasible for fixed
$h,N,\mathbf n$. Choose maximizing data and take a diagonal
subsequence converging in every fixed finite group of variables,
with the discrete counts eventually constant there. Closedness
gives a single infinite system passing all checks, with objective
$\inf_j e_j$. Generate $\mathcal G$ by all positive homotheties
of the responses and $\mathcal D$ by adding the orbit of $R$.
For each check on finitely many named sets, the check is enforced
at every stage beyond both its enumeration index and the last
stage introducing those sets. The checks extend to all real copies
by continuity of box integrals and union volumes and openness of
containment of the observer.
For the weak bound, restrict an integrable nonnegative input to
the finite union of successful copies and approximate this
restriction globally in $L^1$ by nonnegative rational steps.
Every mean on the fixed finite list converges, so rational
thresholds tending to the tested level preserve strict success
eventually. The input integrals converge as well.
This gives the bound with the original constant $L$ on all
finite unions, hence globally by compact exhaustion. Both
families differentiate $L^1$ by cube enclosure with the common
volume bound. Also $M_\mathcal G h(0)\le m$.

Given any $x\in R$ and any bounded nonnegative $K$-height test
$g$, approximate it on $[-2,2]^d$ in $L^1$ by rational step
functions with at most $K$ positive values. This follows by
approximating its disjoint level sets on a common grid and the
heights by rational numbers. Resolve overlaps of approximating
sets in a fixed priority order. The misclassified points lie in
the union of the symmetric differences, so this operation preserves
convergence and creates no new heights. Use the corresponding pairs with
$q_i\to\infty$. Eventually $x$ belongs to the contracted core
because it is interior to one box of $R$. A response through
$x$ exists at each such step, and all errors of means are bounded
by $N$ times the $L^1$ approximation error. Passing to the
supremum proves the test at diameter one. Pullback by any
homothety supplies the other diameters and hence \eqref{allcuts}.
The dual formula now bounds $\inf_j e_j$ by $E(L)$.
\end{proof}

The formula removes the quantifiers over arbitrary bases and
measurable tests in favor of explicit finite problems and an
integer sequence. It does not give an effective truncation rule
or a closed evaluation for every budget. In particular one
cannot interchange the outer supremum and the decreasing limit
on the strength of this compactness argument.

One can state the resulting value test without an optimization
over infinite sequences. For $0<u\le1$ make a rooted tree.
Its children are the triples $(h,N,n_0)$ for which $e_0\ge u$.
Append one integer $n_j$ at a time, keeping a child precisely
when $e_j\ge u$ for that prefix. The nodes form a countable
set and each decision involves only the finite problem above.
Delete terminal nodes simultaneously, repeating at successor
ordinals and taking intersections at limit ordinals until the
tree stabilizes. Write $I(u)=1$ if the root survives, zero
otherwise. Stabilization occurs at a countable ordinal, since
prior to stabilization each successor step deletes a distinct
node. Any infinite branch survives by induction. Conversely,
each surviving node has a surviving child, so survival gives
an infinite branch. By Theorem~\ref{finiteE}, $I(u)=1$ for
$u<E(L)$ and $I(u)=0$ for $u>E(L)$. The equality case is
immaterial to the exact bounds
\[
  0\le E(L)-2^{-m}\sum_{\ell=1}^{2^m} I(\ell\,2^{-m})
                       \le 2^{-m}\qquad (m\ge1).
\]
This is a countable characterization. There is no proof here that pruning
terminates in finitely many steps, so the displayed error estimate
does not provide a finite-time numerical algorithm.

\subsection{Two ordinary limits on the line}

For $d=1$ the weak constraint separates into constraints on
individual shapes. Here one can remove the supremum over infinite
integer sequences.

Put $\delta=2/L$. Enumerate the rational step functions $h$ used
above as $h_1,h_2,\ldots$. Enumerate triples $(x_i,g_i,q_i)$
as above with the addition of a rational observer $x_i\in(-1,1)$,
using every triple. Fix one grid for each rational step function used as an $h$
or a $g$. Let $b(g)$ and $b(h)$ count their respective finite
grid endpoints, including the ends of the support, with $b(0)=0$. For integers $p\ge2$, $j\ge1$ use one
$h$ among $h_1,\ldots,h_p$, and the stage-zero variables $R,m$
above with $n_0=p$ and volume lower bound $\delta$. For every
$i\le j$ with $x_i\in R$ require just one response $S_i$ through
$x_i$, lying in $[-2,2]$, of diameter one and measure at least
$\delta$. Allow at most
\[
     4\big(\lceil 16(1+b(h))q_i/\delta\rceil+b(g_i)+2\big)
\]
open intervals for this response. Impose
\begin{equation}\label{linecheck}
 \avg_{S_i}g_i\ge\avg_R g_i-1/q_i,\qquad
 \avg_{S_i} h(t+s\,\cdot)\le m+1/q_i
 \quad (s>0,\ 0\in t+sS_i).
\end{equation}
Write $F_{p,j}(L)$ for the supremum of $\avg_R h-Cm$ in this
finite problem, with empty value $-\infty$. Endpoints of the
response intervals are real variables with no minimum separation.
The two universal variables $t,s$ in \eqref{linecheck} can be
eliminated by real quantifier elimination. Indeed order the endpoints
of $t+sS_i$ and the grid of $h$ and clear the positive denominator
$s|S_i|$. Thus the prescription only uses finite-dimensional
semialgebraic optimization, retaining strict inequalities where needed.

\begin{theorem}[Two scalar limits on the line]\label{lineformula}
For every $L\ge2$ and every $K,C$ in Theorem~\ref{heights},
\[
             E(L)=\lim_{p\to\infty}\lim_{j\to\infty}F_{p,j}(L).
\]
The inner limit decreases and the outer limit increases.
\end{theorem}
\begin{proof}
First use actual admissible bases and choose $R,h,m$ as in
Theorem~\ref{finiteE}. A genuine response $S$ to a required triple
can be chosen of diameter one with the stated $g_i$ inequality.
Subdivide its unit hull into $\lceil 1/\eta\rceil$ equal intervals,
where $\eta=\delta/[16(1+b(h))q_i]$, and cut also at the endpoints
of $g_i$. On each cell keep exactly the old occupied length in
at most three open intervals. In the extreme cells require
pieces abutting the extreme endpoints of the hull. Also
require an open neighbourhood of $x_i$, joining the two
adjacent pieces if $x_i$ is a cut point. To do this, first
reserve sufficiently short pieces for the required ends and
observer. Each affected cell has positive occupied length by
openness at $x_i$ and the definition of the hull. Enlarge the
reserved pieces continuously until the desired length is
attained, merging overlaps. Use one interval of the prescribed
length on each other nonempty cell. At a shared endpoint only
$x_i$ itself need be restored, by joining the incident pieces. The new $S_i$ has the same measure and integral
of $g_i$, and every point of $S_i$ lies within distance $\eta$ of $S$.

For any specified copy through zero choose $z\in S_i$ and $z'\in S$
with $t+sz=0$ and $|z-z'|\le\eta$. The original map
$u\mapsto s(u-z')$ gives a copy through zero. Changing $z'$
to $z$ changes the integral over $S$ by at most $2b(h)\eta$,
by considering the preimages of the grid endpoints. Replacing
$S$ by $S_i$ changes this last integral by at most $2b(h)\eta$
since only cells touching such a preimage can contribute.
Divide by $|S|\ge\delta$. This proves \eqref{linecheck} with
the announced number of intervals, uniformly in the dilation.
It proves the lower bound for the double limit.

Conversely, for fixed $p$ and finite inner limit take almost
maximizers along $j\to\infty$. Pass to a subsequence with $h$
fixed, $m$ converging to $m_*$ and the stage-zero interval data
converging to a valid $R_*$. Given $\epsilon>0$, generate
$\mathcal G$ by all translates and positive dilates of the responses
from a sufficiently late tail with
$1/q_i<\epsilon$ and $|m-m_*|<\epsilon$. Adjoin the orbit of
$R_*$ for $\mathcal D$. By Corollary~\ref{linebudget} and its proof both weak
constants are at most $L$, and $M_\mathcal G h(0)\le m_*+2\epsilon$.
For each rational $x\in R_*$ and rational $K$-height test $g$,
fix a triple with $1/q_i<\epsilon$. It occurs at all sufficiently
late stages, and $x$ is eventually interior to the approximating
$R$, because one limiting open interval contains $x$ strictly
between its endpoints. The limit of the row means gives
$M_{\mathcal G,\{1\}}g(x)\ge\avg_{R_*}g-1/q_i$. Now let $q_i$
tend to infinity inside the same generated family. No limiting
response is needed. For a general $x\in R_*$ translate the responses
from rational $x'$ tending to $x$ by $x-x'$. The error in the
average is bounded by $\delta^{-1}\|g(\cdot+x-x')-g\|_1$.
Approximation and rescaling as in Theorem~\ref{finiteE} give
\eqref{allcuts}. Letting $\epsilon$ tend to zero gives the reverse
bound. Monotonicity is immediate from the prescription.
\end{proof}

The order of the limits is part of the formula. There is no
truncation bound here for a prescribed numerical accuracy.

\subsection{An exact one-height calculation on the line}\label{profiles30}

When $d=K=C=1$, fix the tested row $R=(0,1)$ and the
witness $h(z)=(1-z)^\alpha$ on $R$, extended by zero, where
$\alpha>0$. Denote the supremum of $\avg_R h-M_{\mathcal G}h(x)$
by $D_\alpha(L)$ over all admissible pairs with $R\in\mathcal D$
and every $x\in R$. Comparison rows may extend outside $R$,
vary in length and use every diameter.

\begin{theorem}[The price of a power profile]\label{powerprice30}
For $0<b<1$ put
\[
 D=\left(\frac{1-b^{\alpha+1}}{1-b}\right)^{1/\alpha},
 \qquad c=1-\frac{1-b}{D}.
\]
Define $M=M_\alpha(b)$ by
\[
 M\left(\alpha+1-\alpha\log\frac{(\alpha+1)bM}{c}\right)=1,
 \qquad 0<M<\frac1{\alpha+1}.
 \tag{P1}\label{powereqn30}
\]
Set $M_\alpha(1)=1/(\alpha+1)$. Then for finite $L\ge2$
\[
 D_\alpha(L)=\frac1{\alpha+1}-M_\alpha(2/L).
 \tag{P2}\label{powerexact30}
\]
The same value holds for bounded open rows. In every dimension
and for $2^d\le L<\infty$,
\[
 E_{d,1,1}(L)\ge\frac1{\alpha+1}-M_\alpha(2^d/L).
 \tag{P3}\label{powerlower30}
\]
In particular $M_1(b)$ is the root of
$M(2-\log((1+b)M))=1$ in $(1/4,1/2]$. At $L=4$ the linear
witness gives $0.1028<D_1(4)<0.1029$.
\end{theorem}

\begin{proof}
We have $D>1$ and $b<c<1$. On the indicated range the left
side in \eqref{powereqn30} increases from zero to a value
greater than one. This proves uniqueness and gives continuity
in $b$, also as $b\uparrow1$. The decimal bounds follow by
substitution. Write
\[
 m=bM,\qquad T=\frac{(\alpha+1)m}{c}<1,\qquad a_*=T/D.
\]
The point $a_*$ specifies the one indicator for the upper bound.

\emph{A necessary integral bound.}
Let $r=1-z$ and $h_s=(r/s)^\alpha\ind_{\{0<r\le s\}}$ on
the unit interval, $0<s\le1$. If $0\le f\le1$ on $(0,1)$
has integral $b$ and $\int_{a_*}^1 f(r)\,dr\ge b(1-a_*)$, then
\[
                \sup_{0<s\le1}\int_0^s(r/s)^\alpha f(r)\,dr
                \ge m .
 \tag{P4}\label{momentnecessary30}
\]
Indeed, if the supremum is $m'$, use the inequality at
$s=1$ and integrate the inequalities over $[T,1]$ with
weight $\alpha\,ds/s$. Adding gives
\[
 \int_0^1 \min\{(r/T)^\alpha,1\} f(r)\,dr
                    \le m'(1-\alpha\log T).
\]
For this increasing weight the minimum uses the maximum
allowed mass $ba_*$ below $a_*$, filling from zero, and the
rest from $a_*$ to the right. This follows by exchanging mass
from larger to smaller arguments. Since
$T-(1-b)a_*=cT=(\alpha+1)m<b$, the second piece reaches $T$.
The minimum is
\[
 \frac{(ba_*)^{\alpha+1}+T^{\alpha+1}-a_*^{\alpha+1}}
           {(\alpha+1)T^\alpha}+b-cT
 =m+b-cT=m(1-\alpha\log T)
\]
by $D^\alpha=(1-b^{\alpha+1})/(1-b)$ and \eqref{powereqn30}.
This proves \eqref{momentnecessary30}.

\emph{Normalizing a response that extends outside the row.}
Take $b=2/L<1$. Test $(0,1-a_*)$ at observers tending to
$1$ from the left, using \eqref{allcuts} at diameter one.
Obtain responses $S_j$ of length $b_j\ge b$ capturing a
fraction at least $1-a_*-o(1)$. If their right hull endpoints
are $v_j$, then $v_j\ge1-o(1)$. The functions
\[
                   f_j(r)=(b/b_j)\ind_{S_j}(v_j-r),
                   \qquad 0<r<1,
\]
have integral $b$ and capture at least $b(1-a_*)-o(1)$ on
$[a_*,1]$. Indeed, captured points have $r\ge a_*-o(1)$,
and $f_j\le1$. Take a weak-star limit $f$ along a subsequence.

For the distinguished observer $x\in R$ and any $0<s\le1$,
map $v_j$ to $x$ at scale $x/s$. Although $v_j$ is an endpoint,
maps sending interior points approaching $v_j$ to $x$ give
the same limiting mean by continuity of translation in $L^1$.
For $0<r<s$ the image is $x(1-r/s)$, where the value of
$h$ is at least $(r/s)^\alpha$. Thus, for every fixed $s$,
\[
 M_{\mathcal G}h(x)\ge b^{-1}\int_0^s(r/s)^\alpha f_j(r)\,dr .
\]
Pass to the limit and use \eqref{momentnecessary30}. This
gives the upper bound in \eqref{powerexact30} without imposing
a common hull on the actual responses.

\emph{Selectors for every measurable indicator.}
On $R=(0,1)^d$ write $r=1-z_1$ and use the same functions
$h_s$ in this coordinate. We prove that for every measurable
$A\subseteq R$ there is $0\le f\le1$ with
\[
 \int_R f=b,\qquad \int_A f=b|A|,\qquad
             \int_R f h_s\le m\quad(0<s\le1).
 \tag{P5}\label{powersel30}
\]
First we reduce to two consecutive intervals in $r$.
For fixed $A$ the selectors with the two mass equalities
form a weak-star compact convex set. To prove the simultaneous
constraints it suffices to minimize against each probability
mixture $B=\int h_s\,d\lambda(s)$ separately and obtain a
minimum at most $m$. Indeed, failure has a finite sublist by
compactness. Strict separation of the convex compact set of
attainable integral vectors from the closed orthant with all
coordinates at most $m$ gives nonnegative separating weights,
which normalize to a contradicting mixture.

For fixed $B$ the minimum equals the supremum over $u,v\in[0,1]$
of
\[
 b(|A|u+(1-|A|)v)-\int_A(u-B)_+-\int_{R\setminus A}(v-B)_+ .
\]
For each class retain its lowest fraction $b$ of values of
$B$, splitting ties, and use the threshold as dual variable.
Interchanging the classes if needed gives $u\ge v$.
Since $(u-B)_+-(v-B)_+$ decreases weakly with $B$, the worst
class can be placed on the largest values of $B$. Thus the
supremum over $A$ depends only on the decreasing rearrangement
of $B$ and increases weakly under pointwise increase of that
rearrangement.

\emph{Rearrangement in logarithmic distance.}
Put $t=-\log r$, and let $\nu$ be the image of $\lambda$
under $s\mapsto-\log s$. In this variable
\[
 B(t)=\int_{[0,t]}e^{-\alpha(t-u)}\,d\nu(u),
 \qquad\int_0^\infty B(t)\,dt=1/\alpha .
\]
Let $Q$ be the decreasing rearrangement in $dt$. Moving the
upper level sets to initial intervals increases their measures
in $e^{-t}dt$, which is the volume distribution on $R$.
Thus the decreasing rearrangement in volume can only increase.
Furthermore $Q$ itself represents a mixture. To see this,
$B(t+h)\ge e^{-\alpha h}B(t)$ and $B(t)\to0$ by dominated
convergence. For $0<v<z<\|B\|_\infty$, following the supremum
of $\{B>z\}$ there is an interval of length $\log(z/v)/\alpha$
on which $v<B\le z$ up to endpoints, by taking times with
$B>z$ approaching that supremum. Thus
\[
 |\{B>v\}|\ge|\{B>z\}|+\alpha^{-1}\log(z/v)
 \quad\text{in }dt .
\]
Taking $v=e^{-\alpha h}z$ and increasing $z$ to $Q(t)$ gives
$Q(t)\ge Q(t+h)\ge e^{-\alpha h}Q(t)$ for its right-continuous
representative. Hence $Q$ is locally Lipschitz and the measure
$Q(0)\delta_0+(Q'+\alpha Q)\,dt$ is positive with total mass
$\alpha\int Q=1$. Its mixture is $Q$ by integration.
Since $Q$ is increasing weakly in $r$, its largest values
are on a terminal interval in $r$. It now suffices to prove
\eqref{powersel30} for the classes $[0,a]$ and $[a,1]$ in
that coordinate, for every $0\le a\le1$. Indeed such a selector
works for the sorted mixture, bounding the original minimum
by the two preceding comparisons.

\emph{Filling under the moment constraint.}
We need a density $0\le f\le1$ in $r$ of masses $ba$ and
$b(1-a)$ on the two intervals, satisfying
$\int_0^s r^\alpha f(r)\,dr\le ms^\alpha$ for every $s$.
For unit density the first contact satisfies
$t_0^{\alpha+1}/(\alpha+1)=mt_0^\alpha$, so
$t_0=(\alpha+1)m$. On the first interval
fill at density one up to $t_0$, then at density $\alpha m/r$,
stopping as soon as the mass reaches $ba$. The first density
respects the constraint up to $t_0$ and the second follows
it with equality and is at most one, since $\alpha m/t_0<1$.
The stopping point and moment are
\[
 z(a)=\begin{cases}
 ba,&ba\le t_0,\\
 t_0\exp((ba-t_0)/(\alpha m)),&ba>t_0,
 \end{cases}
 \qquad
 C(a)=\begin{cases}
 (ba)^{\alpha+1}/(\alpha+1),&ba\le t_0,\\
 m z(a)^\alpha,&ba>t_0 .
 \end{cases}
\]
Indeed $z(a)\le a$. In the second range $z(a)/a$ increases
since $ba>t_0>\alpha m$. At $a=1$, \eqref{powereqn30} gives
$z(1)=t_0\exp((b-t_0)/(\alpha m))=t_0/T=c<1$.
Note that $C'(a)=b z(a)^\alpha$ in both ranges.

Starting at $a$, resume filling at density one until
the next contact at $t\ge a$, determined by
\[
 C(a)+\frac{t^{\alpha+1}-a^{\alpha+1}}{\alpha+1}
       =m t^\alpha,\qquad t>\alpha m .
\]
Use the root above $\alpha m$. The difference of the two sides is
nonpositive at $a$ and strictly increasing above $\alpha m$.
At $a=0$ the desired root is $t_0$. For $a>0$ the first
fill ends strictly before $a$ and the difference at $a$ is
strictly negative. If $t\ge1$ there is room for the prescribed
mass. Otherwise fill at density $\alpha m/r$ after $t$, again
stopping at the prescribed mass. The required capacity
inequality is
\[
 F(a):=b+(1-b)a-t+\alpha m\log t\le0 .
\]
We verify it even for the formal root beyond one. Differentiation
gives
\[
 F'(a)=1-b-\frac{a^\alpha-bz(a)^\alpha}{t^\alpha}.
\]
When $ba\le t_0$, this has the sign of $t-Da$ for $a>0$.
In this range
$t^{\alpha+1}-(1-b^{\alpha+1})a^{\alpha+1}
=(\alpha+1)mt^\alpha$, so $t/a$ decreases strictly in $a$
by division by $t^\alpha a$. At $a=a_*$ we have $t=T$,
and $ba_*\le t_0$ since $D-(1-b)\ge b$.
Here $F(a_*)=b-cT+\alpha m\log T=0$.

When $ba>t_0$, the contact equation gives
$t^{\alpha+1}-a^{\alpha+1}=(\alpha+1)m(t^\alpha-z(a)^\alpha)$.
Integrating the derivatives of the two powers from $a$ to $t$
yields
\[
 t^\alpha-a^\alpha
 \le \frac{\alpha m}{a}(t^\alpha-z(a)^\alpha)
 \le b(t^\alpha-z(a)^\alpha).
\]
Thus $F'\le0$ there. This proves the capacity inequality in
all cases. Stopping early only reduces subsequent moments,
and \eqref{powersel30} follows.

\emph{All homothetic copies.}
Take $2^d/L<b<1$. Use every finite open box union $S\subset R$
with opposite corners $\mathbf0,\mathbf1$ in its closure and
\[
       \big||S|-b\big|\le\eta,\qquad
       \sup_{0<s\le1}\avg_S h_s\le M_\alpha(b)+\eta .
\]
Approximate the selector in \eqref{powersel30} as in
Theorem~\ref{allpositive}. The integrals against $h_s$ converge
uniformly by a finite net, since $s\mapsto h_s$ is continuous
into $L^1(R)$ after adjoining zero at $s=0$. The corner and
observer additions have vanishing volume. Generating the two
bases as there gives \eqref{allcuts} at one height and weak
bound $2^d/(b-\eta)<L$ for small $\eta$.

Extend $h_1$ by zero and take $x_0=(1-\eta,1/2,\ldots,1/2)$.
Let $\omega_\alpha$ be the modulus of continuity of
$u^\alpha$ on $[0,1]$. For $x_0\in v+qS$, $q>0$, and $v_1\ge0$, we have
$h_1(v+qz)\le h_1(z)+\omega_\alpha(\eta)$ on $S$, using $v_1+q>1-\eta$
when $q\le1$. If $v_1<0$, put $s=1+v_1/q\in(0,1)$.
Then $qs>1-\eta$ and the image can contribute only for $r<s$,
where $1-q(s-r)\le r/s+\eta$. It follows that
$h_1(v+qz)\le h_s(z)+\omega_\alpha(\eta)$.
All competing averages are at most
$M_\alpha(b)+\eta+\omega_\alpha(\eta)$.
Let $\eta\downarrow0$ and then $b\downarrow2^d/L$ to obtain
\eqref{powerlower30} and the matching lower bound on the line.
At $L=2$ the interval basis and observers tending to the right
endpoint give zero supremum for this witness. Indeed the best
interval mean is at most $(\int_R h)/x$ by monotonicity.
The general upper bound at the minimum follows from
\eqref{unitorder28}.
\end{proof}

\paragraph{The first-order coefficient for monotone witnesses.}
On $R=(0,1)$ let $T_K(L)$ be the supremum at unit budget
over all nonincreasing witnesses $0\le h\le1$ extended by zero,
all observers in $R$ and all admissible pairs on the line
with $R\in\mathcal D$. Put $\delta=2/L$, $\gamma=1-\delta$.
Then, with $W$ at unit budget as in Theorem~\ref{heights},
\[
 \frac{\gamma}{W(K)}-O_K(\gamma^2)
 \le T_K(L)\le\frac{\gamma}{\delta W(K)}
 \qquad(\gamma\downarrow0).
 \tag{MD}\label{monotoneline30}
\]
The upper bound holds for every finite $L\ge2$. Both assertions
extend to the open class. In particular the first-order coefficient
at one height is $1/e$ in this restricted problem.

Indeed, for any nonincreasing test $g$ on $R$ with at most
$K$ positive values and zero extension, use observers tending
to one as in the proof of \eqref{powerexact30}. Translating
the unit hull of each response back to $[0,1]$ can lower its
integral of $g$ by at most $o(1)$. For a hull shifted to the
right the translation increases $g$ on the portion in $R$,
and a shift to the left has length $o(1)$, so use translation
continuity in $L^1$. Write $S'$ for the normalized response.
At any distinguished $x\in R$ we have
$M_{\mathcal G}h(x)\ge\avg_{S'}h$ by the limiting copies
$z\mapsto xz$ and monotonicity, approximating the right
endpoint from within $S'$.

Use the downward rounding $q_s$ in Theorem~\ref{heights} and
put $P_s=1-q_s(1-h)$ on $R$. It is nonincreasing, majorizes
$h$ and takes at most $K+1$ values. Take
$g=P_s-\operatorname{ess\,inf}_R P_s$ on $R$, choosing the
monotone representative and extending $g$ by zero.
The subtracted constant cancels on normalized responses, so
$\avg_{S'}P_s\ge\avg_R P_s-o(1)$. Since $|S'|\ge\delta$,
\[
 \avg_R h-M_{\mathcal G}h(x)
 \le(\delta^{-1}-1)\int_R(P_s-h).
\]
The shift integral of $P_s-h$ at each point is
$\min(1-h,1/W(K))$. This proves the upper estimate.
The second construction of Theorem~\ref{allpositive} already
uses nonincreasing witnesses in dimension one and gives the
stated lower estimate. No spatial rearrangement of a general
witness has been justified here.

\paragraph{Can a power profile be extremal near the minimum?}
Even allowing the exponent to depend on $L$ leaves a strict
first-order gap. In the notation of \eqref{monotoneline30},
\[
 \lim_{L\downarrow2}\frac{\sup_{\alpha>0}D_\alpha(L)}{\gamma}
 =\max_{\alpha>0}\frac{\alpha}{\alpha+1}
         \left(1-(\alpha+1)^{-1/\alpha}\right)<\frac1e .
 \tag{PG}\label{powergap30}
\]
Indeed, write $b=2/L$, $p=\alpha+1$ and $u=pD_\alpha(L)$.
Equation \eqref{powereqn30} gives
\[
 \frac{u}{1-u}=\frac{\alpha}{p}
              \left(\log(c/b)-\log(1-u)\right).
\]
Using $-\log(1-u)\le u/(1-u)$ and $D\le p^{1/\alpha}$
by the mean value theorem, we obtain
\[
 D_\alpha(L)\le\frac{\alpha}{p}\log(c/b)
 \le\frac{\gamma}{b}\frac{\alpha}{p}
                 (1-p^{-1/\alpha}).
\]
For fixed $\alpha$, $D\to p^{1/\alpha}$ and expansion of the
same equation at $u=0$ gives the matching limit after division
by $\gamma$. This proves the equality by taking the supremum.
The continuous coefficient is strictly below $(\log p)/p\le1/e$
by $1-e^{-v}<v$ for $v>0$. It tends to zero at both ends of $(0,\infty)$,
so its maximum is attained and the gap is strict.
Consequently even within decreasing witnesses a family of
power profiles cannot attain the leading term of the optimum.
For the linear profile the coefficient is $1/4$.

The maximizing exponent in \eqref{powergap30} is unique.
With $p=1+\alpha$ and $t=\log p/(p-1)$, differentiation
of the coefficient gives $(1-pt e^{-t})/p^2$.
The product $pt$ increases strictly from one to infinity
since $p-1>\log p$, and $t$ decreases strictly from one
to zero since $\log p>1-1/p$. Thus $pt e^{-t}=1$ gives
the unique maximum. The exponent is about $2.213$ and
the coefficient is about $0.28231$.

\paragraph{A numerical interval at a prescribed weak constant.}
For example, at $L=4$ take $\alpha=9/10$. Substitution in
\eqref{powereqn30} gives
\[
 0.10319<D_{9/10}(4)<0.10320,\qquad
 0.10319<E_{1,1,1}(4)\le 1/4 .
\]
For a reproducible check write $p=19/10$. We have
$0.67266070<c<0.67266071$ by raising positive quantities
to integer powers in the definition of $D$.
At $M=1/p-u$ the left side of \eqref{powereqn30} minus one
lies in $(6,7)\cdot10^{-6}$ at $u=0.10319$ and
$(-9,-8)\cdot10^{-6}$ at $u=0.10320$. These signs follow
by bounding $\log x$ with the first twelve terms of
$2\sum_{k\ge0}v^{2k+1}/(2k+1)$, $v=(x-1)/(x+1)$,
with absolute remainder at most $2|v|^{25}/(25(1-v^2))$.
The upper bound for the full problem uses \eqref{oneheight29}
at $\delta=1/2$. The narrow interval concerns the specified
witness alone.

\subsection{A single sequence of finite problems on the line}\label{cellline30}

We eliminate the inner limit in Theorem~\ref{lineformula}.
The error at fixed variation of the dual witness can be
bounded explicitly. A single spatial grid handles all simple
tests, even those cutting every cell.

Normalize the tested row $R$ to have closed interval hull
$[0,1]$. Fix $\delta=2/L$, $2\le L<\infty$, $K\ge1$ and
$C\ge1$. A \emph{witness} is a function $0\le h\le1$
vanishing outside $[0,1]$, used on the right of \eqref{deficit}.
It may be nonzero in the gaps of $R$. Write $E[V]$ and
$E^{\rm open}[V]$ for the two suprema on the line with the
additional constraint $\operatorname{Var}_{\R} h\le V$.
Use a representative of bounded variation, counting jumps
at the ends. Isolated values are immaterial to all averages.

\paragraph{The finite problem, first for one height.}
Choose integers $N,J\ge2$ and put $w=1/N$. Use the cells
$I_i=((i-1)w,iw)$, $1-N\le i\le 2N$. Choose
\[
 0\le r_i\le w\quad(1\le i\le N),\qquad
 r_1 r_N>0,\qquad r=\sum_{i=1}^N r_i\ge\delta .
\]
These are the proposed lengths of $R$ in the cells.
Choose $x\in(0,1)$, requiring $r_i>0$ whenever
$x\in\overline I_i$. Choose $m\in[0,1]$ and a witness $h$
of variation at most $V$ with at most $J$ constant pieces on
$(0,1)$. Its breakpoints are free variables. For any vector
of cell lengths $(b_i)$ put $F_b=\sum_i (b_i/w)\ind_{I_i}$,
using zero for unlisted lengths. Maximize, as a supremum,
\[
                     r^{-1}\int F_r h-Cm .
 \tag{G1}\label{finitegoal30}
\]

For \emph{every} index $p$ with $r_p>0$ and \emph{every}
choice $0\le e_i\le r_i$ on the $N$ central cells, require
a block $B$ of $N$ consecutive cells containing cell $p$
and lengths $0\le b_i\le w$ in the block with $b=\sum_i b_i
\ge\delta$. The one-height success condition is
\[
              \sum_{i=1}^N\min(e_i,b_i)
                 \ge (b/r)\sum_{i=1}^N e_i .
 \tag{G2}\label{finitehit30}
\]
Mark the two end cells of $B$, cell $p$ and all cells with
$b_i>0$. Require
\[
 \int F_b(z) h\big(x+s(z-y)\big)\,dz\le bm
 \quad(s>0,\ y\text{ in the closure of any marked cell}).
 \tag{G3}\label{finitecopies30}
\]
The comparison with $h$ is made at $x$ for every copy. The
indicator test must be recovered at every observer in $R$,
even one remote from $x$.

\paragraph{Several heights.}
For general $K$, quantify over
$0\le a_1\le\cdots\le a_K\le1$ and $e_{i\ell}\ge0$ with
$\sum_\ell e_{i\ell}\le r_i$. Replace \eqref{finitehit30}
by existence of $0\le t_{i\ell}\le e_{i\ell}$ with
\[
 \sum_\ell t_{i\ell}\le b_i,\qquad
 \sum_{i,\ell}a_\ell t_{i\ell}
       \ge (b/r)\sum_{i,\ell}a_\ell e_{i\ell}.
 \tag{G4}\label{finiteheights30}
\]
Both $b_i$ and $t_{i\ell}$ are zero outside the chosen block.
The zero class needs no allocation. Positive values can be
normalized by their maximum. At $K=1$ maximizing the captured
lengths gives exactly \eqref{finitehit30}.
Denote the supremum by $P_{N,J}(V)$, suppressing $K,C,L$.
This is a finite semialgebraic problem. In \eqref{finitecopies30}
cut the cells at the inverse images of the breakpoints of $h$,
order the endpoints and clear $s>0$ in the denominators. All
quantifiers are over real variables or finite lists. For
algebraic data real quantifier elimination determines the
supremum to arbitrary precision.

\begin{theorem}[A finite error bound and one increasing limit]\label{onegrid30}
Let $V>0$ and $J,N\ge2$. Set $D_N=(1+4C)V/(\delta N)$.
Then
\[
 P_{N,J}(V)-D_N\le E[V]\le E^{\rm open}[V]
 \le P_{N,J}(V)+D_N+\frac{(1+C)V}{J-1}.
 \tag{G5}\label{gridbounds30}
\]
In particular $E[V]=E^{\rm open}[V]$. At unit budget put
\[
 A_n=\max\left(\{0\}\cup
 \left\{P_{j^3,j^3}(j)-\frac{5}{\delta j^2}:2\le j\le n\right\}\right).
\]
Then for every $K$,
\[
 E_{1,K,1}(L)=E^{\rm open}_{1,K,1}(L)=\lim_{n\to\infty} A_n,
 \qquad A_n\le A_{n+1}.
 \tag{G6}\label{singlelimit30}
\]
For budget $C\ge1$ use $1+4C$ in place of $5$,
$P_{N,J}(V)$ at that budget and the two suprema at $C$.
\end{theorem}

\begin{proof}
Two estimates keep the observer condition under control.
For $0\le f_1,f_2\le1$ supported on the grid, with equal
integrals on each cell, and $H$ of variation at most $V$,
\[
                  \left|\int(f_1-f_2)H\right|\le wV .
 \tag{G7}\label{gridosc30}
\]
Subtract a constant on each cell and sum its oscillation
times $w$. The oscillations sum to at most $V$. The bound
applies unchanged to $H(z)=h(x+s(z-y))$ for every $s>0$.
Also
\[
 \int_{\R}|h(x+s(z-y))-h(x+s(z-y'))|\,dz\le V|y-y'|.
\]
For our step functions sum the jump sizes times the displacement
of each preimage. The cancellation of the scale is essential.

\emph{From a finite certificate to actual rows.}
Realize $(r_i)$ by a finite union $R$ of open intervals with
hull $[0,1]$ containing $x$. Reserve arbitrarily short intervals
at the two extreme ends and around $x$, then complete the
lengths cell by cell. At a partition point $x$ both incident
cells have positive length available. By \eqref{gridosc30}
the average on $R$ differs from the first term in
\eqref{finitegoal30} by at most $wV/\delta$.

Take any observer in $R$ interior to a cell $p$. For any
simple test take the actual lengths of its positive classes
on $R$ as the data $e_{i\ell}$. Use \eqref{finiteheights30}
to select the indicated amounts in each class by nonatomicity.
Fill up to $b_i$ in each cell of $B$ in any way.
The resulting measurable set $S_0$ of length $b$ has test
mean at least the mean on $R$. It is supported on the cells
with $b_i>0$ up to null sets. The mean of every
transform in \eqref{finitecopies30} on $S_0$ is at most
$m+wV/\delta$ by \eqref{gridosc30}.

Approximate $S_0$ in measure by finite open interval unions
inside the marked cells, adding vanishingly small end intervals
and a neighbourhood of the observer. Keep length at least $b$
by approximating separately in each positive-length cell,
then enlarging intervals to recover any missing length.
A full cell may be used in its entirety. The new sets have
diameter one. Every point of every new set is covered by the
marking rule, including points added in cells of zero prescribed
length. Since $0\le h\le1$ and $b\ge\delta$, comparison of
normalized means costs $o(1)$ uniformly over all $s,y$.

For fixed $\eta>0$ generate $\mathcal G$ from these approximants
for all observers and tests, keeping sufficiently late tails
so that all copies through $x$ have $h$-mean at most
$m+wV/\delta+\eta$. Add the orbit of $R$ to get $\mathcal D$.
Both weak constants are at most $L$ by Corollary~\ref{linebudget}
and its proof. Interval enclosure gives differentiation.
Each test is recovered in the supremum. For an observer on
a grid boundary, translate responses from nearby interior
observers to that point. Continuity of translation in $L^1$
on a bounded neighbourhood and the lower bound $\delta$ for
the lengths give the required limiting averages. Rescaling
proves \eqref{allcuts}. Let $\eta\downarrow0$. This proves the
first inequality in \eqref{gridbounds30} even with
$(1+C)wV/\delta$ in place of $D_N$.

\emph{From open rows to the finite certificate.}
Take an admissible pair, one row $R$, the observer $x$ and
a step witness as specified. Put $r_i=|R\cap I_i|$ and
$m_0=M_{\mathcal G}h(x)$. For the proposed test data choose
measurable classes of the prescribed lengths in $R$ and set
the test to zero elsewhere. Equal nonzero heights may be kept
as separate classes. Pick a probe in $R\cap I_p$ and use
\eqref{allcuts} to obtain a diameter-one response $S$ at this
probe, of length $b\ge\delta$, with test mean within $\eta$
from below of the required mean. Its hull $I=[a,a+1]$
meets $(0,1)$.

We round the hull without losing any captured test mass.
If $a\ge0$, round $a$ down to the preceding grid point.
If $a<0$, round it up. Leave a grid point unchanged.
The resulting closed unit block $B$ covers $I\cap[0,1]$
and contains cell $p$. Write $d$ for the signed displacement,
$|d|\le w$. Keep $S\cap B$ and replace the discarded length
from $(S+d)\setminus(S\cap B)$, which has sufficient measure
since $S+d\subset B$. The discarded length is at most $w$
and lies outside the support of the test. The resulting set
$S'$ has length $b$, satisfies $|S'\mathbin{\triangle} S|\le 2w$
and lies within distance $w$ of $S$. Assign its cell lengths
to $b_i$ and the captured class lengths to $t_{i\ell}$. This
gives \eqref{finiteheights30} up to an additive error $b\eta$.

Every point $y$ in the closure of a marked cell lies within
$2w$ of $\overline S$. For the two end cells use the original
hull endpoints, and for cell $p$ use the probe. For other
marked cells use $S'$. At $y'\in\overline S$ the mean on $S$
of $h(x+s(\cdot-y'))$ is at most $m_0$ by continuity from
points in $S$. Moving to $y$ costs at most $2wV$ in the
integral. Replacing $S$ by $S'$ costs at most $wV$, since
equal masses at most $w$ were exchanged and the oscillation
is at most $V$. Replacing $S'$ by $F_b$ costs another $wV$
by \eqref{gridosc30}. This proves \eqref{finitecopies30}
with $m=\min(1,m_0+4wV/\delta)$.

For these fixed test data let $\eta\downarrow0$. Pass to a
subsequence with fixed block, fixed markings and convergent
lengths and allocations. Obligatory marks persist and a
positive limiting length had positive approximating lengths.
The inequalities for every fixed $s,y$ pass to the limit.
The success inequality is now exact. Each test may use a
different subsequence, since $r_i,h,x,m$ were fixed before
choosing the test. Applying \eqref{gridosc30} to $R$ proves
the upper estimate up to $D_N$ for the specified step witnesses.

\emph{Removing the two restrictions.}
A witness of variation at most $V$ has a step approximation
with at most $J$ pieces, variation at most $V$ and essential
uniform error at most $V/(J-1)$. Group points according to
the integer part of their cumulative variation divided by
$V/(J-1)$. The groups are intervals, possibly singletons.
Take a sample value in each positive-length interval in
order and retain zero outside $[0,1]$. Variation cannot
increase, and the oscillation on each group is at most the
chosen increment. This proves \eqref{gridbounds30}. At fixed
$V$ let $J,N\to\infty$ to obtain equality of the two suprema.

Finally, for any bounded measurable witness remove a small
neighbourhood of $x$ and take a step approximation in $L^1$
vanishing on a smaller neighbourhood of radius $\rho>0$.
Removal loses arbitrarily little on $R$ and can only lower the
competing maximum. Every comparing row through $x$ meeting
either remaining essential support has length at least $\delta\rho$.
Hence the $L^1$ approximation changes all relevant means by
arbitrarily little. This proves
$E^{\rm open}_{1,K,C}(L)=\sup_{V>0}E^{\rm open}[V]$ and the
same for finite interval unions. Taking $V=j$, $N=J=j^3$
in \eqref{gridbounds30} proves \eqref{singlelimit30}.
\end{proof}

For $K=C=1$ the program requires only \eqref{finitehit30}
and \eqref{finitecopies30} besides the row data. For algebraic
$L$ the strict inequality $E_{1,1,1}(L)>a$ at a given rational
$a$ is witnessed by a finite stage whenever true.
The estimate \eqref{gridbounds30} gives a stopping rule at
fixed variation. For unrestricted witnesses there is no bound
here on the loss from imposing a variation cutoff. Thus
\eqref{singlelimit30} is an exact increasing formula, with
a numerical evaluation at a general prescribed accuracy still
open in the unrestricted case.

\section{What is the cost of adding dimensions?}\label{products}

Independent scales and coupled scales give different answers.
For the transfer above a lower power strictly larger than one,
compare \cite[Theorem 8.1]{dualitypaper}. Here we also seek
a converse expressed on the original space.
Theorem~\ref{trans} reduces the product estimate to a truncated
moment. Theorem~\ref{overlaptest} and Corollary~\ref{overlapmom}
give a geometric criterion for the order of that moment.
Proposition~\ref{simulLP} and Theorem~\ref{stacks} address
simultaneous thresholds, and Theorem~\ref{triad} gives a direct
construction.

Adding $k$ coordinates as a single cube differs from adding $k$
independent intervals. To keep track of the distinction let
\[
       \mathcal T_m=\Q_{k_1}\otimes\cdots\otimes\Q_{k_m},
       \qquad \mathcal P_m=\B\otimes\mathcal T_m,\qquad m\ge1,
\]
where $\Q_k$ is the basis of axis-parallel open cubes in $\R^k$.
All choices in $\otimes$ are independent. For $u\ge0$ put
$L_m(u)=u(1+\logp u)^{m-1}$ with $L_m(0)=0$ and $L_m(+\infty)=+\infty$.
For $|f|$ use a nonnegative Borel representative, changing it on
a null set if necessary. Define
\[
 T_m(f,\lambda)=
  \int_{\{M_\B f>\lambda\}}
     L_m\big(M_\B f(x)/\lambda\big)\,dx,\qquad
 H_m(t)=\sup_{0<|E|<\infty}\frac{T_m(\ind_E,1/t)}{|E|},\quad t>1.
\]
The supremum is taken after the integral. Thus a single set has
to supply the distribution at all the levels in this integral.

\begin{theorem}[A transverse test and its converse]\label{trans}
With constants depending on the transverse dimensions,
\begin{equation}\label{transhalo}
       c H_m(t)\le\Phi_{\mathcal P_m}(t)\le C H_m(2^m t)
                           \qquad(t>1).
\end{equation}
For every increasing doubling gauge $G$ vanishing at zero,
$W_{\mathcal P_m}(G)$ holds if and only if
\begin{equation}\label{transmod}
             T_m(f,\lambda)\le C_G\int G(|f|/\lambda)
                      \quad\text{for measurable }f\text{ and }\lambda>0 .
\end{equation}
In particular, for the full weak estimate it suffices to test
$f\otimes\ind_{Q_*}$, where $Q_*=\prod_i(0,1)^{k_i}$ is fixed.
\end{theorem}

\begin{proof}
We give the measurability detail used also below. For each rational
open ball $B_0$, rational $\delta>0$ and integer $N\ge1$,
take a countable $L^1$-dense sublist of the indicators of
\[
       \{R\in\B:B_0\subset R\subset(-N,N)^d,\ \diam R<\delta\}.
\]
Such lists exist by separability. For any anchor inside a given row
one of the balls contains the anchor and lies in that row.
For a strict truncation choose a rational cutoff strictly between
the row diameter and the truncation parameter. Approximation
in the list for that cutoff, ball and a sufficiently large bounding
cube gives convergence of volumes and of integrals of a locally
integrable input, by absolute continuity of integration. The union of the lists computes the same suprema, including
strict diameter truncations. This particular countable reduction
is needed only for unrestricted or strictly truncated suprema.
For a nonnegative Borel input $F(x,y)$ the average over each fixed
row in $x$ is measurable in $y$ by Tonelli. Multiplication by
the row indicator in $x$ and the countable supremum now give
joint measurability of the slice maximum. The term
corresponding to a row is defined to be zero off that row,
even if the integral defining its average is infinite.
One may first use bounded compactly supported inputs and then
increase to arbitrary nonnegative data. The operator and its
countable version both commute with increasing limits by
monotone convergence and interchange of suprema.

Let $N_i$ be the cube maximal operator in transverse block $i$.
Its weak $(1,1)$ estimate, after removing the part below half
the threshold, gives
\[
       |\{N_i h>\lambda\}|
            \lesssim\int_{\{|h|>\lambda/2\}} |h|/\lambda .
\]
Iteration yields
\begin{equation}\label{itercube}
       |\{N_m\cdots N_1 h>\lambda\}|
          \lesssim \int_{\{|h|>\lambda/2^m\}}L_m(|h|/\lambda).
\end{equation}
Indeed for the induction step use the preceding weak bound on the
last factor and write the truncated integral of the previous maximum
as its boundary term plus the integral of its distribution over
$s>\lambda/2$. For each input value $u=|h|$ the latter term costs
at most
\[
 \frac{u}{\lambda}\int_{\lambda/2}^{2^{m-1}u}
       (1+\logp(u/s))^{m-2}\frac{ds}{s}
       \lesssim_m L_m(u/\lambda)
\]
when the interval is nonempty. The boundary term has the same bound.
Since $M_{\mathcal P_m}F\le N_m\cdots N_1 M_\B^x F$,
\begin{equation}\label{sliceupper}
 |\{M_{\mathcal P_m}F>\lambda\}|
       \lesssim \int T_m(F(\cdot,y),\lambda/2^m)\,dy .
\end{equation}

For the reverse direction first take $f$ bounded with bounded
support. Product averages of $|f|\otimes\ind_{Q_*}$ factor, and
so do their suprema by independence of the rows. For $y_i$
in the positive orthant the cube maximal function of the unit
cube indicator is at least $1/\xi_i$ with
$\xi_i=\max(1,\|y_i\|_\infty)^{k_i}$, by slightly enlarging
the cube from the origin. For $u>1$ the volume where
$\prod_i\xi_i<u$ is at least $c_m L_m(u)$. Indeed the pushforward
of volume under each $\xi_i$ is a unit atom at one and Lebesgue
measure on $(1,\infty)$. For $u\le e^2$ use the product atom.
For larger $u$ the continuous parts alone give
\[
          \frac1{(m-1)!}\int_0^{\log u} e^v v^{m-1}\,dv
                         \gtrsim_m u(1+\log u)^{m-1}
\]
by logarithmic coordinates and the last unit interval. Consequently
\begin{equation}\label{slicelower}
 |\{M_{\mathcal P_m}(f\otimes\ind_{Q_*})>\lambda\}|
                  \gtrsim T_m(f,\lambda).
\end{equation}
For general $f$, increase bounded truncations on expanding boxes
to $|f|$. The strict superlevel sets increase to the desired sets,
and $u\mapsto\ind_{\{u>1\}}L_m(u)$ is continuous from below,
including at one. Thus \eqref{slicelower} follows by monotone
convergence. For \eqref{transhalo} apply \eqref{sliceupper} to
$\ind_E$. Almost every slice $E_y$ has finite measure and contributes
at most $H_m(2^m t)|E_y|$ when $|E_y|>0$, and zero otherwise.
Integrate and use \eqref{slicelower} on product indicators for
the reverse bound. For \eqref{transmod} apply the same inequalities
to general inputs and absorb the fixed level change by doubling.
\end{proof}

For one transverse group set
$D_E(s)=|\{M_\B\ind_E>1/s\}|/|E|$ for $s>1$.
Layer integration yields
\[
       H_1(t)=\sup_E\left(D_E(t)+t\int_1^t D_E(s)\frac{ds}{s^2}\right).
\]
Putting the supremum inside the integral gives a useful upper
estimate. It need not represent the same optimization.
In particular, for doubling $\Phi_\B$, preservation of its order
on adding one independent cube is equivalent to
$H_1(t)\lesssim\Phi_\B(t)$. The lower comparison
$\Phi_{\mathcal P_m}\ge\Phi_\B$ follows by observing the product
test on the transverse unit cube.

\begin{corollary}[Above and at the linear boundary]\label{powers}
Suppose $\Phi=\Phi_\B$ is doubling and has lower power type
$s>1$ above one, meaning
$\Phi(vt)\ge c v^s\Phi(t)$ for $v,t\ge1$. Then
$\Phi_{\mathcal P_m}\asymp\Phi$, and the two bases have the same
native endpoint behavior. For $m+1$ independent cube
factors the halo has order $t(1+\log t)^m$ for $t>1$, and the
basis differentiates its own native class.
\end{corollary}
\begin{proof}
On $2^j\lambda<M_\B\ind_E\le2^{j+1}\lambda$, with
$\lambda=1/t$, the contribution to $T_m/|E|$ is at most
$C_m2^j(1+j)^{m-1}\Phi(t/2^j)$, and only $2^j<t$ can contribute.
Sum using $\sum_{j\ge0}2^{-(s-1)j}(1+j)^{m-1}<\infty$.
This proves the halo comparison.

For a positive base, Theorem~\ref{cost} gives $W_\B(\Phi)$.
At output level $2^j\lambda$, discard $|f|\le2^{j-1}\lambda$.
With $v=|f|/\lambda$ the estimate for \eqref{transmod} is bounded by
\[
 C_m\int\sum_{j:\,2^j<2v}
        2^j(1+j)^{m-1}\Phi(2v/2^j)
       \lesssim\int \Phi(v).
\]
Here $j\ge0$ and the inner gauge arguments exceed one.
The reverse direction follows from \eqref{slicelower} or the
ordinary unit-cube test. In particular the projected level set
times $Q_*$ is contained in the product level set for the tensor
input. For density use \eqref{boundedtest} with the halo of
$\mathcal P_m$, which has just been shown to be finite.
Theorem~\ref{cost} now applies on both spaces.

For $m+1$ cubes, \eqref{itercube} with $m+1$ gives the full bound
since the product maximal function is dominated by the iteration.
The positive-orthant calculation with $m+1$ factors gives the
matching indicator lower bound. Apply Theorem~\ref{cost}.
\end{proof}

\begin{remark}[The number of free scales]
One $(d+1)$-cube has a linear halo up to constants. An independent
$d$-cube and interval give one extra logarithm. Both families
live in $\R^{d+1}$ and project onto the $d$-cube basis. Adding any number of independent cube factors to a power halo
$t^p$, $p>1$, preserves its order. Thus the effect of a lift depends
on the transverse choices and on the original growth, even when
the projection is prescribed.
\end{remark}

\subsection{When a single set gives the integrated order}\label{sec:overlap}

Write $\Phi=\Phi_\B$ and set
\[
 A(t)=\frac{\Phi(t)}t+\int_1^t\Phi(s)\frac{ds}{s^2}.
\]
We ask when $H_1(t)\asymp tA(t)$ for all sufficiently large $t$.
For each $t$ one set may be chosen for the entire integral.
The set may depend on $t$. Even a lower bound for the integral
of the right order need not give a pointwise lower bound at
each threshold for the chosen set.

Take any finite list of rows $R_i\in\B$ and allocate disjoint
measurable subsets $W_i\subset R_i$ to them. Write
\[
     V=\sum_i|W_i|>0,\qquad
     g=\sum_i\frac{|W_i|}{|R_i|}\ind_{R_i},\qquad
     \Omega(a)=\sup_{R,W}\frac1V\int(g-a)_+,\quad a\ge0 .
\]
In particular $\int g=V$. The weights account for how many
observers actually use each region.

\begin{theorem}[Finite geometric criterion for the integrated order]\label{overlaptest}
For $t>1$ put $q(t)=\inf\{a\ge0:\Omega(a)\le1/t\}$. Then
\begin{equation}\label{softq}
 q(t)=\sup_{0<|E|<\infty}\frac1{|E|}
             \int (M_\B\ind_E-1/t)_+,\qquad
 \max\{q(t),\Phi(t)/t\}\le\frac{H_1(t)}t
                              \le q(t)+\Phi(t)/t .
\end{equation}
If $\Phi$ is doubling, $H_1(t)\asymp t A(t)$ at infinity if
and only if there is $c>0$ such that for each sufficiently large
$t$ some finite allocation satisfies
\begin{equation}\label{overlapcrit}
                 \int(g-cA(t))_+>V/t.
\end{equation}
It suffices to consider allocations assigning each Boolean atom
of the list in its entirety to one row containing it or leaving
the atom unused. A witnessing set is $E=\{g>cA(t)\}$.
\end{theorem}

\begin{proof}
For fixed $E$, the integral in \eqref{softq} is the supremum
of $\int_E g-V/t$ over the allocations, allowing also the
zero allocation. Indeed a finite maximum can be realized by
assigning each observer to the first maximizing row whenever
its average exceeds $1/t$. Elsewhere assign nothing. Use the
countable reduction of Theorem~\ref{trans} and monotone
convergence. Thus an upper bound $a|E|$ for this integral
for every $E$ is equivalent to
$\int_E(g-a)\le V/t$ for every allocation and every $E$.
Taking $E=\{g>a\}$ proves the formula for $q$. In particular
the infimum is an admissible bound. It is finite, since the
layer formula bounds $q(t)$ by $\int_1^t\Phi(s)\,ds/s^2$. Adding the
boundary term $|\{M_\B\ind_E>1/t\}|/t$ before taking the supremum
gives the inequalities.

If $t>2$, then $q(t)\ge\Phi(t/2)/t$ by integrating on
$\{M_\B\ind_E>2/t\}$. Under doubling,
$q(t)\asymp H_1(t)/t$ for these $t$. The criterion now follows
by choosing $c$ strictly below the constant in the desired lower
bound for $q(t)$, or by using the stated witness for the converse.
For a fixed list, the fractions of each atom allocated to the
eligible rows and the unused fraction lie in a simplex.
The expression $\int(g-cA(t))_+-V/t$ is convex in these fractions.
Its maximum over the product of the simplices occurs at a vertex.
A positive value excludes $V=0$.
\end{proof}

For a doubling halo, Theorem~\ref{trans} also gives the unshifted
comparison $\Phi_{\mathcal P_m}(t)\asymp H_m(t)$. In fact splitting
at $M_\B\ind_E=1/t$ gives
$H_m(2t)\lesssim_m H_m(t)+\Phi(2t)$, since $L_m(2u)\lesssim_m
L_m(u)$ for $u>1$ and the newly included values cost at most $L_m(2)$.
Use $\Phi(t)\le H_m(t)$ and iterate.

\begin{corollary}[Intersection moments and product growth]\label{overlapmom}
Let $a_k=\Phi(2^k)/2^k$, $b_k=ka_k$ for integers $k\ge1$.
Suppose $a_{2k}\le C a_k$ for every $k$. The following are equivalent.
\begin{enumerate}
\item $H_1(t)\asymp tA(t)$ at infinity.
\item For some $m\ge1$, or equivalently for every $m\ge1$,
$\Phi_{\mathcal P_m}(t)\asymp\Phi(t)(1+\log t)^m$ at infinity.
\item For every sufficiently large integer $r$,
\[
        B_r=\sup_{R,W}\left(\frac1V\int g^r\right)^{1/r}
                       \asymp b_r .
\]
\end{enumerate}
In particular, if $\Phi(t)\asymp t(1+\log t)^\beta$ for $t>1$
with $\beta\ge0$, we always have $B_r\lesssim r^{\beta+1}$.
The matching lower bound for all large $r$ is equivalent to (1).
The condition uses only finite intersections. Expanding $g^r$
sums the volumes of ordered $r$-fold intersections, with repetitions,
weighted by $\prod_{j=1}^r |W_{i_j}|/|R_{i_j}|$.
Whole atoms again suffice by convexity of $\int g^r-bV$
for each fixed $b$.
\end{corollary}

\begin{proof}
By the monotonicity of $\Phi(t)/t$, $a_k$ is nondecreasing.
Consequently $\Phi$ is doubling, $b_{2k}\le2Cb_k$ and
$A(2^k)\asymp b_k$, using the top half of the logarithmic
integration interval for the lower bound. In particular
$A(\sqrt t)\asymp A(t)\asymp(1+\log t)\Phi(t)/t$ at infinity.
The first equivalence follows from the unshifted comparison and
\[
 (1+\tfrac12\log t)^{m-1}\frac{H_1(\sqrt t)}{\sqrt t}
 \le\frac{H_m(t)}t
 \le(1+\log t)^{m-1}\frac{H_1(t)}t .
\]
For the lower bound retain only $M_\B\ind_E>1/\sqrt t$.

No attainment of the suprema in $H_m$ is required here.
For the upper bound $H_1(t)/t\le A(t)$ use the layer formula.
Thus an estimate in (2) for any $m$ forces the lower bound in
(1) by the right-hand inequality, and (1) yields (2) for every
$m$ by the left-hand inequality.

Choose $D$ large enough that $q(2^j)<D b_j$ for every $j$.
Then $\Omega(D b_j)\le 2^{-j}$ by \eqref{softq}. For $r\ge2$
split the $r$th moment at $2D b_r$ and use successive cutoffs
$2D b_{2^l r}$, $l\ge0$. Since $\int g=V$ and
$V^{-1}\int_{\{g>2u\}}g\le2\Omega(u)$,
\[
 \frac1V\int g^r
 \le(2D b_r)^{r-1}
    +2\sum_{l\ge0}(2D b_{2^{l+1}r})^{r-1}2^{-2^l r}.
\]
Thus $B_r\lesssim b_r$, using the summability of
$(2C)^{l+1}2^{-2^l}$ and $b_r\ge1$. If (1) holds,
$q(2^r)\gtrsim b_r$ for large $r$, so $\Omega(c b_r)>2^{-r}$
for small fixed $c>0$. This implies $B_r^r\ge
(c b_r)^{r-1}2^{-r}$. Since $b_{2k}\le 2C b_k$ and $b_k$ is nondecreasing,
iteration gives polynomial growth in the index and hence bounded
$b_r^{1/r}$. This gives (3).

Conversely assume (3) and choose an allocation with
$V^{-1}\int g^r\ge(c b_r)^r$. Put $u=c b_r/4$.
The contribution of $g\le2u$ is at most $(2u)^{r-1}$.
For large $r$, Cauchy--Schwarz therefore gives
\[
 \tfrac12(c b_r)^r
 \le\frac1V\int_{\{g>2u\}}g^r
 \le (2\Omega(u))^{1/2}B_{2r-1}^{(2r-1)/2}.
\]
As $B_{2r-1}\lesssim b_{2r}\lesssim b_r$, we get
$\Omega(u)\ge 2^{-D' r}$ with fixed $D'\ge1$.
For large $k$ take $r=\lfloor k/(2D')\rfloor$.
Then $\Omega(u)>2^{-k}$ and $q(2^k)\ge u\gtrsim b_k$ by
doubling of $b_k$. Monotonicity and \eqref{softq} give (1).
\end{proof}

For a halo of order $t(1+\log t)^\beta$, Proposition~\ref{logcriterion}
seeks \emph{one} mixture of norm $O(r^\beta)$ per list to prove
the native estimate. Here the supremum over all disjoint assignments
has order $r^{\beta+1}$ precisely when
$H_1(t)\asymp tA(t)$ at infinity.
The two optimizations answer different questions.

\begin{proposition}[A common centre gives simultaneous thresholds]\label{starhalo}
Under the hypothesis $a_{2k}\lesssim a_k$ of
Corollary~\ref{overlapmom},
suppose that for every sufficiently large $s$ a finite list
of rows star-shaped about the same point $z$ and a set $E_s$
of positive finite measure satisfy
\[
    \avg_{R_i}\ind_{E_s}>1/s,\qquad
    |\bigcup_i R_i|\ge c \Phi(s)|E_s| .
\]
The centre and the list may depend on $s$. Then the three
conditions of the corollary hold. In fact the same $E_{\sqrt t}$
satisfies $D_{E_{\sqrt t}}(u)\gtrsim\Phi(u)$ simultaneously for
$\sqrt t\le u\le t$.
\end{proposition}
\begin{proof}
Dilate all rows about $z$ by $(u/s)^{1/d}$ for $u\ge s$.
Each row contains its original copy, so its new average exceeds
$1/u$. The union grows by $u/s$, giving
$D_{E_s}(u)\ge c(u/s)\Phi(s)$. Set $s=\sqrt t$ and use the
comparability of $\Phi(s)/s$ and $\Phi(u)/u$ on this range
by logarithmic-scale doubling.
Integration over the range gives assertion (1).
\end{proof}

\subsection{One set for a range of thresholds}

The preceding integral criterion uses one set at a given upper
limit $T$. A stronger request is a set $E_T$ satisfying
\begin{equation}\label{simgoal}
        D_{E_T}(t)\ge c\Phi(t)\qquad(1<t\le T)
\end{equation}
with $c$ independent of $T$. A finite linear program gives a test
valid even without a growth model.

\begin{proposition}[A simultaneous test]\label{simulLP}
Fix $t_1,\ldots,t_N>1$. Choose finite lists $\F_j$ from $\B$,
allowing empty lists but requiring at least one nonempty list.
Set $U_j=\bigcup_{R\in\F_j}R$, $U=\bigcup_j U_j$ and let $b$ be
the minimum of $\int_U h$ for $0\le h\le1$ satisfying
$\int_R h\ge |R|/t_j$ for $R\in\F_j$.
Then $b>0$ and
\[
 \sup_E\min_j \frac{D_E(t_j)}{\Phi(t_j)}
  = \min_{\omega\in\Delta_N}\ \sup_{(\F_j)}
       \frac{1}{b}\sum_{j=1}^N \omega_j\frac{|U_j|}{\Phi(t_j)},
\]
where $\Delta_N$ denotes the probability simplex and $E$ ranges
over sets of finite positive measure. For doubling $\Phi$,
\eqref{simgoal} for every $T$ is equivalent to a positive uniform
lower bound on this expression for $t_j=2^j$, $1\le j\le N$,
independent of $N$.
\end{proposition}
\begin{proof}
The minimum uses one variable per Boolean atom and is attained
by compactness. Each nonempty constraint gives a positive lower
bound. For fixed $\omega$, the supremum of the weighted sum of
normalized halo ratios equals the right-hand inner supremum.
Indeed approximate each active union by finite lists for one $E$.
Its indicator restricted to $U$ is feasible. Conversely, replace
a minimizer by $(1-\epsilon)h+\epsilon$ on $U$ for strict success,
and select the prescribed fractions on the atoms to get an
indicator of mass tending to $b$. The case of a zero weighted sum
causes no difficulty.

Take the closed downward hull in $[0,1]^N$ of the attainable
normalized vectors. It is convex. In fact, each vector can be
approached from below, up to an arbitrarily small error, by
bounded inputs with finitely many witnessing regions, by restricting
to their union. Translate two such configurations far apart so
that their entire bounded witnessing sets are disjoint. Their union
of inputs gives at least the mass-weighted average of the vectors.
Using a common dilation within each configuration adjusts the
masses in any desired ratio. Thus finite-dimensional minimax on
this compact convex hull proves the equality. Finally use
monotonicity between dyadic thresholds, doubling, and
$D_E(t)\ge1$ for $t>1$ by density. Supremal lower bounds may
be decreased by a fixed factor when choosing actual witnesses.
\end{proof}

\subsection{From an integrated bound to simultaneous bounds}\label{stacksec}

An optimizer for an integral can perform poorly on some subintervals.
For the growth rates below we can change the set to remove all
such gaps on a prescribed finite range. The construction uses thinning
to spread the successful thresholds over one range, then nests copies
of the resulting sets on different spatial scales.

\begin{theorem}[A single set on every finite range]\label{stacks}
Put $a_k=2^{-k}\Phi(2^k)$ for integers $k\ge1$. Suppose
$a_{2k}\le C a_k$ uniformly in $k$. Then $H_1(t)\asymp tA(t)$
at infinity if and only if \eqref{simgoal} holds. In this case
$E_T$ can be a bounded finite union of open boxes. In particular,
the three equivalent assertions of Corollary~\ref{overlapmom} also characterize \eqref{simgoal}.
\end{theorem}

\begin{proof}
The sequence $a_k$ is nondecreasing by the thinning argument
in Theorem~\ref{cost}. Thus $a_{k+1}\le C a_k$, so $\Phi$ is
doubling by monotonicity, and iteration gives
$a_k\lesssim(1+k)^B$ for some fixed $B$. Moreover
$A(2^K)\asymp K a_K$ by integrating $\Phi(s)/s$ against $ds/s$,
using $2^{\lceil K/2\rceil}\le s\le 2^K$ for the lower bound.
One direction follows by layer integration with $T=t$.
For the converse, work first with $t=2^k$.
All constants below are independent of the number of thresholds.
A recorded success consists of a finite list of rows with averages
strictly above the specified threshold. Its output is their union.
At any finite stage a bounded measurable input set can be approximated
in measure by a finite union of open boxes without losing any
recorded success. Indeed all the strict margins are positive and
only finitely many means are involved. Inside the open unit cube
$Q$ we can even prescribe the original volume. After approximation,
remove or add the required small volume using subboxes of the
approximant or of its complement. A finite rectangular partition
by all the faces suffices, ignoring null boundaries.

\emph{One range of indices.}
Fix a sufficiently large integer $K$. By the hypothesis on
$H_1(2^K)$ and monotonicity of $D_F$, there is one bounded
set $F$ and finite lists at thresholds $2^{-h}$ with output
volumes $v_h$ satisfying
\begin{equation}\label{massK}
      \sum_{h=1}^K 2^{-h}v_h\gtrsim K a_K |F|,\qquad |F|>0.
\end{equation}
Indeed take an initial set $F_0$ attaining at least half the
supremum in $H_1(2^K)$. After division by $2^K$ the integral
over $[2^{h-1},2^h]$ in the layer formula is at most
$2^{-h}D_{F_0}(2^h)$, and the boundary term repeats the last
summand. Approximate each open halo from below by a finite
union of active rows retaining at least half its volume. Taking
$F$ to be $F_0$ restricted to the union of all these rows
preserves every recorded mean and cannot increase the input cost.

For $0\le l<4K$ retain the fraction $2^{-l}$ of $F$ on each
Boolean atom of all the lists, using nonatomicity. Each recorded
mean is multiplied by $2^{-l}$. Take $2^l$ translated copies of
this thinned input together with its rows. Place all copies for
all $l$ in mutually disjoint boxes. Each group has input measure
$|F|$. For any $K\le k\le4K$ use the list $h$ in group $l=k-h$,
for all $1\le h\le K$. The combined input $G$ gives recorded
output $U_k$ at threshold $2^{-k}$ with
\[
    \frac{|U_k|}{|G|}\ge
      \frac1{4K|F|}\sum_{h=1}^K2^{k-h}v_h
          \gtrsim 2^k a_K.
\]
We can take $G$ to be a finite union of open boxes by the initial
observation, allowing a factor two in this lower bound.

\emph{Fixing the density.}
We next put this entire experiment inside $Q$ with input measure
$\eta_K=2^{-8K}$. Use $N$ independent translated copies, each
scaled to input measure $\eta_K/N$. Take $N$ so large that the
input and all its recorded rows in each copy fit into a cube
of side $1/4$ before translation. Locate its lower corner uniformly
in $(0,1/2)^d$. For a fixed $k$ the sum of the output volumes is
\[
            V_k=\eta_K |U_k|/|G|\le\eta_K\Phi(2^k).
\]
At each point the chance of coverage by any one specified copy
is at most $2^d V_k/N$. If $U_{ki}$ denotes the output for
copy $i$, independence and integration give
\[
 \mathbb E\sum_{i<j}|U_{ki}\cap U_{kj}|
       \le \binom{N}{2}2^d(V_k/N)^2\le 2^d V_k^2 .
\]
Here $V_k>0$ by construction. Subtracting these intersections
bounds the loss in volume from taking the union. Hence the
expected sum over $k$ of the relative losses on taking unions
is at most
\[
      2^d\sum_{k=K}^{4K}V_k
              \lesssim 2^{-4K}(1+K)^B <1/2
\]
for all sufficiently large $K$. Some placement therefore retains
at least half the output at every threshold. The input union has
measure at most $\eta_K$. Fill it to exactly $\eta_K$ by adding
boxes in $Q$. We have constructed a finite union $F_K\subset Q$
of open boxes with this measure, and recorded rows inside $Q$
whose output at each $K\le k\le4K$ has volume at least
$c_0\eta_K 2^k a_K$.

\emph{Composition of two experiments.}
Let $A,B\subset Q$ be finite unions of open boxes, of measures
$a,b>0$, with finitely many recorded lists in $Q$. Suppose
$b=2^{-s}$ for an integer $s$. We can combine them with input
measure $ab$ so that each recorded index $k$ of $A$ becomes
$k+s$ with output volume unchanged or increased. Each index of
$B$ stays unchanged and its output volume is at least
$(1-\epsilon)a$ times its original value, for any $0<\epsilon<1$.

Indeed divide $Q$ into grid cubes of side $1/L$ and in each
cube with closure contained in $A$ put a scaled copy of $B$ and
its lists. These cubes have total volume tending to $a$, so the
assertion for $B$ follows from disjointness. On every fixed row
of $A$ the mean of the new indicator tends to $b$ times the
mean of $\ind_A$. To see this, the indicators of the selected
cubes converge in $L^1$ to $\ind_A$ when summed. On each selected
cube the copy has density $b$, so integration against a continuous
function on $\overline Q$ gives convergence by uniform continuity.
Approximation in $L^1(Q)$ gives the same for each row indicator.
The finitely many strict inequalities for $A$ thus persist at
the indicated shifted thresholds when $L$ is large. Fill the
remaining volume up to $ab$ by boxes. This preserves all the
inequalities.

\emph{Covering all indices.}
Use $K=2^j$ above a fixed lower cutoff and up to a finite upper
cutoff sufficient for $T$. Split the $j$ into six residue classes
modulo six. In each class start with the smallest $K$ and,
in increasing order, use $F_K$ as the new outer input $A$ and
the experiment constructed so far as the finer input $B$.
The final measure is the product of the measures of the inputs.
Choose the $\epsilon$'s with sum below $1/2$ in each class.
In units of output volume divided by input measure, an inner
experiment retains at least the factor $1-\epsilon$ at each
composition and an outer experiment gains exactly the factor
$1/b$ in its lower bound. Thus for the part originating in
$F_K$ the final shift is
\[
        s_K=8\sum_{\substack{K'<K\\\text{in the same class}}}K'
                        \le \frac{8K}{63}.
\]
At each shifted index $k+s_K$, $K\le k\le4K$, the final ratio
is at least $(c_0/2)2^{k+s_K}a_K$. In particular it is
at least a fixed multiple of $\Phi(2^l)$ at every integer
$2K\le l\le4K$, since $a_{4K}\le C^2 a_K$. These intervals cover all sufficiently large
indices up to the desired cutoff. Rescale the at most six final
experiments to have equal input measure and separate them by
translations. Their union loses at most a factor six in these
lower bounds. Doubling fills the intervals between dyadic
thresholds. On the fixed bounded range left at the start,
$D_E(t)\ge1$ since the input is open and arbitrarily small
rows are available at each point. This proves the assertion.
\end{proof}

\subsection{One test set for all thresholds in a finite range}

For a unit vector $e$ let $w_e(R)$ be the length of the smallest
closed interval containing the projection of $R$ onto that axis.
Write $w_*(R)=\min_{|e|=1}w_e(R)$. The slab estimate and the
two families of random grids below are from
\cite[Appendix E, Lemmas E.2 and E.3]{exact}. In the single-threshold
argument the number of fine grids is fixed across the selected rows.
We use a triangular array of rows to vary this number while keeping
the test set fixed.

\begin{theorem}[Simultaneous logarithmic lower bound]\label{triad}
Suppose $\sup_{R\in\B}\diam R/w_*(R)=\infty$. For every $T>1$
and $0<\varepsilon<1$ there is a bounded measurable set $E$ of
positive measure such that
\begin{equation}\label{triadbound}
       D_E(t)\ge(1-\varepsilon)t(1+\log t)
                   \qquad(1<t\le T).
\end{equation}
In particular $H_m(t)\gtrsim_m t(1+\log t)^{m+1}$ for all $m\ge1$.
No convexity or common orientation of the regions is needed.
\end{theorem}

\begin{proof}
\emph{Thin slabs.} Put
\[
 \omega_{\rm slab}(\eta)=\sup_{R\in\B,\ |e|=1,\ a\in\R}
 \frac{|\{z\in R:|e\cdot z-a|\le\eta w_e(R)\}|}{|R|}.
\]
Then $\omega_{\rm slab}(\eta)\to0$ as $\eta\downarrow0$. Indeed if such
a slab carries a fraction $\gamma>0$, choose coordinates with
first axis $e$. Scale that coordinate by $1/(\eta w_e(R))$
and all others by $1/\diam R$. The slab portion fits inside a ball
of radius bounded in terms of $d$, while the transformed region
has diameter at least $1/\eta$. The transformed basis has the same
halo because an invertible linear map conjugates homotheties to
homotheties and multiplies both volumes by the same factor.
Thus \eqref{tube} gives $1/\eta\lesssim_d\Phi_\B(2/\gamma)$.

There are fixed orthogonal unit vectors $e,f$ with
$\inf_R w_f(R)/w_e(R)=0$. Take a sequence normalized to diameter
one with minimum widths tending to zero. Pass to convergent
subsequences of the minimizing directions and of the directions
of chords with lengths tending to one. The respective limits $f,e$
are orthogonal. The width in direction $f$ tends to zero and that
in direction $e$ tends to one since
$|w_u(R)-w_v(R)|\le |u-v|\diam R$.

\emph{Choice of rows.} Fix an integer $n\ge1$, $0<p<1$ and
$0<\eta<1/4$. Use $n$ grids $X_i$ on the $e$-axis of increasing
meshes $u_i$ and $n$ grids $Y_i$ on the $f$-axis of decreasing
meshes $v_i$. We choose $R_{ab}\in\B$ containing zero for
$0\le a\le b\le n$. In row $(a,b)$ the grids
\[
                X_i\ (i\le a),\qquad Y_i\ (i>b)
\]
are fine, meaning mesh at most $\eta$ times the corresponding
width. All other grids are coarse, meaning width at most $\eta$
times the mesh. To realize this, put $A_a=\eta^{-2a}$ and
$u_i=\eta A_i$. In column $b=0$ choose $R_{00}$ with $e$-width
$A_0$. Before column $b\ge1$, take $v_b$ positive and at most
$\eta$ times the least $f$-width in the preceding columns.
Choose all $R_{ab}$ in this column with $e$-width $A_a$ and
$f$-width at most $\eta v_b$ by the width ratio just proved and
homothety invariance. In particular for $b\ge1$ and $b<n$,
$v_{b+1}\le\eta w_f(R_{ab})\le\eta^2 v_b$. Earlier columns
therefore see every later $Y$ mesh as fine. Also
$u_{a+1}=A_a/\eta$ for $a<n$, proving the $X$ inequalities.

\emph{Random labels.} Shift each grid uniformly over one mesh
and label each half-open cell by a bit which equals one with probability
$p$. Take all shifts and labels independent. Also denote by
$X_i(z),Y_i(z)$ the bits at the respective projections of $z$.
Let $F$ be the set passing all $2n$ tests, so that each point
belongs to $F$ with probability $p^{2n}$.

Fix an observer $z$ and $0\le k\le n$. Exactly $k+1$ rows
$(a,b)$ have $a+n-b=k$, with $a=0,\ldots,k$. For each require
all its coarse bits at $z$ to equal one and, if $a>0$, require
$X_a(z)=0$. These events are disjoint since a larger index $a$
requires a zero where a smaller index requires a one. Their total
probability is
\[
                    p^{2n-k}(1+k(1-p)).
\]
For each row the probability that a coarse grid boundary crosses
the projected interval of $z+R_{ab}$ is at most $2n\eta$ after
summing over the coarse grids. Conditional on the shifts, the
fraction of $z+R_{ab}$ passing its $k$ fine tests has mean $p^k$
and variance at most $k\omega_{\rm slab}(\eta)$. Indeed integrate the covariance
of the two test products over two independent uniform points of the
row. It vanishes unless some fine grid puts both points in the same
cell. Conditional on the first point, each such collision has
probability at most $\omega_{\rm slab}(\eta)$.

For any fixed $t_k>p^{-k}$, Chebyshev's inequality and a union bound
therefore give probability at least
\[
 P_k=p^{2n-k}(1+k(1-p))-
      (k+1)\left(2n\eta+
       \frac{k\omega_{\rm slab}(\eta)}{(p^k-1/t_k)^2}\right)
\]
that one of these rows translated by $z$ has mean of $\ind_F$
strictly above $1/t_k$. No conditioning on the event $X_a(z)=0$
is used in the variance estimate. We subtract the unconditional
probabilities of the bad events for each candidate from the
probability of the disjoint union. This avoids any independence
assumption between a required zero and the average on its row.

\emph{One realization.} Restrict $F$ to a cube of side $L$ and
count only observers farther from the boundary than the largest
diameter of this finite array. For each $k$ the expected successful
volume divided by $L^d$ is at least $P_k$ times the interior volume
fraction. The expected input fraction is $p^{2n}$. These are
measurable random variables by integration of the finitely many
translated tests. Take independent copies of the experiment in
disjoint translated cubes. By the law of large numbers the empirical
means of the input and all $n+1$ output fractions can simultaneously
be made arbitrarily close to their expectations with finitely many
copies. The union $E$ of the resulting inputs preserves all counted
successes. Thus for any $\xi>0$, choosing first $\eta$ small, then
$L$ large, then sufficiently many copies, gives
\[
             D_E(t_k)\ge p^{-k}(1+k(1-p))-\xi
                          \qquad(0\le k\le n).
\]
The choice of $\eta$ is made with $p,n$ and the $t_k$ fixed.
In particular the limiting input fraction $p^{2n}$ is strictly
positive, so the errors before division can be made small compared
with this fraction.

Finally let $p=e^{-h}$, $t_k=e^{(k+1)h}$ and
$n=\lceil(\log T)/h\rceil$. For $t_k\le t<t_{k+1}$ with $t\le T$,
monotonicity gives the lower bound at $t_k$ and
\[
 p^{-k}(1+k(1-p))\ge e^{-2h}t\left(1+
       \frac{1-e^{-h}}{h}(\log t-2h)\right).
\]
For $1<t<t_0$ use $D_E(t)\ge1$, by density or directly at
interior points of the labelled cells. To make the choice uniform,
put $\rho_h=(1-e^{-h})/h$. In the displayed bound the bracket
is at least $\min(1-2h\rho_h,\rho_h)(1+\log t)$.
On $1<t<t_0$ use $t(1+\log t)\le e^h(1+h)$. Thus first taking
$h$ small and then $\xi<\varepsilon/2$ gives \eqref{triadbound}
since $t(1+\log t)\ge1$.

For $t>1$ the layer formula is
\[
 \frac{T_m(\ind_E,1/t)}{|E|}
      =D_E(t)+\int_1^t L_m'(v)D_E(t/v)\,dv .
\]
Use \eqref{triadbound} with $T=t$ and let $\varepsilon\downarrow0$
after taking the supremum. The integral alone contributes at least
\[
      t\int_1^t(\log v)^{m-1}\log(t/v)\,\frac{dv}{v}
          =\frac{t(\log t)^{m+1}}{m(m+1)} .
\]
The first term covers bounded $t$.
\end{proof}

\begin{corollary}[At most one logarithm]\label{triadcor}
Suppose $\Phi_\B(t)\lesssim t(1+\log t)$ for $t>1$. Suppose also
that each $R$ contains a convex set of measure at least $\theta|R|$
for a fixed $\theta>0$. This includes convex regions and unions of
a uniformly bounded number of convex regions. Put $j=0$ if
$\sup_R\tau(R)<\infty$ and $j=1$ otherwise. Then
\[
  \Phi_\B(t)\asymp t(1+\log t)^j,\qquad
  \Phi_{\mathcal P_m}(t)\asymp H_m(t)
                      \asymp t(1+\log t)^{m+j}\qquad(t>1).
\]
For each $T>1$ a single bounded set realizes $D_E(t)\gtrsim\Phi_\B(t)$
simultaneously for $1<t\le T$, with a constant independent of $T$.
In the case $j=1$ the same conclusions hold without the convex
subset assumption if $\sup_R\diam R/w_*(R)=\infty$.
\end{corollary}
\begin{proof}
If $j=1$, the slab bound above gives $w_e(K)\ge c w_e(R)$ in every
direction for a convex subset $K$ carrying the prescribed fraction.
A convex set of minimum width $w$ has volume at least
$(w/3)^d/d!$. Start with a point in the set. At each step choose
a direction normal to the current affine span, and then a point of
the set at distance at least $w/3$ from the span. The resulting
simplex gives the inequality. Thus $|R|\gtrsim w_*(R)^d$ and the
unboundedness of $\tau$ forces the hypothesis of Theorem~\ref{triad}.

If $j=0$, cube enclosure gives the linear upper bound. Take a fixed
unit cube as $E$. By homothety invariance one can enclose $E$ in
a basis region of volume $t/2$ for all sufficiently large $t$,
using one prototype with an interior ball. This gives $D_E(t)\ge t/2$
there, and $D_E(t)\ge1$ suffices on the bounded range. The layer
formula gives $H_m(t)\gtrsim t(1+\log t)^m$. In either case the same
formula with $D_E\le\Phi_\B$, $L_m'(v)\le m(1+\log v)^{m-1}$ for
$v>1$, gives the matching upper bound. Apply \eqref{transhalo}.
\end{proof}

\begin{proposition}[Several independent width choices]\label{multigrid}
Fix $r\ge2$. Suppose that for each $n$ and each sufficiently small
$\eta>0$ one can choose $r$ unit directions, each with $n$ increasing
mesh sizes. For every tuple $(a_1,\ldots,a_r)$ of nonnegative
integers with $\sum a_i\le n$ suppose there is a row for which
in direction $i$ the first $a_i$ meshes are fine and the rest
coarse, with the inequalities in Theorem~\ref{triad}. Then for
each $T>1$ and $0<\varepsilon<1$ one bounded $E$ satisfies
\[
       D_E(t)\ge(1-\varepsilon)t
       \sum_{j=0}^{r-1}\binom{r-1}{j}\frac{(\log t)^j}{j!}
                              \qquad (1<t\le T).
\]
In particular if $\Phi(t)\lesssim t(1+\log t)^{r-1}$, this gives
the simultaneous property \eqref{simgoal} and the product orders
in Corollary~\ref{overlapmom} with $\beta=r-1$.
\end{proposition}
\begin{proof}
Use the $rn$ independent grids as before. Translate every row to
contain zero. At a fixed sum $k$ require every coarse bit at the
observer to equal one. In each of the first $r-1$ directions
with $a_i>0$ require also that its last fine bit be zero.
Different tuples at the same sum differ in one of the first
$r-1$ entries, so these events are disjoint. There are
$\binom{r-1}{j}\binom{k}{j}$ tuples with exactly $j$ positive
entries among the first $r-1$, by distributing $k$ between
those entries and the last one. The sum of the probabilities is
\[
       p^{rn-k}\sum_{j=0}^{r-1}\binom{r-1}{j}\binom{k}{j}(1-p)^j.
\]
At $t_k>p^{-k}$ the error to subtract from this probability
is at most
\[
 \binom{k+r-1}{r-1}
 \left(rn\eta+
       \frac{k\omega_{\rm slab}(\eta)}{(p^k-1/t_k)^2}\right).
\]
It tends to zero for fixed $n,p,t_k$. This uses independent
labels on the grids and the uniform slab bound for whichever
directions were chosen at that $\eta$.
Divide by the input probability $p^{rn}$ using the same disjoint
copies argument. For $p=e^{-h}$ and $k h$ in a bounded interval,
$\binom{k}{j}(1-e^{-h})^j-(kh)^j/j!$ tends uniformly to zero
as $h\downarrow0$ by expansion of the falling factorial.
The final interpolation in Theorem~\ref{triad} proves the claim.
\end{proof}

The hypothesis holds for $r$ independent cube blocks by choosing
a coordinate direction in each block and separating consecutive
meshes by at least $\eta^{-2}$. For two directions the triangular
array supplies the hypothesis by reversing the order of the
$Y$ meshes.

\begin{proposition}[Dependence on the upper threshold]\label{sparse}
Allow just the planar axis-parallel rectangles of width-to-height
ratios $2^{2^j}$, $j\ge1$, with all translations and dilations.
Then \eqref{simgoal} holds for every $T$, yet every \emph{fixed}
set $E$ of finite positive measure satisfies
\[
    D_E(t)=o(t\log t),\qquad
    T_m(\ind_E,1/t)/|E|=o\big(t(1+\log t)^{m+1}\big)
                 \quad(t\to\infty).
\]
\end{proposition}
\begin{proof}
The full rectangle bound and Theorem~\ref{triad} give
$\Phi(t)\asymp t(1+\log t)$ and the simultaneous assertion.
First suppose $E$ is bounded. Translate and rescale into the unit
square. At most $O(1+\log\log t)$ of the allowed ratios are at
most $t^2$ for large $t$. For each ratio an affine change reduces
the operator to the square maximal operator with the same weak
constant, so the total contribution is $O(t(1+\log\log t)|E|)$.
For any larger ratio a successful rectangle of width $w$ and
height $h$ satisfies $wh/t<|R\cap E|\le h$. Hence $w<t$ and
$h<1/t$. All these rectangles meet the square and lie in a box of
area $O(t)$. This proves the first limit for bounded $E$.
In general split $E$ into a bounded part and a remainder of
arbitrarily small measure, testing each at $1/(2t)$. The full
rectangle estimate controls the remainder. For the second limit
use the layer formula in the proof of Theorem~\ref{triad}.
For $t/v$ above a large fixed threshold use the first limit
with arbitrarily small coefficient. The remaining part of the
integral is $O(t(1+\log t)^{m-1})$ with threshold-dependent
constant.
\end{proof}

\begin{corollary}[A native endpoint with two controlled factors]\label{twoblock}
Suppose each $R$ contains a convex subset of volume at least
$\theta|R|$ for fixed $\theta>0$. Suppose also that each $R$
is contained in some $P$ with $|P|\le A|R|$, where the $P$ are
drawn from a finite union of fixed invertible linear images of
two independent cube factors, with the block dimensions allowed
to differ between the images. Then $\B$ differentiates its native
class.
\end{corollary}
\begin{proof}
Enclosure, change of variables and the union bound give the full
weak estimate with gauge $G_1(v)=v(1+\logp v)$ for $v>0$,
$G_1(0)=0$, by Corollary~\ref{powers}. Indeed the enclosing
average is at least $1/A$ times the original average for a
nonnegative input, and this fixed change of threshold is absorbed
by doubling. If $\tau$ is unbounded,
Corollary~\ref{triadcor} identifies this gauge with the halo up
to constants. If $\tau$ is bounded, cube enclosure gives weak
$(1,1)$. Apply Theorem~\ref{cost} in either case.
\end{proof}

\subsection{A finite criterion at the native growth rate}

Here is a version which does not presuppose a fixed logarithmic
power. Write $h(t)=\Phi(t)/t$ for $t>0$. Suppose
\begin{equation}\label{hshift}
        h(t(1+\log t)^2)\lesssim h(t) \qquad(t\ \text{large}).
\end{equation}
This implies ordinary doubling. The condition holds, for example,
under \eqref{starreg} below.

\begin{proposition}[One mixture for all tail bounds]\label{nativeprofile}
Under \eqref{hshift} the native endpoint is equivalent to the
following assertion. For each finite list of regions with union $U$
there is one probability vector $\pi$ such that, writing
$g=\sum_i\pi_i k_{R_i}$, we have
\begin{equation}\label{reqprofile}
   \int_E g\le \frac1t+D h(t)\frac{|E|}{|U|}
   \quad(E\subset U,\ t>1)
\end{equation}
with a uniform $D$. Equivalently
$\int (g-Dh(t)/|U|)_+\le1/t$ for all $t>1$.
\end{proposition}
\begin{proof}
For necessity take the convex gauge
$G(s)=\int_0^s\Phi(v)\,dv/v\asymp\Phi(s)$ from Theorem~\ref{cost}.
By finite minimax as in Proposition~\ref{logcriterion} there is
one $\pi$ for which $\int f g\le B$ whenever $f\ge0$ and
$\int_U G(f)\le |U|$. Indeed the weak inequality bounds the
minimum average on this convex ball by scaling, and conditional
expectation on the atoms preserves all averages without increasing
the cost. Increase $B$ to at least one. For $u=|E|/|U|$ and
$s=Bt$, the function $s\ind_E/\max(1,uG(s))$ is admissible
by convexity. Thus $\int_E g\le\max(1,uG(s))/t$, which gives
\eqref{reqprofile} by doubling and $G(s)\le\Phi(s)$. This
direction requires only ordinary doubling.

Conversely let $f$ be admissible for \eqref{activation}. The
part $f\le1/4$ contributes at most $1/4$ to $\int f g$.
For $E_j=\{2^{j-1}<f\le 2^j\}$, $j\ge-1$, take
$t_j=32\cdot 2^j(j+2)^2$. Then
$\sum_j2^j/t_j<1/8$ and $h(t_j)\lesssim h(f)$ on $E_j$ by
\eqref{hshift} and doubling, adjusting the first few constants.
Consequently
\[
      1\le\int f g\le\frac14+\frac18+
                   \frac{C_D}{|U|}\int_U\Phi(f).
\]
Apply Theorem~\ref{cost}. Maximizing over $E$ gives the
positive-part version.
\end{proof}

There is a useful distinction between this test and
Theorem~\ref{overlaptest}. There the allocations are arbitrary
and the quantity being measured includes the cost of the new
dimension. Here one chooses the mixture before any level is
specified, and the desired coefficient is the original $h(t)$.

\subsection{Common centres and a sufficient condition for the native endpoint}

A familiar sufficient condition for \eqref{hshift} is
\begin{equation}\label{starreg}
          h(t^2)\lesssim h(t)\qquad(t\ge2).
\end{equation}
We will only require \eqref{hshift}, which includes this case.
Let $\mathcal C$ be a homothety-invariant BF family satisfying
$\Phi_{\mathcal C}(t)\lesssim\Phi_\B(t)$ for $t>1$.
One can always take $\mathcal C=\B$. Under \eqref{hshift},
$M_{\mathcal C}\le D M_\B$ for a fixed $D\ge1$ also suffices.
Indeed, $\Phi_{\mathcal C}(t)\le\Phi_\B(Dt)\lesssim\Phi_\B(t)$
by doubling. Theorem~\ref{duality} gives a test for the operator
domination.

Given a finite list $\F=(R_i)$ in $\B$, call a nonempty sublist
$J$ admissible if there are sets $P_i\in\mathcal C$, $i\in J$,
star-shaped about a common point $z$, such that
\[
              R_i\subset P_i,\qquad |P_i|\le B|R_i|.
\]
Here $B\ge1$ is fixed, while the enclosures and the centre can
depend on the sublist. For convex $\B$ and $\mathcal C=\B$
we may use any sublist
whose members have a common point, or even one whose members have
a common point after enlarging each about an interior point by
a factor at most $B^{1/d}$. Write $U_J=\bigcup_{i\in J}R_i$,
$U=\bigcup_i R_i$.

\begin{theorem}[Weighted packing by sublists with a common centre]\label{starpack}
Suppose every nonempty finite list admits nonnegative weights on
its admissible sublists such that
\begin{equation}\label{starpackhyp}
    \sum_J\lambda_J\ind_{U_J}\le1\quad\text{a.e.},\qquad
    V=\sum_J\lambda_J|U_J|\ge c|U|
\end{equation}
for a uniform $c>0$. Under \eqref{hshift} the basis $\B$
differentiates its native class.
\end{theorem}

\begin{proof}
For each $J$, partition $U_J$ up to null sets by assigning
all its points on a ray from $z$ to an index $i$ for which
$P_i$ reaches farthest on that ray. Break ties by the first
index. The radial lengths are measurable, since a length greater
than a positive number is detected by a rational radius above
that number lying in the open set. Write $W_{Ji}$ for the assigned
parts. On a fixed ray each open star-shaped enclosure contains all
positive radii below its radial length and excludes its finite
endpoint. Every assigned radius belongs to some enclosure, so it
is strictly below the largest length. Thus $W_{Ji}\subset P_i$ and the sets
$z+s_i(W_{Ji}-z)$ remain disjoint, apart from the centre, for
\emph{arbitrary independent} $s_i\ge1$. The assigned part need
not lie in $R_i$.

For a measurable $E\subset U$ put $d_i=|E\cap R_i|/|R_i|$.
Fix $t>1$. For $td_i>1$ use $s_i=(td_i)^{1/d}$.
Star-shapedness gives $R_i\subset P_i\subset z+s_i(P_i-z)$,
so the average of $\ind_{E\cap U_J}$ over this enlarged set is
at least $1/(Bt)$. Its observers belong to the strict halo at
$1/(2Bt)$. Disjointness of the enlarged assigned parts therefore gives
\[
 t\sum_{i\in J}|W_{Ji}|d_i
        \le |U_J|+\Phi_{\mathcal C}(2Bt)|E\cap U_J|.
\]
The first term pays for $td_i\le1$.
Let $\pi_i=V^{-1}\sum_{J\ni i}\lambda_J |W_{Ji}|$ and
$g=\sum_i\pi_i k_{R_i}$. These probabilities are independent of
$E,t$. By \eqref{starpackhyp} and doubling,
\begin{equation}\label{starprofile}
           \int_E g\le \frac1t+C_0 h(t)\frac{|E|}{|U|}.
\end{equation}

This is \eqref{reqprofile}. Apply Proposition~\ref{nativeprofile}.
\end{proof}

The geometric hypothesis admits two variations.
First, it suffices to have a collection of groups with overlap
bounded by $A$ on the \emph{original} unions, with their total
volume at least $c|U|$. Take weights $1/A$. No overlap bound is
required for the enclosures from different groups.
Second, the centres within each group may vary if every $P_i$
is star-shaped about its chosen centre and one can assign
measurable parts $W_{Ji}\subset P_i$ partitioning $U_J$ and the
independent dilates about their respective centres have multiplicity
at most $A$ almost everywhere for each choice of the factors.
Indeed only the halo term in the preceding proof then increases
by the factor $A$.

For a fixed list the largest $V$ under the first constraint of
\eqref{starpackhyp} is also the minimum of $\int_U w$ over $w\ge0$
satisfying $\int_{U_J}w\ge|U_J|$ for every admissible $J$.
This is finite linear programming duality on the positive-volume
Boolean atoms, with the dual variable on an atom equal to its
mass under $w$. Thus an obstruction to this method can be tested
on finite configurations. Convexity alone gives the radial
argument within each group. A uniform packing of enough groups
is an additional assumption.

\subsection{When independent cube factors restore the native endpoint}

Write $h(t)=\Phi_\B(t)/t$ for $t>0$ and $K_m(t)=H_m(t)/t$
for $t>1$. Set $K_m(t)=1$ on $0<t\le1$. Both are nondecreasing.
Indeed $K_m(t)$ is the supremum over $E$ of
\[
 \frac1{|E|}\int_{\{t u>1\}}u(1+\log(tu))^{m-1},
             \qquad u=M_\B\ind_E ,
\]
and $K_m(t)\ge h(t)\ge1$. We need no native endpoint hypothesis
on $\B$.

\begin{theorem}[Regularization by independent cubes]\label{manycubes}
Let $m\ge1$. If
\begin{equation}\label{kmshift}
 K_m\big(t(1+\log t)^2\big)\lesssim K_m(t)
                        \qquad(t\ \text{large}),
\end{equation}
then $\mathcal P_m$ differentiates its native class and
$\Phi_{\mathcal P_m}(t)\asymp t K_m(t)$ for $t>0$.
Each of the following suffices for \eqref{kmshift}.
\begin{enumerate}
\item $h(t)\lesssim(1+\log t)^A$ for $t>1$ and $m>A$.
For convex bases it suffices that $m+1>A$.
\item $h(t^2)\lesssim h(t)$ for large $t$ and $m\ge2$.
\item $h(t^2)\lesssim h(t)$ for large $t$ and the simultaneous
property \eqref{simgoal} holds. In this case even $m=1$ suffices.
\end{enumerate}
\end{theorem}
\begin{proof}
The shift bound implies doubling of $K_m$ by monotonicity and
boundedness on compact intervals. The halo comparison follows
from \eqref{transhalo}. We prove \eqref{transmod} with gauge
$tK_m(t)$ and $\lambda=1$, which suffices by homogeneity.
First take bounded $f\ge0$ of bounded support and write
$f_j=f\ind_{E_j}$ for
$E_j=\{2^{j-1}<f\le2^j\}$, $j\ge-1$. Choose
$\epsilon_j=c/(j+2)^2$ with sum at most $1/4$, so
$2^j/\epsilon_j>1$ for all the indicated indices.
On $\{M_\B f>1\}$, discarding $f\le1/4$ and the summands with
$M_\B f_j\le\epsilon_j$ leaves a sum at least $M_\B f/2$.
The increasing doubling function $L_m$ is convex by differentiation
on both sides of one and comparison of the one-sided slopes.
Apply Jensen's inequality with weights $\epsilon_j$, residual
weight at zero, and arguments
$(M_\B f_j/\epsilon_j)\ind_{\{M_\B f_j>\epsilon_j\}}$. This gives
\[
 \begin{aligned}
 T_m(f,1)
 &\lesssim_m\sum_j\epsilon_j T_m(f_j,\epsilon_j)
 \lesssim_m \sum_j 2^j|E_j| K_m(2^j/\epsilon_j)\\
 &\lesssim \int f K_m(f),
 \end{aligned}
\]
where the integrand at zero is zero. The second inequality uses
$f_j\le2^j\ind_{E_j}$, and the last uses \eqref{kmshift} and
doubling. Bounded compact truncations followed by monotone
convergence of the left side suffice, since the input costs
are bounded by that of $f$. Density follows from \eqref{boundedtest}.
Apply Theorems~\ref{trans} and~\ref{cost}.

For $1\le w\le t$, splitting at $tu=w$ gives
\begin{equation}\label{kmterm}
 K_m(tw)\lesssim_m K_m(t)+h(tw)(1+\log w)^m .
\end{equation}
Indeed on $tu>w$ the two logarithmic weights are comparable.
On $1/w<tu\le w$ the weight is at most $(1+2\log w)^{m-1}$.
The integral of $u$ there divided by $|E|$ is bounded by
$h(tw)(1+2\log w)$, by layer integration from $1/(tw)$ to
$w/t$ including the lower boundary term and using monotonicity of $h$.

Always $K_m(t)\gtrsim(1+\log t)^m$ for large $t$.
In fact a unit cube $E$ lies in a copy of one fixed prototype of
volume $s/2$ for each sufficiently large $s$, so $D_E(s)\ge s/2$.
In the layer formula of Theorem~\ref{triad} integrate over
$1<v<\sqrt t$ and use $L_m'(v)\ge(1+\log v)^{m-1}$.
For convex sets of unbounded $\tau$ the simplex argument in
Corollary~\ref{triadcor} and Theorem~\ref{triad} give the stronger
lower bound $(1+\log t)^{m+1}$. Bounded $\tau$ gives bounded $h$
by cube enclosure. Taking $w=(1+\log t)^2$ in \eqref{kmterm}
now proves the first assertion since any positive power of
$\log t$ dominates $(1+\log\log t)^m$. In particular the
polynomial bound \eqref{allmom} of Theorem~\ref{convexpower}
and Proposition~\ref{logcriterion} supply a finite exponent $A$
for every convex density basis. This last use of the convex
maximal theorem is the only external input needed to remove
the polynomial-growth hypothesis in the convex application.

If $h(t^2)\lesssim h(t)$, then $h(tw)\lesssim h(t)$ and
\[
 K_m(t)\ge(1+\tfrac12\log t)^{m-1}h(\sqrt t)
          \gtrsim (1+\log t)^{m-1}h(t),
\]
by restricting to $u>1/\sqrt t$. For $m\ge2$ this absorbs the
error in \eqref{kmterm} at the same $w$. Finally under
\eqref{simgoal}, Theorem~\ref{stacks} and
Corollary~\ref{overlapmom} give
$K_m(t)\asymp(1+\log t)^m h(t)$ for large $t$, proving the last
assertion.
\end{proof}

\subsection{A weaker growth assumption for a single cube}

Put $K(t)=K_1(t)$, where $K$ now denotes a function.
The preceding proof split the input according to its size. The
next one uses bands of $K$ instead. This can allow much smaller
changes of argument than \eqref{kmshift} when $K$ grows slowly.

\begin{theorem}[Native differentiation after an independent lift]\label{nativelift}
Suppose that for all sufficiently large $t$,
\begin{equation}\label{slowK}
 K\big(tS(t)\big)\lesssim K(t),\qquad S(t)=(1+\log K(t))^2 .
\end{equation}
Then for every $m\ge1$, $\Phi_{\mathcal P_m}(t)\asymp H_m(t)$
for $t>1$, and $\mathcal P_m$ differentiates its native class.
No native bound for $\B$ is assumed. In particular this applies if
$K(t^2)\lesssim K(t)$ at infinity. Under this stronger condition,
\[
       \Phi_{\mathcal P_m}(t)\asymp t(1+\log t)^{m-1}K(t)
                          \qquad(t>1).
\]
\end{theorem}

\begin{proof}
\emph{One cube.}
Since $S(t)\to\infty$, \eqref{slowK} gives ordinary doubling for
$K$ above one, with the bounded range covered by $K(t)\ge1$.
By \eqref{transhalo} the product halo is comparable to the doubling
gauge $G(t)=t K(\max(e,t))$. To prove the weak estimate use a
finite maximum $M_0$ from the base and write $v=|f|/\lambda$.
We can start with bounded data of bounded support. Set $U=\{M_0v>1\}$
and $V=|U|>0$. Assign each point in $U$ to a maximizing row, breaking
ties by index. The density $g$ of Theorem~\ref{overlaptest} satisfies
\[
 \int_U M_0v=\int vg,\quad \int g=V,\qquad
        \int(g-K(s))_+\le V/s\quad(s\ge e).
\]
The last assertion follows from $q(s)\le K(s)$ in
\eqref{softq}, or by testing on $\{g>K(s)\}$. The rows used
in the assignment lie in $U$ because their averages exceed one,
so $g$ vanishes off $U$.

Partition $v>1/4$ according to the nonempty bands of values
\[
 I_j=\{u>1/4:2^j K(e)\le K(\max(e,u))<2^{j+1}K(e)\},
       \qquad j\ge0.
\]
Let $t_j=\sup I_j<\infty$ and $s_j=D\max(e,t_j)(1+j)^2$.
Here and below $j$ ranges only over nonempty bands, so a
jump of $K$ may skip indices. For a fixed $D\ge1$ we claim
$K(s_j)\lesssim_D 2^j K(e)$.
Indeed choose $u\in I_j$ with $u>t_j/2$. Along the nonempty bands with $j\to\infty$ we have
$u\to\infty$ by local boundedness of $K$. Then
$\log K(u)\ge j\log 2+\log K(e)$, so
$s_j\le C_D u S(u)$. Apply ordinary doubling a bounded number
of times and then \eqref{slowK} to obtain
$K(s_j)\lesssim_D K(u S(u))\lesssim_D K(u)\le 2^{j+1}K(e)$. The remaining finitely many bands have
finite upper endpoints and contribute a fixed constant. It follows that
\[
 \int_{\{v\in I_j\}}vg
    \le C_D\int_{\{v\in I_j\}}G(v)+t_j V/s_j .
\]
Choose $D$ so that the errors sum to at most $V/4$.
The part $v\le1/4$ costs at most $V/4$. Since $V\le\int_U M_0v$,
absorption gives $\int_U M_0v\lesssim\int G(v)$.
Pass to increasing finite maxima as in Theorem~\ref{trans} and
then to general inputs by monotone convergence on the maximal
side. The modular of each truncation is bounded by the original
modular by monotonicity. This gives
\eqref{transmod} for $m=1$. Theorems~\ref{trans} and~\ref{cost}
give the conclusion.

\emph{Several cubes.}
Put $S=S(t)$. Ordinary doubling gives
$K(t/S)\gtrsim K(t)/S^A$ with some constant $A$ for large $t$.
Here $t/S\to\infty$ since doubling bounds $K$ by a power.
Thus $K(t/S)\ge\sqrt{K(t)}$ eventually, so $S(t/S)\gtrsim S$.
Apply \eqref{slowK} at $t/S$ and use ordinary doubling to get
$K(t/S)\asymp K(t)$. By retaining $M_\B\ind_E>S/t$,
\[
 K_m(t)\ge (1+\log S)^{m-1} K(t/S).
\]
On the other hand, splitting at $M_\B\ind_E=1/t$ and expanding
the logarithmic weight up to a constant gives
\[
 K_m(tS)\lesssim_m K_m(t)+(1+\log S)^{m-1}K(tS)
                \lesssim_m K_m(t).
\]
Since $K(t)\le K_m(t)\le(1+\log t)^{m-1}K(t)$ and
$K(t)\gtrsim 1+\log t$, we have
$(1+\log K_m(t))^2\lesssim_m S(t)$. Since $S(t)\to\infty$,
the bound for $K_m(tS)$ first gives ordinary doubling of $K_m$.
A bounded number of doublings now allows the replacement of
$S(t)$ by $(1+\log K_m(t))^2$, so $K_m$ satisfies
\eqref{slowK} with its own function $S$.

Now \eqref{transhalo} gives $\Phi_{\mathcal P_m}(t)\asymp t K_m(t)$.
For $m\ge2$, apply the same formula to the base $\mathcal P_{m-1}$
with one more cube. Writing $J(t)=H_1^{\mathcal P_{m-1}}(t)/t$ for its
normalized one-cube moment, we obtain for $t>2$
\[
    \frac{\Phi_{\mathcal P_m}(t/2)}{t}\lesssim J(t)
          \lesssim\frac{\Phi_{\mathcal P_m}(t)}t .
\]
The first inequality uses the upper estimate in
\eqref{transhalo} at $t/2$ and the second uses its lower estimate
at $t$. Thus $J(t)\asymp K_m(t)$ at infinity, and
$(1+\log J(t))^2\lesssim (1+\log K_m(t))^2$ there.
It inherits \eqref{slowK} by this comparison and doubling.
All intervening products have finite halos by \eqref{transhalo}
and hence are density bases by \eqref{boundedtest}. Thus the
one-cube result applies to $\mathcal P_{m-1}$ without assuming
that this intermediate base differentiates its native class.

Finally $K(t^2)\lesssim K(t)$ implies \eqref{slowK} because
iterating the bound at square roots until reaching a fixed
bounded interval gives $K(t)\lesssim(1+\log t)^A$ for some $A$.
In particular $S(t)\le t$ eventually. Retaining $M_\B\ind_E>1/\sqrt t$
then gives $K_m(t)\ge(1+\tfrac12\log t)^{m-1}K(\sqrt t)$,
which matches the upper bound.
\end{proof}

\subsection{Products with several independent bases}

\begin{theorem}[Convolution of normalized halos]\label{prodconv}
Let $\B_i$ be homothety-invariant BF density bases with doubling
halos $\Phi_i$ for $1\le i\le r$. Assume the native endpoint and
\eqref{simgoal} on every factor. Set
\[
 a_i(k)=2^{-k}\Phi_i(2^k),\qquad
 b_r(N)=\sum_{\substack{k_1+\cdots+k_r=N\\ k_i\ge0}}
                            \prod_{i=1}^r a_i(k_i)
                    \qquad(N=0,1,\ldots).
\]
The independent product has the native endpoint, satisfies
\eqref{simgoal}, and has halo comparable to
$t b_r(\lfloor\log_2^+ t\rfloor)$ for $t>0$, where
$\log_2^+t=\max(0,\log_2t)$. If also
$a_i(2k)\lesssim a_i(k)$ for all $i,k\ge1$, its halo for $t>1$
is comparable to
\begin{equation}\label{prodprofile}
          t(1+\log t)^{r-1}\prod_{i=1}^r\frac{\Phi_i(t)}{t}.
\end{equation}
\end{theorem}

\begin{proof}
Increment the first index to see that $b_r$ is nondecreasing.
Decrementing the first nonzero index costs a bounded factor and
has at most $r$ preimages, so $b_r(N+1)\lesssim b_r(N)$.
Write $G_r$ for the asserted gauge, extended by zero at zero.
For $r=1$ the full weak bound follows from Theorem~\ref{cost}.
For the induction let $A$ be the maximal operator on the first
$r-1$ blocks, acting on $v=|f|/\lambda$. Applying the last factor
to $Av$ dominates the product maximum of $v$.
Discard $Av\le1/2$. Apply the last factor's weak inequality
once, at $1/2$, to the entire remaining function. Split its
input integral $\int_{\{Av>1/2\}}\Phi_r(2Av)$ into shells
$2^{j-1}<Av\le2^j$, $j\ge0$. Use
$\Phi_r(2^{j+1})\lesssim\Phi_r(2^j)$ and then the induction
hypothesis on each superlevel set $\{Av>2^{j-1}\}$ after
discarding $v\le 2^{j-2}$. Fubini as in Theorem~\ref{trans}
bounds the desired volume by a constant times
\[
   \int\sum_{\substack{j\ge0\\2^{j-2}<v}}
                      \Phi_r(2^j)G_{r-1}(2^{2-j}v).
\]
Start with bounded compactly supported inputs. For $2^N\le v<2^{N+1}$,
$N\ge0$, the sum is bounded by
$4v\sum_{j=0}^{N+2}a_r(j)b_{r-1}(N+2-j)
=4v b_r(N+2)\lesssim G_r(v)$. Below one there are at most
two terms and they cost $O(v)$. Increasing truncations give the
full level set as an increasing union at a strict threshold.
Each input cost is at most the untruncated cost.

For a finite dyadic range up to $2^{N_*}$ choose one witnessing
set $E_i$ per factor, with common lower fraction $c>0$.
Let $u_i=M_{\B_i}\ind_{E_i}$. For an integer $b$ with $2^{-b}<c/2$,
use the sets $\{2^{-k}<u_i\le2^{b-k}\}$ at indices $b\le k\le N_*$.
Each has volume at least $(c/2)\Phi_i(2^k)|E_i|$, since the
subtracted strict halo costs at most $2^{-b}$ times that scale
by monotonicity of $\Phi_i(t)/t$. At $k=b$ nothing is subtracted.
For $0\le k<b$ use $E_i$ itself up to a null set, where $u_i=1$
by differentiation of indicators. These indices cost only a
constant in the lower bound, since $\max_i\Phi_i(2^b)<\infty$.
For $u_i>0$ the shell condition requires
$-\log_2 u_i< k\le b-\log_2 u_i$, which allows at most $b$
integers. The first $b$ indices add at most $b$ more. Thus the
multiplicity per factor is at most $2b$.
For $rb<N\le N_*$ take their products for every composition of
$N$. At least one index is at least $b$, so $\prod u_i>2^{-N}$.
The tensor indicator has exactly this product of maximal functions.
Summing volumes with multiplicity at most $(2b)^r$ gives the lower
bound at $2^N$ simultaneously. The input itself suffices on the
fixed remaining range. Doubling and monotonicity interpolate,
and the full weak bound implies finiteness of the indicator halo.
Thus \eqref{boundedtest} gives density and Theorem~\ref{cost}
applies using the two-sided comparison.

Under the additional assumption each summand is bounded by
$\prod_i a_i(N)$, and a constant fraction of the compositions
have all $k_i\ge N/(2r)$ for large $N$. Their summands are
comparable to this upper bound by iteration. Counting compositions
gives \eqref{prodprofile}.
\end{proof}

For example, take the planar dyadic parallelogram bases
$\B_\Omega$ of Solyanik \cite[Theorem 4(b)--(d)]{solyanik}.
They use the dyadic slope intervals meeting $\Omega$, at all
scales, with all translates and dilates of the associated
parallelograms. The slope sets consist of zero together with
either sums of up to $n$ distinct $2^{-i}$, $i\ge1$, or the
sequence $2^{-2^i}$, $i\ge1$. The cited theorem gives the native
estimates and normalized orders $(\log t)^{n+1}$ and
$(\log t)\log\log t$ at infinity, respectively.
To reconcile the conventions, replace each closed parallelogram by
its interior. A dilation by $1+\delta$ about its centre places all
the original observers in the new interior, and the averages of
locally integrable inputs converge as $\delta\downarrow0$.
Conversely the closure retains the average and all interior
observers. Bounded test sets in \cite[(5.1)]{solyanik} give the
same halo by exhaustion of an arbitrary finite-measure set by
bounded parts at a strict threshold. Both stated halo orders give
doubling at infinity and hence globally by normalization and
finiteness. Thus the constant inside the gauge in
\cite[(5.3)]{solyanik} is absorbed by doubling, giving
\eqref{weak} with the original gauge. Truncation extends the
estimate to arbitrary nonnegative inputs.

The square $Q=[-1/2,1/2]^2$ in the cited proof works simultaneously.
Indeed (5.4) there gives volume at least $(\log 2)u V(u)$
at the non-strict threshold $1/(8u)$ for large $u$, where $V(u)$
counts marked vertices up to height $\log_2(u/6)$. Taking $t=16u$
makes the threshold strict, as in (5.9). The counts in (5.10)
and in part (d) give the respective lower bounds
$V(u)\gtrsim (\log u)^{n+1}$ and $V(u)\gtrsim(\log u)\log\log u$.
These bounds and $D_Q(t)\ge1$ on the bounded range prove
\eqref{simgoal}.
Thus $r$ planar factors of the first kind with indices $n_i$,
$s$ of the second kind and $l$ independent cube blocks,
with $r+s+l\ge1$, give the native order
\[
       t(\log t)^{r+s+l-1+\sum_i(n_i+1)+s}
                    (\log\log t)^s\qquad(t\ \text{large}).
\]
This application uses the stated planar results. The convolution
theorem does not require a classification of directions.

\section{Descent through projected measures}\label{descent}

In \cite[Theorems 8.1 and 8.2]{dualitypaper}, the descent theorem
uses uniform two-sided bounds on sections and a containing cylinder.
Here a collective lower estimate replaces the individual lower
bounds. Projection forgets section sizes. Let $\mathcal H$ be a
homothety-invariant BF family of bounded nonempty open sets in
$\R^{d+k}$, and let $\B=\{\pi R:R\in\mathcal H\}$ for
$\pi(x,y)=x$. Write
\[
 A_R=\pi R,\quad R_z=\{y:(z,y)\in R\},\qquad
             \ell_R(z)=\frac{|R_z|}{|R|}.
\]
Then $\pi_\#(k_R\,dx\,dy)=\ell_R\,dx$.
Even when $\pi R=A$ exactly, the latter density may be far from
$k_A$. The correct observation for an input constant in the
transverse variable is
\[
       P_{\mathcal H}g(x)=\sup_{R:\,x\in A_R}
                                 \int |g(z)|\ell_R(z)\,dz .
\]
Its strict superlevel sets are open. Use full transverse translations
of the lifts, as guaranteed by homothety invariance.

\begin{lemma}[Testing on large slabs]\label{slab}
For every nonnegative locally integrable $g$ and $\lambda>0$,
\[
 |\{P_{\mathcal H}g>\lambda\}|
 \le\liminf_{L\to\infty}
 \frac{|\{M_{\mathcal H}(g\otimes\ind_{(-L,L)^k})>\lambda\}|}{(2L)^k}.
\]
\end{lemma}
\begin{proof}
Take a finite list of active projected rows with union $U$ and
let $D$ exceed their upstairs diameters. For each $x\in U$ choose
one such region with a point above $x$. Translate this point in
the transverse direction to any $y\in(-L+D,L-D)^k$. The whole
translated region lies in the slab and has unchanged mean of $g$
there. The active volume is at least $|U|(2L-2D)^k$ when $L>D$.
Take the limit and then exhaust the open union.
\end{proof}

\begin{theorem}[Fractional descent]\label{down}
Suppose the following conditions hold with fixed constants $b,c$.
\begin{enumerate}
\item For each $A\in\B$ and $x\in A$ there are finite probability
mixtures of the densities $\ell_R$ with $x\in A_R$ for which
\[
                \inf_\pi\int(k_A-b\textstyle\sum_R\pi_R\ell_R)_+=0 .
\]
\item Upstairs one has $M_{\mathcal H}\le c M_{\B\otimes\Q_k}$.
For instance it suffices that each $R$ be contained in a cylinder
$A_R\times Q$ of volume at most $c|R|$, or one may use the fractional
condition of Theorem~\ref{duality} with those product rows.
\end{enumerate}
If $\B$ is a density basis whose halo is doubling with lower power
type greater than one, then $\mathcal H$ is a density basis,
$\Phi_{\mathcal H}\asymp\Phi_\B$, and the native endpoint holds
upstairs if and only if it holds downstairs.
\end{theorem}
\begin{proof}
For $0\le g\le N$, integration against any of the mixtures
in (1) gives
\[
 \avg_A g\le bP_{\mathcal H}g(x)
               +N\int(k_A-b\textstyle\sum_R\pi_R\ell_R)_+ .
\]
First take the infimum for this $A,x$, then the supremum in $A$,
and finally let the truncation level increase. This gives
$M_\B g\le bP_{\mathcal H}g$ without any measurable choice of
mixtures. Thus
\[
       \Phi_\B(t)\le\Phi_{\mathcal H}(bt),\qquad
       \Phi_{\mathcal H}(t)\le\Phi_{\B\otimes\Q_k}(ct)
                         \qquad(t>1)
\]
by Lemma~\ref{slab} and the second condition (increase $b,c$ to
at least one). First the second inequality and Corollary~\ref{powers}
give a finite upper bound $\Phi_{\mathcal H}(t)\lesssim\Phi_\B(t)$.
Equation~\eqref{boundedtest} gives density. For $t>b$ the first
inequality gives $\Phi_{\mathcal H}(t)\ge\Phi_\B(t/b)$, bounded
below by a fixed multiple of $\Phi_\B(t)$ by doubling. For
$1<t\le b$ use $\Phi_{\mathcal H}(t)\ge t$ and boundedness of
$\Phi_\B$ on this range.

By Theorem~\ref{cost} and comparability of the two halos,
it remains to compare the weak estimates with gauge $\Phi_\B$.
Given $W_{\mathcal H}(\Phi_\B)$, use $M_\B g\le bP_{\mathcal H}g$
and Lemma~\ref{slab} at level $\lambda/b$. The input integral
upstairs is exactly $(2L)^k\int\Phi_\B(b|g|/\lambda)$.
Divide by the slab volume, pass to the lower limit and use
doubling. Bounded compact truncations suffice, with monotone
convergence for the level sets in the general case.
In the other direction use Corollary~\ref{powers} and the second
condition. Comparable doubling gauges permit the fixed changes of
threshold.
\end{proof}

\subsection{Three ways to use the theorem}
\emph{Coupled lift.}
Take all $A\times Q$ with transverse cube side $\diam A$.
Each projected law is $k_A$, and the second comparison holds with
$c=1$. Thus the density and growth hypotheses on $\B$ in
Theorem~\ref{down} suffice for all its conclusions. In addition,
if $f\ge0$ has infinite upper averages on a set $F$ downstairs,
$f\otimes\ind_{(-1,2)^k}$ has infinite upper averages on
$F\times[0,1]^k$ for this lift. For each shrinking row choose the
transverse cube centred at the observing point. It is eventually
inside $(-1,2)^k$ and the product diameter tends to zero.
This last pointwise assertion uses no growth assumption. If $f$
already has finite native cost downstairs, the growth assumption
ensures that its tensor has finite native cost upstairs.

\emph{Complementary sections.}
For each $A$ divide it by a coordinate hyperplane into open halves
$A_1,A_2$ of equal measure, up to the separating null set.
Fix $0<\varepsilon<1$ for each pair, allowing variation between
pairs. Take concentric cubes $Q'\subset Q$ with $|Q'|=\varepsilon |Q|$,
and both lifts
\[
             R_i=(A_i\times Q)\cup(A\times Q'),\quad i=1,2.
\]
Take all homotheties of these pairs, at least one pair over each
$A$. The projection is exactly $A$ before rescaling,
and $\frac12(\ell_{R_1}+\ell_{R_2})=k_A$ almost everywhere.
The upper comparison holds with $c=2$. On the thin half of each
individual row $\ell_{R_i}/k_A=2\varepsilon/(1+\varepsilon)$.
Thus one may allow $\varepsilon\downarrow0$ across the family
although no uniform positive lower ratio holds for every individual
lift. Fractional reconstruction removes the need to choose a
single representative with good sections.

\emph{Descent of an actual divergent input.}
Under the cylinder enclosure in Theorem~\ref{down}, fix an observer
$(x,y)\in R$. Then
\[
             \avg_R|f|\le c\,\avg_{A_R}
                                  M_{\Q_k}^y f(\cdot,y).
\]
Take $f\in L^p$ with $1<p<\infty$. By the strong cube inequality
and Fubini the transverse maximal function belongs to $L^p$.
If the upper averages of $|f|$ are infinite on a measurable set
of positive measure upstairs, Fubini gives a $y$ for which its
horizontal section has positive measure and
$M_{\Q_k}^y f(\cdot,y)\in L^p(\R^d)$. At each point of this section
the displayed inequality gives infinite upper averages of that
slice downstairs, since projected diameters tend to zero.
One may restrict the slice to a bounded box around a bounded
portion of the bad set.
No lower section bound is needed for this one direction. The
coincidence of the two native growth orders is a separate issue.

\subsection{What can go wrong with projection?}
Take the enlarged rectangles with satellites of Section~\ref{approx} in the last two coordinates,
and form independent products with the interval basis in the first
coordinate. The projection is the ordinary interval basis while the
upstairs Tauberian constant at threshold $1/2$ is infinite.
Indeed, testing on products of an interval with the planar test sets
gives $\Phi_{\mathcal H}(2)=\infty$ for this product family
$\mathcal H$. This example lies outside the finite-halo hypothesis.
Even among density bases, all rectangles in the plane and all squares
project to intervals but have different halo orders.
A measure-space encoding of several coordinates by one coordinate
preserves integration but need not preserve openness, diameters or
the group of allowed copies. Each of these additional properties
has to be justified for a descent of differentiation bases.

\subsection{Lifting a particular counterexample to any higher dimension}

Fix $k\ge1$. Assign to each $A\in\B$ a nonempty set
$\Gamma(A)\subset(0,\infty)$ of transverse side lengths, with
$\Gamma(u+sA)=s\Gamma(A)$ for $u\in\R^d$ and $s>0$. Define
\[
 \mathcal L_\Gamma=\{A\times Q:A\in\B,\ Q\in\Q_k,\
                         \text{side}(Q)\in\Gamma(A)\}.
\]
All transverse translations are included. To ensure that shrinking
rows can be used, assume that some $\ell\in\Gamma(A)$ satisfies
$\ell\le D\diam A$ for each $A$, with $D$ fixed.
Examples include the singleton $\{\diam A\}$, the singleton
$\{|A|^{1/d}\}$, and the independent choice $(0,\infty)$.
The condition holds for the second example by cube enclosure.
This construction is BF and homothety invariant.

\begin{theorem}[Pointwise failure and the native class]\label{anylift}
Let $\B$ be a homothety-invariant BF density basis on $\R^d$
with finite halo. For any of the above lifts into $\R^{d+k}$,
\begin{equation}\label{liftcompare}
        \Phi_\B(t)\le \Phi_{\mathcal L_\Gamma}(t)
                    \le \Phi_{\mathcal P_1}(t)
                    \lesssim_k H_1(2t)\qquad(t>1).
\end{equation}
The lift is a density basis. The following statements separate
the two issues.
\begin{enumerate}
\item Fix a representative of a locally integrable $f$ that is finite at every point. If $f$ fails to differentiate along
$\B$ at points of $F$, the function
$F_f(x,y)=f(x)\ind_{(-1,2)^k}(y)$ fails at every point of
$F\times[0,1]^k$ along $\mathcal L_\Gamma$, with the same
witnessing averages. This includes infinite upper averages.
\item For a given $f$ this tensor belongs to the new native class
exactly when $\int_{\R^d}\Phi_{\mathcal L_\Gamma}(|f|)<\infty$.
Every input in the original native class passes this test if
and only if
\begin{equation}\label{liftcondition}
         \sup_{t>1}\frac{\Phi_{\mathcal L_\Gamma}(t)}{\Phi_\B(t)}
                          <\infty.
\end{equation}
If $\Gamma(A)=(0,\infty)$ and $\Phi_\B$ is doubling, this is
equivalent to $H_1(t)\lesssim\Phi_\B(t)$ for all $t>1$.
\item If the original halo is doubling with lower power type
strictly greater than one, \eqref{liftcondition} holds for
every such choice of $\Gamma$. The base and every one of these
lifts have equivalent native endpoint assertions.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemma~\ref{slab} on indicators gives the first comparison since
each projected density is the normalized density of its base.
Inclusion and Theorem~\ref{trans} give the other inequalities.
$H_1(2t)$ is finite, for example by the layer formula. Apply
\eqref{boundedtest}.

For $x\in F$ choose a sequence $A_j\ni x$ of diameters decreasing
to zero along which differentiation fails. For any fixed
$y\in[0,1]^k$ take a permitted cube $Q_j$ centred at $y$ with
side at most $D\diam A_j$. Then
\[
 \diam(A_j\times Q_j)\le\sqrt{1+kD^2}\,\diam A_j,\qquad
       \avg_{A_j\times Q_j}F_f=\avg_{A_j}f
\]
for all sufficiently large $j$. In particular the same sequence
of discrepancies from $f(x)$ occurs. Only the convergence of
some permitted side to zero along this sequence is used here.
This argument also works for signed inputs.

The lifted native integral is exactly $3^k$ times the integral
in part (2). Both gauges agree with the identity on $[0,1]$,
so \eqref{liftcondition} suffices without any doubling assumption.
If \eqref{liftcondition} fails, choose $t_j>1$
with ratios at least $2^{2j}$. On disjoint subsets of the unit
cube of measures $2^{-j}/\Phi_\B(t_j)$ take the values $t_j$
and put zero elsewhere. This input has finite original cost and
infinite new cost. It proves the necessity for inclusion of
\emph{all} inputs, without asserting that this particular function
is a divergent witness. For independent cubes use
$\Phi_{\mathcal P_1}(t)\asymp H_1(t)$ under doubling, as proved
after Theorem~\ref{overlaptest}. Finally Corollary~\ref{powers}
and Theorem~\ref{down} apply with $b=c=1$.
\end{proof}

The effect of adding $k$ coordinates as one block can be very
different from the effect of adding $k$ independent coordinates.
For example a cube basis has halo comparable to $t$ and lifting it
by one independent cube gives order $t(1+\log t)$, so inclusion
of all native functions already fails here. Theorems~\ref{manycubes}
and~\ref{nativelift} give circumstances in which the lift itself
satisfies its native endpoint regardless of whether the base does.
Thus persistence of the numerical averages alone cannot decide
a native question at nearly linear growth.

\subsection{Which witnesses survive a change of halo?}

Use the notation of Theorem~\ref{anylift} and put
$\Phi=\Phi_\B$, $\Psi=\Phi_{\mathcal L_\Gamma}$.
For a gauge $A$ write $\mathcal N(A)=\{f:\int A(|f|)<\infty\}$.
There are three distinct questions. Does a specified $f$ survive?
Does every $f\in\mathcal N(\Phi)$ survive? Is there at least one
counterexample which survives? The following results give different
tests for these questions.

\begin{theorem}[Fixed amplitude, rescaling and a common witness]\label{survive}
Fix a representative as in Theorem~\ref{anylift}.
For $y\in[0,1]^k$ the set of sequential limits of shrinking averages
of $F_f$ at $(x,y)$ is exactly that for $f$ at $x$, allowing infinite
limits. The equality holds also for averages of absolute deviations
from the point value. For any $c>0$,
\[
     \int\Psi(c|F_f|)=3^k\int\Psi(c|f|).
\]
For each $f\in\mathcal N(\Phi)$ to admit some $c_f>0$ with
$c_f F_f\in\mathcal N(\Psi)$ it is necessary and sufficient that
\begin{equation}\label{rescale}
   \text{for some }0<c\le1,\qquad
       \sup_{t>1}\frac{\Psi(ct)}{\Phi(t)}<\infty .
\end{equation}
For unscaled tensor extension the test uses $c=1$. If $\Psi$ is
doubling these two tests are equivalent.

Let $\Psi_l$, $l\ge1$, be the halos of a finite or countable
list of such lifts, repeating the last in a finite list. Suppose
each $\Psi_l$ is doubling. Put $G_j=\max_{1\le l\le j}\Psi_l$.
The following are equivalent.
\begin{enumerate}
\item A single $f\in\mathcal N(\Phi)$ fails differentiation on
a set of positive measure and all its unscaled tensors are native.
\item For every $j$, $W_\B(G_j)$ fails.
\item For every $j$, $\inf_{\F} a_{G_j}(\F)=0$, over nonempty
finite horizontal lists in \eqref{activation}.
\item There is one nonnegative compactly supported $f$ native
for all these tests, with infinite upper averages almost everywhere
on the horizontal unit cube, hence on each lifted unit cube.
\end{enumerate}
\end{theorem}
\begin{proof}
Every sufficiently small lifted row through $(x,y)$ lies in the
transverse slab and projects to a row of no greater diameter.
The reverse inclusion follows from the choice of short sides in
Theorem~\ref{anylift}. The identity follows by Fubini.
If \eqref{rescale} fails, choose $t_j>1$ with
$\Psi(2^{-j}t_j)\ge 2^{2j}\Phi(t_j)$. Put $f=t_j$ on disjoint sets
of measures $2^{-j}/\Phi(t_j)$ in the unit cube, zero elsewhere.
Then $\int\Phi(f)=1$ while $\int\Psi(cf)=\infty$ for every $c>0$
by taking all sufficiently large $j$. The converse follows by
integration. Doubling absorbs any fixed change of scale.

Each $G_j$ is doubling, has nondecreasing ratio to its argument,
agrees with the identity up to one and dominates $\Phi$.
Consequently the proof of Theorem~\ref{cost} applies to $G_j$
for the equivalence of (2) and (3) and for differentiation under
$W_\B(G_j)$. Indeed the convex minorant and approximation there use
only these gauge properties. A function in (1) has finite
$G_j$-integral for every $j$, proving (2).
For (3) to (4), use \eqref{flood} at height $j$ with cost measured
by $G_j$, diameter cutoff $2^{-j}$ and both errors $2^{-j-2}$.
Multiplication by $2j$ before replication costs only a finite
factor depending on $j$. Write $v_j$ for the bounded outputs of
the construction and take $f=\sup_j v_j$. For fixed $l$ the
first $l-1$ functions have finite $\Psi_l$-cost by bounded support
and boundedness. The remaining costs sum to at most
$\sum_{j\ge l}2^{-j-2}$. The strict halos are left continuous as
in Theorem~\ref{cost}, so the supremum has finite cost. Summability
of the exceptional volumes proves (4), and (4) implies (1).
\end{proof}

There is a useful converse to the witness statement when the base
is negative. In that case \eqref{liftcondition} is also equivalent
to preservation of \emph{every original counterexample} under
unscaled tensor extension. To see necessity, first restrict a bad
input to a large box with a positive-measure set of failure in
its interior. In a disjoint distant unit cube put the disjoint-set
function from the proof of Theorem~\ref{anylift}. The combined
input remains native and has the same local failure inside the
first box, but its tensor has infinite lifted cost. This construction
preserves nonnegativity and infinite upper averages whenever
present in the starting example.

For one lift with doubling halo this gives the exact test
$W_\B(\Psi)$ for the \emph{absence} of any surviving tensor
counterexample. A positive lifted endpoint implies this weak bound
by the slab lemma. For a nondoubling $\Psi$ the fixed-input identity
and the two class tests still apply. Also, if $\Phi$ exceeds every
polynomial bound, every such lift is negative in its own native
class. Indeed $\Psi\ge\Phi$ precludes doubling and
Theorem~\ref{cost} applies upstairs. This last argument may produce
a different witness.

\subsection{A common witness without doubling}

A finite error can be as important as infinite upper averages.
We give the sharp test for the largest error that one input can
produce while paying several, possibly nondoubling, costs. For
increasing finite gauges $G\ge{\rm id}$ with $G(0)=0$ let
\[
 \rho_G(\lambda)=
   \inf_{\F,v}\frac{\int_U G(v)}{|U|},\qquad
 \alpha_G=\sup\{\lambda>0:\rho_G(\lambda)=0\}.
\]
Here $\F$ runs through nonempty finite horizontal lists, $v\ge0$
is bounded, vanishes off $U$, and $\avg_{R_i}v>\lambda$ for every
$i$. The empty supremum is zero. The subscript $G$ measures cost,
while the rows always belong to the homothety-invariant BF basis
$\B$ with finite halo. Since increasing $\lambda$ shrinks the
feasible set, $\rho_G$ is nondecreasing. In particular
$\rho_G(\lambda)=0$ for $0<\lambda<\alpha_G$. For a
locally integrable $f$ write
\[
 \omega_\B f(x)=\limsup_{\substack{x\in R\in\B\\\diam R\to0}}
                  \avg_R |f-f(x)|.
\]

\begin{theorem}[Sharp simultaneous error]\label{sharpcommon}
Let $\Psi_l\ge{\rm id}$, $l\ge1$, be increasing finite gauges
vanishing at zero. Put $G_j=\max_{l\le j}\Psi_l$ and
$\alpha=\inf_j\alpha_{G_j}$. Then every
$f\in\bigcap_l\mathcal N(\Psi_l)$ has $\omega_\B f\le\alpha$
almost everywhere. There exists one nonnegative compactly
supported $f$ in that intersection satisfying
\[
 \limsup_{\substack{x\in R\in\B\\\diam R\to0}}
           \big(\avg_R f-f(x)\big)=\omega_\B f(x)=\alpha
             \quad\text{a.e. on }(0,1)^d ,
\]
including $\alpha=\infty$. In particular, when the list consists
of the original halo and the halos of lifts in
Theorem~\ref{anylift}, $\alpha>0$ is necessary and sufficient for
one horizontal counterexample to survive all the tensor costs.
This last assertion uses the shrinking partners to preserve
averages as well as the modular identity to preserve integrability.
\end{theorem}
\begin{proof}
If $\rho_G(\lambda)>0$, finite exhaustion and truncation give
\[
   |\{M_\B v>\lambda\}|\le \rho_G(\lambda)^{-1}\int G(|v|).
\]
For $\lambda>\alpha$ choose $j$ with $\lambda>\alpha_{G_j}$.
Apply this bound to $w_N=|f|\ind_{\{|f|>N\}}$ for integers $N$.
Since $G_j(|f|)\le\sum_{l\le j}\Psi_l(|f|)$ is integrable,
$\{M_\B w_N>\lambda\}$ decrease to a null set. Outside a single
null set the bounded parts $f\ind_{\{|f|\le N\}}$ have zero
mean oscillation for every $N$, by density and uniform simple
approximation. Thus $\omega_\B f(x)\le M_\B w_N(x)$ for every
$N>|f(x)|$. Taking a sequence $\lambda\downarrow\alpha$ proves
the upper bound when $\alpha<\infty$. Otherwise it is automatic.

For the converse assume $\alpha>0$. Choose positive numbers
$r_j\uparrow\alpha$ with $r_j<s_j'<t_j'<\alpha$ for each $j$,
using finite numbers tending to infinity when appropriate.
Take $\epsilon_j>0$ with $(1+\epsilon_j)r_j<s_j'$.
We construct bounded $v_j$ successively with small
$G_j((1+\epsilon_j)v_j)$-cost. Choose $T_j>\max(1,t_j')$ so large that
$\sum_{i<j}v_i\le\epsilon_j T_j$ everywhere, taking bounded
representatives throughout.
As $\rho_{G_j}(t_j')=0$, replication as in \eqref{flood}
gives bounded $u_j\ge0$ supported in $(-1,2)^d$ with
$M_{\B,2^{-j}}u_j>t_j'$ off a set of measure below $2^{-j}$
in the unit cube. Its $G_j$-cost can be made arbitrarily small.
No continuity of the gauge is needed here. Replication takes a
finite maximum at unchanged amplitudes, so its cost is bounded
by the sum of the costs of the copies.
The part below or equal to $(1+\epsilon_j)T_j$ has maximal
function above $t_j'-s_j'$ on a set of measure at most
\[
 \frac{\Phi_\B((1+\epsilon_j)T_j/(t_j'-s_j'))}
      {(1+\epsilon_j)T_j}\int u_j
\]
by \eqref{boundedtest}. Having chosen $T_j$, make this bound
and the cost at most $2^{-j}$. Set
\[
 v_j=(1+\epsilon_j)^{-1}u_j
              \ind_{\{u_j>(1+\epsilon_j)T_j\}} .
\]
Then $M_{\B,2^{-j}}v_j>r_j$ outside exceptions of summable
volume in the cube. Also
$\int G_j((1+\epsilon_j)v_j)\le2^{-j}$. At each point where
$v_j>0$ we have $v_j>T_j$, whence
$\sum_{i\le j}v_i\le(1+\epsilon_j)v_j$.

Set $f=\sum_j v_j$. Since $G_j\ge{\rm id}$ we have
$\sum_j\int v_j\le\sum_j2^{-j}<\infty$. Redefine $f$ on the
null set of divergence. As each nonzero term exceeds one,
almost every point has a last nonzero summand if any. Split according to this last index.
For fixed $l$ the part with last index below $l$ is bounded with
bounded support, and on the other parts the $\Psi_l$-cost sums to
at most $\sum_{j\ge l}2^{-j}$. This is the step that avoids
doubling. For almost every $x\in(0,1)^d$ all finite partial
sums differentiate and all sufficiently late stages succeed at
$x$, by summability of the exceptional volumes. For any fixed
$N$ use a successful row at stage $j>N$ and the inequality
$f\ge\sum_{i\le N}v_i+v_j$ almost everywhere on that row. Pass first to the upper limit in $j$
and then let $N\to\infty$. This gives the asserted signed lower
bound. If $\alpha=0$, take $f=0$.
\end{proof}

\begin{theorem}[One witness in every dimension at superpolynomial growth]
\label{allfast}
Suppose the finite halo $\Phi$ admits no polynomial upper bound.
There is a single compactly supported $f\ge0$ with
$\int\Phi(f)<\infty$ and signed upper error at least one almost
everywhere on the unit cube. For \emph{every} finite product of
independent cube blocks of dimensions $k_1,\ldots,k_m$, put
$k=\sum_{b=1}^m k_b$. The tensor $f\otimes\ind_{(-1,2)^k}$ has
finite native cost, and its signed upper error at $(x,y)$ equals
that of $f$ at $x$ for $y\in[0,1]^k$. The same conclusions hold
for every subfamily with all transverse translations and the
following property. For every sequence $A_i\ni x$ with
$\diam A_i\to0$, there are products in the subfamily with first
factors $A_i$ and all transverse sides tending to zero.
One exceptional set in the original variables works
for all these choices simultaneously.
\end{theorem}
\begin{proof}
List the base halo and all the independent product halos, one for
each finite tuple of positive integer dimensions. For each finite
maximum $G_j$ of this list, $D>1$ and maximum number of blocks
$M\ge1$ (enlarge it to one if needed), one has for $t>1$
\begin{equation}\label{smalldilation}
 \frac{G_j(t)}t\lesssim_{j,D}
 h(Dt)+\int_1^{Dt}h(v)(1+\log(Dt/v))^{M-1}\,\frac{dv}v.
\end{equation}
Here $h(t)=\Phi(t)/t$. To see why $D$ can be arbitrarily close to
one, use the proof of \eqref{itercube} with $m$ blocks and
$b=D^{1/m}$. In the last weak $(1,1)$ bound discard values at
most $\lambda/b$ and use threshold $\lambda(1-1/b)$ on the
remainder. At the induction step integrate the preceding
distribution from $\lambda/b$ up to $b^{m-1}|h_0|$ for each input
value $|h_0|$, including the boundary term at $\lambda/b$.
Integrating $(1+\log^+(|h_0|/s))^{m-2}\,ds/s$ on this interval
costs $O_{m,b}((1+\log^+(|h_0|/\lambda))^{m-1})$ when nonempty.
Thus the cutoff is $\lambda/D$ in place of $\lambda/2^m$.
Apply this to $h_0=M_\B^x\ind_E$ with $\lambda=1/t$.
On the retained set the weight is bounded by
$L_m(Dt h_0)$. Layer integration from one, using
$L_m'(w)\le m(1+\log w)^{m-1}$ above one, gives a boundary
term $D h(Dt)$ after division by $t|E|$. The remaining term is at most
\[
 \frac1t\int_1^{Dt}L_m'(w)\Phi(Dt/w)\,dw
 \le mD\int_1^{Dt} h(v)(1+\log(Dt/v))^{m-1}\,\frac{dv}{v},
\]
by $v=Dt/w$. This proves \eqref{smalldilation} for the products.
For the base use $\Phi(t)\le\Phi(Dt)$.

For each $a>1$ we claim $\sup_{t>1}\Phi(at)/G_j(t)=\infty$.
Otherwise fix $1<D<a$ and put $u(x)=h(e^x)$, $\delta=\log(a/D)$.
By \eqref{smalldilation}, for $x>\log D$,
\[
 u(x+\delta)\le C\left(u(x)+
           \int_0^x u(y)(1+x-y)^{M-1}\,dy\right).
\]
Choose $A>0$ with
$C(1+\int_0^\infty e^{-Av}(1+v)^{M-1}dv)<e^{A\delta}$.
The bound $u(x)\le K e^{Ax}$ on $[0,\log D+\delta]$ now extends
by induction on intervals of length $\delta$ to all $x\ge0$.
This contradicts the growth hypothesis.

Choose an indicator within a factor two of the supremum for
$\Phi(at)$. By finite exhaustion take rows active at $1/(at)$
whose union $U$ has measure at least $\Phi(at)|E|/4$. Then
$v=t\ind_{E\cap U}$ has all row means strictly above $1/a$ and
$\int_U G_j(v)/|U|\le4G_j(t)/\Phi(at)$. The unbounded ratio
gives $\rho_{G_j}(1/a)=0$. Hence $\inf_j\alpha_{G_j}\ge1$. Apply
Theorem~\ref{sharpcommon} and the pointwise argument of
Theorem~\ref{survive}. Every stated restriction has no larger
halo than its independent product. The argument uses a countable
list of dominating costs and requires no union of exceptional
sets over menus.
\end{proof}

The number one in Theorem~\ref{allfast} cannot be increased
uniformly, by the exponential example below. The result concerns
one common input. It does not require the ratio
\eqref{liftcondition}, and it includes rapidly growing halos for
which a doubling argument is unavailable.

\subsection{An upper bound without changing the argument of the halo}

Replacing $t$ by $2t$ can invalidate an exponential comparison.
The following estimate keeps the final comparison at $t$.
For sharp oscillation we will instead use a change of argument
by a factor arbitrarily close to one.
\begin{theorem}[Subtraction at a variable threshold]\label{unshifted}
For all the lifts of Theorem~\ref{anylift},
\begin{equation}\label{subthreshold}
  \Phi(t)\le\Psi(t)\le C_k\inf_{s>t}
       \frac{\displaystyle\int_1^s\Phi(v)\,dv/v^2}{1/t-1/s},
              \qquad t>1.
\end{equation}
In particular, if $\Phi(t)\asymp\exp(a t^\nu)$ at infinity,
$a,\nu>0$, then $\Psi\asymp\Phi$. This conclusion persists through
any fixed finite number of further cube lifts.
\end{theorem}
\begin{proof}
Let $u=M_\B^x\ind_E\le1$ on the product. An active lifted row
gives $M_{\Q_k}^y u>1/t$. Since $u\le 1/s+(u-1/s)_+$,
the transverse weak $(1,1)$ estimate and Fubini bound the active
volume by
\[
 \frac{C_k}{1/t-1/s}\int (u-1/s)_+
 \le\frac{C_k |E|}{1/t-1/s}\int_{1/s}^1\Phi(1/w)\,dw .
\]
Use the slice convention of Theorem~\ref{trans}. The lower estimate
is \eqref{liftcompare}. For large $t$ take $s=(t^\nu+1)^{1/\nu}$.
Then $1/t-1/s\asymp t^{-1-\nu}$ and
$\int_1^s\Phi(v)\,dv/v^2\lesssim e^{a s^\nu}s^{-1-\nu}$.
For the latter bound differentiate $e^{a v^\nu}v^{-1-\nu}$
above a fixed large number. The compact remaining range follows
by monotonicity and finiteness. Iterate the comparison.
\end{proof}

\begin{corollary}[Sharp error for lower power type greater than one]\label{exptransfer}
Let $\Phi=\Phi_\B$ have lower power type $p>1$ above one.
For a basis $\mathcal A$ denote by $e(\mathcal A)$ the least
$a\in[0,\infty]$ such that $\omega_{\mathcal A}f\le a$ almost
everywhere for every native $f$. Then for every finite independent
cube product and every homothety-invariant restriction
$\mathcal L$ as in Theorem~\ref{allfast},
\[
                  e(\mathcal L)=e(\B).
\]
One nonnegative compactly supported horizontal native input
attains this value as its signed upper error almost everywhere
on the unit cube, simultaneously with all its unscaled slab
extensions on the corresponding lifted unit cubes. In particular
the native endpoints are equivalent. No doubling is required.

More generally, for the two comparisons of
Theorem~\ref{down} with $b,c\ge1$,
\[
           (bc)^{-1}e(\B)\le e(\mathcal H)\le bc\,e(\B).
\]
In the exponential case $\Phi(t)\asymp e^{t-1}$ above one,
a horizontal upper bound of one for the mean oscillation of
every $f$ with $e^{|f|}$ locally integrable passes to all the
stated cube lifts. A native line witness attaining one almost
everywhere on the unit interval attains one by tensor extension
almost everywhere on each lifted unit cube.
\end{corollary}

\begin{proof}
For clarity write $\rho_G^{\mathcal A}$ and $\alpha_G^{\mathcal A}$
for the tests of Theorem~\ref{sharpcommon} with rows from
$\mathcal A$. That theorem with a single gauge gives
$e(\mathcal A)=\alpha_{\Phi_{\mathcal A}}^{\mathcal A}$ and
shows that $e(\mathcal A)=0$ is equivalent to the native endpoint.
Also $\rho_G^{\mathcal A}(\lambda)>0$ is equivalent to a
fixed-height bound
\[
       |\{M_{\mathcal A} v>\lambda\}|\lesssim_\lambda\int G(|v|).
\]
For the reverse implication use the fact that the whole union
of a feasible list lies in the strict level set. A weak constant
$C$ therefore forces $\rho_G^{\mathcal A}(\lambda)\ge 1/C$.
It suffices throughout to prove such bounds for bounded nonnegative
inputs of bounded support. Use the truncations
$\min(|v|,N)\ind_{(-N,N)^d}$ in the relevant dimension.
Their strict level sets increase to the desired level set, while
their costs are bounded by the original cost. This argument
works even at jumps of $G$.

\emph{Keeping the gauge fixed.}
For one transverse cube maximal operator $N$ and any
$0<\gamma<1$, $\delta>0$, we have
\begin{equation*}
       \int_{\{\gamma Nv>\delta\}}\Phi(\gamma Nv)
                   \lesssim_{\gamma,\delta}\int\Phi(v).
\end{equation*}
Indeed, the term $\Phi(1)|\{\gamma Nv>\delta\}|$ is controlled by
weak $(1,1)$ on slices. For $s>\Phi(1)$ put
$u_s=\inf\{u\ge1:\Phi(u)>s\}$. If $\Phi(\gamma Nv)>s$, then
$Nv\ge u_s/\gamma$. Discarding $v\le u_s$ leaves a maximal
average strictly above $(\gamma^{-1}-1)u_s/2$. Thus
\[
       |\{\Phi(\gamma Nv)>s\}|
            \lesssim_\gamma u_s^{-1}\int_{\{v>u_s\}}v.
\]
For a value $a>1$, on $2^{-j-1}a\le u_s<2^{-j}a$ one has
$s<\Phi(2^{-j}a)$, including when the gauge jumps. Hence
\[
 a\int_{\{s>\Phi(1):\,u_s<a\}}\frac{ds}{u_s}
    \le \sum_{j\ge0:\,2^{-j}a>1} 2^{j+1}\Phi(2^{-j}a)
    \lesssim \Phi(a)
\]
by lower power type. Layer integration and Tonelli prove the claim.

Suppose a fixed-height bound at $\eta>0$ holds with gauge $\Phi$
on a base $\mathcal A$. For $\lambda>\eta$ choose
$\eta/\lambda<\gamma<1$ and $\delta=\gamma\lambda-\eta$.
The product maximal function is bounded by $M_{\mathcal A}^x Nv$.
If it exceeds $\lambda$, then
\[
 M_{\mathcal A}^x\big(\gamma Nv\ind_{\{\gamma Nv>\delta\}}\big)>\eta .
\]
Slice in the original variables and apply the preceding integral
bound. This gives the fixed-height bound at $\lambda$ on the
product with the \emph{same} gauge. By inserting finitely many
intermediate heights it holds on $\mathcal P_m$ for every
$\lambda>e(\B)$.

\emph{Paying for the actual halos.}
For every $D>1$ and $t>0$,
\[
 \Phi(t)\le\Phi_{\mathcal L}(t)\le \Phi_{\mathcal P_m}(t)
                                      \lesssim_{D,m}\Phi(Dt),
\]
where constants may depend on the block dimensions and the
base. The first comparison follows from the slab test, since
every horizontal row occurs and all transverse translations are
available. Indeed a given row can be placed first in a sequence
shrinking to any one of its points, so the partner hypothesis
applies to that row as well. For the last, use \eqref{smalldilation}, whose proof
by layer integration works for every finite halo before any
superpolynomial hypothesis is invoked. Apply
$h(v)\lesssim (v/(Dt))^{p-1}h(Dt)$ on $1\le v\le Dt$.
The remaining integral is bounded by a constant times
$\int_0^1 x^{p-2}(1+\log(1/x))^{m-1}\,dx<\infty$.
In particular the fixed-height bound just proved gives
$e(\mathcal L)\le e(\B)$.

List $\Phi$ and the countably many independent product halos as
in Theorem~\ref{allfast}. For each finite maximum $G_j$ and
each $D>1$ we have $G_j(v/D)\lesssim_{j,D}\Phi(v)$.
Scaling each horizontal test input down by $D$ gives
\[
 \rho^{\B}_{G_j}(\lambda/D)\lesssim_{j,D}
                                  \rho^{\B}_\Phi(\lambda).
\]
Letting $D\downarrow1$ proves $\alpha^{\B}_{G_j}\ge e(\B)$.
The opposite inequality follows from $G_j\ge\Phi$.
Theorem~\ref{sharpcommon} now supplies the common witness.
Its slab extensions have finite cost by the product upper bounds
on the restricted halos. All their signed upper errors agree
pointwise at interior transverse observers by the shrinking
partners in Theorem~\ref{allfast}. Indeed, all sufficiently small product
rows give horizontal averages, and every shrinking horizontal
sequence can be realized with transverse cubes centred at the
observer and eventually contained in the slab. Hence the same
horizontal exceptional set works for this witness for all menus.
This proves the equality and simultaneous assertion, including
infinite error.

\emph{Fractional descent.}
Under the comparisons of Theorem~\ref{down}, the slab test
and the independent upper bound give
\[
       \Phi(t/b)\le\Phi_{\mathcal H}(t)
                  \le\Phi_{\mathcal P_1}(ct)\lesssim_D\Phi(cDt)
                 \qquad(t>0,\ D>1).
\]
For $t\le b$ the lower bound follows from
$\Phi_{\mathcal H}(t)\ge t$. In particular the upstairs halo
is finite. At height $bc\lambda$ with $\lambda>e(\B)$, use
$M_{\mathcal H}\le c M_{\mathcal P_1}$ and the fixed-gauge
bound on $\mathcal P_1$ for $v/b$. We obtain
\[
 |\{M_{\mathcal H}v>bc\lambda\}|\lesssim_\lambda
       \int \Phi(v/b)\le\int\Phi_{\mathcal H}(v).
\]
This proves the upper estimate. Conversely take
$\lambda>e(\mathcal H)$. Use $M_\B\le bP_{\mathcal H}$ and
Lemma~\ref{slab} on $v/(cD)$ at height $\lambda$. The fixed-height
bound upstairs, divided by the transverse volume, gives
\[
   |\{M_\B v>bcD\lambda\}|\lesssim_\lambda
          \int\Phi_{\mathcal H}(v/(cD))\lesssim_D\int\Phi(v).
\]
For each such $D,\lambda$ this gives
$e(\B)\le bcD\lambda$. Only in this numerical inequality do we
let $D\downarrow1$ and $\lambda\downarrow e(\mathcal H)$. No
uniform bound on the weak constants as $D\downarrow1$ is needed.
An infinite upper bound requires no limiting argument.

Finally the exponential order has lower power type $p>1$
for any fixed $p>1$, since $e^{(v-1)t}\gtrsim_p v^p$ for
$v,t\ge1$. By Theorem~\ref{unshifted} the lifted halos have the same
exponential order, so the local assertion follows by cutting
off on larger boxes. Theorem~\ref{unshifted} and the pointwise
tensor identity in Theorem~\ref{survive} give the assertion for
a specified line witness.
\end{proof}

\subsection{An obstruction to descent with sparse transverse scales}

Write $\mathcal P_m$ for the independent lift of
Theorem~\ref{trans}. Consider a subfamily $\mathcal L\subset
\mathcal P_m$ with the following property. For each horizontal
$A\in\B$ there are nonempty sets $\Gamma_b(A)$,
$1\le b\le m$, of permissible transverse side lengths.
The family contains every $A\times Q_1\times\cdots\times Q_m$
with $\operatorname{side}(Q_b)\in\Gamma_b(A)$, at every transverse
location. For each fixed $b$ suppose either
$\inf\Gamma_b(A)=0$ for every $A$, or
$\sup\Gamma_b(A)=\infty$ for every $A$. No common sequence
and no bound on the gaps is imposed. For the numerical tests
only, $\mathcal L$ may be any such BF family, even without
homothety invariance or arbitrarily small rows.

\begin{theorem}[Sparse transverse scales]\label{sparsevertical}
For measurable $f$ and $\lambda>0$,
\[
  T_m(f,\lambda)\lesssim_m
   \sup_F\frac{|\{M_{\mathcal L}(f\otimes\ind_F)>\lambda\}|}{|F|},
\]
where $F$ ranges over products of bounded finite unions of open
cubes in the transverse spaces, of positive measure. Consequently
\[
   H_m(t)\lesssim_m \Phi_{\mathcal L}(t)
      \le\Phi_{\mathcal P_m}(t)\lesssim H_m(2^m t)
         \qquad(t>1).
\]
For any doubling gauge $G$ as in Theorem~\ref{trans},
$W_{\mathcal L}(G)$ and $W_{\mathcal P_m}(G)$ are equivalent.
If $\Phi_\B$ is doubling, the two lifted halos are comparable to
$H_m$ above one and the native assertions are equivalent whenever
$\mathcal L$ is homothety invariant. Under the same doubling
hypothesis, for one block the finiteness of the cost of every
unscaled native tensor is equivalent to $H_1(t)\lesssim\Phi_\B(t)$.
\end{theorem}

\begin{proof}
Fix a finite list $A_i$ and an integer $N\ge1$. In one transverse
block of dimension $k$ choose lengths $\ell_{ij}\in\Gamma_b(A_i)$,
$j=0,\ldots,N$, with
\[
     1000k\max_i\ell_{i,j-1}<\min_i\ell_{ij}\qquad (1\le j\le N).
\]
Choose them backwards from $N$ if lengths approach zero, and
forwards from zero if lengths are unbounded. Let $F_N$ be an open cube
of side $D>2\max_i\ell_{iN}$. For each $j\ge1$ choose a dyadic
subdivision length $w_j$ of $D$ with
\[
     2\max_i\ell_{i,j-1}< w_j <
                         \min_i\ell_{ij}/(100k).
\]
Work downwards. In every component cube of $F_j$ use the partition
into cubes of side $2w_j$ and retain half of the $2^k$ children of
each such cube, chosen by the first coordinate. Their interiors form
$F_{j-1}$. All partitions are exact up to null faces, since the
lengths divide the preceding component sides dyadically.
Indeed, writing $w_{N+1}=D$, we have
$2w_j<\ell_{ij}<w_{j+1}/2$ for $1\le j\le N$ and
$\ell_{i0}<w_1/2$. Thus $|F_j|=2^j |F_0|$, and each parent cube of side $2w_j$ in
$F_j$ has final density $2^{-j}$ of $F_0$.

For almost every $y\in F_j$ a cube through $y$ of side $\ell_{ij}$
can be put inside its component cube. When $j\ge1$, complete
parent cubes in that test cube fill at least the fraction
$(1-4w_j/\ell_{ij})^k>1/2$. Consequently its mean of $\ind_{F_0}$
is greater than $2^{-j-1}$. When $j=0$ the mean is one.

Use this construction separately for each transverse block,
writing $F_{bj}$ for the sets and $F=\prod_bF_{b0}$. At $x$
let $u$ be the largest horizontal average of $|f|/\lambda$ among
the listed rows containing $x$, with empty maximum zero. Suppose
first $1<u\le2^N$ and choose a maximizing index $i$. Put
$J=\max(0,\lfloor\log_2 u\rfloor-m)$.
Every tuple of nonnegative indices $j_b$ summing to $J$ gives
success over $\prod_b F_{b j_b}$ at the strict threshold
$\lambda$. Indeed, if $J=0$ all transverse means are one,
and otherwise their product exceeds $2^{-J-m}\ge1/u$.
Replace each $F_{bj}$ by $F_{bj}\setminus F_{b,j-1}$, using empty
$F_{b,-1}$. The resulting products are disjoint, and each has
measure at least $2^{J-m}|F|$. There are
$\binom{J+m-1}{m-1}$ such tuples, giving a total measure
$\gtrsim_m |F| L_m(u)$. For $u>2^N$ use the same computation at
$2^N$ in place of $u$. Integrating in $x$ gives
\[
 \int_{\{u>1\}} L_m(\min(u,2^N))\,dx
 \lesssim_m
 \frac{|\{M_{\mathcal L}(f\otimes\ind_F)>\lambda\}|}{|F|}.
\]
First take the supremum over $F$ on the right. For a fixed
finite list let $N\to\infty$ and use monotone convergence on
the left. Then exhaust the countable family of
Theorem~\ref{trans} by finite lists, using monotone convergence
again at the strict cutoff. This gives $T_m(f,\lambda)$.
The transverse sets may change at both steps.

Testing on indicators and applying Theorem~\ref{trans} proves
the comparisons. For general data the integral of the tensor
gauge is exactly $|F|\int G(|f|/\lambda)$, so the converse weak
estimate follows from \eqref{transmod}. Under doubling of
$\Phi_\B$, $H_m(2t)\lesssim_m H_m(t)$ as proved after
Theorem~\ref{overlaptest}, with constants also depending on the
doubling bound. When $\mathcal L$ is homothety invariant,
translated arbitrarily small copies exist at every point.
Finiteness now gives density by \eqref{boundedtest}, and
Theorem~\ref{cost} gives the native equivalence. The assertion
on tensor costs follows from the disjoint-set argument of
Theorem~\ref{anylift}, which uses no shrinking assumption.
\end{proof}

In particular an arbitrarily lacunary sequence of transverse sides
through every row gives the same growth as a fully independent
lift under doubling. For example, if we drop homothety invariance
and take exactly the one-block menu $[1,\infty)$ over every $A$,
the comparisons of maximal estimates hold but no row shrinks to
a point. A singleton choice can behave differently.
For example, if $\B$ has weak type $(1,1)$, the one-block lift
with side $\diam A$ has bounded ratio of diameter to the
appropriate root of volume by Lemma~\ref{perbasis}, hence linear
halo. Every sparse lift above with one transverse block has halo
of order $t(1+\log t)$ in this example, by the layer formula and
the fixed cube lower test in Theorem~\ref{manycubes}.

\subsection{Descent at the original cost by averaging over dilations}

Suppose now that $\B$ is convex. The estimate
$\Phi(st)\lesssim\Phi(s)\Phi(t)$ for $s,t>1$ in
\cite[Theorem 1.1, equation (2)]{convexpaper} gives ordinary doubling.
Doubling controls the changes of threshold. In the argument
with nonempty assignments we will also use containment of a
row in its dilates about interior points. Write $h(t)=\Phi(t)/t$ and fix $m\ge1$. For
$n\ge1$ set
\[
 a_n=64(n+1)^2 2^n,\qquad s_n=2^{2n}a_n,\qquad
 d_n=\frac{\Phi_{\mathcal P_m}(s_n)}
             {s_n n^{m-1}h(2^n)} .
\]
The denominator uses the \emph{horizontal} cost. The factor
$d_n$ measures the additional volume the proof has to recover
before the product estimate can descend.

For a list $\F=(R_i)$ use $U,\mu,g_i$ from Section~\ref{finite},
$U_J=\bigcup_{i\in J}R_i$, and $g_\pi=\sum_i\pi_i g_i$.
At each $n$ give nonempty sublists nonnegative weights $\lambda_J$
with $\sum_J\lambda_J\ind_{U_J}\le1$. Choose $z_{Ji}\in R_i$ and
\[
 W_{Jij}\subset P_{Jij}=z_{Ji}+2^{j/d}(R_i-z_{Ji}),\qquad
 i\in J,\quad 0\le j\le n .
\]
Require the measurable $W_{Jij}$ to be disjoint in $(i,j)$ for
each fixed $J$. The entire choice may depend on $n$. Define
\[
 b_{in}=\frac1{d_n|U|}
       \sum_{J\ni i}\lambda_J\sum_{j=0}^n 2^{-j}|W_{Jij}|.
\]
Thus $b_{in}$ is the normalized mass available to row $i$ at this
level. It need not be bounded by one. Here $g_i$ are densities
relative to $\mu$, so $\int_E g_i\,d\mu=|E\cap R_i|/|R_i|$.

\begin{theorem}[An adaptive descent test]\label{descentassign}
For every nonempty finite list choose one probability vector
$\pi$ for all levels $n\ge1$. The weights, centres and assigned sets
may vary with $n$. Constants must be independent of the list and
of $n$. A sufficient condition for the native endpoint is that, with
one uniform $C\ge1$, the assignments can be made so that
\begin{equation}\label{assoutputs}
                         \pi_i\le C b_{in}\quad(i,\ n\ge1).
\end{equation}
More generally, set $q_{in}=\min(\pi_i,C b_{in})$ and
$D_n=\sum_i(\pi_i-q_{in})g_i$. The exact condition is the
existence of a uniform $C$ and choices as above with
\begin{equation}\label{adaptivecharge}
       \sum_{n\ge1}2^n\int_U
          (D_n-C h(2^n))_+\,d\mu \le 1/16
                   \qquad\text{on every finite list}.
\end{equation}
In particular one can leave the part of the density below the
indicated height unassigned. Ordinary doubling is the only
growth hypothesis on the halo. For the geometric argument we
use the inclusions $R_i\subseteq P_{Jij}$ supplied by convexity.
For a general homothety-invariant BF basis with doubling halo,
the criterion with \emph{all assignments empty} still characterizes
the native endpoint.
\end{theorem}
\begin{proof}
For $E\subset U$ set $p_i=|E\cap R_i|/|R_i|$. For $i\in J$ and
$p_i>1/a_n$, the function $u_J=M_\B\ind_{E\cap U_J}$ satisfies
on $W_{Jij}$
\[
                u_J\ge2^{-j}p_i,\qquad s_n u_J>2^n .
\]
Indeed convexity gives $R_i\subset P_{Jij}\in\B$ and
$s_n u_J>2^{2n-j}\ge2^n$. Consequently the logarithmic factor
in $L_m(s_n u_J)$ is at least $(n\log 2)^{m-1}$.
Disjointness for each fixed $J$ and Theorem~\ref{trans} give
\[
 n^{m-1}\sum_{\substack{i\in J\\p_i>1/a_n}}
     p_i\sum_{j=0}^n2^{-j}|W_{Jij}|
 \lesssim_m \frac{T_m(\ind_{E\cap U_J},1/s_n)}{s_n}
 \lesssim \frac{\Phi_{\mathcal P_m}(s_n)}{s_n}|E\cap U_J|.
\]
Weight and sum. Division by $d_n n^{m-1}|U|$ cancels the
transverse cost. Indeed $\sum_J\lambda_J |E\cap U_J|\le |E|$
and $q_{in}\le C b_{in}$ on the indices just estimated. For clarity, the identity used to normalize the left
side after summing is
\[
 \sum_J\lambda_J\sum_{\substack{i\in J\\p_i>1/a_n}}
       p_i\sum_{j=0}^n2^{-j}|W_{Jij}|
       =d_n |U|\sum_{i:\,p_i>1/a_n}p_i b_{in}.
\]
The other indices contribute at most $1/a_n$ to
$\sum_i q_{in}p_i$ since $\sum_i q_{in}\le1$. We get at the \emph{original} order
\begin{equation}\label{paidpart}
          \sum_i q_{in}p_i\le 1/a_n+C' h(2^n)\mu(E).
\end{equation}
For the remaining density the integral on $E$ is at most
$C h(2^n)\mu(E)+e_n$, where $e_n$ is the integral in
\eqref{adaptivecharge} before multiplication by $2^n$. Adding
\eqref{paidpart} and taking the supremum over measurable $E\subset U$
yields
\[
 \int_U\big(g_\pi-(C+C') h(2^n)\big)_+\,d\mu\le 1/a_n+e_n .
\]
For an input $f$ admissible in
\eqref{activation} take $E=\{2^{n-1}< f\le2^n\}$, $n\ge1$.
For $\{1/4<f\le1\}$ use the estimate at $n=1$ once more.
The part below or equal to $1/4$ costs at most $1/4$. Since
$\sum_{n\ge1}2^n/a_n+1/a_1=(\pi^2/6-1)/64+1/512<1/16$ and $\sum 2^n e_n+e_1\le3/32$,
doubling gives
\[
        1\le\int_U f g_\pi\,d\mu
                 \le \tfrac12+C''\int_U\Phi(f)\,d\mu .
\]
Apply Theorem~\ref{cost}. In \eqref{assoutputs} the residual
$D_n$ is zero, proving the first assertion.

For necessity there is a useful stronger conclusion. We may use
empty assignments, that is, $\lambda_J=0$ for all $J$ and hence
$D_n=g_\pi$. By the minimax argument of
Proposition~\ref{nativeprofile} with the convex minorant
$G(t)=\int_0^t\Phi(v)\,dv/v$, choose $\pi$ with
$\int f g_\pi\,d\mu\le B$ for $\int G(f)\,d\mu\le1$,
$f\ge0$. Scaling down by $\max(1,\int G(f)\,d\mu)$ gives
\[
            \int_U(fg_\pi-B\Phi(f))\,d\mu\le B
\]
for every bounded nonnegative $f$. Choose the maximizing value
pointwise from $\{0\}\cup\{2^l:1\le l\le N\}$. Taking increasing limits gives
\[
 \int_U\sup_{l\ge1}2^l(g_\pi-Bh(2^l))_+\,d\mu\le B.
\]
Pointwise the sum over $l$ with $2B$ in place of $B$ is bounded
by four times this supremum. Indeed, up to the last positive
term use the geometric sum of $2^l g_\pi$ and at that index the
original difference is at least $g_\pi/2$. Apply this first to
finite sums. For an integer $r$ choose $C$ so that
$C h(2^n)\ge2B h(2^{n+r})$ for every $n$, possible by doubling.
Then the sum in \eqref{adaptivecharge} is at most $4B\,2^{-r}$.
Fix $r$ large enough. The same vector works for all $n$ and any
further assignments only reduce the residual.
\end{proof}

The necessity proof gives a criterion using just the horizontal
densities. The extra content of \eqref{paidpart} is a way of
verifying the difficult part of that criterion by \emph{indicator}
estimates in higher dimension. It does not use an upstairs weak
estimate for general inputs. With all assignments empty the sufficient direction starts
directly from $D_n=g_\pi$, so neither the expanded rows nor
convexity are used. Convexity alone has not supplied the
uniform residual bound in \eqref{adaptivecharge}.

For fixed centres, weights and $n$, the possible vectors dominated
by $b_{in}$ admit an explicit finite dual. For example,
\eqref{assoutputs} holds at this $n$ if and only if for every
$c_i\ge0$,
\[
 \sum_J\lambda_J\int
       \max_{\substack{i\in J\\0\le j\le n}}
         c_i 2^{-j}\ind_{P_{Jij}}
       \ \ge\ \frac{d_n |U|}{C}\sum_i c_i\pi_i.
\]
Indeed split the Boolean atoms of the expanded sets into assigned
parts using nonatomicity. The attainable vectors form a compact
convex downward closed subset of the nonnegative orthant. Its
support function, after multiplication by $d_n |U|$, is the left
side by assigning each atom to a maximizing index. Separation gives
the equivalence.

Under \eqref{starreg}, $d_n\lesssim n$. This follows from
\eqref{transhalo}, $K_m(v)\le(1+\log v)^{m-1}K_1(v)$ and
$K_1(v)\le(1+\log v)h(v)$, since $\log s_n\asymp n$ and
$h(2^m s_n)\lesssim h(2^n)$. Suppose in addition that
\eqref{starpackhyp} holds with $P_i=R_i$, so the members of
each weighted sublist have a common point in the original rows.
These two hypotheses together supply \eqref{assoutputs}. In the ray cone assigned to $i$ take the
difference between the $j$th and $(j-1)$st expansions of $R_i$
about the common centre, $1\le j\le n$. Its volume is at least
$2^{j-1}|W_{Ji}|$ in the notation of that proof. These pieces
are disjoint across both indices. Summing in $j$ supplies the
factor $n$. The weights and the probability vector are precisely
those used in Theorem~\ref{starpack}.

\subsection{Why paying for every row by expansion fails}

\begin{theorem}[A planar obstruction]\label{gridpacking}
For all open axis-parallel rectangles in the plane the native
endpoint holds, but neither the packing hypothesis
\eqref{starpackhyp} for any fixed enclosure ratio nor the pure
assignment condition \eqref{assoutputs} for any fixed $m$ holds
uniformly. For the latter conclusion the sublists, weights and
centres may change at every scale.
\end{theorem}
\begin{proof}
The endpoint is Corollary~\ref{powers} with two interval factors.
Take an integer $N\ge5$ and radix $q=N^2$. On the unit square use
the first $N$ digits of its coordinates in orders
$X_1,\ldots,X_N$ and $Y_N,\ldots,Y_1$, respectively. All $2N$
digits are independent and uniform, ignoring the grid boundaries.
Define
\[
 E_i=\{X_i\equiv Y_i\pmod N\},\qquad
                    w=N^{N-1}\ind_{\bigcap_i E_i}.
\]
Use as level $i$ rows all open grid rectangles fixing
$X_1,\ldots,X_i,Y_N,\ldots,Y_i$ and satisfying $E_i$.
Every row has area $a=q^{-N-1}$, their union has area
$1-(1-1/N)^N\ge1-e^{-1}$, and $\int w=1/N$.
On a given row the remaining $N-1$ conditions each have conditional
probability $1/N$ independently, so $\int_R w=a$.
For intersecting rows at levels $i<l$,
\[
             \int_{R_i\cap R_l} w\le aN^{-(l-i)}.
\]
Indeed under normalized $w$ on $R_i$ the $l-i$ additional
horizontal digits are independent with $N$ choices apiece,
since their partners are fixed.

Consider any sublist $J$ using $r_J$ different levels. By taking
one row per represented level and subtracting pair intersections,
\begin{equation}\label{levellow}
    \int_{U_J}w\ge a r_J\left(1-\sum_{v\ge1}N^{-v}\right)
                     \ge a r_J/2 .
\end{equation}
If $J$ admits a common centre and enclosures of area at most $Ba$,
it has at most $M_B$ rows per level for a constant depending only
on $B$. Indeed an enclosure star-shaped about $z$ contains the
segments from $z$ to the rectangle. A triangle on a vertical side,
approximated from within, bounds the horizontal distance of $z$
from that side by $2B$ times the width. The analogous estimate
holds vertically. Counting the possible left and lower endpoints
on each grid, one may take $M_B=(\lceil4B\rceil+2)^2$. Thus $|U_J|\le 2M_B\int_{U_J}w$. Summing under
the input constraint in \eqref{starpackhyp} yields
$V\le 2M_B/N$, which proves the first obstruction. It applies
even to nonconvex star-shaped enclosures.

For pure assignment take an arbitrary $J$. For fixed $N$ all
rectangles at one level have the same sides $u,v$ with $uv=a$.
The $j$th dilates of that level about any permitted centres lie
in a box of sides $1+2^{1+j/2}u,1+2^{1+j/2}v$, since all centres
lie in the unit square. Thus their union has area at most
$9\cdot2^j a$ once $2^{j/2}\min(u,v)\ge1$. This holds for every
level for $j\ge j_0(N)$. The finitely many earlier indices cost
at most a finite $K_N$, independent of $J,n$ and the centres,
by summing the volumes of the dilated rows. Hence
\[
       \sum_{i\in J}\sum_{j=0}^n2^{-j}|W_{Jij}|
                    \le K_N+9(n+1)a r_J .
\]
The input constraint gives $\sum_J\lambda_J\le1/a$ by integrating
on the unit square and $\sum_J\lambda_J a r_J\le2/N$ by
\eqref{levellow}. But $d_n\asymp_m n$ by the halo orders for
two and $m+2$ independent cube factors in Corollary~\ref{powers}.
Summing \eqref{assoutputs} in $i$ would therefore imply
\[
             c_m n |U|/C\le K_N/a+18(n+1)/N.
\]
First let $n\to\infty$ with the list fixed, then let $N\to\infty$.
This is impossible.
\end{proof}

For these same lists it is easy to see where the adaptive
criterion saves the estimate. Take $\pi_i=a$ for every individual
row (there is total row area one). Then $g_\pi=|U|\sum_{i=1}^N
\ind_{E_i}$ almost everywhere on $U$, and
$\int_U e^{g_\pi}\,d\mu\le |U|^{-1}(1+(e-1)/N)^N$ is uniformly
bounded. Since $(u-v)_+\le e^{u-v}$ and $h(2^n)\gtrsim n$,
the left side of
\eqref{adaptivecharge} with no assignments is bounded by
$C_0\sum_{n\ge1}2^n e^{-c C n}$, as small as desired for large
$C$. The obstruction is to requiring all the mass to be assigned,
even on atoms whose densities already have adequate tails. It is
not a counterexample to convex native differentiation.

\subsubsection*{How much mass can be assigned?}
There is a version of the example with sharp bounds at \emph{finite}
$N$ and $n$. Use the same radix and change just the digit condition to
\[
          E_i=\{\lfloor X_i/N\rfloor=\lfloor Y_i/N\rfloor\}.
\]
The previous proof still applies. Conditional on either digit
there are $N$ choices for its partner, now consecutive. For this
list, uniformly for $N\ge5$ and $n\ge1$,
\begin{equation}\label{gridrate}
 \sup_{\rm assignments}\sum_i b_{in}\asymp_m \frac1N+\frac1n.
\end{equation}
The same order holds for the supremum of $\sum_i q_{in}$ at
$\pi_i=a$ with fixed $C\ge1$, allowing dependence on $C$.
Here the sums are over individual rectangles.

To prove the upper bound fix $J$ and $j$, put $s=2^{j/2}$ and
partition the digit range into consecutive groups of $\lfloor s\rfloor$
digits, allowing a shorter last group. At level $i$ put rows in
the same class if they agree on
$X_1,\ldots,X_{i-1},Y_N,\ldots,Y_{i+1}$ and on the groups of
$X_i,Y_i$. Choose one row of $J$ per occupied class. Let $M$
be the total number chosen and $T$ the sum of their indicators.
For a chosen level-$i$ row, a chosen row at level $l>i$ with
positive intersection in $w\,dx$ has at most
\[
                 N^{l-i-1}(2+2N/s)
\]
possibilities. Indeed $Y_l$ is already fixed, as are the higher
$Y$ digits. Each of $X_{i+1},\ldots,X_{l-1}$ has $N$ choices,
and the $N$ consecutive choices of $X_l$ meet at most
$2+N/\lfloor s\rfloor$ groups. The intersection bound in the
proof of Theorem~\ref{gridpacking} gives
\[
 \int Tw=aM,\qquad
 \int T^2w\le aM\big[1+2(N-1)N^{-1}(2+2N/s)\big].
\]
Cauchy--Schwarz on $U_J$ implies
$aM\lesssim(1+N/s)\int_{U_J}w$.
The level-$i$ rectangles of one class lie in a block of sides at
most $su,sv$. Their expansions at this $j$ fit in a box of sides
$3su,3sv$ regardless of the centres. Disjointness thus gives
$\sum_{i\in J}2^{-j}|W_{Jij}|\le9aM$, with $i$ now indexing rows.
Weighting and using $\int w=1/N$ gives a bound
$O(1/N+2^{-j/2})$. Sum over $j$ and divide by
$d_n|U|\asymp_m n$.

For one lower bound take the full list with weight one and
partition $U$ at $j=0$ among rows containing each point. This
gives total $1/d_n$. For another, use singleton lists of weight
$1/N$ and assign the nested expansion shells, including the
original row at $j=0$. At most $N$ original rows cover any point.
The resulting total is $(1+n/2)/(N d_n |U|)$, since the sum of
all row areas is one. In both choices every $b_{in}\lesssim_m a$,
so truncation at $\pi_i=a$ loses at most a fixed factor.
This proves \eqref{gridrate}. At $N=n$ every probability vector
therefore leaves mass at least $1-O_m(C/n)$ unassigned at this
level. Nevertheless the equal-area vector satisfies
\eqref{adaptivecharge} at \emph{all} levels, by the exponential
moment calculation above. Total mass and mass above the prescribed
height can behave very differently.

\subsection{Two limits on preservation of additional structure}

The next observation applies even when the price of lifting a
single input is unchanged. Knowing all the lifted indicator
operators recovers general inputs downstairs.

\begin{theorem}[Separation by a transverse interval]\label{detectfunctions}
Let $\B_i$ act on the same $\R^d$, and let $\mathcal L_i$ be
cube lifts for the same splitting $\R^d\times\R^k$, $k\ge1$, 
with arbitrary nonempty side menus and all transverse translations.
If $M_{\mathcal L_1}\ind_E\le M_{\mathcal L_2}\ind_E$ almost
everywhere for every bounded measurable $E$, then
$M_{\B_1}h\le M_{\B_2}h$ almost everywhere for every measurable $h$.
The pointwise version holds as well.
\end{theorem}
\begin{proof}
Truncate and normalize to $0\le h\le1$ of bounded support. If the
claim fails, choose $a>b$, a row $A\in\B_1$ with $\avg_A h>a$,
and a positive-measure set $F\subset A$ where $M_{\B_2}h\le b$.
This uses rational levels and a countable subcover of the open
union of successful rows. In the pointwise version use a single
offending observer. Choose an allowed side $l$ over $A$ and put
\[
 E=\{(z,v):l(1-h(z))<v_1<l,\ |v_i|<2l\ (2\le i\le k)\}.
\]
Take $-\epsilon l<y_1<0$, $|y_i|<l/4$ for $i\ge2$, with
$0<\epsilon<\min(1,a-b)$. Every interval through $y_1$ meets
$(l(1-h(z)),l)$ in a fraction at most $h(z)$ of its length.
Indeed, with left endpoint $a_0<0$ and right endpoint $b_0>0$
the fraction is
$(\min(b_0,l)-l(1-h(z)))_+/(b_0-a_0)$.
It is nondecreasing up to $b_0=l$ and nonincreasing thereafter,
with maximum $lh(z)/(l-a_0)\le h(z)$. Thus every second lift has mean at most $b$
at the indicated observers above $F$. The first lift can use the
interval $(-\epsilon l,(1-\epsilon)l)$ and the other intervals
of length $l$ centred at zero. The fraction is $(h(z)-\epsilon)_+$,
giving mean greater than $b$. This separates the two maximal
functions on a set of positive measure, or at the prescribed
horizontal point in the pointwise version.
\end{proof}

In particular the two bases in \cite[Theorem 1.1]{exact} cannot
both be taken to higher dimensions by these lifts while preserving
equality of all indicator operators. Their full maximal operators
differ even modulo null sets. Otherwise the smaller basis's full
weak bound would apply to the larger basis and contradict the
stated divergence. This argument concerns equality of the
\emph{operators}. Two scalar halo functions can still agree.
The extra cuts in all coordinates in \cite[Lemma 1.2]{exact}
address a stronger problem than lifting a single negative example.

\begin{proposition}[Separated stages under translations]\label{stageonly}
In this proposition only, omit dilation invariance. Suppose the
base consists of all ordinary cubes and translates of shapes in
nonempty stages $j\ge1$. Each stage-$j$ shape lies in $(0,\lambda_j)^d$
and is a finite union of open axis-parallel boxes whose sides are at
least $\delta_j>0$. Assume $\lambda_j\downarrow0$ and
$\lambda_{j+1}\le\delta_j$. Form the upstairs basis from ordinary
cubes and the stage shapes times cubes of side $\lambda_j$, with
all translations. Then
\[
    \Phi_\B(t)\le\Phi_{\mathcal L}(t)
             \le C_{d,k}\Phi_\B(t)\qquad(t>1).
\]
For finite halos this preserves the entire native class under
tensor extension and preserves its shrinking averages at interior
transverse observers.
\end{proposition}
\begin{proof}
The lower slab argument uses only translations. For one stage and
a finite active list with union $V$, replace $E$ by $E\cap V$.
For a transverse observer $y$ use
\[
 h_y(z)=\min\left(1,\lambda_j^{-k}
        \int_{y+(-\lambda_j,\lambda_j)^k}\ind_{E\cap V}(z,v)\,dv\right).
\]
Every active row through $y$ projects to a row active on $h_y$ at
the same threshold. On the positive-measure atoms of this finite
horizontal list within its union realize the integrals of $h_y$
by an indicator using nonatomicity. Thus the section of $V$ has
volume at most $\Phi_\B(t)\int h_y$. This bound can be integrated
without making a measurable selection of indicators. Fubini gives
$|V|\le2^k\Phi_\B(t)|E\cap V|$.

For a finite list in several stages, retain at each stage all
rows missing all previously retained stages. The retained unions
$V_j$ are pairwise disjoint. Each rejected row meets some $V_j$
and lies in its sup-norm $\lambda_{j+1}$-neighbourhood up to
boundary. Enlarging $V_j$ in this way multiplies volume by at most
$3^{d+k}$, by expanding successively in each coordinate. Every
nonempty component interval of each slice has length at least
$\delta_j$ and retains this property in the unexpanded directions.
Sum the one-stage estimates on $E\cap V_j$ and add the ordinary
cube bound $C_{d+k}t|E|$. Exhaust the active union.
A shrinking sequence either uses cubes or has stage index tending
to infinity along its noncube terms, since each fixed finite
prefix has a positive minimum side. The tensor identity follows
in both directions. Finiteness gives density by \eqref{boundedtest}.
\end{proof}

This covers the separated line masks in
\cite[Theorem 2.1]{translationpaper}. There the shortest normalized
box size may be taken to be the mesh, smaller than the added
interval, and the next scale is smaller than that mesh times the
present scale. Thus even the nondoubling example transfers without
a change of argument. The proposition makes no assertion about
the optimal leading coefficient, or about closing the family under
arbitrary dilations.

\subsection{Application to Euclidean counterexamples}
Fix $1<p<\infty$. Assume a line basis with $\Phi(t)\asymp t^p$
above one and a compactly supported $L^p$ witness with infinite upper
averages almost everywhere on the unit interval, as reported in
\cite{goel}. For every $d\ge2$ the coupled lift with $k=d-1$
has a comparable halo and the displayed tensor witness diverges
almost everywhere on the unit cube. This deduction uses just one
bad dimension. The line prototypes yield finite unions of boxes
if they are finite unions of intervals.

Consequently, for a fixed $p>1$, existence of a homothety-invariant
BF density basis with this halo and this kind of witness in
\emph{every} finite dimension is equivalent to existence on the
line. The reverse implication simply selects dimension one.
It offers no procedure for projecting a given higher-dimensional
example.

If instead one starts with the reported simply connected planar
examples, take an independent cube factor for $d>2$ and then the
analytic exhaustion of Section~\ref{approx}. Corollary~\ref{powers}
and \eqref{inner} give the native class and the pointwise transfer.
This is the application of \cite{structure}.
For a separate construction see \cite[Theorem 7.1]{finitepaper}. The planar starting
point is useful because it supplies topology that a disconnected
line example does not provide by inner exhaustion.
The all-dimensional construction reported in \cite{exact} supplies
a different route, with equality on finite-height tests. These
applications state explicitly which conclusions require external
Euclidean constructions.

\subsection{Non-power halos on the line and in products}\label{twomechanisms}

The examples below use the cited existence and geometric estimates
as inputs. We verify the transfer, indicating when the proof uses
information about specific rows. Put $L(t)=1+\log^+t$ for $t>0$
and $L(0)=1$. Order $A$ means two-sided comparability to $A$
above one. A halo is \emph{non-power} if it is incomparable in
this two-sided sense with every single power $t^s$. This concerns
growth at infinity. Only the range $t>1$ is used in these comparisons.
At smaller arguments the native halo remains linear.

\emph{A logarithmic factor already on the line.}
The starting basis has an order different from every power when
$\beta\ne0$ in the following corollary.

\begin{corollary}[All real logarithmic corrections]\label{allbeta}
Fix $p>1$ and $\beta\in\R$. For any negative basis with halo of
order $t^p L(t)^\beta$ every cube lift in Theorem~\ref{anylift}
has this same order, and every native counterexample survives
without rescaling. In particular a single line example suffices
for every prescribed higher dimension, with the same $\beta$.
\end{corollary}
\begin{proof}
For $t,v\ge1$ the ratio $L(vt)/L(t)$ belongs to $[1,1+\log v]$.
Hence for $1<s<p$ the growth ratio of the actual halo is bounded
below by a constant times
$v^p(1+\log v)^{-|\beta|}\gtrsim v^s$, and doubling follows from
the upper ratio at $v=2$. Use Theorem~\ref{anylift}.
The line input for all these parameters is
\cite[Theorem 3.4]{dualitypaper}. More generally it suffices that the halo be comparable above
one to a gauge $\Gamma$ satisfying, for some $1<P\le Q<\infty$,
\[
 v^P\lesssim \Gamma(vt)/\Gamma(t)\lesssim v^Q\qquad(v,t\ge1),
\]
as in \cite[Theorems 1.1 and 8.1]{dualitypaper}. These bounds
are uniform in both variables.
If the given witness works for every infinite subselection, the
tensor is independent of that subselection. No intersection of
uncountably many full-measure sets is needed when a common set
of bad points is supplied.
\end{proof}

For $\beta\ne0$ the quotient $t^{p-s}L(t)^\beta$ tends to
zero or infinity for every $s$, according to the sign of $p-s$
and, at $s=p$, the sign of $\beta$. Yet $\log\Phi(t)/\log t$
tends to $p$. Thus a non-power halo can have a limiting power
index. A concrete line example has $p=2,\ \beta=1$.

Even the index need not exist. Take the other example in
\cite[Remark 3.5]{dualitypaper}, of order
\[
        A(t)=t^{p+\eta\sin(\log(1+\log t))},\qquad
          0<2\eta<p-1,\quad t\ge1.
\]
The derivative of $\log A(e^u)$ lies in $[p-2\eta,p+2\eta]$
for $u>0$, since the term from differentiating the sine has
magnitude at most $\eta u/(1+u)$. This gives doubling and
lower power type greater than one. By Theorem~\ref{anylift}
every admissible cube lift has the same order. Its lower and
upper limits of $\log\Phi(t)/\log t$ are $p-\eta$ and $p+\eta$,
as is seen by taking successive extrema of the sine.

\emph{A logarithmic factor created by the product.}
In \cite[Theorem 1.1]{nonpower} the line factors have pure power
order $t^p$ with $p>2$. Their independent $r$-fold product has
order $t^pL(t)^{p(r-1)}$. In particular
$p=\log(3/2)/\log(9/8)>2$ gives the planar order $t^p L(t)^p$.
The extension \cite[Theorem 9.1]{dualitypaper} uses special
line factors of orders $t^p L(t)^{\beta_i}$ with $p>1$ and
$\beta_i\ge0$. It gives a negative density basis of order
\[
        t^p L(t)^B,\qquad
        B=\sum_{i=1}^r\beta_i+p(r-1).
\]
The term $p(r-1)$ occurs even when all the $\beta_i$ vanish.
The same cited theorem gives one input with infinite upper
averages throughout the closed unit cube simultaneously for
its infinite subselections. We give a proof below for more
general line hypotheses.
Theorem~\ref{prodconv} assumes positive factors. It does not
compute this negative product.

\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\toprule
Construction & $d=1$ & $d=2$ & $d=3$\\
\midrule
Non-power already on the line
 & $t^p L^\beta$ & $t^p L^\beta$ & $t^p L^\beta$\\
Non-power created by critical products
 & $t^p$ & $t^p L^p$ & $t^p L^{2p}$\\
Non-power first appearing in dimension three
 & $t^p$ & $t^p$ & $t^p L^p$\\
\bottomrule
\end{tabular}

\smallskip
Two-sided orders for $t>1$, $p>1$, $\beta\ne0$ and $L=1+\log t$.
\end{center}

In the first row the logarithm comes from the one-dimensional
geometry in \cite[Theorem 3.4]{dualitypaper}. Use ordinary
intervals for the next factors. In the second row every new
coordinate is an independent copy of the special power line
of \cite[Theorem 9.1]{dualitypaper}. In the third row insert
an ordinary interval before the second special line.

\emph{The first non-power dimension can be prescribed.}
Fix a line basis from \cite[Theorem 9.1]{dualitypaper}
with $\beta_i=0$ and a set $J\subset\mathbb N$ containing $1$. In position $i$ use that
basis if $i\in J$ and the ordinary interval basis otherwise.
Allow all independent choices. The first $d$ coordinates give
a negative basis with halo of order
\[
      t^p L(t)^{p(r_d-1)},\qquad r_d=|J\cap\{1,\ldots,d\}|.
\]
Indeed reorder the coordinates, form the critical product on
the $r_d$ special factors and adjoin the ordinary factors by
Corollary~\ref{allbeta}, one at a time. Coordinate permutations
preserve volumes, diameters and averages. Projecting the resulting
family onto the first $e<d$ coordinates recovers exactly the family
defined at $e$, by independence. More generally every coordinate
projection retains precisely the factors in those positions.
Taking $J=\{1,m\}$ for any integer $m\ge2$ gives
\[
 \Phi_d(t)\asymp
 \begin{cases}
   t^p,&1\le d<m,\\
   t^p(1+\log t)^p,&d\ge m .
 \end{cases}
\]
Compatibility here concerns the families of rows. In this
example an input failing differentiation on a set of positive
measure in dimension $m-1$ cannot remain native after extension
by a nonempty bounded open interval at step $m$.
Indeed finite cost upstairs would give the original input finite
$t^pL(t)^p$-cost above one and finite $L^1$-norm. The lower
basis has halo of order $t^p$, so Proposition~\ref{sectionloss}
with $b=0$ and $\delta=p>p-1$ gives differentiation downstairs.
This argument includes the intervening ordinary factors.

For $\beta=p$ the first two rows have the same planar order
$t^p L(t)^p$. Their first coordinate projections have orders
$t^p L(t)^p$ and $t^p$, respectively.
In the first row the same failing line input extends by tensors
through every step. In the second, when $r\ge2$, dividing the
product halo by the first factor's halo gives a ratio tending to
infinity. The disjoint-set test in Theorem~\ref{anylift}, which
uses only the two costs, excludes preservation of the full class.
Proposition~\ref{sectionloss} says more. A line witness failing on
a set of positive measure cannot even be extended by a bounded
slab indicator as a native witness for the critical product.
Ordinary interval factors may be added after the critical product
is formed.

\subsubsection*{A product formula including decreasing corrections}
We extend the product argument of \cite[Section 9]{dualitypaper}.
Measuring thresholds by inverse gauges allows decreasing corrections
and unequal power indices. The same calculation gives a sharp test
for whether any divergent input of a projection survives at the
full cost.

Let $\Gamma_i$, $1\le i\le r$, be continuous, equal to $t$ up to
one and such that for common $1<P\le Q<\infty$,
\[
       v^P\le\Gamma_i(vt)/\Gamma_i(t)\le v^Q\qquad(v,t\ge1).
\]
Set $b=3/2$ and choose $a>b^{P/(P-1)}$. For integers $n\ge0$
and nonempty $I\subseteq I_*=\{1,\ldots,r\}$ put
\[
 F_i(n)=\frac1{\Gamma_i^{-1}(a^n)},\qquad
 F_I(n)=\sum_{\substack{l_i\ge0,\ i\in I\\\sum_{i\in I}l_i=n}}
                  \prod_{i\in I}F_i(l_i),\qquad F=F_{I_*}.
\]
The sum is over integers. Use homothety-invariant BF families
$\mathcal A_i$ of bounded open sets on the line. We require the
following two inputs.
\begin{enumerate}
\item The line halo satisfies $\Phi_i(t)\lesssim\Gamma_i(t)$ for $t>1$.
\item For every sufficiently large integer $N$, there is a row
$G_i\subset(0,1)$ with $z_i\in G_i$, $z_i>c>0$, and disjoint
measurable pieces $P_{i,l}\subset G_i$, $0\le l\le2N$, with
\[
       y\asymp a^{-l}\quad(y\in P_{i,l}),\qquad
           |P_{i,l}|/|G_i|\gtrsim F_i(l).
\]
All constants are independent of $N$ and $l$.
\end{enumerate}
These are external geometric inputs for the lines of
\cite[Theorems 1.1 and 3.1]{dualitypaper}. More precisely take
a sequence of good rows as in Section 3 there, or any infinite
subsequence. The indicator estimate of Section 3.1 gives (1).
To verify (2), suppress $i$. By \cite[(10)--(11)]{dualitypaper},
$\Gamma(v_j)/v_j=b^j$, $w_j=1/\Gamma(v_j)$, $w_0=1$ and
$b^{-P/(P-1)}\le w_{j+1}/w_j<b^{-1}$. Choose the first $j$
with $w_j\le a^{-l}$. Then $a^{-l-1}<w_j\le a^{-l}$, so
the indices increase strictly. Use a good row deeper than
the last index. Its nonterminal band at $j$ lies at distance
comparable to $w_j$ from zero and has relative mass comparable
to $1/v_j\asymp F_i(l)$. The row meets $(3/4,1)$.

\begin{productresult}[Independent products of the prescribed lines]\label{inverseproduct}
Write $\Phi_I$ for the product halo on $I$ and
$D_I(n)=\sup_{s\ge n}F_I(s)$, over integer $s$. Then
\[
  D_I(n)\asymp F_I(n),\qquad
       \Phi_I(1/D_I(n))\asymp a^n\qquad(n\ \text{large}).
\]
This determines the halo up to constants. For $v,t\ge1$,
\[
       v^P\lesssim\Phi_I(vt)/\Phi_I(t)
                       \lesssim_\epsilon v^{Q+\epsilon}
                              \quad(\epsilon>0).
\]
Every such product is a negative density basis. There exists a
compactly supported nonnegative native input with infinite upper
averages at every point of the closed unit cube. For fixed gauges, $a$
and coordinate set one input works simultaneously for all
these products. The line constants may vary with the product.
The upper estimate at $1/D_I(n)$ uses only the first line
hypothesis.
\end{productresult}
\begin{proof}
Relabel so that $I=I_*$. For $n,k\ge0$,
\[
 a^{-k/P}F(n)\le F(n+k)\le
       \binom{k+r-1}{r-1}a^{-k/Q} F(n).
\]
For the lower bound add $k$ to the first index. For the upper
bound distribute $k$ units among the indices in every possible
way. Every final tuple is counted at least once. Indeed one
can remove units from its entries until precisely $n$ remain.
For $l,j\ge0$ the inverse inequalities give
\[
 a^{-j/P}\le F_i(l+j)/F_i(l)\le a^{-j/Q}.
\]
Multiplying these bounds for the increments gives the claim. The upper factor is
bounded by $C_\epsilon a^{-k/(Q+\epsilon)}$. This proves the
envelope comparison. Both shift bounds hold also for the
envelope by taking suprema. In particular the envelope is
positive and finite, decreases to zero, and satisfies
$D_{I_*}(n+1)\ge a^{-1/P}D_{I_*}(n)$. It may have repetitions.
For each large height use the last index whose threshold is
at or below that height.

\emph{Upper estimate.}
If $0<|V|<\infty$ and $|E|\le a^{-n}|V|$, then
$\avg_V M_i\ind_E\lesssim F_i(n)$, where $M_i$ acts in just
the $i$th coordinate. Indeed, integrate the distribution bound
from Fubini. Below $s_0=F_i(n)$ use the trivial bound and for
$s_0<s<1$ use $\Gamma_i(1/s)\le (s_0/s)^P a^n$ and $P>1$.

Starting at $\ind_E$, $0<|E|<\infty$, iterate in separate
coordinates as in Theorem~\ref{trans}. Its countable
approximation argument gives measurability of the slice maxima.
The average of the
iterate for $I$ on any set of volume $a^n|E|$ is $O(F_I(n))$.
To see the induction step let $0\le u\le1$ be the previous
iterate and set $H_j=u^*(a^j|E|)$, $E_j=\{u>H_j\}$, using
$u^*(v)=\inf\{s\ge0:|\{u>s\}|\le v\}$. The average bound
implies the same bound on the rearrangement by taking subsets
of strict level sets. We have $|E_j|\le a^j|E|$ and
\[
          u\le H_n+\ind_{E_0}+\sum_{j=1}^n H_{j-1}\ind_{E_j},
\]
by the first strict exceedance. For a new coordinate $i$, the
average of $M_i u$ is therefore bounded by a constant times
\[
 F_I(n)+F_i(n)+\sum_{j=1}^n F_I(j-1)F_i(n-j)
                  \lesssim F_{I\cup\{i\}}(n)
\]
since the first two terms are bounded by the extreme terms of the
new convolution and $F_I(j-1)\le a^{1/P}F_I(j)$. This proves the
induction. The product maximal function is bounded by the iterate
by successive averaging. To justify a common exceptional set,
use the countable lists of Theorem~\ref{trans} in each factor.
On their products the iterated bound follows by Fubini outside a
common null set. Approximate each factor in symmetric difference,
retaining the given interior observer, to recover the supremum on
bounded inputs. At $n+k$ the average bound is strictly
less than $F(n)$ for a fixed large $k$, by exponential decay
of the upper shift factor. If the strict level set at $F(n)$
had measure at least $a^{n+k}|E|$, a subset of precisely that
measure would have average strictly above $F(n)$, a contradiction.
Thus $\Phi_{I_*}(1/F(n))\le a^{n+k}$ for large $n$. This also bounds
the halo at $1/D_{I_*}(n)$, and gives finiteness at every level
and density by \eqref{boundedtest}.

\emph{Lower estimate.}
Write $\Pi(y)=\prod_i y_i$ on the positive orthant. Put
\[
 V_N=\{x\in(0,c/2)^r:a^{-N-1}<\Pi(x)<a^{-N}\},\qquad
 E_N=\{y\in(0,1)^r:\Pi(y)<a^{-2N}\}.
\]
Their volumes are comparable to $a^{-N}N^{r-1}$ and
$a^{-2N}N^{r-1}$. In variables $u_i=-\log_a y_i$ the volume
element is $(\log a)^r a^{-\sum u_i}\,du$. Integrate this weight
against the derivative in $s$ of the simplex volume
$(s-ru_0)_+^r/r!$ for $u_i>u_0$, $\sum u_i<s$, with a fixed
shift $u_0$ for the first set.

For each $x\in V_N$ take $R_x=\prod_i (x_i/z_i)G_i$ through $x$.
On the corresponding product pieces with $\sum_i l_i=s$,
$\Pi(y)\asymp a^{-N-s}$. For $s=N+C_0$ with $C_0$ a fixed
large integer these disjoint pieces lie in $E_N$. Their relative
volumes sum to at least $c_1 F(N+C_0)\gtrsim F(N)$.
It follows that $\Phi_{I_*}(C_1/F(N))\gtrsim a^N$ for a fixed
$C_1$ chosen for strict success. Take $N=n-k$ with fixed $k$
large enough that $C_1 D_{I_*}(n)\le F(n-k)$.
Indeed the upper shift bound gives
$D_{I_*}(n)\le C_\epsilon a^{-k/(Q+\epsilon)}F(n-k)$.
Thus monotonicity gives the required lower bound
$\Phi_{I_*}(1/D_{I_*}(n))\gtrsim a^{n-k}\asymp a^n$.

The numbers $t_n=1/D_{I_*}(n)$ increase to infinity and
$c_\epsilon a^{k/(Q+\epsilon)}\le t_{n+k}/t_n\le a^{k/P}$.
If $t_n\le t<t_{n+1}$ and $t_j\le vt<t_{j+1}$, then $j\ge n$.
By monotonicity, the halo ratio is comparable to $a^{j-n}$
and $a^{-1/P}t_j/t_n\le v\le a^{1/P}t_j/t_n$. Hence
\[
                 v^P\lesssim a^{j-n}\lesssim_\epsilon v^{Q+\epsilon}.
\]
These estimates first apply above a fixed threshold $t_0'>1$.
When $1\le t<t_0'\le vt$ apply them from $t_0'$ to $vt$,
using $1\le\Phi_{I_*}(t)\le\Phi_{I_*}(t_0')$ and
$1/t_0'\le t/t_0'\le1$. When $vt<t_0'$ all ratios are bounded.
Finally $1/F(n)\ge t_n$, so monotonicity and the upper
estimate already proved at $1/F(n)$ give
$\Phi_{I_*}(1/F(n))\asymp a^n$.

\emph{Failure at the product cost.}
In the unit cube use the shells
\[
 A_s=\{y\in(0,1)^r:|-\log_a\Pi(y)-(N+s)|\le C_2\},
                         \qquad 0\le s\le N .
\]
Take $C_2$ fixed large enough to include the dilated pieces of
index sum $s$ for every $x\in V_N$. The shells have bounded
overlap and $|A_s|\lesssim a^{-s}|V_N|$ by the same simplex
calculation. For any $u_s\ge0$ we thus have
\[
    \avg_{R_x}\sum_{s=0}^N u_s\ind_{A_s}
                          \gtrsim\sum_{s=0}^N u_s F(s).
\]
Choose $u_s=K/(NF(s))$ for $\lceil N/2\rceil\le s\le N$
and zero elsewhere. A fixed large $K$ gives all averages
strictly above one. For large $N$ each nonzero $u_s$ exceeds
one, since $F(s)$ decays exponentially. The lower power bound,
doubling and bounded overlap give
\[
 \int\Phi_{I_*}\left(\sum_s u_s\ind_{A_s}\right)
    \lesssim |V_N|N^{-P}
       \sum_{\lceil N/2\rceil\le s\le N}
                       a^{-s}\Phi_{I_*}(1/F(s))
    \lesssim |V_N|N^{1-P}.
\]
This handles the linear part of the gauge near zero. In the
case of nonnegative logarithmic exponents and common power $p$
one may take $P=p$. In the cost estimate the factor $N^{-P}$
comes from comparing $u_s$ to $(N/K)u_s=1/F(s)$ only where
$u_s\ge1$. At each point the sum is at most a fixed multiple
of the largest contributing amplitude, so doubling suffices for
the overlaps.
Finitely many of the open rows cover a compact subset of $V_N$
of at least half its volume. Restricting to their union proves
that the normalized activation cost vanishes.

\emph{A common witness.}
For fixed gauges, $a$ and uniform constants (including $c$ and
the starting index for the second hypothesis), fix one of
the product halos $\Psi_0$. The bounds at the common thresholds
$t_n$ show that all the product halos are comparable to $\Psi_0$.
Write $g_N=\sum_s u_s\ind_{A_s}$. The same $g_N$ and $V_N$ work
for every product, since the constants $C_2,K$ may be chosen
uniformly. Only the witnessing rows change. They all lie inside
the unit cube. For each fixed integer $j\ge1$,
$\int\Psi_0(jg_N)/|V_N|\to0$ by doubling.

Apply the periodic construction of \eqref{flood} with $jg_N$
on the entire unit cube, using $V_N$ as the common active set
of volume $u=|V_N|$. For failure probability $2^{-j}$ the
replicated cost is bounded by
$3^r(1+(j+1)\log 2)\int\Psi_0(jg_N)/u$. Choose $N$ large
enough to make this less than $2^{-j}$. The shifts are chosen for coverage by
copies of $V_N$ alone. Take the period so small that all copied
rows have diameter less than $2^{-j}$. The resulting $v_j$ has
an average above $j$ for each product at every point of the
common covered set in $[0,1]^r$, with complement of measure
less than $2^{-j}$. The limsup of these complements is a
single null set $Z$. For each $j$ enclose $Z$ in an open
$O_j\subset(-1,2)^r$ with $|O_j|\Psi_0(j)<2^{-j}$.
The function
\[
        \sup_{j\ge1}\max\{v_j,j\ind_{O_j}\}
\]
has finite $\Psi_0$-cost by left continuity and summation.
Make it finite on the exceptional null set where necessary.
This changes no averages. At $x\in Z$, arbitrarily small rows
through $x$ lie inside $O_j$ for each $j$. Off $Z$ the copied
tests work for all sufficiently large $j$ on the closed cube.
It remains to remove uniformity of the line constants.
Group the products by integer upper bounds for the constants,
the reciprocals of positive lower bounds and the starting indices.
This is a countable cover. Fix one reference product halo $\Psi$.
All product halos are comparable to it, individually, by the common
thresholds. For each nonempty group take the witness $w_j$ just
constructed. Since $\int\Psi(w_j)<\infty$, choose $0<e_j\le1$
with $\int\Psi(e_j w_j)<2^{-j}$ by dominated convergence.
The supremum of the $e_jw_j$, made finite on a null set, has
finite $\Psi$-cost and common compact support. Its averages dominate
the corresponding scaled averages for each group. This proves the
simultaneous assertion, including arbitrary infinite subselections
of the good rows. There is no assertion of a uniform bound on the
native integrals over all products.
\end{proof}

\begin{productresult}[Which projected witnesses can survive?]\label{sectiondual}
Put $\Psi=\Phi_{I_*}$, $G(t)=\int_0^t\Psi(u)\,du/u$ and
$G^*(v)=\sup_{t\ge0}(vt-G(t))$. For any nonempty $I\subseteq I_*$
the following are equivalent.
\begin{enumerate}
\item The $I$-product differentiates every input $f$ on its own
space with $\int\Psi(|f|)<\infty$.
\item For every full native input, almost every ordinary $I$-section
differentiates on the $I$-product.
\item For some $\xi>0$,
\[
          S(\xi):=\sum_{s\ge0}a^{-s}G^*(\xi a^sF_I(s))<\infty .
\]
\item The maximal operator $M_I$ of the $I$-product satisfies
$|\{M_I f>\lambda\}|\le C\int\Psi(|f|/\lambda)$ for every
measurable $f$ and every $\lambda>0$.
\item Write $z_k=a^kD_{I_*}(k)$ and $y_s=a^sF_I(s)$.
For all sufficiently large $s$ let $k(s)=\max\{k\ge0:z_k\le y_s\}$.
Then
\[
                \sum_{s\ {\rm large}}
                                     a^{k(s)-s}<\infty .
\]
\end{enumerate}
If the series diverges for every $\xi>0$, there is a compactly
supported nonnegative $I$-input of finite $\Psi$-cost with
infinite upper averages everywhere on the closed unit cube.
For $I\ne I_*$ its extension by the indicator of any nonempty
bounded open box in the other coordinates is a full native
counterexample. For $I=I_*$ no extension is needed. With fixed gauges,
$a$ and $I$, this input can be chosen simultaneously for all
the prescribed products.
\end{productresult}
\begin{proof}
For (1) to (2), fix the full input and apply Fubini to its
$\Psi$-cost. For almost every value of the omitted variables the
section has finite $\Psi$-cost, and (1) applies. The exceptional
set may depend on the input. Conversely extend an input of finite
$\Psi$-cost by a bounded open box indicator of positive measure
in the omitted variables. Every section in that box is the
original input, so (2) gives (1). For $I=I_*$ there are no
omitted variables. By Theorem~\ref{cost} and its proof, $G$ is
convex and comparable to $\Psi$ by doubling.
It has superlinear growth. To check (5), note that
\[
 a^{1-1/P}\le z_{k+1}/z_k\le a,\qquad
 a^{s(1-1/P)}\le y_s\le z_s .
\]
Indeed setting the omitted indices to zero embeds every tuple
for $I$ into one for $I_*$. Thus $k(s)\le s$ exists for large $s$
and tends to infinity. At $T=1/D_{I_*}(k(s))$ we have
$G(T)\asymp a^{k(s)}$ and $G(T)/T\asymp z_{k(s)}\asymp y_s$.
For fixed $\xi>0$, Theorem~\ref{inverseproduct} gives
$G(cT)/(cT)\le\xi y_s/2$ and $G(CT)/(CT)\ge\xi y_s$ for
fixed $0<c<1<C$ and large $s$, by lower power type $P>1$.
Testing $cT$ in the conjugate and excluding $t>CT$ by convexity
give $G^*(\xi y_s)\asymp_\xi a^{k(s)}$. This proves the equivalence
of (3) and (5), and shows that convergence at one $\xi$ is
equivalent to convergence at every $\xi>0$.

\emph{Convergence.}
For $f$ of finite $\Psi$-cost and any measurable $V$ of finite
positive volume set
$u_s=|f|^*(a^{-s}|V|)$ and $E_s=\{|f|>u_s\}$. Then
\[
 |f|\le u_0+\sum_{s\ge0}u_{s+1}\ind_{E_s}\quad\text{a.e.},\qquad
 \avg_V M_I f\lesssim u_0+\sum_{s\ge0}F_I(s)u_{s+1}.
\]
Indeed if $u_j<|f(x)|\le u_{j+1}$ then the term with $s=j$
suffices. Points exceeding all these quantiles lie in
$\bigcap_{s\ge0} E_s$, a null set since
$|E_s|\le a^{-s}|V|$. This also covers unbounded inputs and
does not require atomless level distributions. For the average estimate enlarge $E_s$ to
measure $a^{-s}|V|$ and use the indicator average bound from
Theorem~\ref{inverseproduct}. Young's inequality bounds $\xi$
times the series by
\[
 \sum_{s\ge0}a^{-s}\big[G(u_{s+1})+G^*(\xi a^s F_I(s))\big].
\]
The first sum is $O_a(|V|^{-1}\int G(|f|))$, by integrating the
rearranged cost on $[a^{-s-2}|V|,a^{-s-1}|V|]$ for each $s$.
The second is $S(\xi)$, with $S(\xi)/\xi\to0$ as $\xi\downarrow0$.
In fact $G^*$ vanishes on $[0,1]$ since $G(t)\ge t$, and convexity
bounds each term after division by $\xi$ by its value at any
larger fixed parameter after the same division. Apply dominated
convergence. Since $u_0\le |V|^{-1}\int G(|f|)$, the estimate gives
\[
 \avg_V M_I f\le C\left((1+\xi^{-1})|V|^{-1}\int G(|f|)
                                      +S(\xi)/\xi\right).
\]
Fix $\xi$ with the last contribution below $1/2$ and take $V$
inside $\{M_I f>1\}$. Exhaustion and scaling prove (4). The
approximation argument of Theorem~\ref{cost} gives (1) from (4).

\emph{Divergence.}
If (3) fails, for any small $\epsilon>0$ choose finitely supported
$u_s\ge0$ with
\[
      \epsilon A-\sum_s a^{-s}G(u_s)>\epsilon,\qquad
                      A=\sum_s F_I(s)u_s>1 .
\]
Optimize the separate terms in a finite partial sum at
$\xi=\epsilon$. Use $V_N,A_s,R_x$ of the previous proof in
$|I|$ variables with $N$ sufficiently large and beyond the support.
For each $s$ the product pieces indexed by tuples summing to $s$
lie in $A_s$ and have combined relative volume at least $c F_I(s)$.
Thus the lower bound on the average of the sum is $cA$,
independently of the support size.
Then $g=(K/A)\sum_s u_s\ind_{A_s}$ has every indicated average
above one for a fixed large $K$. Convexity at scale $1/A$,
bounded overlap and doubling at fixed scales give
\[
 \frac{\int\Psi(g)}{|V_N|}
        \le\frac{C}{A}\sum_s a^{-s}G(u_s)<C\epsilon ,
\]
where $C$ is independent of $\epsilon$ and $N$. At any fixed
integer height multiplying by that height costs a fixed factor
by doubling, so $\epsilon$ can be chosen accordingly. Repeat the
common-set replication and null-set correction in the proof of
Theorem~\ref{inverseproduct} in $|I|$ variables with the full
$\Psi$ as cost. For a group with bounded line constants take
a single reference $\Psi$ and the same coefficients and shells.
Indeed criterion (5) involves only the fixed gauges and $a$,
so divergence is independent of the reference basis. The
geometric lower bound for the averages is uniform in the
group and the witnessing rows all lie in the same unit cube.
All costs are individually comparable with the reference cost
by Theorem~\ref{inverseproduct}. The final countable supremum
there removes the uniformity condition. The remaining factors admit shrinking partners at every
interior observer, so the tensor retains divergence. This proves
the contrapositive of (1) implying (3) and the witness assertion.
\end{proof}

\subsubsection*{The sharp rearrangement test for independent products}
The shell argument also gives a distributional conclusion. For
one factor compare \cite[Theorem 11.5]{dualitypaper}. The issue
for a product is to replicate the sets $V_N$ without losing
control of the distribution of the input.

\begin{productresult}[All placements on a cube]\label{prodsharp13}
Under the hypotheses of Theorem~\ref{inverseproduct}, fix $I$
and let $h$ be nonnegative, integrable, nonincreasing and
right continuous on $(0,1)$, extended by zero on $[1,\infty)$.
On the open unit cube of dimension $|I|$ use zero extension
for inputs. The product differentiates every input whose
absolute value has decreasing rearrangement $h$ if and only if
\[
                    \sum_{s\ge1}F_I(s)h(a^{-s})<\infty .
\]
When this fails, there is a nonnegative realization of $h$ with
infinite upper averages at every interior point. For fixed
gauges and $a$ this realization may be taken simultaneously
for all the prescribed products on $I$. The same test holds
after any finite succession of cube lifts of
Theorem~\ref{anylift}, using the corresponding unit cubes.
\end{productresult}

\begin{proof}
Write $F=F_I$. On the original product and on each such lift
the halo $\Theta$ has lower power type $P>1$ and
$\Theta(1/F(s))\lesssim a^s$ for large $s$, by
Theorems~\ref{inverseproduct} and~\ref{anylift}. Hence for
$|E|\le a^{-s}$ we have $\int_V M\ind_E\lesssim F(s)$ on
the unit cube $V$. Indeed in the distribution integral use
one up to $F(s)$ and $C(F(s)/u)^P$ for $F(s)<u<1$, increasing
the constant for finitely many initial $s$. By the quantile
decomposition in Theorem~\ref{sectiondual},
\[
          \int_V Mf\lesssim\sum_{s\ge0} F(s)h(a^{-s-1})
                      \le a^{1/P}\sum_{s\ge1} F(s)h(a^{-s}).
\]
For $f\ind_{\{|f|>T\}}$ each fixed quantile is eventually zero
and the terms have the same summable majorant. The maximal
functions of the tails decrease to zero almost everywhere on
$V$. Apply density to bounded truncations and note that outside
the closed cube the input vanishes locally.

For divergence work first in the original dimension. At stage
$j$ take all products with line constants, reciprocals of
positive lower bounds and starting indices bounded by $j$, so
each product is included eventually. Empty stages can be skipped.
Use the sets $V_N,A_s$ in Theorem~\ref{inverseproduct}, with
constants uniform for this stage. For a positive integer $b_0$
put
\[
 u_N=\max_{0\le s\le N} h(a^{b_0-s})\ind_{A_s}.
\]
On each product piece of index sum $s$ used for $R_x$ the
value is at least $h(a^{b_0-s})$. These pieces are disjoint,
so at every $x\in V_N$ there is an average of $u_N$ at least
$c_j\sum_{s=0}^N F(s)h(a^{b_0-s})$. This tends to infinity for
fixed $b_0$ by $F(s+b_0)\ge a^{-b_0/P}F(s)$. On the other hand,
with $d_h(t)=|\{h>t\}|$, for $t\ge0$ we have
\[
 |\{u_N>t\}|\le C_j |V_N|
       \sum_{\{s:\ a^{b_0-s}\le d_h(t)\}}a^{-s}
          \le C'_j |V_N|a^{-b_0}d_h(t).
\]
Only $0\le s\le N$ is used. For given $b_0,N$ use
$M=\lceil(j+1)\log 2/|V_N|\rceil$ independent uniform shifts
on the unit torus as in \eqref{flood}. The expected uncovered
volume for the copies of $V_N$ is $(1-|V_N|)^M\le2^{-j-1}$.
Fix shifts with uncovered volume below $2^{-j}$. The maximum
of the corresponding periodic copies of $u_N$ has distribution
on one period bounded by $M$ times that of $u_N$ at every
threshold. These shifts work for the entire stage since $V_N$
is common and every witnessing row lies in the original cube.
As $M|V_N|\le1+(j+1)\log 2$ uniformly in $N$, we may first
choose $b_0$ so large that
$C'_j(1+(j+1)\log 2)a^{-b_0}\le 2^{-j-1}$ and then choose $N$
so that the averages exceed $j$. Shrink the period to an
integer reciprocal giving witnessing diameters below $2^{-j}$
and restrict to the unit cube. The resulting input has
distribution at most $2^{-j-1}d_h(t)$ at every $t$ because
the cube contains an integral number of periods. The uncovered
sets before restriction have volumes at most $2^{-j}$ in the
cube. At every fixed interior observer all sufficiently small
witnessing rows lie inside the cube.

The limsup of the uncovered sets is a common null set. Cover
it at each stage by an open subset of the cube of measure below
$2^{-j-1}d_h(j)$, possible since divergence forces $h$ to be
unbounded. Take $v$ to be the supremum of the stage inputs and
of $j$ times these open-set indicators. For $t<j$ the
latter term costs at most $2^{-j-1}d_h(t)$ in distribution,
and for $t\ge j$ it costs zero. Summing both bounds for
$j\ge1$ gives
$|\{v>t\}|\le d_h(t)$, and the upper averages are infinite
throughout the open cube, using arbitrarily small rows within
the open covers on the null set.

Since $|\{v>t\}|\le d_h(t)$ and $h$ is integrable, we may
replace $v$ by a finite Borel representative without changing
any row average for any of the products. Rank points by decreasing
$v$, breaking ties by increasing first coordinate. The rank
\[
 R(x)=|\{v>v(x)\}|+|\{z:v(z)=v(x),\ z_1<x_1\}|
\]
on the cube is measurable by Tonelli's theorem and uniform
on $(0,1)$ up to null sets. For
$0<r<1$ take $\{v>v^*(r)\}$ and complete it to measure $r$
from the level of equality in order of the first coordinate,
possible since coordinate hyperplanes are null. On this set
$R\le r$ and on its complement $R\ge r$. Thus
$|\{R<r\}|\le r\le|\{R\le r\}|$ for every $r$, giving uniformity
by one-sided limits. For rational $t\ge0$, $v(x)>t$ implies
$R(x)\le d_h(t)$, with equality only on a null set.
For $0<R(x)<d_h(t)$ monotonicity gives $h(R(x))>t$.
Intersect the conull sets for rational $t\ge0$. Thus $h(R(x))$
is equimeasurable with $h$ and dominates $v$ almost everywhere. Redefining null values leaves the averages
unchanged. Tensoring with the indicator of each added open
unit cube preserves the distribution, and every interior
divergence transfers by shrinking partners.
\end{proof}

For example, if all $\Gamma_i(t)=t^p$ for $t\ge1$, $p>1$,
then $F_I(s)=a^{-s/p}\binom{s+|I|-1}{|I|-1}$. The condition
of Theorem~\ref{prodsharp13} becomes
\[
               \int_0^1 h(u)u^{1/p-1}
                      (1+\log(1/u))^{|I|-1}\,du<\infty.
\]
Indeed on $[a^{-s-1},a^{-s}]$ bound $h$ between its two
endpoint values. The integral of the weight there is comparable
to $F_I(s)$, and successive weights are comparable. The number
of special line factors determines the logarithm even after
further admissible cube lifts.

\subsubsection*{Mixed logarithmic exponents and further non-power examples}
For real $\beta_i$, put $a_i(j)=(1+j)^{\beta_i/p}$ and let
$C_I$ be their discrete convolution over $I$ as in the definition
of $F_I$. Write $C=C_{I_*}$ and $q=p/(p-1)$. For the prescribed
lines of orders $t^p L(t)^{\beta_i}$ we have
\[
 \Phi_I(t)\asymp t^p C_I(\lfloor\log t\rfloor)^p\qquad(t>1).
\]
The convergence condition of Theorem~\ref{sectiondual} is exactly
\[
                 \sum_{s\ge1}\left(\frac{C_I(s)}{C(s)}\right)^q
                                  <\infty .
\]
The upper estimate uses only the individual halo bounds.
The proof of the reverse estimate and of the necessity in the
series test uses the pieces in the second line hypothesis.

\begin{proof}
Take $\Gamma_i(t)=t^p(1+c_i\log t)^{\beta_i}$ above one, with
$c_i=1$ for $\beta_i\ge0$ and $0<c_i<(p-1)/|\beta_i|$ otherwise,
as in \cite[Theorem 3.4]{dualitypaper}. Its logarithmic slope is
bounded above and bounded away from one on the upper side.
Since $\log\Gamma_i^{-1}(a^n)\asymp n$ for $n\ge1$,
\[
 F_I(n)\asymp a^{-n/p}C_I(n),\qquad
 C_I(n)\asymp\sum_{i\in I}a_i(n)
                 \prod_{j\in I\setminus\{i\}}\sum_{k=0}^n a_j(k).
\]
For the upper convolution estimate, some index is at least
$n/|I|$ and is determined by all the others. For the lower bound
fix that index, letting every other index range independently up
to $\lfloor n/(2|I|)\rfloor$. The partial sums at this cutoff
are comparable to the full ones by integral comparison. Take the
largest of the finitely many resulting lower bounds.
Consequently $C_I$ has polynomial upper and lower bounds in $1+n$
and comparable values when $1+n$ changes by bounded factors.
For $t$ between the consecutive thresholds of
Theorem~\ref{inverseproduct} we have $\log t\asymp n$ for large
$n$ and $t^p C_I(n)^p\asymp a^n$. This proves the first formula.

For large $z$ set $T=z^{1/(p-1)} C(\lfloor\log z\rfloor)^{-q}$.
Then $\log T\asymp\log z$ and $G(T)/T\asymp z$.
By the lower power bound with $P>1$ and $G\asymp\Psi$, the ratio
$G(u)/u$ is at most $z/2$ at a fixed small multiple of $T$
and at least $z$ at a fixed large multiple. Convexity makes the
ratio increasing. Testing the small multiple and restricting the
supremum to the large one gives $G^*(z)\asymp zT$.
For $z=\xi a^s F_I(s)$, $\log z\asymp s$ at large $s$.
Substitution gives the second formula, including equality cases
of power-series summability.
\end{proof}

\emph{Consequences.}
\begin{enumerate}
\item If all $\beta_i>-p$, the logarithmic exponent is
$\sum_i\beta_i+p(r-1)$. In particular setting all $\beta_i=0$
recovers the critical-product row of the table. The extra power $p(r-1)$ comes from convolution
of the independent indices, since the number of tuples summing to
$n$ is $\binom{n+r-1}{r-1}$. The shell argument supplies the new
product witness. The original case $\beta_i\ge0$ agrees with
\cite[Theorem 9.1]{dualitypaper}.
\item For $(\beta_1,\beta_2)=(0,-p)$ the harmonic sum gives the
planar order
\[
                     t^p(1+\log L(t))^p .
\]
The ratio to the first line order tends to infinity, yet
$\sum_{s\ge1}(1+\log(1+s))^{-q}$ diverges. Some divergent
first-line input survives, although the entire class cannot.
More generally for $(0,\beta_2)$ the threshold for survival of
\emph{some} first-line witness is exactly $\beta_2\le-1$.
Indeed $C(s)=\sum_{j\le s}(1+j)^{\beta_2/p}$, which is bounded
for $\beta_2<-p$ and comparable to $(1+s)^{1+\beta_2/p}$
for $\beta_2>-p$. In the latter case the test diverges exactly
when $q(1+\beta_2/p)\le1$.
\item Pure power growth can occur in just one prescribed
dimension. For a fixed integer $m\ge2$ repeat a single special
line with $\beta=-p(1-1/m)$. The compatible independent products
are negative in every dimension and
\[
             \Phi_d(t)\asymp t^p L(t)^{p(d/m-1)} .
\]
Thus growth is non-power both below and above $m$, and pure power
at $m$. In dimension $m$ some divergent input from a subproduct
of size $j$ survives by slab extension precisely when $pj\ge m$,
since the deciding series has terms of order
$(1+s)^{-q(1-j/m)}$.
\item For individual orders $t^{p_i} L(t)^{\beta_i}$, $p_i>1$,
let $p=\max_i p_i$ and $J=\{i:p_i=p\}$. Then the full order
is $t^p C_J(\lfloor\log t\rfloor)^p$. Indeed after factoring out $a^{-n/p}$, every smaller
power contributes an exponentially decaying sequence times a
polynomial correction. Convolution with it preserves the order
of the remaining $C(n)$. Keep its zeroth term for the lower
bound. For the upper bound split at $n/2$ and use respectively
comparable values and exponential decay against the polynomial
bounds. This too can change a non-power order back to a power.

The same calculation decides when \emph{some} divergent input
on a nonempty subproduct $I$ survives slab extension. This means
that an input of finite full cost fails differentiation on a set
of positive measure in the retained variables. In fact the
divergent alternative even gives infinite upper averages throughout
their closed unit cube. The criterion
is as follows, with the series evaluated only for $I\cap J\ne\varnothing$.
\[
 I\cap J\ne\varnothing\quad\text{and}\quad
 \sum_{s\ge1}\left(\frac{C_{I\cap J}(s)}{C_J(s)}\right)^q=\infty,
 \qquad q=\frac{p}{p-1}.
\]
Indeed, if $I$ retains a maximal power, the preceding convolution
estimate gives $F_I(s)\asymp a^{-s/p}C_{I\cap J}(s)$.
The conjugate calculation above with $C_J$ in place of $C$ gives
the displayed test by Theorem~\ref{sectiondual}. If $I$ retains
none, put $p_I=\max_{i\in I}p_i<p$. Then $a^s F_I(s)$ equals
$a^{s(1-1/p_I)}$ up to factors bounded above and below by powers
of $1+s$. For fixed $\xi>0$ the terms
$a^{-s}G^*(\xi a^sF_I(s))$ are bounded by a polynomial times
$a^{-s(1-q(1-1/p_I))}$. The exponent in parentheses is positive,
so the series converges. At the other extreme $J\subseteq I$,
the two halos are comparable and every native input on $I$
retains finite cost.
\end{enumerate}

\emph{Evaluating the test at the logarithmic boundaries.}
One can dispense with the series even when several exponents
equal $-p$. For any nonempty $K\subseteq J$ let
$U_K=\{i\in K:\beta_i>-p\}$ and $Z_K=\{i\in K:\beta_i=-p\}$.
Define
\[
 (\gamma_K,\delta_K)=
 \begin{cases}
 \bigl(\sum_{i\in U_K}(1+\beta_i/p)-1,\ |Z_K|\bigr),
       & U_K\ne\varnothing,\\
 (-1,\ |Z_K|-1), & U_K=\varnothing,\ Z_K\ne\varnothing,\\
 (\max_{i\in K}\beta_i/p,\ 0), & U_K=Z_K=\varnothing .
 \end{cases}
\]
Then
\[
 C_K(s)\asymp (1+s)^{\gamma_K}(1+\log(1+s))^{\delta_K}.
\]
Indeed, write $B_i(s)=\sum_{j=0}^s a_i(j)$. The convolution
estimate above can be written as
\[
 C_K(s)\asymp\left(\prod_{i\in K}B_i(s)\right)
                   \sum_{i\in K}\frac{a_i(s)}{B_i(s)} .
\]
The ratios have orders $(1+s)^{-1}$ on $U_K$,
$[(1+s)(1+\log(1+s))]^{-1}$ on $Z_K$, and
$(1+s)^{\beta_i/p}$ elsewhere. Taking the largest of these
and multiplying by the partial sums gives the formula.
Thus, for $K=I\cap J\ne\varnothing$, put
$\alpha=q(\gamma_J-\gamma_K)$ and $\sigma=q(\delta_J-\delta_K)$.
The integral test gives survival precisely when
\[
          \alpha<1\qquad\text{or}\qquad
          \alpha=1\ \text{ and }\ \sigma\le1 .
\]
For example, take two factors of maximal power with
$(\beta_1,\beta_2)=(0,-1)$. A divergent witness on the first
coordinate can survive in this pair, where $(\alpha,\sigma)=(1,0)$. Adding a
third factor of the same power with $\beta_3=-p$ gives $(\alpha,\sigma)=(1,q)$,
so no such witness survives in the triple. The extra
iterated logarithm alone changes the answer.

Every product in Theorem~\ref{inverseproduct} has doubling and
lower power type strictly above one. Thus any further admissible
cube lift retains its halo order and all its native tensor
witnesses. The test for adjoining another special factor is
Theorem~\ref{sectiondual}.

\emph{Correlated columns at and above the logarithmic boundary.}
For $\beta\ge1$ the line construction and the coupled-dimensional
estimate are \cite[Theorem 12.1 and Corollary 12.6]{dualitypaper}.
More generally, take $A(t)=t$ up to one, $A(t)/t$ nondecreasing,
$A$ finite and doubling and $A(t)\gtrsim tL(t)$ above one.
Corollary 12.7 there gives prototypes $G_i$ and the estimates
\[
 \Phi_\B(t)\asymp A(t),\qquad
 \Phi_{\mathcal L}(t)\lesssim_d A(t),\qquad
 \mathcal L=\{(u+sG_i)\times(v+(0,s)^{d-1}):s>0,\ u,v,i\}.
\]
Here $d$ is the target dimension, $u\in\R$, $v\in\R^{d-1}$ and
$i$ ranges over all the prescribed rows. The second estimate is
a geometric input in its own right. In the cited argument each
translation block projects to a line block and its normalized
volume is at most $3^{d-1}$ times the normalized projected length.
At comparable scales only a bounded number of transverse blocks
can meet a fixed cube. In products of slots with smallest scale
$r$ the transverse intersection costs at most $r^{d-1}$, changing
the horizontal volume factor $r$ to $r^d$. These comparisons use
the common scale $s$.

The slab lower bound now gives \eqref{liftcondition}. The cited
witness uses $s\to0$, including the small copies used on exceptional
sets. Thus its tensor is native and diverges throughout the closed
unit cube. This last argument needs only shrinking partners along
the witnessing sequence. It does not require a uniform bound on
$s/\diam(sG_i)$ for unrelated rows. Examples include
$tL(t)^\beta$ for $\beta\ge1$ and $t\exp((\log t)^\gamma)$ above
one for every $0<\gamma<1$. For the latter, subadditivity of
$u^\gamma$ gives doubling and $\exp(u^\gamma)/(1+u)$ tends to
infinity. The separate logarithmic construction in
\cite[Theorem 8.1]{finitepaper} also uses the prototype scale in
its transverse coordinates.

\begin{corollary}[A change of endpoint for the same line basis]\label{flip}
Let a negative line basis have halo of order $tL(t)^\beta$,
$\beta\ge1$. Every homothety-invariant one-block lift as in
Theorem~\ref{sparsevertical} loses some original native inputs,
including the independent one-block lift. With two or more
independent cube blocks the lifted basis has the native endpoint,
and \emph{no} tensor of a native counterexample is native
upstairs. These conclusions apply in particular to the preceding
logarithmic examples, for which the synchronized lift preserves
all native inputs.
\end{corollary}
\begin{proof}
If the ratio were bounded in the one-block case, then
$K_1(t)\asymp h(t)\asymp L(t)^\beta$ by
Theorem~\ref{sparsevertical} and $K_1\ge h$. By
Theorem~\ref{nativelift} the independent one-block lift would be
positive with halo comparable to $\Phi_\B$. Its weak estimate
would descend by Lemma~\ref{slab}, a contradiction.
For $m\ge2$ use $h(t^2)\lesssim h(t)$ and
Theorem~\ref{manycubes}. The pointwise tensor identity rules
out every counterexample tensor of finite lifted cost. For
$m\ge2$ the same two conclusions hold for homothety-invariant
sparse products satisfying Theorem~\ref{sparsevertical} and
admitting shrinking partners. Indeed their halos are comparable
to the independent halo and the weak estimate transfers. The
shrinking partners then transfer the failure of any surviving
tensor, contradicting the lifted endpoint.
\end{proof}

In particular for every target dimension $d\ge3$, a synchronized
cube of dimension $d-1$ and two independent cube blocks of
dimensions $1,d-2$ can give opposite answers from exactly the same
line basis. For one independent block, failure of the class inclusion
alone does not decide the fate of a specified witness.

\begin{theorem}[Opposite outcomes after adding one coordinate]\label{onecoord}
There is a single negative planar basis $\mathcal D$ of order
$tL(t)$ with two cube lifts into $\R^3$ having the following
properties. Both project exactly onto $\mathcal D$. Both reproduce
the same divergent averaging sequence of one tensor. Their
native endpoints are opposite.
\[
\begin{array}{lll}
\toprule
\text{Side over }A\times I\in\mathcal D
      & \text{Halo order} & \text{Native differentiation}\\
\midrule
 |I| & tL(t) & \text{fails}\\
 \text{any positive length} & tL(t)^2 & \text{holds}\\
\bottomrule
\end{array}
\]
For each fixed $k\ge1$ the assertion holds with a new $k$-cube
in place of the interval. The planar basis may depend on $k$,
but is common to both lifts for that $k$.
\end{theorem}
\begin{proof}
Fix the dimension $k\ge1$ of the new cube. Start with the
synchronized construction of \cite[Theorem 12.1 and Corollary
12.6]{dualitypaper} for $\beta=1$ in dimension $2+k$. The input
we use is a family
\[
 \mathcal H_k=\{(u+sG_i)\times(v+(0,s)^{1+k}):
       s>0,\ u\in\R,\ v\in\R^{1+k},\ i\ge1\}
\]
of halo order $tL(t)$, with a native divergent tensor
$f\otimes\ind_{(-1,2)^{1+k}}$ from the line. Use the same slab
convention throughout, since any bounded slab containing the unit
cube in its interior works.

Project $\mathcal H_k$ onto the first two coordinates, obtaining
$\mathcal A$. All projected densities are normalized indicators,
so Lemma~\ref{slab} gives $\Phi_{\mathcal A}\le\Phi_{\mathcal H_k}$.
Adjoin to $\mathcal A$ all open axis-parallel rectangles to obtain
$\mathcal D$. A finite union of families has halo at most the
sum of the halos and at least their maximum. Corollary~\ref{powers}
for two independent intervals now gives
$\Phi_{\mathcal D}(t)\asymp tL(t)$. Since $\Phi_{\mathcal D}\lesssim\Phi_{\mathcal H_k}$ also
below one, the finite native integral in dimension $2+k$ gives
the corresponding integral for $f\otimes\ind_{(-1,2)}$ in the
plane by Fubini.
On the unit cube the shrinking averages in the source coincide
eventually with the averages on their planar projections. Indeed
the last $k$ coordinates of each sufficiently small row lie in
$(-1,2)^k$, and the omitted factor then cancels from the mean.
The projected diameters cannot increase. In particular every
divergence point of the tensor on this cube projects to a planar
divergence point, which gives divergence on a set of positive
planar measure.

Every planar row is $A\times I$ with $I$ an interval. Taking the
new side equal to $|I|$ reconstructs exactly $\mathcal H_k$ over
$\mathcal A$, as all transverse translates occur. Over the ordinary
rectangles it gives $\Q_1\otimes\Q_{1+k}$, again of order $tL(t)$.
The same tensor therefore remains native and divergent.

With independent side, $\mathcal D\otimes\Q_k$ contains the
product of three independent cube factors. Its halo is therefore
at least of order $tL(t)^2$. For the reverse bound use
\eqref{transhalo} and the layer formula with
$\Phi_{\mathcal D}(t)\lesssim tL(t)$. Thus the normalized
one-cube moment is comparable to $L(t)^2$ and satisfies
\eqref{kmshift}. Theorem~\ref{manycubes} gives differentiation.
Every row used in the first lift is still available, so its very
same divergent tensor has infinite cost for this second halo.
\end{proof}

The additional rectangles supply the lower halo bound in the
independent case. Removing them would require a separate lower
estimate for the specified synchronized family. In particular this
argument does not settle the independent lift of every negative
line example with one added coordinate.

\emph{A common witness with a weaker halo comparison.}
In \cite[Theorem 10.1]{dualitypaper}, for $1/2\le\gamma<1$ the
estimate is $\log(\Phi_d(t)/t)\asymp(\log t)^\gamma$ at infinity.
Even the functions $t\exp(c(\log t)^\gamma)$ with two distinct
positive $c$ satisfy this comparison and have unbounded larger
to smaller ratio. Instead use the source's estimate (33) for
the independent cube lift. In its notation each of the $N_j$
bands has width $6w_a$ and height $jv_a/N_j$, with
\[
 w_a\Phi_d(jv_a/N_j)\lesssim_d b^{-N_j/2}+(j/N_j)^2 .
\]
Thus the cost of the maximum in stage $j$, before tiling, is
$O_d(N_j b^{-N_j/2}+j^2/N_j)$, summable by the prescribed choice
of $N_j$. The tiling has bounded total rescaled length and taking
maxima adds costs as upper bounds. Hence the same line function
passes the actual test of Theorem~\ref{survive}. By inclusion
in the independent product, every intermediate cube menu with
shrinking partners has this transfer for that function. The
proof establishes no uniform ratio for this example.

\emph{Exponential growth.}
For the line basis of \cite[Theorem 5.1 and Corollary 5.2]{finitepaper},
$\Phi(t)\asymp e^{t-1}$. Theorem~\ref{unshifted} and
Corollary~\ref{exptransfer} give full class inclusion and sharp
native oscillation one for every cube lift. By scaling, inputs
with all local exponential moments have vanishing mean oscillation
almost everywhere. The separate input with blowup at each prescribed
small diameter belongs to every finite $L^p$. It cannot have finite
native cost, since that would contradict the oscillation bound.
Ordinary shrinking divergence transfers. For the particular rule
$\Gamma(A)=\{\diam A\}$, a prescribed upstairs diameter $r$
corresponds exactly to horizontal diameter $r/\sqrt{1+k}$.
Indeed $\diam(A\times Q)^2=(\diam A)^2+k\,\mathrm{side}(Q)^2$.
If $0<r\le1$, every witness at that horizontal diameter lifts
using a cube centred at the transverse observer and contained
in the slab. This preserves the infinite supremum at each such
$r$ for the same tensor. For any $r>0$ the restricted slab test
also transfers the exponential lower halo bound at the single
diameter. The upper bound follows by inclusion in the unrestricted
lift. A general menu need not give this correspondence for every
horizontal shape.

\subsection{Scope of the transfer statements}

Three qualifications matter for the examples listed in
Section~\ref{register}.

First, in \cite[Theorem 11.1]{dualitypaper} all proper surjective
linear images differentiate locally integrable inputs. These
examples cannot be product lifts projecting onto a negative line
basis. One can still lift them from their actual dimension when
the growth condition holds. Connectedness, analytic boundary,
prescribed holes and the behavior of other projections require
separate geometric arguments. For instance a product with a
disconnected factor stays disconnected. Finite affine enlargements
containing the original basis preserve its halo order when each
added family has bounded relative halo, by the union bound on
strict superlevel sets. They preserve the old witnessing rows.

Second, an asymptotic equivalent such as
$\Phi(t)\sim tL_0(t)$ with $L_0$ slowly varying and
$L_0(t)/\log t\to\infty$ in \cite[Theorem 14.5]{dualitypaper}
requires a leading constant. For the order alone the prescribed
growth construction above applies after harmless adjustment on a
bounded range for nondecreasing $L_0$. Likewise a common order
does not guarantee the diameter identities in \cite{exact}.
The translation examples with order $t\log t/\log\log t$ at
infinity in \cite{translationpaper,continuouspaper,exceptionpaper}
belong to a different invariance class. Full homotheties with
that order are excluded by \cite[Theorem 14.1]{dualitypaper}.
The critical-level examples in \cite[Theorem 6.1]{finitepaper}
can have infinite unrestricted tests and do not then fit our
finite-halo hypothesis.

Third, signed interval increments in \cite{denjoy}, nonuniform
weighted kernels, and abstract incidence systems use different
observations. A tensor identity for their integrals alone does
not realize them as Euclidean normalized Lebesgue averages.
For example, a weighted average with density
$2/[y\log^2(e^2/y)]$ on $(0,1)$ gives mass $2/\log(e^2/a)$
to $(0,a)$, whereas the unweighted interval gives $a$.
Even on a common underlying interval these are different tests.
The ultrametric construction earlier in this paper likewise has
its own family of similarities. These distinctions prevent the
transfer rules from certifying a proposed Euclidean seed solely
from a model calculation.

\subsection{A separate check for weighted line models}

For comparison take all open intervals $(u,u+r)$, every observer
in the interval, and the average
\[
            \int_0^1 f(u+rs)w(s)\,ds,\qquad
        w\ge0,\quad w\ \text{nonincreasing},\quad\int_0^1 w=1 .
\]
This is a weighted problem. The support alone does not specify
the averaging law. A cube lift here means the product of the given
probability measure with normalized Lebesgue measure on the cube.
Use the same hypotheses on transverse translations and shrinking
partners as in Theorem~\ref{anylift}.

\begin{proposition}[Two weighted counterexamples]\label{weightedlines}
For $1<p<\infty$ the two weights
\[
 w_p(s)=p^{-1}s^{1/p-1},\qquad
 w_*(s)=\frac{2}{s\log^2(e^2/s)}
\]
give indicator halo orders $t^p$ and $e^{2(t-1)}$, respectively.
Each admits a compactly supported native input with infinite
upper averages throughout $[0,1]$. For every finite number of
added cube coordinates in a single block, the corresponding
weighted lift has comparable halo and the tensor has the same
failure throughout the unit cube.
\end{proposition}
\begin{proof}
Write $m(a)=\int_0^a w$. Moving a set of length $a$ in $(0,1)$
to the left end maximizes its weighted mass, by monotonicity.
Thus an active interval at height $1/t$ has unweighted density
greater than $m^{-1}(1/t)$. Conversely the input $(0,1)$
tested on $(0,L)$ for $1<L<1/m^{-1}(1/t)$ gives the reverse
bound. The interval weak bound gives halo order
$1/m^{-1}(1/t)$. Here $m(a)=a^{1/p}$ or
$m(a)=2/\log(e^2/a)$, respectively. The same domination for
weighted means of $0\le h\le1$ by $m(\avg_I h)$ follows by
filling the left end first. It also shows differentiation of
indicators at ordinary density points, by applying it to the
absolute error.

Use the following profiles on $0<s<e^{-4}$, set to zero elsewhere,
where $[b]_+=\max(b,0)$:
\[
 v_p(s)=\frac{s^{-1/p}}{\log(e^2/s)},\qquad
 v_*(s)=\left[\tfrac12\log(1/s)-\log\log(e^2/s)\right]_+ .
\]
The first has finite $p$-integral, and the second has finite
exponential cost on its support since
$e^{2v_*(s)}\le1+1/(s\log^2(e^2/s))$. For every $0<r<1$ the
weighted mean of $v(rs)$ over $0<s<1$ is infinite for the
corresponding weight. In both cases the product with $w(s)$
dominates a positive multiple of $1/(s\log(1/s))$ near zero,
with the starting point allowed to depend on $r$.

Enumerate a dense subset $u_j$ of $(-1,1)$ and take the supremum
of the translated profiles $v(x-u_j)$ restricted to
$0<x-u_j<\delta_j$, where $\delta_j$ is so small that the native
cost of the $j$th piece is below $2^{-j}$. Comparability with
the stated continuous growth functions above one and linear cost
below one give a finite total cost. Modify infinite point values
on a null set. Every $x\in[0,1]$ lies in arbitrarily short
intervals with one of these left endpoints, with infinite weighted
average. Even if only finite averages are desired, for a fixed
length the mean of a bounded truncation is continuous in the
left endpoint by $L^1$ continuity of translations of the
kernel. A strict success therefore persists under a small shift,
and the full mean is finite for almost every shift by Fubini.

The slab lower bound and the subtraction proof of
\eqref{subthreshold} use just the product law and the horizontal
indicator estimate. The slice maximal functions here are measurable
by continuity of the translated and dilated $L^1$ kernels on
bounded data and then truncation. For $t^p$ take $s=2t$ in
\eqref{subthreshold}, and for $e^{2(t-1)}$ take $s=t+1$.
This proves both upper bounds. To check density fix an observer
$(x,y)$ and use $H(z,v)=|\ind_E(z,v)-\ind_E(x,y)|$. On a product
row $(u,u+r)\times Q$, set $h(s)=\avg_{v\in Q} H(u+rs,v)$.
Then $0\le h\le1$, so the weighted error is at most
$m(\int_0^1h(s)\,ds)$. The argument of $m$ is precisely the
ordinary product mean of $H$. It tends to zero almost everywhere
by differentiation of indicators with two independent cube blocks.
Since $m(0+)=0$, this proves density. Finally apply the tensor
identity.
\end{proof}

These examples verify the weighted calculation within its own
model. In particular they do not give unweighted counterexamples
with convex supports.

\subsection{Why lifting and descent differ}\label{asymmetry}

\emph{Freedom to choose the input.}
Let $Y=(-1,2)^k$, $F_f(x,y)=f(x)\ind_Y(y)$, and consider
one of the cube lifts in Theorem~\ref{anylift}. For each allowed
row $A\times Q$ with $Q\subseteq Y$ we have the two identities
\[
 \avg_{A\times Q} F_f=\avg_A f,\qquad
 \int\Phi_{\mathcal L_\Gamma}(|F_f|)
      =|Y|\int\Phi_{\mathcal L_\Gamma}(|f|).
\]
The first identity preserves the sequence of bad averages through
each interior observer who has shrinking partners. The second uses
the \emph{upstairs} halo. The very same sequence can witness
failure of differentiation while its input lies outside the class
for which the new basis is positive. Condition~\eqref{liftcondition}
is the exact test for preserving the entire input class.

\emph{Information lost by projection.}
There are three different objects one can project. A set projects
to $A_R$, its probability measure projects to $\ell_R\,dx$, and
a sequence through an observer projects to a sequence with smaller
diameters. Only the second object describes averages of functions
constant in the omitted variables. Only for specially chosen
functions does it describe all the data in an upstairs average.
Lifting a given witness lets us choose such a function. Descent
of a given witness starts with the function already fixed.
For example, the average of an integrable $F$ on $R$ equals
\[
       \int_{A_R}\left(\frac1{|R_z|}\int_{R_z} F(z,y)\,dy\right)\ell_R(z)\,dz .
\]
Changing $R$ changes both the conditional average and its weight.
Even if the weight is uniform, success on almost all sections of a
given function need not be uniform in the successive rows.
Proposition~\ref{sectionloss} illustrates this issue.

\emph{A positive basis with a negative image.}
In Theorem~\ref{onecoord} the independent three-dimensional lift
is positive at order $tL(t)^2$ and projects onto a negative
planar basis at order $tL(t)$. The larger gauge still descends
in the weak inequality by Lemma~\ref{slab}. The missing estimate
would have to use the smaller gauge. Theorem~\ref{cutimages}
shows how taking set images can itself alter the averaging
geometry. These examples use nonconvex regions. The next result
quantifies what convexity restores.

\begin{proposition}[Convex projection at a fixed change of height]\label{convexprojection}
Let $\mathcal H$ be a homothety-invariant convex BF family in
$\R^{d+k}$ with image $\B$ under the first-coordinate-block
projection. Write $\theta=d/(d+k)$ and
$C=\theta^{-d}(1-\theta)^{-k}$. Then
\[
  P_{\mathcal H}g\le \binom{d+k}{d}M_\B g,\qquad
  M_\B g\le C P_{\mathcal H}g,\qquad
  \Phi_\B(t)\le \Phi_{\mathcal H}(Ct)\quad(t>1).
\]
Thus the first hypothesis of Theorem~\ref{down} is automatic.
If $\mathcal H$ is a density basis with finite halo, so is $\B$.
A weak estimate upstairs with a doubling gauge descends with
that gauge. In particular a positive convex $\mathcal H$ has
positive image if $\Phi_{\mathcal H}\lesssim\Phi_\B$.
\end{proposition}
\begin{proof}
Fix $z\in A_R$. For $w\in A_R$ and $0<u<1$, the fibre over
$(1-u)z+uw$ contains a translate of $(1-u)R_z$ by convexity.
For $v\in A_R$ let $r(v)=\inf\{u>0:v\in z+u(A_R-z)\}$.
The sublevel $\{r<u\}$ has volume $u^d|A_R|$ for $0<u<1$.
Passing to the limit in the fibre bound gives
$|R_v|\ge(1-r(v))^k|R_z|$. Hence
\[
 |R|\ge |A_R||R_z|\,d\int_0^1 u^{d-1}(1-u)^k\,du
       =\frac{|A_R||R_z|}{\binom{d+k}{d}}.
\]
Thus $\ell_R\le\binom{d+k}{d} k_{A_R}$, giving the first
comparison. This coefficient is sharp for domination of a
\emph{single projected density} by its uniform density. Indeed
for $R=\{(x,y):|x|+|y|<1\}$ with Euclidean norms, equality
holds at $z=0$ and the density is continuous there.

Conversely choose $z$ with $|R_z|\ge |R|/|A_R|$ and expand $R$
about any point over $z$ by $\theta^{-1}$. On all of $A_R$ the
new projected density is at least
$\theta^d(1-\theta)^k/|A_R|$, by the same fibre inclusion and
change of variables. The expanded projection contains the
observer. This proves both comparisons. Use Lemma~\ref{slab} for
the halo and weak inequalities as in Theorem~\ref{down}, and
\eqref{boundedtest} for density. For the last assertion use
convex doubling and Theorem~\ref{cost}.
\end{proof}

This comparison does not bound the diameter of an upstairs row
in terms of its projection. Nor does it turn the upper bound for
the projected halo into the reverse inequality. All conclusions
about unrestricted weak estimates survive fixed invertible
coordinate changes, so the projection statement applies also to
surjective linear maps with a nonzero kernel.

\subsubsection*{Starting on the line or in the plane}
In the convex class the difference is already decisive on the
line. All nonempty bounded open convex sets are intervals, so
the original halo has linear order and differentiation holds.
Even without convexity, connected open line sets give only
intervals. A negative line basis must allow unbounded numbers
of components by Proposition~\ref{remote}. In the plane a connected
set can have thin parts in many directions, and convex sets may
have unbounded eccentricity. Every one-dimensional linear image
of a connected bounded open planar set is an interval. Thus any
negative example with connected planar rows has a positive
interval basis as every surjective linear image on the line. For a supplied
example see \cite[Theorem 11.1]{dualitypaper}. Its higher-dimensional
version even has positive images in every proper dimension.
It cannot arise by merely tensoring a negative line basis with
cubes while retaining that basis as its projection.

For the tensor operation itself Theorem~\ref{anylift} is independent
of the starting dimension. Starting at one or two makes a difference
through the geometry already present and the number of free
scales added. For the same target dimension $D\ge3$ one can take
an interval and one independent $(D-1)$-cube, or a planar rectangle
and one independent $(D-2)$-cube. Corollary~\ref{powers} gives
orders $tL(t)$ and $tL(t)^2$ respectively. Replacing the planar
rectangles by squares gives $tL(t)$ again. For a prescribed
superlinear power with a logarithmic correction the starting
dimension causes no such change of order.

In higher dimensions there are further choices.
The long directions of the rows can vary, the transverse scales
can be synchronized or independent, and two or more factors
can have the same largest power. For the critical products with nonnegative corrections in
Proposition~\ref{sectionloss}, adding an independent line factor
of order $t^p L(t)^b$ with $b\ge0$ and the geometric piece
estimates of Theorem~\ref{inverseproduct} adds $b+p$ to the
logarithmic exponent. This conclusion uses the lower piece
estimates in addition to the individual halo orders.
Adding one ordinary cube block to that product for $p>1$
leaves the exponent unchanged. Thus a comparison by dimension
alone misses the role of the additional scales and of the
individual factor halos.

\subsection{Three operations on counterexamples}

\emph{A tensor.}
For a lift in Theorem~\ref{anylift}, take a tensor $F_f$ of
finite lifted cost and a transverse observer in the interior
of its slab. Every sufficiently small witnessing row has its
transverse cube inside that slab. Thus a divergent sequence
descends to one for $f$ at the projected observer, and
\eqref{liftcompare} gives the original native integrability.
A set of failure of positive measure gives a positive-measure
set of such projected observers by Fubini.
For a synchronized construction it suffices that the rows under
consideration have shrinking partners. In particular if the full
rows are $(u+sG_i)\times(v+(0,s)^k)$, projection keeping the
line and any subset of the cube coordinates keeps the construction.
Successive uses of Lemma~\ref{slab} sandwich the intermediate
halos between the line halo and the full halo. Every stated
divergent tensor using $s\to0$ descends at each step. Projection
keeping only transverse coordinates gives ordinary cubes.

\emph{A general input of superlinear growth.}
For a doubling base halo $\Phi=\Phi_\B$ of lower power type $q>1$ above one,
a native function $F$ on the lift gives
$M_{\Q_k}^y F$ of finite $\Phi$-cost on bounded boxes.
Indeed, write $G(t)=\int_0^t\Phi(s)\,ds/s\asymp\Phi(t)$.
At each $s\ge1$ discard $|F|\le s/2$ in the transverse
weak $(1,1)$ estimate. Integrate the resulting bound against
$G'(s)=\Phi(s)/s$, adding the boundary term at one. This gives
\[
 \int_{\{M_{\Q_k}^y F>1\}}\Phi(M_{\Q_k}^y F)
 \lesssim \int |F|+
      \int_{\{2|F|>1\}} |F|\int_1^{2|F|}\frac{\Phi(s)}{s^2}\,ds
 \lesssim\int\Phi(|F|).
\]
The last step uses the lower type on $1\le s\le2|F|$ and
doubling. Finiteness follows from
$\Phi_\B\le\Phi_{\mathcal L_\Gamma}$. Values at most one cost at most the box volume.
The cutoff at one is essential for a gauge linear near zero. If the upper averages of $|F|$ in an admissible cube lift
are infinite on a set of positive measure, a slice of
$M_{\Q_k}^y F$ therefore supplies
a native divergent input downstairs after localization. Indeed
the product mean is bounded by its horizontal average at the
fixed transverse observer. Apply Fubini on a box meeting the bad
set in positive measure and cut off the slice on a slightly
larger horizontal box. This statement concerns a transformed
slice. An ordinary section need not carry the divergence.

\begin{proposition}[Ordinary sections of a critical product]\label{sectionloss}
Suppose a density basis has
$\Phi(t)\lesssim t^p L(t)^b$ for $t>1$, $p\ge1$, $b\ge0$.
It differentiates all integrable $f$ satisfying
\[
       \int |f|^p L(|f|)^{b+\delta}<\infty,
       \qquad
       \begin{cases}
          \delta>p-1,&p>1,\\
          \delta=1,&p=1.
       \end{cases}
\]
Consequently, for a critical product with all $\beta_i\ge0$ as in
\cite[Theorem 9.1]{dualitypaper}, every nonempty proper coordinate
subproduct is negative, but almost every ordinary section of
\emph{every} full native input differentiates there. So does its
average over any fixed omitted-variable set of finite positive
measure. If a native subproduct input fails differentiation on a
set of positive measure, tensoring it with the indicator of a
bounded slab of positive measure cannot give a native input of
the full product.
\end{proposition}
\begin{proof}
Let $E_j=\{2^j<|f|\le2^{j+1}\}$ for $j\ge1$,
$u_j=2^{j+1}M_\B\ind_{E_j}$ and
$v_j=u_j\ind_{\{u_j>2^{-j}\}}$. For $s<2^{j+1}$ the halo bound
at the larger of $s,2^{-j}$ gives
\[
 |\{v_j>s\}|\lesssim
       \frac{2^{pj}(1+j)^b |E_j|}{\max(s,2^{-j})^p}
                   \qquad(s>0).
\]
Above the upper cutoff the distribution vanishes. For $p>1$
integrate the minimum of this estimate and $|V|$ on a bounded
box $V$. With $p'=p/(p-1)$, H\"older gives
\[
 \sum_{j\ge J}\int_V v_j
 \lesssim_p |V|^{1/p'}
 \left(\sum_{j\ge J}2^{pj}(1+j)^{b+\delta}|E_j|\right)^{1/p}
 \left(\sum_{j\ge J}(1+j)^{-\delta/(p-1)}\right)^{1/p'} .
\]
For $p=1$ integrate directly up to $2^{j+1}$, obtaining
$\int v_j\lesssim 2^j(1+j)^{b+1}|E_j|$.
In either case $M_\B(f\ind_{\{|f|>2^J\}})$ is bounded above
by $2^{1-J}+\sum_{j\ge J}v_j$, which tends to zero almost
everywhere. Use density on bounded truncations.

In the product of $r$ specified line constructions, restriction
to coordinates $I$ gives the same hypotheses of the cited theorem
on $I$. Its exponent is
$B_I=\sum_{i\in I}\beta_i+p(|I|-1)$. The difference
$B-B_I=\sum_{i\notin I}\beta_i+p(r-|I|)$ is at least $p$.
The full native integral controls both the $L^1$ integral and
the integral with gauge $t^p L(t)^B$. Fubini gives the required
sectional integrals. For a fixed omitted-variable set of finite
positive measure apply Jensen to its normalized restriction and
then Fubini. Indeed $t^p L(t)^B$ is convex for $p\ge1,B\ge0$.
The jump in slope is $B$ at one, and for $t>1$ the second
derivative has the sign of
\[
 p(p-1)L(t)^2+(2p-1)B L(t)+B(B-1)\ge0 .
\]
A slab tensor would give the original witness on a set of
sections of positive measure, which is impossible. The same
argument applies to the equal-power examples of
\cite{nonpower} for $p>2$, using the same line
templates in the retained coordinates and all $\beta_i=0$.
\end{proof}

For Theorem~\ref{onecoord}, the case $p=b=1$ shows also that
every native input of the independent lift has differentiating
ordinary sections on the negative planar basis, almost everywhere
in the omitted variables. The synchronized tensor in that theorem
retains its divergence on the planar sections.

\subsection{Prescribed subpower growth and separated translation stages}

\begin{proposition}[Prescribed subpower growth]\label{subpowerlift}
Let the original basis be negative with
$\Phi(t)\asymp t\exp((\log t)^\gamma)$, $t>1$, $0<\gamma<1$.
For every one-block sparse family of Theorem~\ref{sparsevertical}
some inputs of finite base cost have infinite unscaled
tensor cost. This cost statement requires no shrinking partners. Every independent lift with
$m\ge2$ has the native endpoint. No divergent native tensor
survives with finite cost in those independent lifts.
The synchronized examples of \cite[Corollary 12.7]{dualitypaper}
preserve the whole class and give the opposite behavior.
\end{proposition}
\begin{proof}
Write $x=\log t$, $w=(1+x)^2$, $v=\exp(x^{1-\gamma})$.
The mean value theorem gives $h(tw)\lesssim h(t)$ and
$h(t/v)\gtrsim h(t)$ for large $t$. Restricting the moment to
$M_\B\ind_E>v/t$ gives
\[
 K_m(t)\ge(1+\log v)^{m-1}h(t/v)
        \gtrsim x^{(1-\gamma)(m-1)}h(t).
\]
For $m\ge2$ this absorbs the error
$h(tw)(1+\log w)^m$ in \eqref{kmterm}, and
Theorem~\ref{manycubes} applies. For one sparse block, inclusion
of the full class would force $K_1\asymp h$ by the lower estimate
of Theorem~\ref{sparsevertical} and $K_1\ge h$. Then
$K_1(tw)\lesssim K_1(t)$ and the independent one-block product
would be positive with halo comparable to $\Phi$. Its weak
estimate would descend by Lemma~\ref{slab}, contradicting
Theorem~\ref{cost}. The synchronized assertion was checked above.
\end{proof}

Here the two-sided comparison of the halos themselves matters.
This argument does not apply to the estimate on their logarithms
alone in \cite[Theorem 10.1]{dualitypaper}.

\begin{theorem}[Equality of the sharp error for separated stages]\label{stageerror}
In Proposition~\ref{stageonly} assume both halos are finite.
For a basis $\mathcal A$ let $e(\mathcal A)$ be the least $a\ge0$
such that $\omega_{\mathcal A}f\le a$ almost everywhere for every
native $f$, allowing $+\infty$. Then
\[
                         e(\mathcal L)=e(\B).
\]
In particular the native endpoint is equivalent in the two
dimensions, including for nondoubling halos.
\end{theorem}
\begin{proof}
We give the localization argument needed without scale invariance.
For a translation-invariant BF density basis with finite halo
define $\rho_\delta(\lambda)$ as in Theorem~\ref{sharpcommon}
with its own halo as cost and lists of diameter below $\delta$.
Then
\[
 e(\mathcal A)=
    \sup\{\lambda>0:\rho_\delta(\lambda)=0
                         \text{ for every }\delta>0\},
\]
with empty supremum zero. The upper bound is the fixed-height
weak estimate for one cutoff followed by truncation, as in that
theorem. For the converse the replication in \eqref{flood} must
avoid dilations. Use lists of diameter below $\min(1,\delta)$.
Among the unit lattice cubes choose $Q$ with $|U\cap Q|>0$ and
\[
 \frac{\int_{3Q}\Phi_{\mathcal A}(v)}{|U\cap Q|}
           \le 3^D\,\frac{\int_U\Phi_{\mathcal A}(v)}{|U|}
\]
in ambient dimension $D$, by summation. Every row meeting $Q$
is inside $3Q$ up to faces. Periodize $v\ind_{3Q}$ by taking
the maximum over integer shifts. Its cost per period is at most
the numerator and it succeeds on at least $|U\cap Q|$ per
period. Apply the random translations in \eqref{flood} and
restrict to the enlarged unit cube. The cost can be made arbitrarily
small at the chosen cutoff. Thus the construction with last
nonzero summand in Theorem~\ref{sharpcommon} applies unchanged,
using \eqref{boundedtest} for the bounded part. It attains the
same lower bound even for signed upper discrepancies of a
nonnegative input. Hence $e=0$ is equivalent to the native endpoint.

Tensor extension in Proposition~\ref{stageonly} gives
$e(\mathcal L)\ge e(\B)$. For the converse take
$\lambda>\eta>e(\B)$, so for some $\delta>0$ the horizontal
maximal operator truncated at $\delta$ has a fixed-height bound
at $\eta$ with cost $\int\Phi_\B$. Choose $0<c<1$ and
$\epsilon>0$ with $c\lambda/(1+\epsilon)^k>\eta$.
Consider a finite list of upstairs rows of diameter below
$\delta$ active on $|F|$ at $\lambda$, and take the disjoint
retained stage unions $V_j$ of Proposition~\ref{stageonly}.

For each transverse observer $y$ all permitted cubes of the
stage side $l=\lambda_j$ through $y$ can be enclosed in one of
at most $C_{k,\epsilon}$ boxes $y+B_b$ of side $(1+\epsilon)l$.
Round their lower corners down on a grid of mesh $\epsilon l$
relative to $y$. For a fixed $b$ set
$u_{y,b}(x)=\avg_{v\in y+B_b}(|F|\ind_{V_j})(x,v)$.
Each $x$ in the section of $V_j$ gives horizontal success at
$\eta$ on some $c u_{y,b}$. Thinning in Theorem~\ref{cost}
requires no dilations, so $G(t)=\int_0^t\Phi_\B(s)\,ds/s$ is
convex and $\log(1/c)\Phi_\B(ct)\le G(t)\le\Phi_\B(t)$.
In fact, for each fixed $b$, Jensen gives
\[
 \log(1/c)\Phi_\B(cu_{y,b}(x))
 \le \avg_{v\in y+B_b} G\bigl(|F(x,v)|\ind_{V_j}(x,v)\bigr).
\]
For each $v$ the set of $y$ with $v\in y+B_b$ has measure $|B_b|$.
Integration therefore cancels the averaging denominator.
The fixed-height bound and Fubini give
\[
 |V_j|\lesssim\sum_b\int\!\!\int\Phi_\B(c u_{y,b}(x))\,dx\,dy
      \lesssim_{c,k,\epsilon}\int_{V_j}\Phi_\B(|F|).
\]
The enlargement bound for discarded rows, disjointness and the
ordinary cube bound yield the upstairs fixed-height estimate at
$\lambda$ with cost $\int\Phi_{\mathcal L}(|F|)$.
The local characterization proves the claim.
\end{proof}

In particular the separated construction with sharp upper
error one in \cite[Theorem 2.1]{translationpaper} has the same
sharp error after this lift. The conclusion uses the
diameter truncations and the actual unscaled modular.

\subsection{What becomes of exact coincidence under projection?}

The comparison of Theorem~\ref{detectfunctions} prevents the
straightforward upward construction for a pair with opposite
full estimates. The following result concerns the specific
higher-dimensional pair made with rational box cuts in
\cite[Theorem 1.1, Sections 1.1--1.2]{exact}.
It concerns the \emph{unweighted images of the open sets}.

\begin{theorem}[Proper linear images of the pair with rational cuts]\label{cutimages}
Let $\mathcal G\subset\mathcal D$ be that pair in dimension
$D\ge2$, with prescribed order $A$ as in \cite[(1.a)]{exact}.
Thus $A$ is finite, equals $t$ on $[0,1]$, has $A(t)/t$
nondecreasing for $t>0$, and satisfies $A(2t)\lesssim A(t)$
and $A(t)\gtrsim t(1+\log t)$ for $t\ge1$.
Let $P:\R^D\to\R^q$ be a surjective linear map,
$1\le q<D$, and $T=\{0\}\times\R^{D-1}$. Then
\[
                        P\mathcal G=P\mathcal D .
\]
If $\ker P\subseteq T$, the common image is negative with halo
comparable to $A$. Otherwise the common image has linear halo
order and differentiates $L^1_{\rm loc}$.
\end{theorem}
\begin{proof}
We specify the construction data used here. Apart from cubes
and a second family of full parents common to both bases, the
larger basis adds full first-family parents
$R_i=G_i\times Q$, where $G_i\subset(0,1)$ is a finite union of
open intervals and $Q=(0,1)^{D-1}$. All translates and positive
dilates are included. The smaller basis contains the variants
$V=R_i\cap O$ from \cite[(1.h)]{exact}, where $O$ is a finite
union of rational open boxes, $|V|>|R_i|/2$, the diameter is
unchanged, and there are finitely many strict upper volume
constraints on the nonfree columns. At least one variant exists
by \cite[Lemma 1.2]{exact}, applied to the constant test on the
parent at a strict lower threshold.

Fix a variant and keep its free columns. The boundary of $R_i$
is compact and null. Enlarge $O$ by a finite union of rational
open boxes covering that boundary, of total volume less than the
minimum of the positive slacks in the constraints, with any
positive budget if there are no constraints. The new variant
$V'$ is still allowed. In particular it contains the intersection
of $R_i$ with an open neighbourhood of its whole boundary, and
$\diam V'=\diam R_i$ by inclusion. Each fibre meeting $R_i$ meets $V'$.
Indeed move from an interior point along a nonzero kernel vector
to the first exit. Points just before the exit lie in the added
open cover. Thus $PV'=PR_i$. Linear images commute with the
allowed transformations, proving equality.

If $\ker P\nsubseteq T$, then $P|_T$ is onto, since a kernel
vector can cancel the first coordinate of any preimage. All
normalized parents have bounded diameter and their images
contain a translate of $P(\{0\}\times Q)$ of fixed positive
$q$-volume. Each variant has a transverse slice with measure
greater than $1/2$ by Fubini. Its image has measure at least
$c_P>0$ by Fubini again in fixed kernel and complementary
coordinates, since the slices lie in the bounded cube $Q$.
The projected ordinary cube also has fixed positive volume.
Cube enclosure gives the linear conclusion.

If $\ker P\subseteq T$, the functional $(x,y)\mapsto x$
factors through $P$. Choose $P(1,0)$ as the first target basis
vector and complete it by a basis of $P(T)$. In these coordinates
$P(x,y)=(x,Ly)$ with $L$ onto $\R^{q-1}$.
For $q=1$ omit the transverse factor. The projected full parents
have the form $G_i\times LQ$. For every cut,
$|PV|\gtrsim_P |V|\gtrsim |G_i|$ by the same bounded-fibre
argument. Enclose $LQ$ in a fixed translate of an axis-parallel
cube. The family of these enlarged projected parents is a fixed
transverse linear rescaling of the coordinate projections of
the full parents. The latter have halo at most that of
$\mathcal D$ by Lemma~\ref{slab}, since the omitted sections
are constant on each projected parent. Doubling of $A$ absorbs
the fixed enclosure ratio for cuts and parents. The projected
ordinary cubes contribute only linear order.

For the reverse estimate we use two facts from the construction
in \cite[Section 1.5]{exact}. The second family supplies horizontal
indicator tests of order $A$ using translates at one common scale.
The first supplies a finite-$A$-cost line function with unbounded
averages along translates of $sG_i$ with $s\to0$ on a positive
measure set. The horizontal lower tests extend over $LQ$ by the
large slab argument. For the witness, extend constantly on a
bounded transverse box with the unit cube in its interior.
Translate $sLQ$ through the observer in that cube. The diameters
tend to zero and the averages agree eventually. The tensor has
finite native cost by the upper estimate. Since both images
contain all these parents, both are negative.
\end{proof}

The image of the smaller basis can therefore be negative even
though the smaller basis is positive. The boundary cover gives a cut meeting
every fibre that meets the parent. The projected set records only
this incidence. The pushforward of normalized volume also records
the retained fibre volumes. The theorem does not identify those
pushforwards.

\clearpage
\subsection{Lifting and descent for the eight families}\label{register}
Here a cube lift is admissible in the sense of
Theorem~\ref{anylift}. A tensor is extended on a bounded slab,
and its descent retains the original variables. A statement
about these witnesses makes no assertion about arbitrary
linear images or all possible sections.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.255\linewidth}
 >{\raggedright\arraybackslash}p{.326\linewidth}
 >{\raggedright\arraybackslash}p{.367\linewidth}@{}}
\toprule
Example & Lifting & Descent\\
\midrule
$t^p$, $p>1$ &
Every admissible cube lift preserves the native class on tensors. &
The endpoint is equivalent. Infinite upper averages admit a transformed slice as above.\\[4pt]
$t^p L(t)^\beta$ on the line, $p>1$, $\beta\ne0$ &
Every admissible cube lift preserves the same correction by Corollary~\ref{allbeta}. &
Native tensors descend. The transformed slice uses lower type $1<q<p$.\\[4pt]
Critical products of $r$ special line bases &
Pure power factors give $B=p(r-1)$. A further cube lift keeps $B$ fixed. &
For $\beta_i\ge0$ use Proposition~\ref{sectionloss}. For mixed signs Theorem~\ref{sectiondual} tests survival.\\[4pt]
$t L(t)^\beta$, $\beta\ge1$ &
The synchronized construction preserves the class. Two independent blocks restore positivity. &
Retaining the line recovers the synchronized example. Projection of a positive lift can be negative.\\[4pt]
$t\exp((\log t)^\gamma)$, $0<\gamma<1$ &
Prescribed-growth synchronization works. Two independent blocks restore positivity by Proposition~\ref{subpowerlift}. &
The synchronized tensor descends with the same order. A comparison only of logarithms requires the separate cost test above.\\[4pt]
$e^{t-1}$ &
Every admissible cube lift preserves the class and sharp error one. &
The same tensor descends. The separate fixed-diameter blowup example is outside the native class.\\[4pt]
Separated translation stages &
Match the cube to each stage. No doubling is needed. &
The endpoint and sharp error agree by Theorem~\ref{stageerror}. This uses separated meshes.\\[4pt]
Identical finite-height tests with opposite behavior &
Simple cube menus cannot preserve the indicator identity. The public construction cuts in all variables. &
For the pair of Theorem~\ref{cutimages} the unweighted images coincide. Keeping the first coordinate gives two negative images, dropping it gives two positive ones.\\
\bottomrule
\end{tabular}
\end{center}

The table uses the specified examples and hypotheses. The
weighted line models of Proposition~\ref{weightedlines} obey the
tensor identity with their given probability laws, and projecting
those product laws back recovers the same weights. The abstract
construction of Theorem~\ref{treethm} has no prescribed Euclidean
projection. Neither example supplies an additional unweighted
convex counterexample.

\subsubsection*{Which additional properties belong to which example?}
The same growth order can describe different geometric constructions.
We record the distinctions relevant to the table. The existence
inputs below are identified by their sources. The transfer assertions
use the results proved here.

\emph{Location of the correction.}
Section~\ref{twomechanisms} includes a correction on the line of
either sign, an example with no limiting power index, and critical
products whose first correction occurs in any prescribed dimension
$m\ge2$. In particular, $t^pL(t)^p$ in the plane can come from
the same order on the line or from two independent pure powers.
In the second case the projection onto a factor has lost the
logarithm. There are also compatible products with a pure power
in just one prescribed dimension. For mixed signs and unequal
powers the convolution and the series following
Theorem~\ref{sectiondual} answer separate questions. The first
computes the new order. The second determines whether \emph{some}
native divergent function from the retained factors survives.
For preservation of \emph{all} native inputs under a product
extension the argument of Theorem~\ref{anylift} gives the ratio
test. Indeed the slab integral is a fixed multiple of the
integral of the new gauge on the old space. At lower type one even the number of
independent transverse scales matters, as Theorem~\ref{onecoord}
illustrates.

\emph{Products below the critical exponent.}
The transverse factor can be much more general than a cube,
as in \cite{perspective}. Let $\B,\mathcal A$ be
homothety-invariant BF density bases in separate variables.
Suppose $\Phi=\Phi_\B$ is doubling,
$\Phi(vt)\gtrsim v^p\Phi(t)$ for $v,t\ge1$, and
$\Phi_{\mathcal A}(t)\lesssim t^q$ for $t>1$, with $1\le q<p$.
Then the independent product has order $\Phi$ and the same
native endpoint status as $\B$. Here is a direct verification.

For any $q<r<p$, the transverse maximal operator satisfies
\[
       |\{M_{\mathcal A}g>1\}|
          \lesssim \int_{\{|g|>1/2\}} |g|^r .
\]
Discard $|g|\le1/2$ and split the rest at
$2^{j-1}<|g|\le2^j$, $j\ge0$. Give the $j$th term threshold
$c2^{-\epsilon j}$, the thresholds summing to $1/2$, with
$q(1+\epsilon)<r$. The indicator test on its support costs
at most a constant times $2^{q(1+\epsilon)j}$ times the
support volume, proving the estimate. Apply it on slices to
$g=M_\B v$ in the first variables. This composition dominates
the product maximal function of $v$. With $v=t\ind_E$,
the upper bound after integration is at most
\[
   C |E|\sum_{j\ge0:\,2^{j-1}<t}
              2^{rj}\Phi(2^{1-j}t)\lesssim |E|\Phi(t)
                \qquad(t>1).
\]
This uses the lower type for $j\ge1$ and doubling for $j=0$.
The reverse halo bound follows by testing on a product with
a transverse box and using small transverse rows. Thus the
product is a density basis. If the base is positive, apply
Theorem~\ref{cost} to $\{M_\B v>2^{j-1}\}$ after discarding
$|v|\le 2^{j-2}$. In place of the preceding sum one obtains
\[
 C\int\sum_{j\ge0:\,2^{j-2}<|v|}
            2^{rj}\Phi(2^{2-j}|v|)\lesssim\int\Phi(|v|).
\]
Indeed when $j\ge2$ occurs in the sum, $2^{2-j}|v|>1$.
Lower type with dilation $2^{j-2}$ bounds that summand by
$C2^{-(p-r)j}\Phi(|v|)$. Doubling handles $j=0,1$, including
$|v|\le1$. Slicing can first be done on bounded
inputs of bounded support as in Theorem~\ref{trans}, followed
by monotone truncation. Apply the finite cost criterion to the
product. In the negative case every native witness lifts on
a slab by the tensor identity and comparability of the gauges.
This proof explains the strict gap in the exponents. At equality
the series need no longer converge uniformly, and the critical
products in the table give an actual change of cost.

\emph{Simultaneous divergence.}
For a continuous $\Gamma$ equal to $t$ up to one suppose
\[
        v^P\le\Gamma(vt)/\Gamma(t)\le v^Q
              \quad(v,t\ge1),\qquad 1<P\le Q<\infty .
\]
In \cite[Theorem 1.1]{dualitypaper} the input space is the
nonnegative cone on $[-1,5]$ with the Luxemburg norm for
$\int_0^t\Gamma(s)\,ds/s$. One dense $G_\delta$ of inputs
works for a conull set of sequences under a full-support product
law on sequences of finite unions of dyadic-endpoint intervals.
The sequence set is stable under finite changes. For every
sequence in it and every infinite subsequence, the invariant
basis generated by that subsequence has order $\Gamma$ and each
of these zero-extended inputs has infinite upper averages
throughout $[0,1]$. Corollary~\ref{allbeta} and its proof
transfer the very same inputs on a slab to every admissible cube
lift, simultaneously at every interior transverse point. There
is no assertion of residuality in the full higher-dimensional
input space. Nor is a growth order a numerical halo. For each
such $\Gamma$, \cite[Theorem 7.1]{dualitypaper} gives continuum
many distinct negative halo functions of that order in every
finite dimension. Another form of multiplicity in
\cite{perspective} uses almost-disjoint prototype families with
one common witness. For lifts with comparable halos the
tensor identity preserves that witness on a fixed interior slab.
The comparison constants may depend on the individual lifts. It does not certify a new count of distinct
numerical halos. Positive families with almost-disjoint
prototype lists occur as well \cite{positive}. The finite
incidence example in \cite{perspective} distinguishes restricted
and full weak bounds before closing the prototypes under all
homotheties. The orbit estimate is an additional requirement.

\emph{Geometry and the largest differentiated class.}
For $d\ge2$, \cite[Theorem 11.1 and Corollary 11.2]{dualitypaper}
give connected examples and analytic variants with positive
proper linear images. In the box-union construction each proper
surjective linear image is generated by the corresponding image
of the open cube. The analytic construction can also accommodate
a prescribed finite number of holes. This geometry requires a
separate construction in the original dimension. For the examples
specified in \cite[Theorem 11.5]{dualitypaper}, including the cube
lifts covered there, the sharp rearrangement-invariant test on
the unit cube with zero extension is
\[
  \int_0^1 f^*(s)\,dH(s)<\infty,\qquad
  H(s)=1/\Gamma^{-1}(1/s),\quad H(0)=0 .
\]
Here $f^*$ rearranges $|f|$ in decreasing order. In particular
the power test gives $L^{p,1}$. The result concerns all
rearrangements of an input. A single function outside that class
need not diverge in its given placement.

\emph{Identical tests and restricted diameters.}
For each fixed finite number of heights the invariant pair
in \cite{exact} agrees on those tests. The pair may depend on
the number of heights. Agreement for one pair at \emph{all}
finite heights would pass to arbitrary nonnegative inputs by
monotone convergence. Theorems~\ref{detectfunctions}
and~\ref{cutimages} distinguish taking a transverse product
from constructing matching tests directly. At the logarithmic
boundary the example of \cite{exact} has a common profile
$tF(4+\log t)$ with $F$ increasing and concave and
$F(x)/x\to1$. The coefficient one and the equality for every
nonempty diameter restriction are stronger than two-sided order.

Without dilations,
\cite[Theorems 4.1, 5.1, 6.1 and Corollary 6.6]{translationpaper}
treats the sharp lower coefficient $2^d$ at the order
$t\log t/\log\log t$ and examples of both signs at any prescribed
coefficient $K\ge2^d$. In the nested triple there the first
two bases are positive and the third negative, despite pointwise
agreement on indicators for every restriction of diameters.
Agreement of the three halos for a fixed restriction must be
distinguished from independence of the restriction.
The recurrent pair of \cite{continuouspaper} has a single
continuous halo for every nonempty restriction, including each
singleton, with value one at one and leading coefficient $2^d$
at infinity. The two bases have opposite endpoints.
In the array models of \cite{exceptionpaper}, the leading
equivalent can agree while restriction to a compact band of
diameters gives strictly smaller values at large heights.
Even one diameter can be exceptional for the right limit at
one with the principal arrays and auxiliary autocorrelations
held fixed. Neither conclusion about prescribed diameters
follows just from the slab identity. The separate
nonrecurrent example of \cite[Theorem 2.1]{translationpaper}
has upper differentiation error one. The stage transfer
in Theorem~\ref{stageerror} requires its own mesh assumptions.
Outside translation invariance even arbitrarily slow divergence
of $\Phi(t)/t$ is possible \cite[Appendix A]{translationpaper}.

\emph{Amplitude and the observation rule.}
For the exponential example the native error and the
all-finite-$L^p$ example with prescribed diameters involve
different inputs. The proof of Corollary~\ref{exptransfer}
and the exponential application above explain why the larger
failure cannot occur at the native cost. For the exponential
model of \cite{finitepaper} the maximal rearrangement-invariant
differentiation class on the unit cube is the exponential heart
(all positive exponential moments finite). The same reference
also gives analytic power examples with simultaneous prescribed
diameters, a separate $tL(t)$ example with a compactly supported
$L\log L$ witness diverging throughout the closed cube, and
a distinction between probability and mean convergence over
anchors. The last comparison changes the observation rule.

In the signed problem
of \cite{denjoy}, bounded component count after cancellation
governs almost-everywhere approximate recovery on the line.
At a prescribed point one also needs a positive lower bound
on the occupied fraction of the hull. Its counterexamples use
exceptional placement probabilities for signed increments.
They answer a different question from the BF supremum over
all observers considered here. Even in the signed setting,
reproducing a weight by projection can increase the variation
budget. The nine-cell example of \cite{denjoy} has variation
four while its least indicator lift has variation five.

\subsection{When is existence equivalent to existence on the line?}\label{onedexist}

Three different quantifiers enter the dimensional question.
One can prescribe an upper bound for the halo, prescribe its
two-sided order, or fix the actual basis and ask for a transfer
of that example. The first two questions allow a change of basis.

For $1\le d<\infty$ write $N_d^{\le}(A)$ for existence in $\R^d$
of a homothety-invariant BF density basis of bounded open sets
with $\Phi_\B(t)\lesssim A(t)$ for $t>1$ that fails to
differentiate some $f$ with $\int\Phi_\B(|f|)<\infty$ on a set
of positive measure. In $N_d(A)$ require instead
$\Phi_\B(t)\asymp A(t)$. These are native statements. The
upper-bound version does not require $\int A(|f|)<\infty$.
Constants may depend on the dimension. Let $A$ be finite and
positive above one and equal to $t$ on $[0,1]$.

\begin{theorem}[Existence at a prescribed order]\label{dimexist}
For any such upper bound, without doubling,
\[
 \begin{aligned}
 N_1^{\le}(A)&\ \Longleftrightarrow\ (\exists d\ge1)\ N_d^{\le}(A)
              \ \Longleftrightarrow\ (\forall d\ge1)\ N_d^{\le}(A)\\
              &\ \Longleftrightarrow\quad
              \inf_{t>1}\frac{A(t)}{t(1+\log t)}>0 .
 \end{aligned}
\]
For a doubling $A$ the corresponding two-sided statement is
\[
 \begin{aligned}
 N_1(A)&\ \Longleftrightarrow\ (\exists d\ge1)\ N_d(A)
       \ \Longleftrightarrow\ (\forall d\ge1)\ N_d(A)\\
 &\ \Longleftrightarrow\quad
 A(t)\gtrsim t(1+\log t),\quad
 \sup_{1\le s\le t}\frac{A(s)}s\lesssim\frac{A(t)}t
                   \quad(t>1).
 \end{aligned}
\]
In both displays one can replace the existential statement
by existence in any one specified dimension. In the second,
if $A(t)/t$ is nondecreasing, only the logarithmic lower
bound has to be tested. Whenever the indicated conditions hold, there are negative
examples generated by finite unions of open boxes with a compactly
supported nonnegative native witness having infinite upper averages
everywhere on the closed unit cube.
\end{theorem}
\begin{proof}
We use two geometric results of \cite{dualitypaper} explicitly.
Corollary 14.4 there gives $L^1$ differentiation in every finite
dimension when $\liminf_{t\to\infty}\Phi_\B(t)/(t\log t)=0$.
A native input is integrable since $\Phi_\B(t)\ge t$. Hence
negativity forces a positive lower limit, with infinity allowed.
The inequality $\Phi_\B(t)\ge t$ handles the remaining bounded
range. This proves necessity for both growth questions.
Comparability to a halo also forces the second inequality of
the second display by monotonicity of $\Phi_\B(t)/t$.

For the first converse apply \cite[Corollary 12.7]{dualitypaper}
to $t(1+\log t)$ above one. For the second define
\[
             A_0(t)=t\sup_{1\le s\le t} A(s)/s
                  \quad(t>1),\qquad A_0(t)=t\quad(0\le t\le1).
\]
By hypothesis $A\le A_0\lesssim A$ and $A_0(t)/t$ is
nondecreasing. Thus $A_0$ is doubling and dominates a fixed
multiple of $t(1+\log t)$ above one. The same corollary applied
to $A_0$ gives the stated witnesses in every finite dimension.
To see that the closed-cube convention entails no extra
hypothesis, use an affine homothety $T$ mapping the closed
unit cube inside the open unit cube of divergence. Replace the
witness $f$ by $f\circ T$. Its cost changes by the constant
$|\det DT|^{-1}$ and every witnessing row pulls back to a row
of the same basis, with unchanged average. These are the
geometric existence inputs to the equivalences.
\end{proof}

In particular, starting with a negative basis in any finite
dimension, one can always find a negative line basis whose halo
is bounded above by a constant times the original halo. If the
original halo is doubling, take $A=\Phi_\B$ to get the \emph{same
order} on the line. The new line basis is produced from the
growth function. The proof uses no projection of the original
regions. Without prescribing a growth function at all, the
one-dimensional and all finite-dimensional existence statements
are true already with $A(t)=t(1+\log t)$ above one.

There is also a sharp distinction between order and equality.
For $A(t)=tL_0(t)$ with $L_0$ positive, nondecreasing, slowly
varying, and $L_0(t)/\log t\to\infty$,
\cite[Theorem 14.5]{dualitypaper} gives examples with
$\Phi_\B(t)/A(t)\to1$ in every dimension. Even this stronger
limit does not specify the values at finite arguments.

\begin{proposition}[A fixed line and a fixed lift]\label{actualdim}
Let $\mathcal A$ be a line basis with halo $\Phi$ and let
$\mathcal H$ be an admissible cube lift of it as in
Theorem~\ref{anylift}, with halo $\Psi$.
\begin{enumerate}
\item Let $f$ have finite $\Phi$-cost and fail differentiation
on a set of positive measure on the line. Its extension by a
nonempty bounded open box indicator is a native counterexample
upstairs if and only if $\int\Psi(|f|)<\infty$. For a negative
line basis, \emph{all such native counterexamples} pass this test
if and only if $\Psi\lesssim\Phi$. For doubling $\Psi$, at least
one passes if and only if $\inf_\F a_\Psi(\F)=0$ on the line.
\item If $\Phi$ has lower power type greater than one,
$\mathcal H$ is negative if and only if $\mathcal A$ is negative.
This holds for every allowed cube menu and every target
dimension. The equivalence in this part also holds for a
general upstairs family $\mathcal H$ of halo $\Psi$ satisfying
the two comparisons of Theorem~\ref{down} with line base
$\mathcal A$, still assuming lower power type greater than one.
\item If $\Psi\asymp\Phi$, negativity downstairs implies
negativity upstairs without a lower power assumption. This
holds for the cube menus and, more generally, for any
homothety-invariant BF lift projecting onto $\mathcal A$ with
$M_{\mathcal A}\le bP_{\mathcal H}$ for a fixed $b\ge1$.
If the common order is nondoubling, both bases are negative.
\end{enumerate}
\end{proposition}
\begin{proof}
Theorems~\ref{anylift} and~\ref{survive} give the tensor tests.
For necessity for all failing inputs one may add the disjoint
bad-cost example far from a bounded region of failure, as after
Theorem~\ref{survive}. For the cube menus part (2) follows from
Corollary~\ref{exptransfer}, including for nondoubling halos.
For the more general comparisons the two-sided estimate for
$e$ in that same corollary suffices. Here is also a direct check
of the endpoint classification. Apply Theorem~\ref{down} if
$\Phi$ is doubling. Otherwise the first part of its proof
still gives, with $b,c\ge1$ and $t>1$,
\[
 \Phi(t)\le\Psi(bt),\qquad
 \Psi(t)\le\Phi_{\mathcal A\otimes\Q_k}(ct)
          \lesssim H_1(2ct)\lesssim\Phi(2ct).
\]
The last bound uses only the lower power type in the dyadic
sum of Corollary~\ref{powers}. Thus the upper family has finite
halo and is a density basis by \eqref{boundedtest}. If $\Psi$
were doubling, then for $t>2c$ we would have
$\Phi(2t)\le\Psi(2bt)\lesssim\Psi(t/(2c))\lesssim\Phi(t)$.
On the remaining bounded
range doubling follows from finiteness and normalization.
This contradicts the hypothesis, so both bases are negative
by Theorem~\ref{cost}.
For (3), doubling is invariant under two-sided comparison of
normalized gauges. In the nondoubling case apply
Theorem~\ref{cost} to both bases. Otherwise suppose the lift is
positive, so $W_{\mathcal H}(\Psi)$ holds. Apply the projected
comparison and Lemma~\ref{slab} at height $\lambda/b$ to obtain
\[
 |\{M_{\mathcal A}f>\lambda\}|
 \lesssim \int\Psi(b|f|/\lambda)
 \lesssim \int\Phi(|f|/\lambda).
\]
Indeed the volume of the transverse box cancels from the
upstairs bound, and bounded compact truncations suffice.
Theorem~\ref{cost} gives positivity downstairs. For cube
menus $P_{\mathcal H}=M_{\mathcal A}$ by constant sections.
\end{proof}

For example, a realized line halo of order $\exp(a t^\nu)$ at
infinity, $a,\nu>0$, keeps its order under the lifts of
Theorem~\ref{unshifted}. For $\exp(t-1)$ the line construction
is \cite[Theorem 5.1]{finitepaper}. We make no general
two-sided realization claim for arbitrary nondoubling $A$.

\emph{Why the class of bases matters.}
Even for a pure power, the examples of
\cite[Theorem 11.1]{dualitypaper} have positive proper linear
images. Conversely, Corollary~\ref{flip} gives a negative line
with a positive higher-dimensional product. The equivalence of
Theorem~\ref{dimexist} survives both phenomena. If one requires
connected rows in all dimensions, the line assertion is false
whereas higher-dimensional counterexamples exist. For convex
rows the line assertion is again false. Proving that every
negative convex basis would give a negative \emph{convex} line
basis would itself prove the convex native conjecture. Realizing
the same growth on disconnected line sets does not give that
implication.

\section{Limits of transfer by full assignment}\label{limits10}

A transverse product can be used to estimate a horizontal
average. To recover the original halo cost one must account for
the increase in the indicator halo upstairs. Here we determine
exactly when the full assignment in \eqref{assoutputs} is
available and give a separate comparison theorem for intermediate
families. We make no assumption that every convex density basis
differentiates its native class.

Use $h(t)=\Phi_\B(t)/t$, $h_l=h(2^l)$ and
$\tau(R)=\diam(R)/|R|^{1/d}$. For a convex density basis fix
$A$ such that $h(t)\lesssim(1+\log t)^A$ for $t\ge1$, as supplied
by \cite[Theorem 1.1]{convexpaper}. We use
$|R-R|\lesssim_d|R|$ for bounded open convex rows. Indeed, choose
an inscribed simplex of volume greater than half the supremum.
Replacing each vertex in turn shows that all barycentric coordinates
of every point of $R$ have absolute value at most two. In these
coordinates the difference body lies in a fixed bounded set.
\subsection{The precise limit of full assignment}

There is an obstruction even when the shapes have no common
orientation. The argument uses two independent grids of labels
as in Theorem~\ref{triad}, with an additional periodicity that
allows many short translations to preserve the input weight.
In this subsection $d_n$ is always computed for the fixed number
and dimensions of the transverse blocks in
Theorem~\ref{descentassign}.

\begin{theorem}[Thin shapes and the assignable mass]\label{randomobstruct}
Let $\B$ be a homothety-invariant convex BF density basis
with $\sup_{R\in\B}\tau(R)=\infty$. Then, for every $n\ge1$,
\begin{equation}\label{sharpassign}
 \inf_{\F}\ \sup_{\text{assignments at }n}\sum_i b_{in}
                        \asymp_d \frac1{d_n} .
\end{equation}
The infimum is over all nonempty finite lists. Moreover no
uniform common-centre packing as in \eqref{starpackhyp} exists,
even allowing arbitrary star-shaped enclosures of fixed volume
ratio. The lists realizing the upper bound in \eqref{sharpassign}
may be chosen to satisfy \eqref{adaptivecharge} simultaneously
at all levels with a uniform constant. The lists may depend on $n$.
\end{theorem}
\begin{proof}
The lower bound in \eqref{sharpassign} holds for every list.
Use the entire list with weight one and partition $U$ among its
rows at $j=0$. We construct the upper example for fixed $n$ and
an arbitrary integer $N\ge5$. Put $S=2^{n/d}$. Constants in the
final bounds are independent of $n,N$.

\emph{Prototypes and grids.}
For convex rows the simplex estimate in the proof of
Corollary~\ref{triadcor} gives $|R|\gtrsim_d w_*(R)^d$.
Thus unbounded $\tau$ forces unbounded $\diam R/w_*(R)$.
By the width argument in Theorem~\ref{triad} there are fixed
orthogonal unit vectors $e,f$ for which $w_f/w_e$ can be
arbitrarily small. Choose $N$ convex prototypes $A_i$ containing
zero. Put
\[
 K_i=A_i-A_i,\quad
 a_i=w_e(A_i),\quad b_i=w_f(A_i),\quad
 \rho_i=\sup\{r:r f\in K_i\},\quad v_i=|A_i|.
\]
Here $a_i,b_i$ are widths, unrelated to the parameters of
Theorem~\ref{descentassign}. We have $0<\rho_i\le b_i$,
$A_i\subset K_i$, and $|K_i|\lesssim_d v_i$.
Choose a small $\eta>0$ depending on $N,d$ only.
The mesh of grid $X_i$ on the $e$-axis is $u_i=a_i/\eta$.
The mesh $l_i$ of grid $Y_i$ on the $f$-axis is at least
$100S b_i/\eta$. Its period $P_i$ is a power of two (integer exponents
of either sign are allowed) with
$P_i/l_i$ an integer at least $1/\eta$.
Require, whenever $i<k$,
\[
  u_i\le\eta a_k,\qquad l_k\le\eta b_i,\qquad
  P_k\le \rho_i,\qquad 8S b_k\le\rho_i .
\]
To arrange this, fix an integer $H\ge 1/\eta$ and use this
same number of cells in each period. At step $k$ first
choose a sufficiently large $a_k$, then rescale a sufficiently
thin shape to that width so $b_k$ is as small as needed. Take
$P_k$ the least power of two above $100 H S b_k/\eta$ and
$l_k=P_k/H$. All earlier requirements hold by taking $b_k$
small enough. In particular no lower bound on $\rho_k/b_k$
is needed.

Shift each grid independently and uniformly over a mesh. Label
its half-open cells independently and uniformly from
$\{1,\ldots,N\}$, repeating the labels of $Y_i$ every $H$ cells.
Use independent labels for all distinct grids and all cells
within one period, with no repetition imposed on $X_i$.
Denote the observed labels by $X_i(x),Y_i(x)$. Define
\[
       E_i=\{X_i=Y_i\},\qquad
       w=N^{N-1}\ind_{\bigcap_i E_i}.
\]
Thus $\mathbb E w(x)=1/N$ for each $x$.

\emph{Good translates.}
For a fixed $x$ call $x+A_i$ good if $x\in E_i$, the coarse
labels $X_k$ for $k\ge i$ and $Y_k$ for $k\le i$ are constant
on $x+2K_i$, the latter $Y_k$ also being constant on
$x+K_i+[-4S b_i,4S b_i]f$, and
\begin{equation}\label{rowmass}
        \int_{x+A_i}w\ge v_i/2,\qquad
        \int_{x+2K_i}w\le 2|2K_i|.
\end{equation}
The probability of a boundary of any of these coarse grids
meeting its specified interval is $O(N\eta)$ by the chosen
meshes. Conditional on the shifts avoiding such boundaries
and on all coarse labels, suppose $x\in E_i$. On each of the
two domains in \eqref{rowmass} the conditional mean of $w$ is
one. Each of the other $N-1$ equalities tests one fine label
against a fixed colour.

For clarity, the conditional variance of the mean of $w$ on
either domain is at most $C_{d,N}\eta$. Fix all the shifts
first and condition only on the coarse labels, leaving all fine
labels independent. The bounds below are uniform in the fixed
shifts with the required boundary avoidance. The one-dimensional
projection of uniform probability on a convex body of width
$b$ has density at most $C_d/b$. Indeed, joining any section
to an interior point towards the farther end gives a cone of
height arbitrarily close to at least $b/2$ and contained in the
body apart from its boundary. Thus two independent points land
in the same fine $X_k$ cell with probability $O_d(u_k/a_i)$.
For a fine $Y_k$ label the corresponding probability of the
same cell index modulo $H$ is
$O_d(l_k/b_i+ l_k/P_k)$, by counting the repetitions of one
cell across the projected interval. All these bounds are
$O_d(\eta)$ uniformly in the shifts. Here a collision means reuse of the same random cell variable,
including repetitions modulo $H$. Distinct random variables may
have equal realized colours and are still independent. Outside
the union of the collision events the two points use disjoint
sets of fine random variables, so the conditional covariance is
zero. Bound its absolute value elsewhere by $2N^{2N-2}$ and
integrate.
This proves the variance assertion.

The events $x\in E_i$ are independent with probability $1/N$.
By Chebyshev's inequality and a union bound for the failed
coarse and fine tests, choosing $\eta$ small enough gives
\[
       \Pr\{x+A_i\text{ is good for some }i\}
        \ge 1-(1-1/N)^N-C_{d,N}\eta\ge 1/2.
\]
Choose an observation cube $Q$ large enough that
$Q+2K_i\subset 3Q$ for all $i$. There is a realization with
good observers of measure at least $|Q|/4$ in $Q$ and
\[
 \int_{3Q}w\le 8|3Q|/N,\qquad
 \int_{3Q}\exp\Big(\sum_i\ind_{E_i}\Big)\le8 e^{e-1}|3Q|.
\]
Indeed the probability of the first event is at least $1/3$
by the expected good volume. The other two fail with probability
at most $1/8$ each, by Markov and
$\mathbb E\exp(\sum_i\ind_{E_i}(x))=(1+(e-1)/N)^N\le e^{e-1}$.
Measurability follows from the finite grid tests on bounded
intervals and Fubini. In detail, each region on which a
coarse label must be constant projects onto an open interval.
Testing constancy on its rational points suffices, since each
cell meeting that open interval meets it in positive length.
The two translated integrals in \eqref{rowmass} are jointly
measurable in the translation and the random data by Tonelli.
Good rows are open and contain their observers. Take a
finite subcollection with union $U$ of volume at least
$|Q|/8$, by inner regularity. In particular
$\int_U w\lesssim_d |U|/N$.

\emph{Translations preserving the weight.}
For each $k$ let $D_k$ be the least power of two at least
$2\rho_k$, so $D_k<4\rho_k$. For any good row $R=x+A_k$ and
$0\le r\le S$ an integer,
\begin{equation}\label{invariantgrid}
                w(z+rD_k f)=w(z)\qquad(z\in R).
\end{equation}
Indeed all $X$ labels stay fixed by orthogonality, earlier and
current $Y$ labels by the buffer in the definition of a good
row, and later $Y$ labels by periodicity, since $P_l$ divides
$D_k$ for $l>k$. The copies of $R$ are disjoint, since the
difference of two shifts is outside $K_k$. If $i<k$ these shifts
belong to $K_i$ because $4S\rho_k\le\rho_i/2$.

\emph{All sublists and expansion centres.}
Fix any nonempty sublist $J$ and any $j=0,\ldots,n$.
Put $s=2^{j/d}$. Within each type $i$ retain a maximal set of
representatives whose translation points $x$ are separated by
at least $12s$ in the norm with unit ball $K_i$. Write
$\mathcal R_i$ for these representatives. Each row
in $J$ has a representative of its own type within $12s$ in
that norm. The expansions by $s$ of all rows assigned to this
representative, about \emph{any} points of their rows, lie in
$x+15sK_i$. Thus the union of the expanded rows has measure
at most $C_d s^d V$, where
\[
                V=\sum_i v_i\#\mathcal R_i,\qquad
                T=\sum_i\sum_{R\in\mathcal R_i}\ind_R.
\]
For one type $k$ all the translates
$R+rD_k f$, $R\in\mathcal R_k$, $0\le r<\lfloor s\rfloor$,
are disjoint. Indeed $f$ has norm $1/\rho_k$ for the norm
with unit ball $K_k$. Each shift has norm $rD_k/\rho_k<4s$.
Thus the copies from different representatives lie in disjoint
$x+5sK_k$, and those from the same one are disjoint by construction. If $R'=x'+A_i$ is a representative
of an earlier type $i<k$, translating the intersections
$R'\cap R$ gives disjoint pieces inside $x'+2K_i$. By
\eqref{invariantgrid} and \eqref{rowmass},
\[
 \lfloor s\rfloor\sum_{R\in\mathcal R_k}\int_{R'\cap R}w
                  \le\int_{x'+2K_i}w\lesssim_d v_i .
\]
Consequently $\int Tw\ge V/2$. The diagonal contribution to
$\int T^2w$ is $O_d(V)$ by the upper bound in \eqref{rowmass},
and distinct representatives of one type are disjoint. Sum the
last display over the at most $N-1$ later types for each $R'$
and then over $R'$. Since $\lfloor s\rfloor\ge s/2$, this gives
$\int T^2w\lesssim_d(1+N/s)V$. Cauchy--Schwarz on $U_J$ gives
$V\lesssim_d(1+N/s)\int_{U_J}w$. Disjointness at this scale
therefore gives, indexing individual rows by $a$,
\[
 \sum_{a\in J}2^{-j}|W_{Jaj}|
       \lesssim_d (1+N 2^{-j/d})\int_{U_J}w .
\]
Weight by $\lambda_J$, use $\sum_J\lambda_J\ind_{U_J}\le1$,
and sum over $j$. We obtain
\[
            \sum_a b_{an}\lesssim_d
                       \frac{1+(n+1)/N}{d_n}.
\]
Taking $N\ge n+1$ proves \eqref{sharpassign}.

\emph{The actual residual on these lists.}
For each type choose a maximal disjoint subcollection from that
type. Each omitted row meets a chosen translate of the same
prototype, hence lies in the translate of $2K_i$ about the
latter's translation point. The sum $V_0$ of the chosen volumes
therefore satisfies $V_0\gtrsim_d|U|$. Give the chosen rows
weights proportional to their volumes. Since each good row of
type $i$ lies in $E_i$, one has
$g_\pi\le (|U|/V_0)\sum_i\ind_{E_i}$. The extra exponential
estimate above gives $\int_U\exp(c_d g_\pi)\,d\mu\lesssim_d1$.
Indeed $U\subset 3Q$, $|Q|\le8|U|$, and we can take
$c_d\le V_0/|U|$ uniformly, so the exponential integral on $3Q$
controls this normalized integral on $U$.
As $h_l\gtrsim l$ by Theorem~\ref{triad}, the inequality
$(u-v)_+\le c_d^{-1}\exp(c_d(u-v))$ proves
\eqref{adaptivecharge} with zero assignments by summing
$2^l\exp(-c_d C h_l)$ and choosing $C$ large. The vector is
independent of $l$.

Finally suppose a sublist has a common centre and star-shaped
enclosures of volume ratio at most $B$. Its union has measure
at most $C_{d,B}\sum_{i\ {\rm represented}}v_i$.
Indeed, for each type send the inscribed simplex used at the
start of this section to a fixed regular simplex of inradius one.
The barycentric bound puts the normalized translates between unit
balls and fixed larger balls about the same respective centres.
The cone from the common centre to a central disc of
each unit ball, perpendicular to the segment joining the centres,
bounds the distances to all the ball centres by
$O_d(B)$. Undo the normalization for each type separately.
For this separate packing test first fix $N$, then take
$n\ge\lceil d\log_2 N\rceil$, and construct the list with that
$n$ so $S\ge N$. Choose just one representative per type in
this sublist. The preceding calculation of $\int T^2w$
needs only separation within a type, and thus applies to
the single representatives at $s=S$. Write $V'$ for the sum
of their volumes. The cone estimate
and Cauchy--Schwarz give, respectively,
\[
 |U_J|\lesssim_{d,B} V',\qquad
 (V'/2)^2\le\left(\int T^2w\right)\int_{U_J}w
       \lesssim_d(1+N/S)V'\int_{U_J}w .
\]
It follows that $|U_J|\lesssim_{d,B}\int_{U_J} w$, and summing
with any admissible weights gives
$\sum_J\lambda_J|U_J|\lesssim_{d,B}|U|/N$.
Let $N\to\infty$. This rules out the stated packing.
\end{proof}

\begin{corollary}[Classification of full assignment]\label{fullclass}
For a convex density basis and a fixed transverse product,
\eqref{assoutputs} holds uniformly if and only if
\[
       \sup_R\tau(R)<\infty\qquad\text{or}\qquad
                         \sup_{n\ge1}d_n<\infty .
\]
The common-centre condition of Theorem~\ref{starpack} holds
for some fixed parameters precisely in the first case.
\end{corollary}
\begin{proof}
For unbounded $\tau$ sum \eqref{assoutputs} over all rows and
apply \eqref{sharpassign} to obtain the necessary bound.
If $d_n$ is bounded, the partition at $j=0$ gives a single
probability vector $\pi_i=|W_i|/|U|$ for all $n$ and
$b_{in}=\pi_i/d_n$.

If $\tau$ is bounded by $T$, greedily take disjoint rows in
decreasing volume. Every omitted row meeting a previously
retained row $R$ lies in the ball of radius $2T|R|^{1/d}$
about any fixed point of $R$. One such ball covers all rows
discarded on account of $R$. Thus the selected volume is comparable to
$|U|$, and singleton groups of weight one suffice for the packing.
Here $h\asymp1$ and $d_n\asymp n$ by
Corollary~\ref{triadcor}. On each selected singleton use the
nested expansion shells from $j=0$ through $n$ and take $\pi_i$
proportional to the selected volumes, zero elsewhere.
Then $b_{in}=(1+n/2)|R_i|/(d_n|U|)$ on the selected rows.
This proves \eqref{assoutputs} with one vector at all levels.
\end{proof}

For example, when the equivalent assertions of
Corollary~\ref{overlapmom} hold under its hypotheses, one has
$d_n\gtrsim n$ by $\log s_n\asymp n$ and monotonicity of $h$.
In that case the classification leaves only bounded normalized
diameter for full assignment. This is a limitation of the stronger
test, with no negative conclusion about \eqref{adaptivecharge}.

\subsection{When cancellation of the extra cost is automatic}

\begin{proposition}[Independence of the transverse dimensions]\label{cancelcost}
Boundedness of $d_n$ for one fixed transverse product is
equivalent to boundedness for each fixed transverse product.
Its exact horizontal conditions are
\[
          h(t^2)\lesssim h(t),\qquad K_1(t)\asymp h(t)
                          \quad(t\text{ large}).
\]
Under these conditions \eqref{adaptivecharge} holds with zero
residual.
\end{proposition}
\begin{proof}
One has $d_n\gtrsim_m K_1(2^{2n})/h(2^n)$ by \eqref{transhalo},
restricting $K_m(s_n)$ to $u=M_\B\ind_E>2^{-2n}$. There the
logarithmic factor is at least a constant times $n^{m-1}$.
If $2^{n-1}<t\le2^n$, boundedness gives
$h(t^2)\le K_1(t^2)\lesssim h(2^n)\lesssim h(t)$, and hence
also $K_1(t)\lesssim h(t)$. Conversely
\[
 K_m(2^m s_n)\le(1+\log(2^m s_n))^{m-1}K_1(2^m s_n)
                 \lesssim_m n^{m-1}h(2^n)
\]
by a fixed number of squarings since $\log s_n\asymp n$.
Apply \eqref{transhalo} and Corollary~\ref{fullclass}.
The constants may depend on the fixed transverse dimensions.
\end{proof}

The next criterion can also work when $d_n$ is unbounded.

\begin{theorem}[Convex families between two product tests]\label{sandwich}
Let $\mathcal H$ be a homothety-invariant convex BF family with
horizontal projection $\B$ a convex density basis. Let $\mathcal L$
be a sparse family over $\B$ satisfying the hypotheses of
Theorem~\ref{sparsevertical}, and assume
\[
          M_{\mathcal L}\le D M_{\mathcal H},
          \qquad M_{\mathcal H}\le D M_{\mathcal P_m}.
\]
If \eqref{kmshift} holds for the projected basis with this $m$,
then $\mathcal H$ satisfies \eqref{adaptivecharge} with its
\emph{own} halo. The first comparison need only hold on indicators.
In particular $m+1>A$ suffices for the exponent of the projected
basis above. The same conclusion holds for $m=1$ if the projected
halo is at most logarithmic, $\Phi_\B(t)\lesssim t(1+\log t)$.
\end{theorem}
\begin{proof}
The upper comparison gives finite halo constants for $\mathcal H$,
hence density and doubling by the convex maximal theorem. Increase
$D$ to at least one. By Theorems~\ref{sparsevertical}
and~\ref{manycubes},
\[
 \Phi_{\mathcal P_m}(t)\lesssim H_m(t)
 \lesssim\Phi_{\mathcal L}(t)\le\Phi_{\mathcal H}(Dt)
 \lesssim\Phi_{\mathcal H}(t)\qquad(t>1).
\]
The full weak bound with the native gauge for $\mathcal P_m$
therefore passes to $\mathcal H$ by the upper comparison and
doubling. Apply Theorems~\ref{cost} and~\ref{descentassign}.
For $m=1$ under the last assumption, Corollary~\ref{triadcor}
gives $K_1(t)\asymp(1+\log t)^{1+j}$ with $j=0$ or $1$,
which implies \eqref{kmshift}.
\end{proof}

For instance one can start with the convex sparse products
having all transverse lengths in
$\{2^{-j}\diam A:j=0,1,\ldots\}$ in each block and add all
homotheties of any collection of convex rows with projections
in $\B$ and individual enclosures in $\mathcal P_m$ of uniformly bounded
volume ratio. The theorem covers these intermediate families.
It proves a residual estimate at their actual cost, which may be larger than the projected halo.

\section{Choosing a method of transfer}\label{choice}

\subsection{Six precise transfer rules}

Write $\mathcal A\preceq_{C,D}\mathcal V$ if for every $\delta>0$,
observer $x$ and nonnegative measurable $f$ one has
$M_{\mathcal A,\delta}f(x)\le C M_{\mathcal V,D\delta}f(x)$.
The constants are independent of all three arguments. In this
notation two successive comparisons have constants $C_1 C_2$ and
$D_1 D_2$. In particular, $C$ controls the change of height and
$D$ controls the shrinking of the rows. The following table gives
the tests. The numbered statements below specify their quantifiers.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.235\linewidth}
                  >{\raggedright\arraybackslash}p{.335\linewidth}
                  >{\raggedright\arraybackslash}p{.34\linewidth}@{}}
\toprule
Method & Geometric operation & Conclusion or test\\
\midrule
1. Inner exhaustion & $V_j\uparrow R$ &
$\B\preceq_{1,1}\mathcal V$ and \eqref{inner}\\[4pt]
2. Outer approximation & $O_j\supset R$, $|O_j\setminus R|\to0$,
$\diam O_j\to\diam R$ & $\B\preceq_{1,1}\mathcal O$, with reverse comparison by enclosure\\[4pt]
3. Fractional approximation & $k_R$ compared to $C\sum\pi_S k_S$ &
Zero deficit is equivalent to $\B\preceq_{C,D}\mathcal V$\\[4pt]
4. Independent lifting & $A\times Q_1\times\cdots\times Q_m$ &
$H_m$ for indicators, $T_m$ for general inputs\\[4pt]
5. Coupled lifting & $A\times Q$ with side in $\Gamma(A)$ &
Witness transfer and the class test \eqref{liftcondition}\\[4pt]
6. Descent & $R\mapsto(A_R,\ell_R)$ &
$M_\B\le b P_{\mathcal H}$ and the slab test of Lemma~\ref{slab}\\
\bottomrule
\end{tabular}
\end{center}

\begin{enumerate}
\item \emph{Inner exhaustion.} For each prototype independently
choose open $V_j$ increasing to it as sets. For $0<\theta<1$
keep a tail with $|V_j|\ge\theta|R|$ and
$\diam V_j\ge\theta\diam R$. Include all homotheties.
Then $\mathcal V\preceq_{1/\theta,1/\theta}\B$ as well as
the forward comparison. This is Proposition~\ref{inout}.
\item \emph{Outer approximation.} Use the two limits in the table
for each prototype and keep a tail. To have
$\mathcal O\preceq_{C,D}\B$ it suffices that every retained
$O$ lie in some $S\in\B$ with $|S|\le C|O|$ and
$\diam S\le D\diam O$. The enclosure must cover the additional
observers. Section~\ref{approx} shows why volume alone fails.
\item \emph{Fractional approximation.} For each $\delta>0$,
$x\in R\in\B$ with $\diam R<\delta$ and $\epsilon>0$, require
a finite probability vector on $S\in\mathcal V$ with
$x\in S$ and $\diam S<D\delta$ satisfying
\[
               \int(k_R-C\textstyle\sum_S\pi_S k_S)_+<\epsilon .
\]
This vector works for every $0\le f\le T$, with additive error
$T\epsilon$. Taking the infimum and then truncating gives the
comparison. Theorem~\ref{duality} gives necessity.
\item \emph{Independent lifting.} For every base row take every
tuple of transverse cubes, with all side lengths chosen separately.
For a doubling gauge $G$ the exact test for $W_{\mathcal P_m}(G)$
is $T_m(f,\lambda)\lesssim\int G(|f|/\lambda)$ for every $f,\lambda$.
For a native assertion first identify $G$ with the product halo
up to constants using \eqref{transhalo} and verify doubling.
\item \emph{Coupled lifting.} Choose $\Gamma$ as in
Theorem~\ref{anylift}. One permitted short side per row suffices
to transfer pointwise failure. To preserve all native inputs one
needs precisely \eqref{liftcondition}. Any larger menu remains
subject to the same test with its own halo.
\item \emph{Descent.} For every projected row $A$ and $x\in A$
apply rule 3 without a diameter cutoff, replacing $k_S$ by
$\ell_R$ for projections $A_R\ni x$, and $C$ by $b$.
This gives $M_\B\le b P_{\mathcal H}$. With the additional comparison $M_{\mathcal H}\le
cM_{\B\otimes\Q_k}$, doubling and lower power type greater than
one for $\Phi_\B$, Theorem~\ref{down} gives equivalence of
the native assertions.
\end{enumerate}

Two-sided comparisons in rules 1--3 transfer a doubling native
endpoint by Proposition~\ref{inout} and the argument following it.
Without the comparison hypotheses, introducing or deleting
independent variables may change the native class, even for
convex sets. For instance the planar rectangle basis and its
one-dimensional projection have orders $t(1+\log t)$ and $t$
above one by Corollary~\ref{powers}.

\subsection{Fractional occupancy for signed increments}
There is another use of fractions in the programme.
For a line section $G$ that is a finite union of intervals and a
finite mesh of cells $I$ on a containing interval, set
$m_I=|G\cap I|/|I|$. For a continuous primitive $P$ let $L P$
denote its piecewise linear interpolant. With
$\Delta_{(a,b)}P=P(b)-P(a)$ and increments summed over components,
\[
              \sum_I m_I\,\Delta_I P=\Delta_G(L P).
\]
Indeed the slope of $L P$ on $I$ is $\Delta_I P/|I|$.
Merge touching components, which does not change increments,
and let $n$ be the resulting number. If the largest cell length
is at most $\delta$,
the difference from $\Delta_G P$ is at most $2n\omega_P(\delta)$,
since $|P-LP|\le\omega_P(\delta)$ at each endpoint, where
$\omega_P$ is the modulus of continuity. Fractions preserve
linearity when these increments are then added across sections.
Replacing $m_I$ by $\ind_{\{m_I=1\}}$ or $\ind_{\{m_I>0\}}$ is
nonlinear. For instance two disjoint halves of a cell with opposite
coefficients $1$ and $-1$ have zero fractional sum, while grouping
the first half as two separate quarter-cell sections and retaining
the second as one section gives outer sum $1+1-1=1$.
There is no order comparison for signed increments analogous to
that for positive integrals. After division by a shrinking length
even the preceding modulus estimate needs a scale-dependent mesh.
This distinguishes the occupancy argument of \cite[Section 8, equation (19)]{denjoy}
from the positive mixtures in Theorem~\ref{duality}.

\subsection{A common transformation across all rows}

We give the full transport argument on probability spaces. Let
$(X,\mu)$ and $(Y,\nu)$ be probability spaces. Let $P$ send
functions on $X$ to functions on $Y$ by integrating against a
probability kernel $P(y,dx)$, with
$\int_Y P(y,E)\,d\nu(y)=\mu(E)$ for measurable $E\subset X$.
Let $Q$ be a probability kernel in the reverse direction with
$\int_X Q(x,F)\,d\mu(x)=\nu(F)$ for measurable $F\subset Y$.
Thus the two operators preserve constants and integrals.
No inverse or common underlying bijection is assumed.

For a nonnegative measurable $u$ on a probability space of
measure $\sigma$, write $\|u\|_{p,\infty}=
\sup_{\lambda>0}\lambda\,\sigma\{u>\lambda\}^{1/p}$.
Let $M_X,M_Y$ be measurable positive maximal operators,
for example suprema of countably many positive averaging
operators on their respective spaces. We require the same
$P,Q$ for all rows. A sufficient condition for
\begin{equation}\label{coupled}
          M_X f\le D Q(M_Y(P f))\qquad(f\ge0)
\end{equation}
is that each row operator on $X$ be dominated by $D$ times
a probability mixture of operators $Q T P$, where $T$ ranges
over the rows on $Y$. Use finite mixtures, or require joint
measurability in the row parameter and the spatial variable for
the integrals used in a mixture. For each $f$ require the
comparisons on $X$, including those after applying $Q$, to hold
simultaneously off one null set. This is automatic for countably
many almost-everywhere row comparisons. Indeed
$T(Pf)\le M_Y(Pf)$ and $Q$ is positive. The marginal assumption
also gives $Q(x,N)=0$ for $\mu$-almost every $x$ whenever
$\nu(N)=0$. Thus an almost-everywhere comparison on $Y$ passes
through $Q$. For a fixed measurable mixture, Tonelli handles
individual exceptional sets. Taking the simultaneous supremum
on $X$ now gives \eqref{coupled}.

\begin{proposition}[Transport of weak estimates]\label{common}
Let $1<p<\infty$. If \eqref{coupled} holds and
$\|M_Y g\|_{p,\infty}\le B\|g\|_p$ for nonnegative $g$,
then $\|M_X f\|_{p,\infty}\le D p' B\|f\|_p$ for nonnegative $f$,
where $p'=p/(p-1)$.
\end{proposition}
\begin{proof}
Jensen's inequality and the marginal condition give
$\|P f\|_p\le\|f\|_p$. For any measurable $E\subset X$ and
$h\ge0$ on $Y$, use the kernel formula and Tonelli to obtain
\[
 \begin{aligned}
 \int_E Qh\,d\mu
 &=\int_0^\infty\int_E Q(x,\{h>t\})\,d\mu(x)\,dt\\
 &\le\int_0^\infty
       \min\big(\mu(E),\|h\|_{p,\infty}^p t^{-p}\big)\,dt\\
 &=p'\|h\|_{p,\infty}\mu(E)^{1-1/p}.
 \end{aligned}
\]
For the last equality split at $\|h\|_{p,\infty}\mu(E)^{-1/p}$
when both quantities are positive and finite. Zero and infinite
bounds follow directly. Use $h=M_Y(Pf)$ and $E=\{M_Xf>\lambda\}$.
The left side is at least $\lambda\mu(E)/D$, proving the result.
\end{proof}

Allowing a separate change of variables for every row can destroy
uniformity. Partition the unit interval up to null endpoints into
$N+1$ equal intervals $E,F_1,\ldots,F_N$. Set
$T_i f=\ind_{E\cup F_i}\avg_{E\cup F_i}|f|$.
The map interchanging $F_1$ and $F_i$ by translations and fixing
the remaining intervals preserves measure and conjugates $T_1$
to $T_i$. Jensen gives $\|T_i f\|_p\le\|f\|_p$.
Yet $\max_i T_i\ind_E=1/2$ almost everywhere, so the maximum has
weak $(p,p)$ norm at least $(N+1)^{1/p}/2$ by taking thresholds
increasing to $1/2$. Thus the individual conjugacies cannot
supply a common comparison with constants independent of $N$.

The restriction $p>1$ is also necessary for general probability
kernels. On $(0,1)$ take $P$ to be the identity, $Qh=\int_0^1h$
and $M_Y$ the uncentred maximal operator over subintervals.
This operator has weak type $(1,1)$. For example, cover a compact
subset of a strict level set by a finite list of successful
intervals. Select disjoint intervals greedily in decreasing length.
Their triples cover the list, proving a bound of $3\|f\|_1/\lambda$
by exhaustion. For $N\ge1$ let $f_N=N\ind_{(0,1/N)}$. Then
$M_Y f_N(t)=h_N(t)=\min(N,1/t)$ almost everywhere. For $t>1/N$,
moving the left endpoint to zero only increases the proportion
of the input interval, and the right endpoint can decrease to $t$.
Hence
\[
       \|h_N\|_{1,\infty}=1,\qquad
       \|Qh_N\|_{1,\infty}=1+\log N,\qquad \|f_N\|_1=1.
\]
In particular \eqref{coupled} alone cannot prove a weak $(1,1)$
estimate, even for $M_X=Q M_Y$. This operator itself is a
supremum of positive averages. Indeed, enumerate the intervals
with rational endpoints, including $(0,1)$ first. For the first
$k$ intervals take measurable choices assigning to each point an
interval containing it. Each fixed choice followed by integration
is a positive linear average. The largest integral is obtained
by choosing a maximizing interval at each point, resolving ties
by the first index. Monotone convergence in $k$ gives $Q M_Y$,
since rational intervals recover the supremum by approximation
on bounded inputs and then by truncation.
A measure-preserving change of variables alone preserves
distribution functions at every exponent.

\subsection{Conclusions and remaining distinctions}

\emph{Geometry and symmetry.}
Theorem~\ref{cost} separates the cost of activating a finite union
from the replication needed to produce a shrinking witness.
Theorem~\ref{treethm} shows that even on a fixed space with a fixed
similarity group, the incidence of the regions can change the endpoint.
In Euclidean space the tube estimate \eqref{tube} restricts which
incidences can persist under all permitted copies. Inner exhaustion
and lifting preserve specified features once such a family has been
obtained. Both methods need separate estimates on the observing
points and the normalized integration measures.

\emph{The limit of a descent argument.}
Corollary~\ref{fullclass} characterizes full assignment,
and Proposition~\ref{cancelcost} shows why boundedness of its
scalar factor is independent of the fixed transverse dimensions. The lists of
Theorem~\ref{randomobstruct} distinguish full assignment from
a bound for the residual. Theorem~\ref{sandwich} gives a positive
conclusion for families between two product tests. These results
leave open whether arbitrary convex density bases differentiate
their own native classes. The unresolved implication is unnecessary
for the transfer rules above.

\emph{How does a common weak bound change the sharp error?}
Theorem~\ref{diffweak} computes the sharp weak constant for
convex rows. Theorem~\ref{minweak} gives the whole admissible
range $L\ge2^d$ for the box-union problem. At $2^d$ even the
diameter-restricted operators agree on all inputs.
For every finite admissible bound $L$, the extremal error is strictly
smaller than $1/W(K)$. Theorem~\ref{fixedL} proves that the improvement
has sharp order $1/L$ for fixed $d,K,C$. Theorems~\ref{zerobudget}
and~\ref{nearminimum} give ranges with exactly zero error.
At unit budget \eqref{unitorder28} gives the sharp order $(1-2^d/L)/K$
in all dimensions, even with bounded open rows in place of
finite box unions. The estimates \eqref{restart30} and
\eqref{detgrid29} give explicit constants. On the line
\eqref{manyline29} fixes the leading coefficient as $K$ grows.
Theorems~\ref{finiteE} and~\ref{lineformula} give exact
variational representations. On the line \eqref{singlelimit30}
identifies the open and finite-union suprema and uses a single
limit. Theorem~\ref{powerprice30} evaluates the one-height
problem with a power witness on an interval. A closed evaluation
for unrestricted rows and witnesses at general finite $L$ and
the leading coefficient
of the large-$L$ gap remain open.

\emph{When does one set suffice over many thresholds?}
Theorem~\ref{overlaptest} answers the integrated question by a finite
test on intersection volumes, and Proposition~\ref{simulLP} gives
the simultaneous test. Under $a_{2k}\lesssim a_k$,
Theorem~\ref{stacks} makes the two equivalent. Theorem~\ref{triad}
also produces simultaneous witnesses directly from separated widths.
Proposition~\ref{sparse} shows the necessity of allowing dependence on
the terminal threshold. The criteria do not assert that every basis
of a given growth order satisfies them.

\emph{Which failures lift?}
Theorem~\ref{anylift} applies from any positive dimension to
any larger finite dimension. A divergence witness at a power
halo $t^p$, $p>1$, lifts with its native integrability intact.
At a general halo, transfer of the averages is unconditional
for the indicated scales. Transfer of the input cost requires a
new estimate. For the entire class the exact test is
\eqref{liftcondition}. For a given witness the exact test is its
lifted modular. For existence of a common witness use
Theorem~\ref{survive} under doubling or
Theorem~\ref{sharpcommon} in general. Theorem~\ref{allfast} gives
one such witness for all finite cube products whenever the base
halo admits no polynomial upper bound. Corollary~\ref{exptransfer}
gives equality of the sharp oscillation bounds for lower power
type $p>1$, even when a full class comparison is unavailable.
Corollary~\ref{flip} illustrates
why the number of independent blocks matters.
Theorem~\ref{onecoord} gives opposite endpoints from a single
planar basis by changing the scale rule for one new coordinate.
Section~\ref{twomechanisms} distinguishes non-power growth on
the line from the extra logarithmic factor created by a critical
product. Theorems~\ref{inverseproduct} and~\ref{sectiondual}
treat decreasing corrections as well. For example an unbounded
ratio of product to projected halos is consistent with survival
of some divergent tensors. Theorem~\ref{prodsharp13} gives
the distributional threshold for all placements in this product
model. Section~\ref{register} records both directions for the
eight families.
The equality of sharp errors in Theorem~\ref{stageerror} depends
on separation of stages. The collapse of the exact-coincidence
pair in Theorem~\ref{cutimages} concerns ordinary image bases.
The distinction is already visible for a linear map. The
smaller family can have the native endpoint while its
ordinary projection fails at the projected halo. Descent
through the densities $\ell_R$ retains the information
needed for comparison. Taken together, the finite cost
criterion, the approximation bounds and the product
formulae give tests for transfer in either direction.
The examples show why one must specify both the geometry
and the integrability cost when stating what survives.

Theorems on existence at a given growth order have different
quantifiers. Section~\ref{onedexist} states the equivalences
and the distinction for connected and convex rows.

\section*{Acknowledgments}
The author conceived the research and devised its mathematical
framework. AI tools were used to assist with mathematical
deductions and manuscript preparation.

\renewcommand{\bibliofont}{\fontsize{9.2}{10.9}\selectfont}


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{deguzman} M. de Guzm\'an,
\emph{Differentiation of Integrals in $\R^n$},
Lecture Notes in Mathematics, vol.~481, Springer, 1975.
\bibitem{goel} D. Goel,
\emph{De Guzm\'an's (1975) Halo Conjecture Is False},
Hexagon preprint 2612.01576v1, 2026.
\url{https://hexagonmath.org/2612.01576v1}.
\bibitem{structure} F. Sun,
\emph{Beyond the Halo Conjecture: Structure and Extensions},
arXiv:2612.20778v1, 2026.
\url{https://arxiv.org/abs/2612.20778}.
\bibitem{exact} F. Sun,
\emph{Beyond the Halo Conjecture: Exact Halo Coincidence and Opposite
Differentiation}, Hexagon preprint 2612.04992v1, 2026.
\url{https://hexagonmath.org/2612.04992v1}.
\bibitem{dualitypaper} F. Sun,
\emph{Beyond the Halo Conjecture: Duality, Cardinality and the
Logarithmic Boundary}, Hexagon preprint 2612.04981v1, 2026.
\url{https://hexagonmath.org/2612.04981v1}.
\bibitem{perspective} F. Sun,
\emph{Beyond the Halo Conjecture: Counterexamples in Perspective},
Hexagon preprint 2612.02435v1, 2026.
\url{https://hexagonmath.org/2612.02435v1}.
\bibitem{positive} F. Sun,
\emph{Beyond the Halo Conjecture: Positive Subclass Certification},
Hexagon preprint 2612.02488v1, 2026.
\url{https://hexagonmath.org/2612.02488v1}.
\bibitem{nonpower} F. Sun,
\emph{Beyond the Halo Conjecture: Non-Power Counterexamples and Nonconstructive Existence},
Hexagon preprint 2612.03567v1, 2026.
\url{https://hexagonmath.org/2612.03567v1}.
\bibitem{translationpaper} F. Sun,
\emph{Beyond the Halo Conjecture: The Sharp Endpoint under Translations},
Hexagon preprint 2612.04984v1, 2026.
\url{https://hexagonmath.org/2612.04984v1}.
\bibitem{continuouspaper} F. Sun,
\emph{Beyond the Halo Conjecture: Continuous Common Halos at Every Diameter},
Hexagon preprint 2612.04987v1, 2026.
\url{https://hexagonmath.org/2612.04987v1}.
\bibitem{exceptionpaper} F. Sun,
\emph{Beyond the Halo Conjecture: Exceptional Diameters and the Geometry of Halo},
Hexagon preprint 2612.04989v1, 2026.
\url{https://hexagonmath.org/2612.04989v1}.
\bibitem{denjoy} F. Sun,
\emph{Beyond the Halo Conjecture: Approximate Differentiation of
Denjoy--Khinchin Integrals}, Hexagon preprint 2612.08342v1, 2026.
\url{https://hexagonmath.org/2612.08342v1}.
\bibitem{convexpaper} F. Sun,
\emph{Beyond the Halo Conjecture: Convex Bases and Solyanik Estimates},
Hexagon preprint 2612.08345v1, 2026.
\url{https://hexagonmath.org/2612.08345v1}.
\bibitem{finitepaper} F. Sun,
\emph{Beyond the Halo Conjecture: Finite Tests and Sharp
Differentiation Classes}, Hexagon preprint 2612.08350v1, 2026.
\url{https://hexagonmath.org/2612.08350v1}.
\bibitem{solyanik} A. Solyanik,
\emph{Maximal operators over convex bases in the plane},
arXiv:2612.28006, 2026.
\url{https://arxiv.org/abs/2612.28006}.
\bibitem{fht} A. Figalli, P. van Hintum and M. Tiba,
\emph{Sharp quantitative stability of the Brunn--Minkowski inequality},
arXiv:2310.20643, 2023.
\url{https://arxiv.org/abs/2310.20643}.
\bibitem{janak} P. Janakiraman,
\emph{Limiting weak-type behavior for singular integral and maximal operators},
Trans. Amer. Math. Soc. \textbf{358} (2006), 1937--1952.
\url{https://doi.org/10.1090/S0002-9947-05-04097-3}.
\bibitem{houwu} X. Hou and H. Wu,
\emph{On the limiting weak-type behaviors for maximal operators
associated with power weighted measure},
Canad. Math. Bull. \textbf{62} (2019), 313--326.
\url{https://doi.org/10.4153/CMB-2018-017-2}.
\bibitem{radocover} G. M. Dall'Ara and A. Dumitrescu,
\emph{Rado's covering problem for cubes and balls: a survey},
arXiv:2604.17509v3, 2026.
\url{https://arxiv.org/abs/2604.17509v3}.
\bibitem{grafkin} L. Grafakos and J. Kinnunen,
\emph{Sharp inequalities for maximal functions associated with general measures},
Proc. Roy. Soc. Edinburgh Sect. A \textbf{128} (1998), 717--723.
\url{https://doi.org/10.1017/S0308210500021739}.
\bibitem{steinStrom} E. M. Stein and J.-O. Str\"omberg,
\emph{Behavior of maximal functions in $\R^n$ for large $n$},
Ark. Mat. \textbf{21} (1983), 259--269.
\url{https://doi.org/10.1007/BF02384314}.
\bibitem{profiles} F. Sun,
\emph{Beyond the Halo Conjecture: Nonlinear Images and
Exterior Density Profiles}, companion manuscript, 2026.
\end{thebibliography}
\end{document}